\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={The Hibi\textendash Li (2016) conjecture is fully resolved, and other miscellanea},pdfauthor={Dave Goel},pdfsubject={Order polytopes, chain polytopes, face numbers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{exampleinner}[theorem]{Example}
\newenvironment{example}{\pushQED{\qed}\exampleinner}{\popQED\endexampleinner}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\dir}{dir}
\newcommand{\RR}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathcal C}
\newcommand{\SSS}{\mathcal S}
\newcommand{\TT}{\mathcal T}
\newcommand{\Refine}{\mathcal R}
\title{The Hibi--Li (2016) conjecture is fully resolved, and other miscellanea}
\author{Dave Goel}
\date{\small First version: October 23, 2026. This version: November 24, 2026.}

\begin{document}
\maketitle

\begin{abstract}
We prove the equality part of the Hibi--Li (2016) conjecture, its last
open part: for every $n$-element poset $P$ and every $2\leq k\leq n-1$,
if the chain polytope $\CC(P)$ and the order polytope $\OO(P)$ have the
same number of $k$-dimensional faces, then they are unimodularly
equivalent. Its inequality part, that $\CC(P)$ has at least as many
$k$-dimensional faces as $\OO(P)$, was first proved by Fourier; for edges
the equality part fails, since the two polytopes always have the same
number of edges. So the conjecture is now fully resolved.\footnote{\raggedright This is an expanded version of the following focused version~\cite{Gshort}: \url{https://hexagonmath.org/2611.00512}} The second
version of Fourier's preprint gives an independent proof of the equality
part.
Both parts follow from two theorems. First, the face numbers of a
bounded marked chain-order polytope weakly increase when its chain part
grows; the partition is arbitrary, and the marking may be real and
degenerate. Its admissible case is also proved, independently, in the
second version of Fourier's preprint. Second, for an ordinary $n$-element poset $P$ whose order and
chain polytopes are not unimodularly equivalent, we prove the sharp
inequalities
$f_k(\CC(P))-f_k(\OO(P))\geq\binom{n-3}{k-2}$ for $2\leq k\leq n-1$.
We characterize the posets for which all these bounds are attained at once, and the set of indices $k$ at which the bound is attained. For posets whose order and chain polytopes differ by one in the number of $2$-faces, we obtain a sharper bound that depends on the difference of the facet numbers. For nested chain parts $C\subseteq C'$ in the bounded marked setting, equality of facet numbers is equivalent to affine equivalence; integral markings give
lattice equivalence. We prove that regular marked posets have
irredundant canonical facet descriptions for every partition, including
when maximal elements are unmarked. In that unbounded setting, a switch, which adds one element to the chain part, weakly increases every face number if the element has an upper endpoint, and weakly decreases every face number otherwise. A nonzero change has its nonzero coefficients exactly in an interval of degrees that ends one below the dimension. Its quotient by $(1+t)^2$ for an increase, and by $1+t$ for a decrease, has coefficients of the sign of the change. A connected example shows that increases and decreases can cancel along a nested sequence.
For bounded marked posets and several pairwise incomparable switched
order elements, the alternating sum of face polynomials is a
higher-order subdivision defect. It obeys a sign rule under mutual
transversality, and for layered posets whose distinct lower and upper
neighbourhoods form Berge-acyclic families; without these hypotheses the sign rule can fail, and the defect can have coefficients of both signs. When all these
neighbourhoods have two elements, the defect is, up to sign, a power of
$2+t$ times the chromatic polynomials of the lower and the upper
neighbourhood graph, evaluated at $-t$; the sign rule then holds exactly
when both graphs are forests. For neighbourhoods of any size, the
defect of a layered poset is, up to sign and a power of $2+t$, a product
of two alternating sums of chromatic polynomials of hypergraphs at $-t$;
for neighbourhoods with three or more elements, Berge-acyclicity is not
necessary for the sign rule. The arguments
combine fixed-height lifts and clipped markings with general
transverse-subdivision results proved in the appendices.
\end{abstract}

\noindent\emph{This is the expanded version of the paper ``The Hibi--Li \textup{(2016)} conjecture is fully \mbox{resolved}''~\cite{Gshort}, at} \url{https://doi.org/10.5281/zenodo.23704734}\spacefactor=3000

\section{Results and conventions}\label{sec:results}
Table~\ref{tab:main} compares the three main results with the best results known
before this paper.

\begin{table}[t]
\centering\small
\caption{The three main results and the best results known before this paper.}\label{tab:main}
\begin{tabular}{@{}p{0.45\textwidth}@{\hspace{0.03\textwidth}}p{0.52\textwidth}@{}}
\toprule
Best result before this paper & New result\\
\midrule
Part~(b) was known for $k=2$ \cite[Theorem~43]{FLM} and for
$k=n-1$ \cite{HL}, and was open for $3\leq k\leq n-2$
\cite[Section~5]{Lee}; for $k=1$ it fails, since the numbers of edges
always agree \cite{HibiEdges}. Part~(a), the inequality, was proved by
Fourier \cite{Fourier}.
& \emph{The Hibi--Li \textup{(}2016\textup{)} conjecture is fully
resolved:} we prove its last open part, the equality part (part~(b)
of \cite[Conjecture~2.4]{HL}), for every $2\leq k\leq n-1$. For an
$n$-element poset $R$, equal numbers of $k$-dimensional faces,
$f_k(\OO(R))=f_k(\CC(R))$, force $\OO(R)$ and $\CC(R)$ to be
unimodularly equivalent (Corollary~\ref{cor:equality}).
Proved independently in the second version of Fourier's preprint \cite[Theorem~8.2]{FourierV2}.\\
\addlinespace
A gap of at least $1$ for $k=2$ and $k=n-1$, where
$\binom{n-3}{k-2}=1$ (from the results in the row above); no positive
lower bound for $3\leq k\leq n-2$ \cite[Section~5]{Lee}. A formula for
the difference of the facet numbers \cite[Theorem~2.1]{FourierGap}.
& \emph{Sharp gap:} $f_k(\CC(R))-f_k(\OO(R))\geq\binom{n-3}{k-2}$ for
$2\leq k\leq n-1$ whenever the two polytopes are not unimodularly
equivalent; for every $n\geq5$ some $R$ attains all these bounds
(Theorem~\ref{thm:sharp}).\\
\addlinespace
The admissible, unmarked case of \cite[Conjecture~5.3]{FF}, proved in
\cite{Fourier}; earlier, for maximal ranked posets, the unmarked case
in which $C$ consists of the elements of rank at most $j$
\cite[Theorem~4.1]{AFJ}. The vertex
case of \cite[Conjecture~5.1]{FF} was open \cite[Remark~5.2(3)]{FF}.
& \emph{Bounded marked monotonicity:} $F_{Q_C(P,\lambda)}\leq F_{Q_{C'}(P,\lambda)}$
for all $C\subseteq C'$, for every partition and every order-preserving
real, possibly degenerate, marking (Theorem~\ref{thm:marked}). This
contains \cite[Conjectures~5.1 and~5.3]{FF}, and it proves
the bounded part of \cite[Conjecture~7.10]{FFLP}, whose version for
unbounded polyhedra fails (Example~\ref{ex:cone}). In particular, it
contains part~(a) of the Hibi--Li (2016) conjecture,
$f_k(\OO(R))\leq f_k(\CC(R))$, first proved by Fourier \cite{Fourier}.
The admissible case (order ideals $C\subseteq C'$), which includes
\cite[Conjectures~5.1 and~5.3]{FF} for order-preserving markings, is proved independently in the second version of
Fourier's preprint \cite[Theorem~8.1]{FourierV2}; non-admissible partitions are new here.\\
\bottomrule
\end{tabular}
\end{table}

\noindent The new results of the paper are listed below; the notation is fixed after the list and in the sections cited.
\begin{itemize}
\item \emph{The Hibi--Li \textup{(}2016\textup{)} conjecture is fully
  resolved} \textup{(}Theorem~\ref{thm:sharp} and
  Corollary~\ref{cor:equality}\textup{)}. We prove its equality part,
  which was open for $3\leq k\leq n-2$ \cite[Section~5]{Lee}: for every
  $n$-element poset $R$ and every $2\leq k\leq n-1$,
  $f_k(\OO(R))=f_k(\CC(R))$ only if $\OO(R)$ and $\CC(R)$ are
  unimodularly equivalent. Its inequality part,
  $f_k(\OO(R))\leq f_k(\CC(R))$, was first proved by Fourier
  \cite{Fourier} and is also contained in Theorem~\ref{thm:marked}
  (next item). For $k=1$ the equality part fails, since the numbers of
  edges always agree \cite{HibiEdges}. The second version of Fourier's preprint
  \cite[Theorem~8.2]{FourierV2} gives an independent proof of the equality part.\footnote{The first version of this paper, with the equality part, was posted on October~24, 2026, and shared with Prof.~Fourier. Later, on \mbox{October}~29, 2026, the second version of Fourier's preprint~\cite{FourierV2} was posted; it proves the equality part independently. \mbox{However}, unlike Fourier's later preprint, our earlier proof also gives a sharp lower bound (Theorem~\ref{thm:sharp}), already in that first version, and the results of the short paper~\cite{Gshort} are also formalized in Lean~4. The first version is at \mbox{\url{https://doi.org/10.5281/zenodo.23601976}}}
\item \emph{Bounded marked monotonicity} \textup{(}Theorem~\ref{thm:marked}\textup{)}.
  The face numbers of a bounded marked chain-order polytope weakly
  increase when its chain part grows. The partition is arbitrary, and the
  marking may be real and degenerate. This contains Conjectures~5.1
  and~5.3 of~\cite{FF} for order-preserving markings, including the vertex
  case of Conjecture~5.1, and proves the bounded part of
  \cite[Conjecture~7.10]{FFLP}. The admissible case, which contains both conjectures,
  is also proved, independently, in the second version of Fourier's preprint
  \cite[Theorem~8.1]{FourierV2}; non-admissible partitions are new here.
\item \emph{Boundedness is needed} \textup{(}Example~\ref{ex:cone} and
  Remark~\ref{rem:fflp-footnote}\textup{)}. For polyhedra with only the
  minimal elements marked, Conjecture~7.10 of~\cite{FFLP} fails as stated: a
  cone over a square becomes an orthant, and the numbers of rays and of
  facets both decrease. The same example shows that the extension of
  \cite[Proposition~2.8]{FFLP} in a footnote of that preprint fails.
\item \emph{The sharp unmarked gap} \textup{(}Theorem~\ref{thm:sharp} and
  Corollary~\ref{cor:equality}\textup{)}. For an $n$-element poset $R$ whose
  order polytope and chain polytope are not unimodularly equivalent,
  $f_k(\CC(R))-f_k(\OO(R))\geq\binom{n-3}{k-2}$ for $2\leq k\leq n-1$, and
  for every $n\geq5$ some $R$ attains all these bounds. So equality of a
  single face number $f_k$, $2\leq k\leq n-1$, forces unimodular
  equivalence. This proves part~(b) of \cite[Conjecture~2.4]{HL} for all
  these $k$; the cases $3\leq k\leq n-2$ were open.
\item \emph{Equality cases and tight indices}
  \textup{(}Theorems~\ref{thm:sharp-equality}, \ref{thm:single-equality},
  \ref{thm:gap-one-twofaces} and~\ref{thm:several-stars-twofaces}, and
  Corollary~\ref{cor:tight-index-sets}\textup{)}. For these posets we
  characterize equality in the whole sharp bound by four poset conditions;
  equality in one coefficient $f_k$, $3\leq k\leq n-2$, already forces it.
  We characterize the posets whose order and chain polytopes differ by one in the number of $2$-faces.
  Call $k\in\{2,\ldots,n-1\}$ \emph{tight} for $R$ if
  $f_k(\CC(R))-f_k(\OO(R))=\binom{n-3}{k-2}$. For every $n$-element poset
  $R$ whose order polytope and chain polytope are not unimodularly
  equivalent, the set of tight indices is $\{2,\ldots,n-1\}$,
  $\{2,n-1\}$, $\{n-1\}$, $\{2\}$ or empty, and
  Corollary~\ref{cor:tight-index-sets} says which.
\item \emph{A prescribed facet difference}
  \textup{(}Theorem~\ref{thm:twin-fixed-gap} and
  Corollary~\ref{cor:twin-fixed-strict}\textup{)}. For such a poset, if the
  numbers of $2$-faces differ by one and the numbers of facets by $m$, then
  $1\leq m\leq n-4$ and
  $F_{\CC(R)}-F_{\OO(R)}\geq t^2(1+t)^{n-m-2}\bigl((1+t)^m-t^m\bigr)$. The
  bound is attained for all such $n$ and $m$, its equality cases are
  characterized, and equality in one coefficient of degree $k$, for some $3\leq k\leq n-2$, forces equality in the whole bound.
\item \emph{Marked equality} \textup{(}Theorem~\ref{thm:zero-defect} and
  Corollary~\ref{cor:nested-affine}\textup{)}. For nested chain parts $C\subseteq C'$ in the bounded marked setting, with polytopes of positive
  dimension, equality of facet numbers, equality of
  all face numbers and affine equivalence are equivalent; the equivalence
  can be chosen as an ambient map with linear part in
  $\operatorname{GL}_{|P\setminus A|}(\mathbb Z)$, and integral
  markings give lattice equivalence. For one switch, unless the two
  polytopes are affinely equivalent, the face polynomial grows by at least
  $t^{e-2}(1+t)^2$, where $e+1$ is the dimension of the two polytopes.
  For $C=\varnothing$ and $C'=P\setminus A$, in dimension at least $3$, the equivalence of
  equal facet numbers and affine equivalence also follows from \cite[Theorem~8.2]{FourierV2}, obtained
  independently.
\item \emph{Regularity implies tameness}
  \textup{(}Theorem~\ref{thm:regular-tame}\textup{)}. If all minimal
  elements are marked and the marked poset is regular, the canonical rows
  give an irredundant facet description for every partition, also when
  maximal elements are unmarked; so the marked poset is tame in the sense
  of \cite[Definition~7.1]{FFLP}.
\item \emph{Comparison without marked maxima}
  \textup{(}Theorem~\ref{thm:unbounded-directions},
  Corollaries~\ref{cor:unbounded-single-support}
  and~\ref{cor:unbounded-nested-support},
  Theorem~\ref{thm:unbounded-single-equality} and
  Example~\ref{ex:nested-unbounded-cancellation}\textup{)}. When all minimal
  elements are marked, a switch weakly increases every face number if the switched element has an upper endpoint chain (the \emph{increasing regime}, Section~\ref{sec:unbounded-directions}), and weakly decreases every face number otherwise (the \emph{decreasing regime}).
  A nonzero change has its nonzero coefficients exactly in the degrees
  $r,\ldots,N-1$ for some $r$, where $N$ is the dimension, and its quotient by $(1+t)^2$ in the increasing regime, and by $1+t$ in the decreasing regime, has coefficients of the sign of the change. For one switch we give an exact facet formula, and
  in positive dimension equality of facet numbers is equivalent to affine
  equivalence. A connected example shows that along a nested sequence the
  facet changes of the two regimes can cancel although the polyhedra are
  not affinely equivalent.
\item \emph{Several switches} \textup{(}Theorems~\ref{thm:ss-identity}
  and~\ref{thm:ss-sign}, Corollary~\ref{cor:ss-binomial} and
  Proposition~\ref{prop:ss-product}\textup{)}. For bounded marked posets and
  several pairwise incomparable switched order elements, the alternating
  sum of face polynomials is a higher-order subdivision defect. Under
  mutual transversality it obeys a sign rule and a binomial lower bound;
  Proposition~\ref{prop:ss-product} gives a poset criterion for mutual
  transversality.
\item \emph{Layered posets} \textup{(}Theorems~\ref{thm:ss-layered},
  \ref{thm:ss-hyperforest}, \ref{thm:ss-graphs}
  and~\ref{thm:ss-chromatic}\textup{)}. For layered posets the alternating
  sum is a product of a lower and an upper factor, and the sign rule holds
  when the distinct lower and the distinct upper neighbourhoods form
  Berge-acyclic families. When all neighbourhoods have two elements, the
  alternating sum is, up to sign, a power of $2+t$ times the chromatic
  polynomials of the lower and the upper neighbourhood graph at $-t$, and
  the sign rule holds exactly when both graphs are forests. For
  neighbourhoods of any size it is, up to sign and a power of $2+t$, a
  product of two alternating sums of chromatic polynomials of hypergraphs
  at $-t$.
\item \emph{Neighbourhoods with three or more elements}
  \textup{(}Theorems~\ref{thm:ss-pendant}, \ref{thm:ss-leading},
  \ref{thm:ss-trees} and~\ref{thm:ss-four}, Corollary~\ref{cor:ss-incomparable},
  and Examples~\ref{ex:ss-not-necessary} and~\ref{ex:ss-mixed}\textup{)}.
  Berge-acyclicity is then not necessary for the sign rule. We give
  sufficient conditions on the groups of neighbourhoods and the leading
  term at $t=-1$. When the groups are single sets, two-member groups
  whose members are not contained in each other, or three-member core
  groups, we determine the sign of every coefficient; each three-member
  core group flips the sign. If the distinct lower neighbourhoods, or the distinct upper ones, form one four-member group as in Theorem~\ref{thm:ss-four}, the conclusion of Theorem~\ref{thm:ss-hyperforest} fails for them unless their factor is zero. The proofs of
  Theorems~\ref{thm:ss-trees} and~\ref{thm:ss-four} use exact computer
  checks; the programs and their outputs are ancillary files of this
  paper. In
  Example~\ref{ex:ss-mixed} the alternating sum has coefficients of both
  signs.
\item \emph{Comparable switches} \textup{(}Theorems~\ref{thm:ss-bridge}
  and~\ref{thm:ss-triangle}\textup{)}. For two comparable switches joined by
  a bridge, or with chain elements between them as in
  Section~\ref{subsec:ss-bridge}, the mixed difference lies in
  $(1+t)^3\mathbb Z_{\geq0}[t]$, and it is zero when the lower envelope of
  the lower switch or the upper envelope of the upper switch is affine.
\item \emph{Transverse polyhedral subdivisions}
  \textup{(}Theorem~\ref{A-thm:local-multi-quotient},
  Corollary~\ref{A-cor:polyhedral-multi-quotient} and
  Theorem~\ref{A-thm:multi-binomial}\textup{)}. For $m$ mutually transverse
  polyhedral subdivisions of a polyhedron, the face-count defect and its
  part at each face of the polyhedron are $(1+t)^m$ times a polynomial
  with nonnegative coefficients, and a nonzero defect is bounded below by
  $t^r(1+t)^{d-r}$, where $r$ is its lowest degree and $d$ the dimension of
  the polyhedron. No regularity or boundedness is assumed.
\end{itemize}

Let $P$ be a finite poset, let $A\subseteq P$ contain all its minimal and maximal elements, and let $\lambda:A\to\RR$ be order-preserving. Partition the unmarked elements as $P\setminus A=C\sqcup O$. We call $C$ the \emph{chain part} and $O$ the \emph{order part}. In the standard endpoint
definition, the marked chain-order polytope $Q_C(P,\lambda)$ consists of the vectors $x\in\RR^P$ with $x_a=\lambda(a)$ for $a\in A$, $x_c\geq0$ for $c\in C$, and
\begin{equation}\label{eq:endpoint}
 \sum_{i=1}^r x_{c_i}\leq x_b-x_a
 \qquad(a<c_1<\cdots<c_r<b),
\end{equation}
where $a,b\in A\cup O$ and all $c_i\in C$. Here $r\geq0$. The inequalities \eqref{eq:endpoint} and the nonnegativities $x_c\geq0$ are the \emph{rows} of this description. For $r=0$ the row reads $x_a\leq x_b$. For $q\in O$, the \emph{switch} of $q$ moves $q$ from the order part to the chain part. It replaces $Q_C(P,\lambda)$ by $Q_{C\cup\{q\}}(P,\lambda)$.
We usually suppress the fixed marked coordinates. This is the
vertex-partition construction of \cite{FFLP,FFP}, not an edge-partition construction. Transfer maps and marking decompositions are established tools \cite{FFLP,FFP}. The hypothesis that $A$ contains all minimal and maximal elements makes $Q_C(P,\lambda)$ bounded; it is in force until expressly relaxed: Section~\ref{subsec:regular-tame} permits unmarked maxima for
tameness, and Section~\ref{sec:unbounded-directions} proves both weak
comparison directions and single-switch equality for general
minimum-marked polyhedra.
A partition is \emph{admissible} when $C$ is an ideal of the
induced unmarked poset; we do not impose that condition.

For a polytope $Q$, let $f_k(Q)$ count its $k$-dimensional faces, with $f_k(Q)=0$ for $k<0$ and for $k>\dim Q$. We include the whole
polytope and exclude the empty face in
\[F_Q(t)=\sum_{k\geq0}f_k(Q)t^k.\]
All comparisons of polynomials below are coefficientwise. Dimensions and
relative interiors are taken in the relevant affine hulls.

\begin{theorem}[Bounded marked monotonicity]\label{thm:marked}
For every $C\subseteq C'\subseteq P\setminus A$,
\[F_{Q_C(P,\lambda)}(t)\leq F_{Q_{C'}(P,\lambda)}(t).\]
No regularity, integrality, distinct-marking, or admissibility hypothesis
is required.
\end{theorem}

For order ideals $C\subseteq C'$ (the admissible case), including degenerate markings, this is
also proved, independently, in the second version of Fourier's preprint \cite[Theorem~8.1]{FourierV2};
this case contains \cite[Conjectures~5.1 and~5.3]{FF}.

For order-preserving markings this contains Conjecture 5.3 of Fang and Fourier \cite{FF}, whose marked
posets have all extrema marked, and proves the bounded part of Conjecture~7.10 of~\cite{FFLP}. That conjecture is stated
there for possibly unbounded marked chain-order polyhedra with all
minimal elements marked. Example~\ref{ex:cone} shows that it fails in
that generality: a cone over a square becomes an orthant, and the
numbers of rays and of facets both decrease. Theorem~\ref{thm:unbounded-directions} gives the
corresponding two weak directions without marked maxima.
For order-preserving markings, Theorem~\ref{thm:marked} with $C=\varnothing$ and $C'=P\setminus A$ gives \cite[Conjecture 5.1]{FF}, including the vertex case $k=0$, which is recorded as open in \cite[Remark 5.2(3)]{FF}. The admissible, unmarked case of \cite[Conjecture 5.3]{FF}, which Theorem~\ref{thm:marked} contains, was proved by Fourier \cite{Fourier}; earlier, Ahmad, Fourier and Joswig \cite[Section 1 and Theorem 4.1]{AFJ} had shown, for maximal ranked posets (ordinal sums of antichains), that the face numbers weakly increase when the elements of rank at most $j$ receive chain coordinates and $j$ grows.

\paragraph{Organization.} The general comparison, support and quotient results used below are
proved in Appendices~\ref{A-sec:comparison}--\ref{A-sec:multi-binomial}.
Section~\ref{sec:imported-tools} restates those for one and two subdivisions.
Section~\ref{sec:several-switches} cites the results for $m$ subdivisions
(Proposition~\ref{A-prop:multiple-carrier-euler},
Corollary~\ref{A-cor:polyhedral-multi-quotient},
Remark~\ref{A-rem:arrangement-tutte},
Theorem~\ref{A-thm:multi-binomial}) directly.
Our task here is to establish the required poset geometry and its
consequences. The fixed-height separation argument is in
Section~\ref{sec:marked-proof}, and the ordinary sharp-gap construction
is in Section~\ref{sec:ordinary-sharp}.
Section~\ref{sec:marked-equality} treats marked equality, affine maps
and regularization. Section~\ref{sec:sharp-equality} gives the ordinary
equality classifications and refinements.
Section~\ref{sec:unbounded-directions} treats the endpoint alternatives
and the limits of nested comparisons without marked maxima.
Section~\ref{sec:examples} gives examples and shows the scope of the comparison.
Section~\ref{sec:several-switches} switches several elements at once
(pairwise incomparable ones, and in Section~\ref{subsec:ss-bridge}
two comparable ones) and studies the sign of the resulting alternating sum.

For an ordinary poset $R$, write
\[\OO(R)=\{v\in[0,1]^R:v_p\leq v_q\text{ if }p\leq q\},\qquad
\CC(R)=\{x\geq0:\sum_{p\in K}x_p\leq1\text{ for every chain }K\}.
\]
These are obtained by adjoining a marked minimum of value $0$ and a marked maximum of value $1$. The order polytope defined with the opposite convention for order coordinates is affinely equivalent to $\OO(R)$.
Let $X$ be the five-element poset $a,b<c<g,h$ of Figure~\ref{fig:X} (left), where $a$ and $b$ are incomparable, and so are $g$ and $h$. A poset $R$ \emph{contains} $X$ if some five elements of $R$ form an induced subposet isomorphic to $X$; these five elements need not form a convex subset of $R$. Otherwise $R$ is \emph{$X$-free}. Write ${\downarrow} v=\{x:x\leq v\}$ and ${\uparrow} v=\{x:v\leq x\}$; these sets include $v$.

\begin{figure}[htb]
\centering
\begin{minipage}{0.40\textwidth}
\centering
\begin{tikzpicture}[scale=0.6,baseline=(current bounding box.north)]
 \foreach \nm/\x/\y/\side in {a/0/0/left,b/2/0/right,c/1/1/right,g/0/2/left,h/2/2/right}
   {\fill (\x,\y) circle (2.2pt); \node[\side] at (\x,\y) {\small $\nm$};}
 \draw (0,0)--(1,1)--(2,0); \draw (0,2)--(1,1)--(2,2);
\end{tikzpicture}
\qquad\qquad
\begin{tikzpicture}[scale=0.6,baseline=(current bounding box.north)]
 \foreach \nm/\x/\y/\side in {a/0/0/left,b/2/0/right,c/1/1/right,g/0/2/left,h/2/2/right}
   {\fill (\x,\y) circle (2.2pt); \node[\side] at (\x,\y) {\small $\nm$};}
 \foreach \y in {-1,-2} {\fill (1,\y) circle (2.2pt);}
 \draw (0,0)--(1,1)--(2,0); \draw (0,2)--(1,1)--(2,2);
 \draw (0,0)--(1,-1)--(2,0); \draw (1,-1)--(1,-2);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{0.56\textwidth}
\caption{The poset $X$ (left) and the seven-element poset obtained from $X$ by adjoining a new minimum two times in succession (right). For every $n\geq5$, adjoining $n-5$ new minima to $X$, one after another, gives an $n$-element poset that attains the bound of Theorem~\ref{thm:sharp} (Section~\ref{subsec:attain}).}\label{fig:X}
\end{minipage}
\end{figure}

\begin{theorem}[Sharp unmarked gap]\label{thm:sharp}
If $R$ has $n$ elements and contains $X$, then
\begin{equation}\label{eq:sharp}
 F_{\CC(R)}(t)-F_{\OO(R)}(t)\geq t^2(1+t)^{n-3}.
\end{equation}
The inequality is coefficientwise.
For every $n\geq5$, equality holds for some $R$.
The simultaneous equality cases are characterized in
Theorem~\ref{thm:sharp-equality}.
\end{theorem}

\begin{corollary}\label{cor:equality}
For $2\leq k\leq n-1$, equality $f_k(\OO(R))=f_k(\CC(R))$ holds if and only if $R$ is $X$-free, equivalently, if and only if the two polytopes are
unimodularly equivalent.
\end{corollary}
For $X$-free posets the two polytopes are unimodularly equivalent, and so have equal face numbers; this is due to Hibi and Li \cite{HL}. Theorem~\ref{thm:sharp} gives the converse: equality of $f_k$ for one $k$ with $2\leq k\leq n-1$ forces $R$ to be $X$-free.
The equality characterization was already known for $k=2$ by
Freij-Hollanti, Lundstr\"om and Mori \cite[Theorem 43]{FLM} (Theorem 6.1 in the arXiv version), and for $k=n-1$ by Hibi and Li \cite{HL}. Earlier, Mori \cite[Theorem 3.6]{Mori} had shown, for maximal ranked posets, that the numbers of triangular $2$-faces agree exactly when the poset is $X$-free. Lee \cite[Section 5]{Lee} records that
the equality statement remained open for $3\leq k\leq n-2$ (see also \cite[Section 3.3]{Lundstrom});
Corollary~\ref{cor:equality} settles it. The second version of Fourier's preprint
\cite[Theorem~8.2]{FourierV2} gives an independent proof of this statement; it shows that, for
posets that contain $X$, the face-number inequalities are strict for $2\leq k\leq n-1$, and it
states no explicit lower bound for the differences. Corollary~\ref{cor:equality} proves part (b) of
\cite[Conjecture 2.4]{HL} for every $2\leq k\leq n-1$. Part (a) is
contained in Theorem~\ref{thm:marked}: for an ordinary poset $R$, adjoin
marked extrema of values $0$ and $1$ and take $C=\varnothing$ and
$C'=R$. So the paper proves the whole conjecture for these $k$. Part~(a) was first proved in general by Fourier \cite{Fourier}; special cases had been proved earlier for maximal ranked posets \cite[Corollary 4.2]{AFJ} and for the posets built from $X$-free posets by disjoint unions and ordinal sums \cite[Theorem 1]{FHL}. For $k=1$, part (b) fails as stated,
since the two polytopes always have the same number of edges
\cite[Theorem 2.1, arXiv version]{HibiEdges}, as noted by Mori \cite[Section 1]{Mori} and by Lundstr\"om \cite[Remark 3.3.1]{Lundstrom}. In degree $n$
both face polynomials have coefficient one (the polytope itself), so equality always holds there. Figure~\ref{fig:beforeafter} shows the equality part before and after this paper.
\colorlet{fbaHoldOld}{green!22}%
\colorlet{fbaHoldNew}{green!45}%
\colorlet{fbaFails}{red!18}%
\colorlet{fbaUnknown}{black!10}%
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.28cm,
  known/.style={circle,fill=black,inner sep=1.5pt},
  cross/.style={font=\footnotesize},
  num/.style={font=\scriptsize,inner sep=0.6pt}]
 \begin{scope}
  \fill[fbaFails] (-0.5,-0.5) rectangle (4.5,0.5);
  \fill[fbaHoldOld] (-0.5,0.5) rectangle (4.5,1.5);
  \foreach \n in {5,...,9} {
    \pgfmathtruncatemacro{\x}{\n-5}
    \pgfmathtruncatemacro{\top}{\n-2}
    \pgfmathtruncatemacro{\open}{\n-3}
    \fill[fbaHoldOld] (\x-0.5,\top-0.5) rectangle (\x+0.5,\top+0.5);
    \fill[fbaUnknown] (\x-0.5,1.5) rectangle (\x+0.5,\open+0.5);
    \fill[pattern=north east lines,pattern color=black!45] (\x-0.5,1.5) rectangle (\x+0.5,\open+0.5);
    \node[cross,text=red!75!black] at (\x,0) {$\times$};
    \node[known] at (\x,1) {};
    \node[known] at (\x,\top) {};
    \foreach \y in {2,...,\open} {
      \node[font=\scriptsize,fill=white,inner sep=0.5pt] at (\x,\y) {?};
    }
    \node[font=\scriptsize] at (\x,-1) {$\n$};
  }
  \foreach \k in {1,...,8} {\pgfmathtruncatemacro{\y}{\k-1}\node[font=\scriptsize,anchor=east] at (-0.55,\y) {$\k$};}
  \node[font=\scriptsize,anchor=east] at (-1.1,3.5) {$k$};
  \node[font=\scriptsize,anchor=east] at (-0.55,-1) {$n$};
  \node[font=\small,anchor=south] at (2,8.1) {known before this paper};
  \node[font=\scriptsize,anchor=west] at (4.5,0) {\textcolor{red!75!black}{false} \cite{HibiEdges,HL}};
  \node[font=\scriptsize,anchor=west] at (4.5,1) {\textcolor{green!40!black}{known} \cite{FLM}};
  \node[font=\scriptsize,anchor=west] at (4.5,7) {\textcolor{green!40!black}{known} \cite{HL}};
  \node[font=\scriptsize,anchor=west] at (4.5,4) {open \cite{Lee}};
 \end{scope}
 \begin{scope}[xshift=7.4cm]
  \fill[fbaFails] (-0.5,-0.5) rectangle (4.5,0.5);
  \fill[fbaHoldOld] (-0.5,0.5) rectangle (4.5,1.5);
  \foreach \n in {5,...,9} {
    \pgfmathtruncatemacro{\x}{\n-5}
    \pgfmathtruncatemacro{\top}{\n-2}
    \pgfmathtruncatemacro{\open}{\n-3}
    \fill[fbaHoldOld] (\x-0.5,\top-0.5) rectangle (\x+0.5,\top+0.5);
    \fill[fbaHoldNew] (\x-0.5,1.5) rectangle (\x+0.5,\open+0.5);
    \node[cross,text=red!75!black] at (\x,0) {$\times$};
    \pgfmathtruncatemacro{\last}{\n-1}
    \foreach \k in {2,...,\last} {
      \pgfmathtruncatemacro{\y}{\k-1}
      \pgfmathtruncatemacro{\b}{round(factorial(\n-3)/(factorial(\k-2)*factorial(\n-1-\k)))}
      \node[num] at (\x,\y) {$\b$};
    }
    \node[font=\scriptsize] at (\x,-1) {$\n$};
  }
  \foreach \k in {1,...,8} {\pgfmathtruncatemacro{\y}{\k-1}\node[font=\scriptsize,anchor=east] at (-0.55,\y) {$\k$};}
  \node[font=\scriptsize,anchor=east] at (-1.1,3.5) {$k$};
  \node[font=\scriptsize,anchor=east] at (-0.55,-1) {$n$};
  \node[font=\small,anchor=south] at (2,8.1) {this paper};
  \node[font=\scriptsize,anchor=west] at (4.5,0) {\textcolor{red!75!black}{false}};
  \node[font=\scriptsize,anchor=west,align=left] at (4.5,4) {exact\\ minimum};
 \end{scope}
\end{tikzpicture}
\caption{Green: the equality part of the Hibi--Li (2016) conjecture (part~(b) of \cite[Conjecture~2.4]{HL}) is known to hold (darker green: it was open before this paper); red: it is known to fail; grey, hatched: unknown. Columns: posets with $n$ elements; rows: faces of dimension $k$; for $n\leq4$ no poset contains $X$. Left, before this paper (sources in Table~\ref{tab:main}): false for $k=1$ ($\times$), known for $k=2$ and for $k=n-1$ (dots), open otherwise (?). Right, this paper: if $R$ contains $X$, then $\CC(R)$ has at least $\binom{n-3}{k-2}$ more $k$-dimensional faces than $\OO(R)$ (the number at each point; this is the exact minimum), and one $n$-element poset attains all these bounds at once (Theorem~\ref{thm:sharp}); so, for $2\leq k\leq n-1$, equality holds exactly when $R$ is $X$-free (Corollary~\ref{cor:equality}).}\label{fig:beforeafter}
\end{figure}

\section{General comparison results used below}
\label{sec:imported-tools}
All results in this section are taken from Appendices~\ref{A-sec:comparison}--\ref{A-sec:multi-binomial};
their proofs are given there. We include the hypotheses and conventions
needed for the applications.
Let $\SSS$ be a finite polyhedral subdivision of a polyhedron $B$. Its cells include all nonempty faces of its cells, and each geometric cell is counted once. We put $F_{\SSS}(t)=\sum_k s(k)t^k$, where $s(k)$ is the number of $k$-dimensional cells of $\SSS$. The carrier of a
cell is the smallest face of $B$ containing it. No faces at infinity
are included. Dimensions are actual affine dimensions.
Two subdivisions $\SSS,\TT$ are transverse relative to every face if,
for every nonempty face $E$ of $B$ and every $x\in\relint(E)$, the minimal cells $S_x$ of $\SSS|_E$ and $T_x$ of $\TT|_E$ that contain $x$ satisfy
\[
 \dim(S_x\cap T_x)=\dim S_x+\dim T_x-\dim E.
\]
These two cells contain $x$ in their relative interiors. We call this property \emph{relative transversality}. For a nonempty face $E$ of $B$, $\dir(E)$ is
the linear space parallel to $\aff(E)$, and the conormal space of a
cell $S$ at $x\in\relint(S)$ is the annihilator of $\dir(S)$ in
$\dir(E)^*$. Let $\Refine=\SSS\vee\TT$ be their common refinement, whose cells are the nonempty sets $S\cap T$ with $S\in\SSS$ and $T\in\TT$.
For $e=\dim E$, write $s_E(k)$, $t_E(k)$ and $r_E(k)$ for the numbers of $k$-dimensional cells of $\SSS$, $\TT$ and $\Refine$ with carrier $E$, and
\[
 \delta_{E,k}=r_E(k)-s_E(k)-t_E(k)+\mathbf1_{k=e},
 \qquad \delta_E(t)=\sum_k\delta_{E,k}t^k.
\]
The effective affinity subdivision of a finite maximum $L$ of affine
functions on $B$ is the complex formed by the maximal convex subsets of
$B$ of dimension $\dim B$ on which $L$ is affine, together with all
their nonempty faces. Such subdivisions are called regular. A finite
minimum is treated after negation.

\begin{lemma}[Two-envelope comparison; Lemma~\ref{A-lem:polyhedral-tool} and its proof]
\label{lem:tool}\label{lem:polyhedral-tool}
Let $B$ be a nonempty polyhedron, $L$ a finite maximum of affine
functions, and $U$ a finite minimum of affine functions, with $L\leq U$.
Let $\SSS,\TT$ be their effective affinity subdivisions and put
\[
 Q=\{(u,z):u\in B,\ L(u)\leq z\leq U(u)\},\quad
 Q'=\{(u,w):u\in B,\ 0\leq w\leq U(u)-L(u)\}.
\]
Then
\begin{equation}\label{eq:identity}
 F_{Q'}-F_Q=F_B+F_{\Refine}-F_{\SSS}-F_{\TT}.
\end{equation}
Under relative transversality, every carrier coefficient satisfies
\begin{equation}\label{eq:carrier}
 \delta_{E,k}\geq0.
\end{equation}
The identity holds also when some fibres have zero width, over all of $B$ or over some of its faces.
\end{lemma}
The carrier-counting part of the proof of
Lemma~\ref{A-lem:polyhedral-tool} uses neither $L\leq U$
nor regularity; it applies to finite transverse subdivisions.
The condition $L\leq U$ is needed only for the \emph{fibre identity} \eqref{eq:identity}.
The underlying comparison arguments follow the proofs in
\cite[Lemmas 4.1 and 4.3]{Fourier}; the general polyhedral proof is
given in Appendix~\ref{A-sec:comparison}.

\begin{lemma}[Ordinary crossing surplus; Lemma~\ref{A-lem:crossing}]\label{lem:crossing}
In the setting of Lemma~\ref{lem:tool}, assume relative
transversality on every face. If in $\relint(E)$ the two subdivisions
have an ordinary crossing, with one effective wall from each,
independent normals and all four full-dimensional sign regions,
then
\[
 \delta_E(t)\geq t^{e-2}(1+t)^2,\qquad e=\dim E.
\]
\end{lemma}

\begin{lemma}[Coface count; Lemma~\ref{A-lem:face-coface-count}]\label{lem:coface-count}
A nonempty $e$-face of a $d$-dimensional polyhedron has at least
$\binom{d-e}{j}$ cofaces of dimension $e+j$, for $0\leq j\leq d-e$.
The cases $j=0$ and $j=d-e$ are included, and the ambient polyhedron need not be simple or pointed.
\end{lemma}

\begin{theorem}[Terminal support for a transverse pair; Theorem~\ref{A-thm:polyhedral-terminal-support} and Remark~\ref{A-rem:multi-binomial-regularity}]
\label{thm:terminal-support}\label{thm:polyhedral-terminal-support}
For two finite polyhedral subdivisions of a nonempty
$d$-polyhedron, transverse relative to every nonempty face,
\[
 \Delta=F_B+F_{\SSS\vee\TT}-F_{\SSS}-F_{\TT}
\]
is either zero or has strictly positive coefficients exactly in
degrees $r,r+1,\ldots,d$, with $0\leq r\leq d-2$.
The base may be unbounded and may have lineality.
\end{theorem}

\begin{lemma}[Weighted carrier Euler; Lemma~\ref{A-lem:weighted-carrier-euler}]\label{lem:weighted-carrier-euler}
For any two finite polyhedral subdivisions transverse relative to every nonempty face, each $\delta_E(t)$ and their total are divisible
by $(1+t)^2$ in $\mathbb Z[t]$. No regularity or boundedness is needed.
\end{lemma}

\begin{theorem}[Nonnegative quotients; Corollary~\ref{A-cor:polyhedral-quotient-positive}]
\label{thm:bounded-quotient-positive}\label{cor:polyhedral-quotient-positive}
Under the hypotheses of Lemma~\ref{lem:weighted-carrier-euler},
each $\delta_E(t)$ and their total belong to
$(1+t)^2\mathbb Z_{\geq0}[t]$.
\end{theorem}

\begin{proposition}[A single-subdivision factor; Proposition~\ref{A-prop:one-subdivision-quotient}]
\label{prop:one-subdivision-quotient}
For every finite polyhedral subdivision $\SSS$ of a nonempty
polyhedron $B$, the carrier excess
$\sum_k(s_E(k)-\mathbf1_{k=\dim E})t^k$
and the total $F_{\SSS}-F_B$ belong to
$(1+t)\mathbb Z_{\geq0}[t]$.
No regularity or transversality is assumed.
\end{proposition}

For a function $L$ on $B$, put $\operatorname{epi}_B(L)=\{(u,z):u\in B,\ z\geq L(u)\}$.

\begin{lemma}[Epigraph face counts; Lemma~\ref{A-lem:epigraph-faces}]\label{lem:epigraph-import}
For a finite affine maximum $L$ on a nonempty polyhedron $B$,
with effective affinity subdivision $\SSS$,
\[
 F_{\operatorname{epi}_B(L)}=F_{\SSS}+tF_B,
 \qquad F_{B\times[0,\infty)}=(1+t)F_B.
\]
\end{lemma}

\begin{theorem}[One-envelope support; Theorem~\ref{A-thm:one-envelope-support}]\label{thm:one-envelope-support}
For $B,L,\SSS$ as in Lemma~\ref{lem:epigraph-import}, with
$d=\dim B$, the difference $F_{\SSS}-F_B$ is zero if and only
if $L$ is affine on $B$. Otherwise its strictly positive
coefficients occur exactly in degrees $r,\ldots,d$, where
$0\leq r\leq d-1$.
\end{theorem}

\Needspace{11\baselineskip}
\section{Proof of bounded marked monotonicity}\label{sec:marked-proof}
This section proves Theorem~\ref{thm:marked}, one switch at a time.
\subsection{The base of one switch}\label{subsec:switch-base}
In \eqref{eq:endpoint} the chain $a<c_1<\cdots<c_r<b$ is arbitrary, but requiring it to be saturated gives the same polytope. Indeed, refine a given chain to a saturated one, split it at every marked or order element that it passes, and add the resulting inequalities. The endpoint values telescope, and dropping
the added nonnegative chain coordinates gives the original inequality.

The known partial transfer \cite[Theorem 2.1]{FFLP} maps an \emph{order extension} of $\lambda$, that is, an order-preserving map $v\colon P\to\RR$ with $v_a=\lambda(a)$ for $a\in A$, to
\begin{equation}\label{eq:transfer}
 (T_Cv)_c=v_c-\max_{p\lessdot c}v_p\quad(c\in C),\qquad
 (T_Cv)_o=v_o\quad(o\in O),
\end{equation}
retaining marks. Here $p\lessdot c$ means that $c$ covers $p$. The inverse of $T_C$
recursively adds the predecessor maximum at chain coordinates, leaving
marked and order coordinates fixed. It applies to arbitrary partitions
and real, possibly degenerate, markings. In particular our polytopes
are nonempty and compact: marked order extensions exist and are bounded
between marked extrema, and the transfer is continuous.

Fix $q\in O$, delete it from $P$, keeping the induced order on $P\setminus\{q\}$, and let $B(\lambda)=Q_C(P\setminus\{q\},\lambda)$ be the \emph{deleted base} of the switch of $q$. For its coordinates $u$ put
\begin{align*}
 L(u)&=\max_{a<K<q}\bigl(y_a+\sum_{c\in K}u_c\bigr),&
 U(u)&=\min_{q<H<b}\bigl(y_b-\sum_{c\in H}u_c\bigr).
\end{align*}
Here $K,H$ are chains in $C$, possibly empty, endpoints are in
$A\cup(O\setminus\{q\})$, and $y_a$ is a marked value or an order
coordinate. Marked extrema make both indexing sets nonempty.
Every lower/upper pair concatenates into a chain of the deleted poset,
so $L\leq U$ on $B$. The nonconstant parts of $L$ and $U$ are supported
strictly below and strictly above $q$, respectively.

Chains of $P$ avoiding $q$ are exactly chains of the induced deletion,
although their cover relations may differ. The old inequalities listing
$q$ have it as an endpoint, and give $L\leq z_q\leq U$. The new
inequalities listing $q$ have it in their chain interior and give
$0\leq w_q\leq U-L$. Conversely, every pair of a lower and an upper chain gives such an inequality. Thus $Q_C(P,\lambda)$ and $Q_{C\cup\{q\}}(P,\lambda)$ project onto $B$ with exactly the fibres of $Q$ and $Q'$ in Lemma~\ref{lem:tool}. We call them the \emph{old} and the \emph{new} polytope of the switch, and $L$ and $U$ its lower and upper \emph{envelopes}.

\subsection{A fixed-height lift and its support faces}\label{subsec:fixed-height-lift}
Let $x\in\relint(E)$ for a face $E$ of $B$, and suppose $L(x)<U(x)$.
Fix a real number $h$ with $L(x)<h<U(x)$. For $y$ near $x$ in $E$, lift it to the
\emph{old full polytope} with $q$-coordinate $h$, then invert
\eqref{eq:transfer} on $P$. Write the order extension as $v(y)$.
Since $q$ is an order element ($q\in O$), $v_q(y)=h$.

Clip the full vector, including the marks, by
\[v^-_p=\min(v_p,h),\quad v^+_p=(v_p-h)_+,\qquad
\lambda^-_a=\min(\lambda_a,h),\quad\lambda^+_a=(\lambda_a-h)_+.
\]
Transfer both pieces with the same $C$ and their respective markings,
and only then project away $q$, obtaining $y^-,y^+$. Monotone clipping
commutes with predecessor maxima, and
\[[\min(s,h)-\min(m,h)]+[(s-h)_+-(m-h)_+]=s-m.
\]
Consequently $y=y^-+y^+$, with $y^\pm\in B(\lambda^\pm)$.
The construction permits coincident clipped marks and dimension drops.
The clipping method follows \cite[Lemma 5.1]{Fourier} and the
order-polyhedron decomposition in \cite[Proposition 15]{FFP};
the calculation above proves the required transferred split directly.

Adding the jointly linear inequalities gives the standard inclusion
\cite[Lemma 11]{FFP}
\[B(\lambda^-)+B(\lambda^+)\subseteq B(\lambda).\]
Choose a linear functional $c$ whose maximum $M$ on $B(\lambda)$ is attained exactly on $E$, and let $M^\pm$ be its maxima on $B(\lambda^\pm)$. Splitting $x$ gives
\[M=c(x^-)+c(x^+)\leq M^-+M^+\leq M.
\]
Thus equality holds, all nearby clipped points lie in fixed maximizing
faces $E^-,E^+$, and $E^-+E^+\subseteq E$. Translating $E^-$ by one
fixed point of $E^+$ shows
\begin{equation}\label{eq:direction}
 a:=y^- -x^-\in\dir(E).
\end{equation}

\subsection{Separation on every carrier}\label{subsec:carrier-separation}
The condition $v_q=h$ implies $v_p\leq h$ below $q$ and $v_r\geq h$ above
$q$. Below $q$, lower clipping preserves an order coordinate and also
each chain-coordinate difference in \eqref{eq:transfer}. Above $q$,
an order coordinate clips to $h$. For a chain coordinate $r>q$, a
saturated $q$--$r$ chain supplies a predecessor of $r$ with value at
least $h$; both $v_r$ and its predecessor maximum clip to $h$, so its
lower transferred coordinate is zero. Hence the vector $a$ in
\eqref{eq:direction} copies $y-x$ on every lower coordinate and vanishes
on every upper coordinate, regardless of their types.

Put $V=\dir(E)$. If a lower-supported linear form $\ell$ and an
upper-supported form $m$ agree on $V$, take $y=x+\varepsilon d$ for
arbitrary $d\in V$ and sufficiently small positive $\varepsilon$.
Then $\varepsilon\ell(d)=\ell(a)=m(a)=0$. Their common restriction
is therefore zero. The conormal spaces of the minimal affinity cells
at $x$ are spanned by linear parts of active effective-branch differences. Those for $L$ have lower supports and those for $U$ have upper supports, so the two conormal spaces in $V^*$ have zero intersection. As $x$ lies in the relative interior of $E$, this gives
the dimension formula of relative transversality at $x$.

If $L(x)=U(x)$, then the concave nonnegative function $U-L$ vanishes at the relative-interior point $x$, hence on all of $E$, as every segment of $E$ that ends at $x$ extends beyond $x$ inside $E$. The common
restriction of $L,U$ is affine, so both subdivisions on $E$ are trivial.
Thus relative transversality holds on all carriers. Lemma~\ref{lem:tool}
proves nonnegativity for this switch. Adding the elements of $C'\setminus C$
one by one proves Theorem~\ref{thm:marked}.

\section{The sharp ordinary gap}\label{sec:ordinary-sharp}
This section proves Theorem~\ref{thm:sharp}.
\subsection{A four-dimensional face}\label{subsec:fourface}
Let $R$ contain $X$, with five elements $a,b,c,g,h$ named as in the definition of $X$. We call $c$ a \emph{centre} of $X$ in $R$. Choose $q\geq c$ maximal among
elements whose strict upper set is not a chain. Such an element has
at least two upper covers, which we again call $g,h$. Indeed, a unique upper cover would
lie below every successor, and its own strict upper set would still
contain an incomparable pair, contradicting maximality. The original
incomparable $a,b<c$ remain below $q$.

Take the order ideal $I=R\setminus{\uparrow} q$ as the chain part. Use marked extrema
$\hat0,\hat1$ of values $0,1$, and consider the switch of $q$. In its
deleted base $B$, retain the chain coordinates $\alpha=x_a,\beta=x_b$
and the order coordinates $\gamma=y_g,\eta=y_h$. Set every other
chain coordinate to zero and every other order coordinate to one.
These supporting equalities define a face $E_0$, described exactly by
\begin{equation}\label{eq:fourface}
 0\leq\alpha,\beta\leq\gamma,\eta\leq1.
\end{equation}
A chain contains at most one of $a,b$. Every order element is above
$q$, and no other such element is below $g$ or $h$, since these cover
$q$. These observations show that \eqref{eq:fourface} describes $E_0$ exactly.
In particular $E_0$ has dimension four.

Write $z$ for the remaining coordinates, and $z_0$ for their values on $E_0$. Let $u_0$ be the point $(1/4,1/4,3/4,3/4;z_0)$ of $E_0$. At $u_0$, every nontrivial defining inequality involving one of these four coordinates is strict. All active inequalities involve only $z$. Hence, for any coface $E\supseteq E_0$, there are neighbourhoods $V_4$ of $(1/4,1/4,3/4,3/4)$ and $V_z$ of $z_0$, and a set $Q_E\subseteq V_z$, such that
\[E\cap(V_4\times V_z)=V_4\times Q_E.
\]
To justify this simultaneously for all cofaces, retain a neighbourhood
where every previously strict inequality stays strict. Facets defining
$E$ contain $u_0$, so their equations involve only $z$ as well.
In this local product, $\relint(E)\cap(V_4\times V_z)=V_4\times\relint(Q_E)$.
Figure~\ref{fig:slice} shows a two-dimensional slice of $E_0$ through $u_0$.

\begin{figure}[htb]
\centering
\begin{minipage}{0.28\textwidth}
\centering
\begin{tikzpicture}[scale=1.45]
 \fill[gray!8] (-1,-1) rectangle (1,1);
 \draw (-1,-1) rectangle (1,1);
 \draw[very thick] (0,-1) -- (0,1);
 \draw[very thick,dashed] (-1,0) -- (1,0);
 \fill (0,0) circle (0.035);
 \node[above left,inner sep=2.5pt] at (0,0) {\scriptsize $u_0$};
 \node[align=center] at (0.5,0.5) {\footnotesize $L=\alpha$\\ \footnotesize $U=\eta$};
 \node[align=center] at (-0.5,0.5) {\footnotesize $L=\beta$\\ \footnotesize $U=\eta$};
 \node[align=center] at (0.5,-0.5) {\footnotesize $L=\alpha$\\ \footnotesize $U=\gamma$};
 \node[align=center] at (-0.5,-0.5) {\footnotesize $L=\beta$\\ \footnotesize $U=\gamma$};
 \node[right] at (1,0) {\small $\xi$};
 \node[above] at (0,1) {\small $\omega$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{0.70\textwidth}
\caption{The face $E_0$ of Section~\ref{subsec:fourface}, sliced by the plane $\{\alpha+\beta=\frac12,\ \gamma+\eta=\frac32\}$ through $u_0$, in the coordinates $\xi=\alpha-\beta$ and $\omega=\gamma-\eta$ ($|\xi|,|\omega|\leq\frac12$). On $E_0$ we have $L=\max(\alpha,\beta)$ and $U=\min(\gamma,\eta)$. The function $L$ is not affine on any neighbourhood of a point with $\xi=0$ (solid line), and $U$ is not affine on any neighbourhood of a point with $\omega=0$ (dashed line). These two walls cross at $u_0$ with independent normals, and all four sign regions occur: this is the ordinary crossing of Lemma~\ref{lem:crossing}, and Lemma~\ref{lem:cofacecrossing} carries it to every coface of $E_0$. For $R=X$ we have $B=E_0$, and the point $u_0$, the four half-axes and the four quadrants are the slices of the crossing cell, the four wall pieces and the four full cells of the common refinement counted in Section~\ref{subsec:attain}.}\label{fig:slice}
\end{minipage}
\end{figure}

\begin{lemma}\label{lem:cofacecrossing}
Every coface $E\supseteq E_0$ contains an ordinary crossing of the
lower and upper affinity subdivisions in its relative interior.
\end{lemma}
\begin{proof}
Near $u_0$, a maximizing lower chain contains exactly one of $a,b$:
chains containing neither have sums near zero, whereas the singleton
sums are near $1/4$. Hence locally
\[L=\max(\alpha+\mu_a(z),\beta+\mu_b(z)),\qquad U=\min(\gamma,\eta),\]
where $\mu_a$ and $\mu_b$ are maxima of residual chain forms, both zero at $z_0$.
The other upper coordinates remain near one.
Choose $z\in\relint(Q_E)$ near $z_0$ outside every proper agreement
hyperplane between these residual forms restricted to $\aff(Q_E)$,
identifying forms whose restrictions to $\aff(Q_E)$ coincide. Then $\mu_a$ and $\mu_b$ are affine on a relative
neighbourhood of $z$; this holds trivially if $Q_E$ is a point.

Set
\[\alpha=\tfrac14+\tfrac{\mu_b(z)-\mu_a(z)}2,\qquad
\beta=\tfrac14-\tfrac{\mu_b(z)-\mu_a(z)}2,\qquad
\gamma=\eta=\tfrac34.
\]
For $z$ close enough to $z_0$, this point belongs to
$V_4\times\relint(Q_E)$. The two lower branches tie, as do the two
upper branches. Their normals have four-coordinate parts
$(1,-1,0,0)$ and $(0,0,1,-1)$, so they are independent on $\dir(E)$.
All four sign regions occur. No additional effective wall is present
because the residual branches were chosen on open chambers and all
other branches have strict slack. Branches agreeing on an open part
of a face agree on its affine hull, so identical restrictions introduce
no artificial cells in the restricted subdivision.
\end{proof}

\subsection{Counting cofaces and attaining the bound}\label{subsec:attain}
Write $d=\dim B=n-1$.
Lemma~\ref{lem:coface-count} gives at least
$\binom{d-4}{e-4}$ cofaces of $E_0$ of dimension $e$, for
$4\leq e\leq d$. When $d=4$, this is the single face $E_0=B$.

Combining Lemmas~\ref{lem:crossing} and~\ref{lem:cofacecrossing}, with
nonnegative contributions from all other carriers, gives for this switch
\begin{align*}
 F_{\mathrm{new}}-F_{\mathrm{old}}
 &\geq\sum_{e=4}^d\binom{d-4}{e-4}t^{e-2}(1+t)^2\\
 &=t^2(1+t)^{d-2}=t^2(1+t)^{n-3}.
\end{align*}
Switch the elements of $I$ first, then $q$, then the rest.
Every switch is nonnegative by Theorem~\ref{thm:marked}, which needs
no admissibility, so telescoping proves \eqref{eq:sharp}.

For sharpness start with $R=X$ and switch its elements in the order $a,b,c,g,h$ of a linear extension. The two lower switches have a constant lower envelope, and the two upper switches have a constant upper envelope;
their differences vanish in \eqref{eq:identity}. For the central switch,
$I=\{a,b\}$ and $B=E_0$. Each proper carrier lies in one of the facets
\[\alpha=0,\ \beta=0,\ \gamma=1,\ \eta=1,\qquad
\alpha=\gamma,\ \alpha=\eta,\ \beta=\gamma,\ \beta=\eta.
\]
On the first four, one function is affine; on the other four $L=U$.
Thus proper carriers contribute zero. On the full carrier, each
subdivision has two full cells and one interior wall, and the refinement
has four full cells, four wall pieces and one crossing cell (Figure~\ref{fig:slice}). The exact
gap is $t^2+2t^3+t^4$.

Adjoining a new minimum (Figure~\ref{fig:X}, right) makes both ordinary polytopes pyramids over
the old ones. In order coordinates, fixing the coordinate of the new minimum at $s$ gives the section $s\mathbf1+(1-s)\OO(R)$; in chain coordinates the section is
$(1-s)\CC(R)$. Since $F_{\mathrm{pyr}(Q)}=1+(1+t)F_Q$, differences
multiply by $1+t$. Repeating this operation $n-5$ times attains
\eqref{eq:sharp}. This completes the proof of Theorem~\ref{thm:sharp}.

\subsection{Support at intermediate ordinary partitions}
\begin{corollary}[Ordinary switches with arbitrary chain parts]
\label{cor:ordinary-terminal-support}
Let $P$ be an ordinary $n$-element poset, adjoin marked
extrema of values $0,1$, and choose any chain part
$C\subseteq P$ and $q\in P\setminus C$.
Write $\widehat P$ for the augmented marked poset,
$\lambda$ for this marking, and
$Q_C=Q_C(\widehat P,\lambda)$.
No ideal condition is imposed on $C$.
Then
\[
 F_{Q_{C\cup\{q\}}}(t)-F_{Q_C}(t)
\]
is zero or has positive coefficients exactly in degrees
$r,\ldots,n-1$, where $2\leq r\leq n-3$.
\end{corollary}
\begin{proof}
The deleted base $B(\lambda)=Q_C(\widehat P\setminus\{q\},\lambda)$
is a bounded polytope of
dimension $n-1$: it is a partial-transfer image of
the full-dimensional order polytope on the remaining
$n-1$ elements. Section~\ref{sec:marked-proof} proves relative transversality
on every face of this base for arbitrary chain parts.
The identity \eqref{eq:identity} and
Theorem~\ref{thm:terminal-support} therefore give the
terminal interval with $0\leq r\leq n-3$.

Put the specified switch in a nested sequence from
the empty chain part to all of $P$, adding the elements
of $C$ first, then $q$, and then the rest.
Every step is nonnegative by Theorem~\ref{thm:marked},
without a linear-extension restriction.
The order and chain polytopes at the two ends of the sequence have equal vertex numbers, by their descriptions using filters
and antichains \cite{Stanley}, and equal edge numbers
by \cite[Theorem 2.1, arXiv version]{HibiEdges}.
The nonnegative increments in each of degrees zero
and one sum to zero, so every step has zero coefficients
there. Hence a nonzero switch has $r\geq2$.
\end{proof}

For admissible ordinary switches, the required
transversality also follows from
\cite[Proposition 5.2]{Fourier}, together with \cite[Lemmas~4.1 and~4.3]{Fourier} for the comparison.
The arbitrary-partition conclusion above instead uses
the relative-transversality proof in Section~\ref{sec:marked-proof}.
The lower bound $r\geq2$ uses the equal vertex and edge numbers of the ordinary order and chain polytopes, so we prove it for ordinary
polytopes.

\section{Marked equality and support}\label{sec:marked-equality}
We retain the bounded marked hypotheses of Theorem~\ref{thm:marked}.
Fix $q\in P\setminus(A\cup C)$, and let $B,L,U,Q,Q'$ be the deleted base, the envelopes and the old and new fibre polytopes from Section~\ref{sec:marked-proof}. All dimensions
in this section are actual affine dimensions. Only
Section~\ref{subsec:regular-tame} relaxes the marked-maxima hypothesis.
The bounded results also supply the tameness input for the later
unbounded extension in Section~\ref{subsec:unbounded-equality}.

\begin{theorem}\label{thm:zero-defect}
The following conditions are equivalent:
\begin{enumerate}
\item $Q$ and $Q'$ have the same face numbers in every dimension;
\item $Q$ and $Q'$ are affinely equivalent;
\item $L$ is affine on $B$, or $U$ is affine on $B$.
\end{enumerate}
If neither function is affine, then $e=\dim B\geq2$,
$\dim Q=\dim Q'=e+1$, and
\begin{equation}\label{eq:marked-top-three}
 F_{Q'}(t)-F_Q(t)\geq t^{e-2}(1+t)^2.
\end{equation}
In particular, for positive-dimensional $Q$, equality of facet
numbers is another equivalent condition.
\end{theorem}

The question of when the marked order polytope and the marked chain polytope are unimodularly equivalent was treated in \cite{FourierMarked}. For admissible mixed partitions, regularization,
facet counts and star-based equivalences appear in
\cite[Propositions 4.4--4.5, Theorem 4.7 and Corollary 4.8]{FF}.
For arbitrary partitions, elementary equivalences for non-chain-order-star switches are given in \cite[Proposition 2.8]{FFLP}. The facet and equivalence criterion for \emph{tame} marked posets, whose prescribed inequalities define facets for every partition, is given in \cite[Proposition 7.11]{FFLP}. The common reductions of
\cite[Propositions 6.1--6.2 and Remark 6.3]{FFLP} already handle
constant marked intervals and redundant covers. Consequently, the tame
conclusion also applies to inputs whose common regularization
is tame. So the reduction of degenerate markings and the elementary affine maps are known tools.
The result here imposes no tameness hypothesis and gives a direct
affine-envelope criterion together with \eqref{eq:marked-top-three}.
Theorem~\ref{thm:regular-tame} below also proves that every regular
marked poset is tame. Hence the earlier common reductions and the tame
criterion \cite[Proposition 7.11]{FFLP} give a second route to the applications
(Corollary~\ref{cor:regularized-test}). This route is not independent of the direct one: the proof of
Theorem~\ref{thm:regular-tame} uses Proposition~\ref{prop:facet-regions}. The direct envelope proof
also gives the exact facet formula of
Proposition~\ref{prop:facet-regions}.

\subsection{Fixed-height slices and compression}
This subsection and the next prove Theorem~\ref{thm:zero-defect}.
If $L$ is affine, the map $(u,z)\mapsto(u,z-L(u))$ is an affine equivalence from $Q$ onto $Q'$; if $U$ is affine, the map $(u,z)\mapsto(u,U(u)-z)$ is one. It remains to prove
\eqref{eq:marked-top-three} when both functions are nonaffine.
Put
\[\alpha=\max_{a\in A,\ a<q}\lambda(a),\qquad
\beta=\min_{b\in A,\ q<b}\lambda(b).
\]
Marked extrema make these sets nonempty, and
$\alpha\leq L\leq U\leq\beta$. Since $L$ is not affine, $\alpha<\beta$: if $\alpha=\beta$, then $L=\alpha$ is constant.
Also $U-L$ is not identically zero: otherwise $L=U$ would be both convex and concave, hence affine. Some fibre has positive
length, so $\dim Q=\dim Q'=e+1$.

The range of the order coordinate $q$ on $Q$ is exactly
$[\alpha,\beta]$. Indeed, any prescribed value in this interval extends
to a marked order extension, and the partial transfer fixes this
coordinate. Choose $h$ with $\alpha<h<\beta$. A linear map sends the relative interior of a convex set onto the relative interior of its image. Hence the slice $q=h$ meets $\relint(Q)$, and it has dimension $e$. Its projection, bijective after deleting the
fixed coordinate, is
\[B_h=\{u\in B:L(u)\leq h\leq U(u)\}.
\]
Thus $\aff(B_h)=\aff(B)$, and their projections onto any chosen
coordinate set also have the same affine hull. This fact will justify
the relative-interior perturbations below, even for degenerate markings.

Let $D=\{p:p<q\}$, a predecessor-closed set. Invert the standard
partial transfer on $D$ to obtain order values $v$ for any feasible
lower-coordinate vector. For $0<\tau\leq1$, replace them by
\[\phi_\tau(v_p)=\min(v_p,\alpha)+\tau(v_p-\alpha)_+.
\]
Every marked value in $D$ is at most $\alpha$, so it is fixed. Order is
preserved, and only values above $\alpha$ decrease. Hence external
upper marked bounds remain valid; an external marked element below
an element of $D$ would itself belong to $D$. For small enough $\tau$,
all predecessor values are below $h$. The prescription together with
$q=h$ therefore extends to a full marked order extension.

Transfer the two clipped pieces on $D$, with their split marks, to
vectors $u^-,u^+$. Commutation of clipping with predecessor maxima
gives the compressed mixed vector $u_\tau=u^-+\tau u^+$, and its lower
maximum is $\alpha+\tau(L(u)-\alpha)$. For each endpoint-chain form
$\ell_i$, its two deficits satisfy
\[g_i^-=\alpha-\ell_i(u^-)\geq0,\qquad g_i^+=L(u)-\alpha-\ell_i^+(u^+)\geq0.
\]
Here each form uses the marking appropriate to its piece. The original
deficit is $g_i^-+g_i^+$, while the compressed deficit is $g_i^-+\tau g_i^+$.
For $\tau>0$ they vanish for exactly the same forms. Thus compression
preserves the entire active-chain set and makes $L<h$.

Choose points in the relative interiors of two full-dimensional affinity regions of
the lower projection on which $L$ has different effective formulas.
Their active-form sets are disjoint: a common form active on open
pieces would identify the formulas. After compression these sets
remain disjoint in the lower projection of $B_h$. A finite maximum
affine on a polytope has one defining form active everywhere: at a
relative-interior point, a vanishing nonnegative affine deficit
vanishes on the whole polytope. Consequently $L$ remains nonaffine
on the projected slice. Equal affine hulls and strict inactive-form
gaps permit moving the two compressed points into its relative
interior while retaining their regions and $L<h$.

Dualizing the poset and negating order values and marks gives the
upper transfer
\[x_c=\min_{r\gtrdot c}v_r-v_c\quad(c\in C),
\]
with order coordinates retained. Its image is the same endpoint-defined
mixed polytope. On $F=\{p:p>q\}$, the dual compression is
\[\psi_\tau(s)=\max(s,\beta)+\tau(\min(s,\beta)-\beta).
\]
It fixes upper marks, preserves external lower marked bounds and all
active upper-chain sets, and moves the upper minimum to
$\beta+\tau(U-\beta)>h$. Thus two different upper affinity regions
persist in the relative interior of the upper projection of $B_h$,
inside $U>h$.

\subsection{Gluing the two projections}
Let $v,w$ be full marked order extensions with $v_q=w_q=h$. Set
\[z_p=\begin{cases}
v_p,&p\leq q,\\
\max\{\min(v_p,h),w_p\},&p\not\leq q.
\end{cases}
\]
No element outside the down-set $\{p:p\leq q\}$ lies below an element of it. For a
comparison $p<r$ with $p\leq q$ and $r\not\leq q$,
$v_p\leq h$ and $v_p\leq v_r$ give $v_p\leq\min(v_r,h)\leq z_r$.
On the complement, $z$ is the pointwise maximum of the two order-preserving functions $\min(v,h)$ and $w$, hence order-preserving. All marks are unchanged. Hence $z$ is a marked order extension.

Below $q$, every predecessor remains in the fixed down-set, so
$T_Cz$ has the lower mixed coordinates of $T_Cv$. Above $q$,
$z_r=w_r\geq h$. For a chain coordinate $r>q$, a predecessor on a
saturated $q$--$r$ path has value at least $h$, unchanged by gluing.
Every other predecessor with $w$-value at least $h$ is also unchanged;
a predecessor strictly below $q$ cannot cover $r$, and $q$ itself
is fixed at $h$. Any changed predecessor stays at most $h$. Thus the
predecessor maximum is unchanged, and all upper mixed coordinates
agree with $T_Cw$.

It follows that the projection of $B_h$ onto the lower and upper
coordinate sets is the Cartesian product of the separate projections.
Coordinates incomparable with $q$ may adjust; $B_h$ itself need not
be a product. To use the upper-compressed data, first extend it using
upper transfer, then invert standard transfer on that full mixed point
to obtain $w$. These two order parametrizations need not coincide,
but both retain $q=h$.

In the relatively open convex lower region $L<h$, a generic segment
between points in the two effective affinity regions crosses a
codimension-one wall and avoids cells of codimension at least two.
Choose such an ordinary wall point. Do the same for the upper region
$U>h$. The two wall points lie in the relative interior of the product
projection. Since a linear map sends the relative interior of a convex set onto the relative interior of its image, the pair lifts to $x\in\relint(B_h)\subseteq\relint(B)$.

At $x$ each active-difference space has rank one on its projected
affine hull. Pullback retains this rank because the projected affine
hulls agree with those of the full base. The two nonzero normal lines
are independent by the product projection, or by the proved marked
relative transversality. An interior ball in $\aff(B)$ realizes all
four sign regions. Thus $x$ is an ordinary full-carrier crossing and
$e\geq2$. Lemma~\ref{lem:crossing} gives
$\delta_B(t)\geq t^{e-2}(1+t)^2$; nonnegativity on other carriers
proves \eqref{eq:marked-top-three}. The coefficient of $t^e$ in $t^{e-2}(1+t)^2$ is positive, so the facet numbers differ; this proves the remaining equivalences in Theorem~\ref{thm:zero-defect}.

\subsection{An exact facet difference}
\begin{proposition}\label{prop:facet-regions}
Let $s_L,s_U$ be the numbers of full-dimensional effective affinity
cells of $L,U$ on $B$, respectively. If some fibre has positive length,
then, for $e=\dim B$,
\[f_e(Q')-f_e(Q)=(s_L-1)(s_U-1).\]
Here $e$ is the facet degree of $Q,Q'$. The counts use distinct
effective regions, not formally listed endpoint chains.
\end{proposition}
\begin{proof}
Positive width implies $\alpha<\beta$ and $\dim Q=e+1$, even if one
envelope is affine. Thus the fixed-height affine-hull argument above
still applies. Choose any full lower affinity cell and a point in its
relative interior also lying in $\relint(B)$. Projection onto the
lower coordinates gives strict gaps to all other effective forms,
after identifying forms whose restrictions agree.

Compression preserves this particular active-form set and moves its
witness into $L<h$. Equal projected affine hulls permit perturbation
into the relative interior of the lower projection of $B_h$ without
losing the strict gaps. Do the same for any full upper cell inside
$U>h$. The product projection lifts the chosen pair to
$\relint(B_h)\subseteq\relint(B)$. A relative neighbourhood lies in
both chosen affinity cells, so their intersection is full-dimensional.
Convexity makes it exactly one full refinement cell. Distinct pairs
give distinct cells, and every full refinement cell identifies its
unique pair. Hence there are exactly $s_Ls_U$ full refinement cells.

At degree $e$ only the full base can be a carrier. The fibre identity \eqref{eq:identity} therefore gives $1+s_Ls_U-s_L-s_U=(s_L-1)(s_U-1)$. This
proves the claim.
\end{proof}
If every fibre collapses, $L=U$ is affine, $s_L=s_U=1$, and the two
polytopes are affinely equivalent. Their facet difference is zero
whenever their actual dimension is positive (a point has no facets to
compare). The proof of Proposition~\ref{prop:facet-regions} shows
that every full lower affinity cell meets every full upper one in
exactly one full refinement cell. In the known tame settings the
facet formula is consistent with the chain-count formula of
\cite[Proposition 7.11]{FFLP}.

\subsection{Nested partitions and ambient affine maps}
\begin{corollary}\label{cor:nested-affine}
Let $C\subseteq C'$, and let $d$ be the common actual dimension of
$Q_C(P,\lambda)$ and $Q_{C'}(P,\lambda)$. For $d\geq1$, equality of
facet numbers, equality of all face numbers, and affine equivalence
are equivalent. When they hold, there is an ambient map $x\mapsto Mx+b$
taking one polytope to the other, with $M\in\operatorname{GL}_{|P\setminus A|}(\mathbb Z)$ and every coordinate of $b$ in the additive integer
span of the marks. For integral marks this is a lattice equivalence. If $d=0$, there is again such a map $x\mapsto Mx+b$.
\end{corollary}
\begin{proof}
Partial transfer and its inverse are finite piecewise-affine maps between each mixed polytope and the same marked order polytope. On each of its finitely many polyhedral pieces an affine map cannot raise dimension. Since the image is convex, its relative interior cannot be covered by finitely many affine images of smaller dimension, so its dimension is at most the largest dimension of those image pieces. Applying this to the map and its inverse shows that the polytopes of all intermediate partitions have the same actual dimension. Fixed coordinates and coincident marks are allowed, so this dimension need not equal $|P\setminus A|$. Choose any ordering of $C'\setminus C$.
By Theorem~\ref{thm:marked}, the successive facet increments are
nonnegative. If their sum is zero, each is zero, and
Theorem~\ref{thm:zero-defect} supplies an affine map at every step.
Composition gives affine equivalence. The reverse implications are
immediate. No ideal condition is needed on intermediate chain parts.

An affine envelope agrees throughout its base with one original
endpoint-chain form, by the nonnegative-affine-deficit argument above.
Such a form has integer coefficients on the other unmarked coordinates, and its constant term is a marked value or zero. The selected shear or reflection
therefore extends to the whole ambient space as an integer matrix
equal to the identity except in row $q$, whose $q$ entry is $1$ or
$-1$. Its determinant is respectively $1$ or $-1$, and its translation
belongs coordinatewise to the integer span of the marks. Composition
preserves these properties. This argument also works on a singleton
base; when $d=0$, apply it at every step without assigning facet counts.
\end{proof}

Different switch orderings can give different affine maps. For real marks the translation need not be integral. For one unmarked element between marks $\sqrt2$ and $\sqrt2+1$, the marked order polytope is $[\sqrt2,\sqrt2+1]$ and the marked chain polytope is $[0,1]$. This is why the lattice statement is restricted to integral markings.

\subsection{Support for nested marked comparisons}
\begin{corollary}[Terminal support for bounded marked comparisons]
\label{cor:marked-terminal-support}
Let $P$ be finite, let $A$ contain all its minimal and maximal
elements, and let $\lambda:A\to\RR$ be order-preserving.
For any $C\subseteq C'\subseteq P\setminus A$, let $N$ be the
common actual dimension of $Q_C(P,\lambda)$ and
$Q_{C'}(P,\lambda)$. Either their face-number polynomials are
equal, or the positive coefficients of
\[
 F_{Q_{C'}(P,\lambda)}(t)-F_{Q_C(P,\lambda)}(t)
\]
occur exactly in degrees $r,r+1,\ldots,N-1$ for some
$0\leq r\leq N-3$. In particular, the polynomials are equal
when $N\leq2$. No integrality, distinct-marking or
admissibility hypothesis is required.
\end{corollary}
\begin{proof}
As in the proof of Corollary~\ref{cor:nested-affine}, the polytopes of all intermediate partitions have the same actual dimension $N$, which need not equal $|P\setminus A|$.

Consider one switch, with deleted base $B$, finite envelopes $L,U$, and $e=\dim B$. Put $H=U-L\geq0$.
If $H$ vanishes identically, then $L=U$ is both convex and
concave on $B$, hence affine. The old polytope is its graph
over $B$, and the new one is $B\times\{0\}$. Their defect
vanishes; in this case $N=e$, not $e+1$.

Otherwise $H>0$ on $\relint(B)$. Indeed, $H$ is concave and nonnegative, so a zero in $\relint(B)$ would force $H=0$ on all of $B$: extend a short segment beyond the zero. A relative-interior base
neighbourhood therefore has positive-length fibres, giving
$N=e+1$ for both old and new polytopes.

Work in $\aff(B)$, suppressing fixed ambient directions.
The marked comparison proof supplies finite affinity
subdivisions transverse relative to every face of $B$,
and Lemma~\ref{lem:tool} identifies their subdivision defect with the switch defect.
Theorem~\ref{thm:terminal-support} then says that the defect of a nonzero switch has positive support exactly $r,\ldots,e$ with $0\leq r\leq e-2$, that is, $r,\ldots,N-1$ with $r\leq N-3$.
Zero-width fibres on proper base faces cause no additional
case: their restricted subdivisions are trivial and are
already accounted for in the fibre identity \eqref{eq:identity}.

Choose any ordering of $C'\setminus C$ and telescope the
switch defects. They are coefficientwise nonnegative by
Theorem~\ref{thm:marked}. If all vanish, the conclusion
is immediate. Otherwise, by the previous paragraph, the $j$th nonzero increment has positive coefficients exactly in degrees $r_j,\ldots,N-1$, for some $r_j\leq N-3$. The union of these intervals is exactly $\{\min_j r_j,\ldots,N-1\}$, and
nonnegativity prevents cancellation. The coefficient at
degree $N$ vanishes because both whole-polytope counts
are one. This proves the result, including the
dimension-zero and empty-sequence cases.
\end{proof}

\begin{remark}
The starting degree need not be at least two for marked
polytopes. Example~\ref{ex:marked} has actual dimension three
and defect $1+2t+t^2$, so $r=0$, even with integral marks.
Corollary~\ref{cor:marked-terminal-support} assumes that all extrema are marked.
Corollary~\ref{cor:unbounded-nested-support} treats sequences with one regime throughout when marked maxima are not assumed.
\end{remark}

\subsection{A first-switch test from marked intervals}
For an unmarked $p$, put
\[\underline\lambda_p=\max_{a\in A,\ a<p}\lambda(a),\qquad
\overline\lambda_p=\min_{b\in A,\ p<b}\lambda(b).
\]
For $C=\varnothing$, let $D_{\max}$ be the maximal unmarked elements
strictly below $q$, and $F_{\min}$ the minimal unmarked elements
strictly above $q$. With $\alpha,\beta$ as above, set
\[D_* =\{p\in D_{\max}:\overline\lambda_p>\alpha\},\qquad
F_* =\{r\in F_{\min}:\underline\lambda_r<\beta\}.
\]
Then $L$ is affine exactly when $D_*$ is empty, or
$D_*=\{p\}$ with $\underline\lambda_p=\alpha$. Dually, $U$ is affine exactly when
$F_*$ is empty, or $F_*=\{r\}$ with $\overline\lambda_r=\beta$.
Together with Theorem~\ref{thm:zero-defect}, these criteria give an exact test, using only the poset and the marking, for equality of all face numbers at the first switch: equality holds exactly when $L$ or $U$ is affine.

Indeed, $L=\max(\alpha,\max_{p\in D_*}v_p)$: nonmaximal unmarked elements below $q$ are dominated by maximal ones, and $\overline\lambda_p\leq\alpha$ prevents a variable
from beating the constant. A sole effective predecessor competes with
the constant precisely when $\underline\lambda_p<\alpha$. If at least two remain, they
form an antichain and their values can be prescribed independently
in a small common interval above $\alpha$ and below all their $\overline\lambda_p$.
Each can be the unique largest value; compatible prescriptions extend
to a marked order extension. Hence the maximum is nonaffine.
The upper assertion is dual. If $\alpha=\beta$, both effective sets
are empty. This test includes repeated marks and is stated for
$C=\varnothing$.

\paragraph{A combinatorial test for general partitions.}
For $C$ arbitrary, Corollary~\ref{cor:regularized-test} below gives a
test after one common regularization. The elementary interval test
above avoids that reduction in the first-switch case.

\subsection{Regularity and canonical facet descriptions}\label{subsec:regular-tame}
In this subsection only, we allow unmarked maximal elements.
Let $P$ be finite, let $A$ contain all minimal elements, and let
$\lambda:A\to\RR$ be order-preserving. We use the same endpoint
definition for the possibly unbounded marked chain-order polyhedron
$Q_C(P,\lambda)$, with $P\setminus A=C\sqcup O$.

A cover $p\lessdot r$ is \emph{nonredundant} if every pair of marked
elements $a,b$ satisfying $a\leq r$ and $p\leq b$ has either $a=b$
or $\lambda(a)<\lambda(b)$. Such $a$ and $b$ are the \emph{lower} and \emph{upper witnesses} of the cover. We call $(P,A,\lambda)$ \emph{regular}
when all its covers are nonredundant. This is the corrected definition
of regularity given in \cite[Definition 3.19]{PegelOrder}, also used in
\cite[Section 6]{FFLP}; it does not require distinct values at
incomparable marked elements.

By the \emph{canonical rows} for a partition we mean
\[
 x_c\geq0\quad(c\in C),\qquad
 x_a+\sum_{i=1}^r x_{p_i}\leq x_b
 \quad(a\lessdot p_1\lessdot\cdots\lessdot p_r\lessdot b),
\]
where $a,b\in A\cup O$, all $p_i\in C$, and $r\geq0$.
Marked coordinates are replaced by their fixed values.
Saturation is in the original poset $P$. The fixed-mark equations
are not facet rows; we omit constant rows with $r=0$ and both endpoints
marked, as permitted in \cite[Proposition 1.3]{FFLP}.
These rows define $Q_C(P,\lambda)$ for every partition, irrespective
of their redundancy.

\begin{lemma}\label{lem:canonical-propagation}
Suppose all extrema are marked, $N=|P\setminus A|\geq1$, $Q_C(P,\lambda)$ is full-dimensional in $\RR^N$, and its canonical description is irredundant, with one row per facet. For every $q\in O$, the same holds once $q$ is moved to the chain part.
\end{lemma}
\begin{proof}
Let $k$ count the canonical chains ending at $q$, let $\ell$ count
those starting at $q$, and let $v$ count all other canonical rows,
including the existing chain nonnegativities. Marked extrema imply
$k,\ell\geq1$. The old polytope has $v+k+\ell$ facets.
Full dimension gives $\dim B=N-1$ and some fibre of positive length.
Moreover $U-L>0$ on $\relint(B)$: otherwise the concave nonnegative function $U-L$ would vanish on all of $B$, contradicting full dimension.

A row ending at $q$ has $q$-coefficient $-1$, when its inequality is
written with zero on the right; a row starting at $q$ has coefficient
$1$. Thus these rows support graph facets, not vertical facets.
Deleting $q$ is injective on each such graph hyperplane, so its
$(N-1)$-dimensional facet projects onto a full-dimensional lower or
upper affinity cell of the deleted base $B$. Distinct irredundant rows
give distinct graph facets and distinct effective full affinity cells.
Conversely, the graph of an effective full lower affinity cell is
a supporting face of dimension $N-1$, hence a facet. Some canonical
row supports it. That row cannot be vertical, since its projection
has full dimension in $B$. It cannot be an upper endpoint row either:
then $U=L$ on the full cell, contrary to the strict width on
$\relint(B)$. It must therefore be a lower endpoint row. The upper
case is symmetric. Consequently the two effective region counts in
Proposition~\ref{prop:facet-regions} are exactly $k$ and $\ell$.
The possibly redundant all-chain expressions used earlier give the
same envelopes and do not create further effective regions.

The new polytope also has dimension $N$, by the finite piecewise-affine
transfer and its inverse.
Proposition~\ref{prop:facet-regions} therefore yields
\[
 f_{N-1}(Q_{C\cup\{q\}})
 =v+k+\ell+(k-1)(\ell-1)=v+1+k\ell.
\]

We now count the new canonical rows, without assuming their
irredundancy. Exactly the $k+\ell$ chains with endpoint $q$ disappear.
A new chain involving $q$ has it in its interior and splits uniquely
there into one old lower chain and one old upper chain. Conversely
any such pair concatenates to a saturated chain: the lower vertices
are strictly below $q$ and the upper vertices strictly above it, and
all successive pairs are original covers. Thus precisely $k\ell$
indexed chain rows appear, together with $x_q\geq0$. All other
chains and nonnegativities remain. The new system has $v+1+k\ell$
rows; its new chain rows are nonconstant because they contain $x_q$.

Every facet of a full-dimensional polytope given by finitely many
rows must be supported by a row, and one row supports at most one
facet. Equality of the number of facets and indexed rows therefore
forces every row to support a distinct facet. In particular no
algebraic duplicate or redundant row remains. This proves the lemma.
\end{proof}

\begin{theorem}[Regularity implies tameness]\label{thm:regular-tame}
Let $P$ be finite with all minimal elements marked, and suppose
$(P,A,\lambda)$ is regular in the corrected sense above.
For every partition $P\setminus A=C\sqcup O$, the canonical rows give
an irredundant facet description of $Q_C(P,\lambda)$ in its unmarked
coordinates. In particular, the marked poset is tame in the sense of
\cite[Definition 7.1]{FFLP}.
\end{theorem}
\begin{proof}
First suppose all maximal elements are marked.
Regularity implies strictness of the marking on comparable marked
elements and excludes covers between marked elements
\cite[Proposition 3.20]{PegelOrder}. A strict marking extends to a
strictly order-preserving map on $P$
\cite[Proposition 2.3]{PegelOrder}. The marked order polytope is
therefore full-dimensional in its $N=|P\setminus A|$ free coordinates.
Its facets correspond bijectively to the covers of $P$
\cite[Theorem 3.22]{PegelOrder}. Since there are no marked-to-marked
covers, these are exactly the canonical rows for $C=\varnothing$.

If $N=0$ there is no unmarked switch and the assertion is vacuous.
Otherwise move the elements of the desired set $C$ one at a time,
in any order. By Lemma~\ref{lem:canonical-propagation}, full dimension and the irredundancy of the canonical description persist at every step. This proves the
bounded assertion without imposing admissibility on the partition.

Now suppose some maximal elements of the full poset $P$ are unmarked.
Adjoin one new marked element $b_\infty$ with value
\[
 H>\max_{a\in A}\lambda(a),
\]
and add the relations $m<b_\infty$ for every old maximal element
$m\in P\setminus A$, along with their transitive consequences.
Here \emph{maximal} means maximal in the full old poset, not merely in
its unmarked induced subposet. For nonempty $P$, the set $A$ is
nonempty because it contains all minima; the empty case is vacuous.

The old induced order and all old covers are unchanged. The new covers
are exactly $m\lessdot b_\infty$ for these unmarked maxima: any other
old element below $b_\infty$ lies below such an $m$.
Old marked maxima remain maximal, so $b_\infty$ is an additional
maximal element and need not be a greatest element. All extrema of the enlarged
poset $P_H$ are now marked, and its unmarked coordinate set is unchanged.

Regularity is preserved. For an old cover $p\lessdot r$, the new
marked element cannot be a lower witness $a\leq r$. The only new
case has upper witness $b_\infty$, and then $\lambda(a)<H$ for every
old lower marked witness. For a new cover $m\lessdot b_\infty$, the
only marked element at or above $m$ is $b_\infty$, because $m$ was an
unmarked maximal element of $P$. A marked lower witness is either $b_\infty$
itself or an old marked element of value less than $H$.
Hence every new cover is nonredundant as well.

Fix a partition of the unchanged unmarked set. The bounded assertion
gives a full-dimensional capped polytope
$Q_H=Q_C(P_H,\lambda_H)\subseteq\RR^N$ with irredundant canonical rows.
Every old canonical row appears unchanged: its old saturated chain
remains saturated, and the new marked element cannot be an interior
chain vertex. The additional rows are endpoint chains ending at
$b_\infty$. After suppressing its fixed coordinate,
\[
 Q_H\subseteq Q_C(P,\lambda)=Q
\]
in the same ambient space.

For any old row, its tight face in $Q_H$ is a facet of dimension
$N-1$. The tight face of the identical valid row in $Q$ contains this
facet. Since $Q$ contains the full-dimensional $Q_H$ and the row is
nonconstant and proper, its tight face in $Q$ has dimension exactly
$N-1$; it is a facet. Two old rows cannot support the same facet of
$Q$, since their supporting hyperplanes would then coincide and would
also give duplicate facets of $Q_H$. Thus all old rows remain distinct
facet rows. This proves the assertion for the arbitrary chosen partition.
\end{proof}

\begin{remark}\label{rem:tameness-scope}
This proves the regularity-to-tameness direction of
\cite[Conjecture 7.2]{FFLP}. No limit as $H$ tends to infinity is needed.
The theorem gives sufficiency. For regular inputs the constant
marked-cover rows do not exist, so their optional omission has no
effect on the theorem.

The converse is noted in \cite{FFLP} directly after that conjecture: without regularity, a constant interval or a redundant cover gives a row that is not a facet. If the constant rows of covers between marked elements are kept, as in that argument, this settles \cite[Conjecture 7.2]{FFLP}. If they are omitted, as permitted by \cite[Proposition 1.3]{FFLP}, the converse fails. For example, take $a<b$ and $a<p<c$ with $a,b,c$ marked $0,1,1$: the cover $a\lessdot b$ is redundant, yet every partition has irredundant rows. With \cite[Proposition 7.9]{FFLP}, the generic descriptions of \cite[Definition 1.2]{FFLP} are irredundant for every regular marked poset as well.

An ordinary poset with adjoined extrema marked $0$ and $1$ is regular, so for every partition its canonical rows define exactly the facets; for ranked posets this is \cite[Proposition 7.6]{FFLP}.
The result concerns irredundancy only: it does not extend bounded
face-number monotonicity to unbounded polyhedra, which fail that
comparison in Example~\ref{ex:cone}.
\end{remark}

\subsection{A common regularization gives a combinatorial test}
\label{subsec:regularized-test}
Return to the bounded hypotheses, with all extrema of $P$ marked.
Choose the following reduction once for the marked poset, independently
of the chain part. Contract all constant-interval blocks, and then
successively remove redundant covers until the resulting marked poset
$(R,A_R,\lambda_R)$ is regular. Redundancy is recomputed after each
deletion; deleting all initially redundant covers at once is not valid
\cite[Remark 3.25]{PegelOrder}. These are the transformations of
\cite[Propositions 6.1--6.2]{FFLP}.

Let $J\subseteq P\setminus A$ be the unmarked elements in contracted
blocks and let $V=(P\setminus A)\setminus J$ be the surviving unmarked
singletons. We identify $V$ with the unmarked set of $R$.
Equally marked incomparable elements are not identified merely because
their values agree. For a chain part $C$, put $D=C\cap V$.

\begin{corollary}\label{cor:regularized-test}
Fix $q\notin A\cup C$. If $q\in J$, the switch from $C$ to
$C\cup\{q\}$ preserves every face number and is an ambient translation.
If $q\in V$, count the saturated chains in the final poset $R$ that
end at $q$, start in $A_R\cup(V\setminus(D\cup\{q\}))$, and have all
internal elements in $D$; call their number $k$. Define $\ell$ dually
for chains starting at $q$ and ending in this same other-endpoint set.
Chains consisting of a single cover are included.
Then $k,\ell\geq1$ and,
with $d=|V|$ the common actual dimension,
\[
 f_{d-1}(Q_{C\cup\{q\}}(P,\lambda))
 -f_{d-1}(Q_C(P,\lambda))=(k-1)(\ell-1).
\]
Consequently all face numbers remain unchanged exactly when
$k=1$ or $\ell=1$. In that event the two polytopes are affinely
equivalent, and are lattice-equivalent for integral marks.
The product and its vanishing are independent of the chosen valid
common reduction.
\end{corollary}
\begin{proof}
For $p\in J$, write $b_p$ for the value of its contracted marked block.
The coordinate description in the proof of
\cite[Proposition 6.1]{FFLP}, followed by Proposition 6.2 there, gives an affine isomorphism, the \emph{insertion map} $\Gamma_C$, from $Q_D(R,\lambda_R)$ onto $Q_C(P,\lambda)$:
\[
 (\Gamma_C y)_p=
 \begin{cases}
 y_p,&p\in V,\\
 b_p,&p\in J\setminus C,\\
 0,&p\in J\cap C.
 \end{cases}
\]
Its inverse is projection to $V$. Cover deletion changes no coordinates.
The reduced order polyhedron is bounded, since it is affinely isomorphic
to the original one. If $R$ had an unmarked minimal element, decreasing
only its coordinate would give an unbounded ray; an unmarked maximal
element similarly gives an increasing ray. Hence all extrema of $R$
are marked. Regularity and transfer give dimension $d=|V|$ for every
partition, and therefore for the original polytopes as well.

When $q\in J$, the reduced chain part is unchanged. The insertion maps
differ only at $q$, so the ambient translation
$x\mapsto x-b_q e_q$ takes the old polytope to the new one.
This also covers the case $d=0$.

When $q\in V$, the two insertion maps agree and the reduced chain
parts differ exactly at the surviving element $q$. All extrema of $R$
are marked, so lower and upper endpoint chains exist. By
Theorem~\ref{thm:regular-tame}, their canonical rows are distinct facets.
Moving $q$ deletes $k+\ell$ endpoint rows and adds $k\ell$ concatenated
rows and one nonnegativity row, as in
Lemma~\ref{lem:canonical-propagation}. This proves the stated facet gap.
The zero criterion and affine assertions follow from
Corollary~\ref{cor:nested-affine} for the original bounded polytopes.
Finally, the product equals an intrinsic facet difference, which proves
its independence of the reduction choices.
\end{proof}

\begin{remark}
Raw chain counts before reduction can be wrong. Let the marked minima
$a,b$ both have value zero and the marked maxima $c,d$ both have value
one, with covers $a,b\lessdot q\lessdot c,d$. Both mixed polytopes are
$[0,1]$. The unreduced counts are two and two, whereas a valid sequential
reduction retains one lower and one upper cover. The reduced counts are
one and one, giving the correct zero gap. All four original covers are
individually redundant, but removing them all at once leaves $q$
unconstrained. The test uses saturation in the final $R$ and the same
reduction for both partitions.
\end{remark}

\subsection{Face-polynomial consequences}
\begin{corollary}[An explicit face-polynomial coefficient]
\label{cor:marked-ftransform-invariant}
Let $P$ be finite, let $A$ contain all its minimal and
maximal elements, and let $\lambda:A\to\RR$ be
order-preserving. The polytopes $Q_C(P,\lambda)$, over
all $C\subseteq P\setminus A$, have a common actual
dimension $N$. For any two chain parts $C,C'$, whether
nested or not,
\[
 (1+t)^2\ \bigm|\
       F_{Q_{C'}(P,\lambda)}(t)-F_{Q_C(P,\lambda)}(t).
\]
For a nonempty convex $N$-polytope $Q$, define the
polynomial
\begin{equation}\label{eq:explicit-face-transform}
 H_Q(u)=(1-u)^{N+1}
       \left[1+\frac{u}{1-u}
                    F_Q\!\left(\frac{u}{1-u}\right)\right].
\end{equation}
Then $[u^N]H_{Q_C(P,\lambda)}(u)$ is independent of $C$.
No integrality or distinct-marking assumption is needed.
\end{corollary}
\begin{proof}
As in the proof of Corollary~\ref{cor:nested-affine}, the polytopes have a common actual dimension $N$; it may be smaller than the number of unmarked coordinates, due to fixed coordinates or coincident marks.

For a single switch the fibre identity \eqref{eq:identity} of Lemma~\ref{lem:tool} and the relative transversality proved
on all carriers in Section~\ref{sec:marked-proof} (the proof of
Theorem~\ref{thm:marked}) identify its face-polynomial
difference with a subdivision defect covered by
Lemma~\ref{lem:weighted-carrier-euler}.
If the width vanishes identically, the old polytope is
an affine graph over its base and the new one is the
zero-height copy of that base, so the defect is zero
directly. In this case $N$ is the base dimension;
otherwise the dimension is one larger. Both cases
give the stated divisibility for a single switch.
Telescope from the empty chain part to each of $C$ and
$C'$, then subtract. This proves divisibility for arbitrary
$C,C'$, without requiring them to be comparable.

The expression in \eqref{eq:explicit-face-transform}
is a polynomial, since a $k$-face contributes
$u^{k+1}(1-u)^{N-k}$ and $0\leq k\leq N$.
Assume first $N\geq1$, and put
$D(t)=F_{Q_{C'}}(t)-F_{Q_C}(t)=\sum_{k=0}^N D_k t^k$.
The empty-face term cancels between the two transforms,
giving
\[
 H_{Q_{C'}}(u)-H_{Q_C}(u)
     =\sum_{k=0}^N D_k u^{k+1}(1-u)^{N-k}.
\]
The $k=N$ term contributes nothing in degree $N$.
Extracting that coefficient from the remaining terms gives
\begin{align*}
 [u^N]\bigl(H_{Q_{C'}}-H_{Q_C}\bigr)
   &=\sum_{k=0}^{N-1}(N-k)(-1)^{N-k-1}D_k\\
   &=(-1)^{N-1}\bigl(ND(-1)+D'(-1)\bigr)=0.
\end{align*}
The last equality follows from the divisibility already
proved. In dimension zero every nonempty polytope is
a point and its displayed transform is $1$, so the
conclusion holds directly as well.
\end{proof}

\begin{remark}
The transform in \eqref{eq:explicit-face-transform} is defined directly from the face numbers, including its displayed empty-face term.
Its coefficient invariance holds for
arbitrary chain parts; the nonnegative quotient statement below
requires nested chain parts.
\end{remark}

\begin{corollary}[Nonnegative bounded marked quotients]
\label{cor:marked-quotient-positive}
Under the bounded marked hypotheses of Theorem~\ref{thm:marked},
for every $C\subseteq C'$ one has
\[
 F_{Q_{C'}(P,\lambda)}(t)-F_{Q_C(P,\lambda)}(t)
       \in (1+t)^2\mathbb Z_{\geq0}[t].
\]
\end{corollary}
\begin{proof}
For each single switch the deleted base is a polytope,
and its two affinity subdivisions are transverse relative to every face by Section~\ref{sec:marked-proof}.
Lemma~\ref{lem:tool} identifies the face difference with their
subdivision defect, so
Theorem~\ref{thm:bounded-quotient-positive} applies.
Telescope along single switches from $C$ to $C'$.
Globally zero-width switches contribute zero and need
no separate dimension assumption.
\end{proof}

\section{Equality in the sharp bound}\label{sec:sharp-equality}
We now characterize the posets for which equality holds in \eqref{eq:sharp} in every degree at once.
This is different from equality of the order and chain face numbers
in Corollary~\ref{cor:equality}.

For $v\in R$, let $d(v)$ count maximal chains from the adjoined minimum
to $v$, and let $r(v)$ count upper covers in the augmented poset.
An element $v$ is a \emph{star} if $d(v)\geq2$ and $r(v)\geq2$; it then has \emph{type} $(d(v),r(v))$. We use the known formula
\cite[Theorem 2.1]{FourierGap}
\begin{equation}\label{eq:facet-star}
 f_{n-1}(\CC(R))-f_{n-1}(\OO(R))
 =\sum_{v\in R}(d(v)-1)(r(v)-1).
\end{equation}
Write $D_R(t)=F_{\CC(R)}(t)-F_{\OO(R)}(t)=\sum_kD_kt^k$. We call $D_{n-1}$ the \emph{facet gap} and $D_2$ the \emph{two-face gap} of $R$. We write $H_n(t)=t^2(1+t)^{n-3}$ for the right side of \eqref{eq:sharp}. As in Section~\ref{sec:results}, an index $k\in\{2,\ldots,n-1\}$ is \emph{tight} if $D_k=\binom{n-3}{k-2}$. For posets $P_1$ and $P_2$, the \emph{ordinal sum} $P_1\oplus P_2$ is their disjoint union, in which every element of $P_1$ lies below every element of $P_2$.
By \eqref{eq:facet-star}, facet gap one means exactly one star $q$, with
$d(q)=r(q)=2$. The facet-gap-one class was previously characterized
as the X-orchids in \cite[Theorem 14]{Bhandari}. We impose further
conditions to characterize equality in the full sharp polynomial.
A switch of $q$ with chain ideal $I$ is \emph{admissible} when
$I\cup\{q\}$ is an ideal; the late switch has $I=R\setminus{\uparrow} q$,
the \emph{late ideal} of $q$.

\begin{theorem}\label{thm:sharp-equality}
Suppose $R$ contains $X$, and put $n=|R|$. Then
\[F_{\CC(R)}-F_{\OO(R)}=t^2(1+t)^{n-3}\]
if and only if the following conditions hold.
\begin{enumerate}
\item[(C1)] There is exactly one star $q$, and $d(q)=r(q)=2$.
\item[(C2)] There are chains $B_0,S,T_0$, where $S$ is nonempty with least element $c$ and greatest element $q$, and incomparable pairs
$d_1,d_2$ and $u_1,u_2$ such that
\[
{\downarrow} q=B_0\oplus\{d_1,d_2\}\oplus S,\qquad
{\uparrow} c=S\oplus\{u_1,u_2\}\oplus T_0.
\]
Here $B_0,T_0$ may be empty.
\item[(C3)] Every element outside $K=({\downarrow} q)\cup({\uparrow} c)$
is above both $d_1$ and $d_2$, or below both $u_1$ and $u_2$.
\item[(C4)] No outside element below both $u_1$ and $u_2$ lies below an outside element above both $d_1$ and $d_2$.
\end{enumerate}
\end{theorem}

The next three subsections prove Theorem~\ref{thm:sharp-equality}.

\subsection{Two cuts and an ascent observation}\label{subsec:two-cuts}
Assume first that the unique star is $q$ with $d(q)=r(q)=2$.
Let $u_1,u_2$ be the two upper covers of $q$.
Use the switch with $I=R\setminus{\uparrow} q$. All other switches in
a compatible linear extension have zero defect by
\cite[Theorem 4.7]{FF}. This also follows from the fibre identity:
at a non-star, either the lower maximal chain is unique and $L$ is
affine, or the upper cover is unique and $U$ is affine.
For the switch of $q$, the lower envelope is the maximum of the sums on the two maximal chains below $q$, and the upper envelope is
$\min(y_{u_1},y_{u_2})$. Thus each affinity subdivision is a single
hyperplane cut of its base $\mathcal B$.

Call a face $E$ of $\mathcal B$ \emph{transverse} if both cuts meet
in its relative interior and both functions are nonaffine there. This property of a face is not the relative transversality of Section~\ref{sec:imported-tools}.
The relative transversality already proved makes their wall normals
independent. If $e=\dim E$, the refinement has four full cells, four
wall pieces and one crossing cell with this carrier. The two original
cuts each have two full cells and one wall. The resulting contribution
is $t^{e-2}(1+t)^2$. If only one function is nonaffine, the contribution
vanishes. If both cuts occur but do not meet in the relative interior,
there are three full cells and two walls, again giving zero.
Convexity makes all these pieces connected cells; boundary pieces
have smaller carriers. Consequently
\begin{equation}\label{eq:one-star}
 F_{\CC(R)}-F_{\OO(R)}
 =(1+t)^2\sum_{E\text{ transverse}}t^{\dim E-2}.
\end{equation}
Vertex numbers of the ordinary endpoint polytopes agree by
\cite[Corollary 1.3 and Theorem 2.2]{Stanley}; their edge numbers
agree by \cite[Theorem 2.1, arXiv version]{HibiEdges}.
Since the summands are nonnegative, every transverse face has
dimension at least four. In particular, the two-face gap counts
transverse four-faces exactly.

We will also need the following \emph{ascent observation}, which uses the notation of condition (C2). If $z>d_1$ and $z>d_2$, and the strict upper set of $z$ is not a
chain, then $z\leq q$. Indeed, choose $v\geq z$ maximal with a nonchain
strict upper set. A unique upper cover would lie below every strict
successor and would still have a nonchain strict upper set, contradicting
maximality. Hence $r(v)\geq2$. The incomparable $d_1,d_2<v$ give two
distinct maximal lower chains, so $v$ is a star. Uniqueness gives
$v=q$, proving the assertion. In particular, an element outside $K$
cannot be both above the two $d_i$ and below the two $u_i$.
Here the star $q$ is unique, but a centre of $X$ in $R$ need not be: every element of $S$ can be a centre.

\subsection{Necessity}
Suppose equality holds. Comparing the coefficients of $t^{n-1}$ and using \eqref{eq:facet-star} gives condition (C1).
Each of the two maximal chains of ${\downarrow} q$ has a nonempty \emph{exclusive part}, the set of its elements that are not on the other chain.
An element exclusive to one chain cannot be comparable with an element exclusive to the other: splicing at such a comparison would give a third maximal
chain. If one exclusive part contains two elements $a,a'$ and the other
contains $b$, the construction in Section~\ref{sec:ordinary-sharp} gives distinct transverse
four-faces with free lower coordinate pairs $(a,b)$ and $(a',b)$.
They are distinct because each fixes to zero a coordinate free in the
other. Formula~\eqref{eq:one-star} would give a two-face gap of at least two. Thus both exclusive parts are singletons $d_1,d_2$, which are
incomparable. Every common element of the two chains lies below both
or above both. Their first common successor $c$ covers both.

Apply this argument to the opposite poset. Coordinate complementation
identifies its order polytope with the original one, and its chain
polytope is unchanged. In the opposite poset, $c$ has upper covers
$d_1,d_2$ and at least two maximal lower chains, from the original
upper chains through $q,u_1$ and $q,u_2$. It is therefore the unique
dual star of type $(2,2)$. The same exclusive-part argument shows that
the two chains of ${\uparrow} c$ differ only at $u_1,u_2$. All their
common lower, middle and upper parts are chains. This proves condition (C2),
without using conditions (C3) and (C4).

Put $\alpha=x_{d_1},\beta=x_{d_2},\gamma=y_{u_1},\eta=y_{u_2}$.
Let $E_0$ be the four-face obtained by setting all other chain
coordinates to zero and all $T_0$ coordinates to one. Its inequalities
are \eqref{eq:fourface}, and the walls are $\alpha=\beta$ and
$\gamma=\eta$.
Every outside element is incomparable with $S$ and belongs to $I$.
Suppose an outside $z$ satisfies neither alternative in condition (C3).
Relabel so that $d_2\not<z$, and put $\varepsilon=\mathbf1_{d_1<z}$. The element $z$ is below at most one $u_i$. Set $R_z=\gamma$ if $z<u_1$,
$R_z=\eta$ if $z<u_2$, and $R_z=1$ otherwise.
Keep $x_z$ in addition to the four core coordinates, fix the other
coordinates as for $E_0$, and make the valid row
\[x_z+\varepsilon\alpha=R_z\]
tight. All other chains through $z$ give weaker bounds. Eliminating
$x_z$ leaves exactly \eqref{eq:fourface}; in particular
$R_z-\varepsilon\alpha\geq0$ there. At
$(\alpha,\beta,\gamma,\eta)=(1/4,1/4,3/4,3/4)$, its $x_z$ is
positive. This is a second transverse four-face, contradicting the
two-face coefficient. Condition (C3) follows.

Call the outside types $\mathcal A_+$ (above both $d_i$) and
$\mathcal A_-$ (below both $u_i$); the ascent observation makes them
disjoint. Suppose $w\in\mathcal A_-$, $z\in\mathcal A_+$ and $w<z$.
The same observation implies that $w$ is above at most one $d_i$ and
$z$ below at most one $u_i$. Relabel so that any $d_i<w$ is $d_1$, and
$z\not<u_2$. Put $\varepsilon=\mathbf1_{d_1<w}$ and set
$R_z=\gamma$ if $z<u_1$, otherwise $R_z=1$.
Keep $x_w,x_z$ and the four core coordinates, fix the others as before,
and impose the valid tight row
\[x_w+x_z+\varepsilon\alpha=R_z.\]
At $\alpha=\beta=1/20$, $x_w=1/5$, $\gamma=\eta=3/4$, take
$x_z=R_z-1/5-\varepsilon/20>0$.
The other effective rows involving $w$ or $z$ are
\[x_w+\varepsilon\alpha\leq\gamma,\eta,\qquad
 x_z+\alpha\leq R_z,\quad x_z+\beta\leq R_z,
\]
or weaker rows. They and the core inequalities are all strict at the
witness. Thus there is one independent equation in six free coordinates:
this is a five-face. Eliminating $x_z$ leaves the four core coordinates
freely variable near the witness, so the walls cross transversely.
This face does not contain $E_0$, where the chosen row is strict at its point with $(\alpha,\beta,\gamma,\eta)=(1/4,1/4,3/4,3/4)$. Cofaces of $E_0$ already give the sharp
lower bound, and this extra face contributes $t^3(1+t)^2$ in
\eqref{eq:one-star}. Equality is impossible. This proves condition (C4).

\subsection{Sufficiency}
Assume conditions (C1)--(C4). Both outside types have chain coordinates in the
chosen ideal $I$; the remaining order coordinates are $u_1,u_2,T_0$.
An outside element is incomparable with $S$. A chain cannot contain
both outside types: an element of $\mathcal A_-$ below an element of $\mathcal A_+$ is forbidden by condition (C4), and an element of $\mathcal A_+$ below an element of $\mathcal A_-$ would put an outside element above
both $d_i$ and below both $u_i$, contrary to the ascent observation.
Therefore a chain containing an $\mathcal A_+$ element uses only
$B_0$, at most one $d_i$, and $\mathcal A_+$ elements. A chain containing
none lies below both $u_i$.

Consider the endpoint inequalities defining $\mathcal B$. No order
element lies below an element of $I$, so a nonempty chain has the
adjoined minimum as lower endpoint. If such a chain has no
$\mathcal A_+$ element, its sum is bounded by both $\gamma$ and $\eta$.
Tightness at one of these endpoints forces a sign for $\gamma-\eta$;
tightness at a $T_0$ endpoint or at the adjoined maximum $\hat1$ forces $\gamma=\eta$.
If the chain contains an $\mathcal A_+$ element and one $d_i$, replace
that $d_i$ by the other one to obtain an equally valid chain with the
same endpoint. Tightness forces a sign for $\alpha-\beta$.
If it contains neither $d_i$, inserting either is possible and
tightness forces $\alpha=\beta=0$.

Tightness of $\alpha\geq0$ or $\beta\geq0$ also forces one lower wall
sign. A tight comparison from $u_i$ to a $T_0$ coordinate or to one
forces one upper wall sign, since the other $u_j$ has the same upper
bound. Tightness of an order-coordinate lower bound forces either
$\alpha=\beta=0$ or $\gamma=\eta=0$. These cases include empty-chain
rows and exhaust the defining inequalities except the noncore chain
nonnegativities, the comparisons within $T_0$, and their upper bound $1$.

Every remaining row is tight on $E_0$. Thus the active rows of any
transverse face all contain $E_0$, so that face is a coface of $E_0$.
Conversely every coface is transverse by Lemma~\ref{lem:cofacecrossing}.
At the point of $E_0$ with $(\alpha,\beta,\gamma,\eta)=(1/4,1/4,3/4,3/4)$, an irredundant active
list consists of $x_i\geq0$ for $i\in I\setminus\{d_1,d_2\}$ and,
writing $T_0=\{t_1<\cdots<t_m\}$, the rows
\[y_{t_1}\leq\cdots\leq y_{t_m}\leq1.\]
There are exactly $n-5$ independent rows. Their slack coordinates
$x_i$, $y_{t_{j+1}}-y_{t_j}$ and $1-y_{t_m}$ form an orthant; the
$T_0$ list is empty when $m=0$. The coface interval above $E_0$ is
therefore Boolean, with $\binom{n-5}{e-4}$ cofaces of dimension $e$.
Substitution in \eqref{eq:one-star} gives
\[(1+t)^2\sum_{e=4}^{n-1}\binom{n-5}{e-4}t^{e-2}
 =t^2(1+t)^{n-3},\]
completing the proof.

\subsection{Equality at one middle coefficient}\label{subsec:single-equality}
\begin{theorem}\label{thm:single-equality}
For an $n$-element poset $R$ containing $X$ and $3\leq k\leq n-2$,
\[f_k(\CC(R))-f_k(\OO(R))=\binom{n-3}{k-2}\]
if and only if $D_R=H_n$, equivalently, if and only if the four conditions in
Theorem~\ref{thm:sharp-equality} hold.
If the facet gap is one, the set of tight indices in $\{2,\ldots,n-1\}$ is
one of $\{2,\ldots,n-1\}$, $\{2,n-1\}$, or $\{n-1\}$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:single-equality}]
We first record two elementary observations about faces. In the
one-star setting of \eqref{eq:one-star}, transverse faces are closed
under taking cofaces. To see this, use the affine map
$\phi=(\ell_1-\ell_2,y_{u_1}-y_{u_2})$ defined by the two wall differences, where $\ell_1$ and $\ell_2$ are the sums on the two maximal chains below $q$. If $E$ is transverse, its wall normals are independent,
so $\phi(\relint E)$ is an open neighbourhood of zero in $\RR^2$.
For a coface $E'$, the convex,
relatively open set $V=\phi(\relint E')$ has closure containing
that neighbourhood. It is therefore full-dimensional and open.
The identity $\operatorname{int}(\overline V)=V$ for a nonempty
open convex set implies that the neighbourhood, and hence zero,
lies in $V$. Thus $E'$ is transverse as well.

Second, if $E$ is a proper face of a polytope $B$ and $H$ is a face
not contained in $E$, then for every $j$ with $\dim E\leq j\leq\dim B-1$ there is a $j$-face containing $E$
but not $H$. In the face figure of $E$, the join of $E$ and $H$
corresponds to a nonempty face $G$. Choose a facet not containing
$G$, or any proper-face flag if $G$ is the whole figure. A flag in
that facet gives all required dimensions. If the face figure is a point, the empty face gives the case $j=\dim E$.

\paragraph{The case of facet gap one.}
Assume there is a unique star $q$ of type $(2,2)$. Choose any
incomparable $a,b<q$ and the two upper covers $u_1,u_2$, and use the
four-face $E_0$ from Section~\ref{sec:ordinary-sharp} with $I=R\setminus{\uparrow} q$.
Every $x>q$ inherits two maximal lower chains, and is not a star.
Thus it has exactly one upper cover in the augmented poset. The
strict upper set together with the adjoined top is a rooted tree,
oriented toward that top.

At the point $u_0$ of Section~\ref{subsec:fourface}, an irredundant list of active rows consists
of the lower
bounds for other chain coordinates and one outgoing order comparison
for each element of $({\uparrow} q)\setminus\{q,u_1,u_2\}$.
Rows starting at the free covers are strict, as are all chain rows.
Each other order coordinate has its parent among those coordinates
or at the adjoined top; the parent cannot be a cover of $q$.
The parent differences form an independent triangular system ending
at one. Together with the chain-coordinate lower bounds, they give
exactly $n-5$ independent orthant coordinates. Consequently the
coface interval above $E_0$ is Boolean even without conditions
(C2)--(C4) of Theorem~\ref{thm:sharp-equality}.

Call a transverse face \emph{extra} if it does not contain $E_0$.
The cofaces of $E_0$ account for $H_n$ exactly in
\eqref{eq:one-star}, so
\begin{equation}\label{eq:extra-faces}
 D_R-H_n=(1+t)^2\sum_{E\text{ extra}}t^{\dim E-2}.
\end{equation}
If extra faces exist, let $e_0$ be their least dimension. The preceding
two observations supply extra faces of every dimension from $e_0$
through $n-2$, and no extra face has dimension $n-1$ because the whole
base contains $E_0$. Thus the excess is positive exactly in degrees
$e_0-2,\ldots,n-2$.

The necessity proof of Theorem~\ref{thm:sharp-equality} shows that
failure of (C2) or of (C3) gives an extra four-face; failure of (C4), when (C2) and (C3) hold, gives an extra five-face. If the second identity of (C2), the one for ${\uparrow} c$, fails, apply the dual argument to obtain $D_2\geq2$, then use \eqref{eq:one-star} in the
original base to obtain its extra four-face. If all four conditions
hold, Theorem~\ref{thm:sharp-equality} gives $D_R=H_n$, and
\eqref{eq:extra-faces} gives no extra faces. All transverse faces have
dimension at least four. Therefore, if extra faces exist,
$e_0\in\{4,5\}$; otherwise $D_R=H_n$. This proves the claimed
three possible tight-index sets in the facet-gap-one case.

\paragraph{The case of facet gap at least two.}
The late-ideal four-face construction and coface-crossing proof in
Section~\ref{sec:ordinary-sharp} apply to any star $p$, any incomparable $a,b<p$, and any
two upper covers $g,h$ of $p$. Maximality was used there only to
obtain the covers. We show that facet gap at least two gives strict
inequality in every degree $3,\ldots,n-1$. Here $n\geq6$: with five
elements, containment of $X$ forces $R=X$, whose facet gap is one.

Suppose first that some star $p$ has $d(p)\geq3$ or $r(p)\geq3$;
other stars are allowed. If $d(p)\geq3$, the poset $\{x\in R:x<p\}$ has
at least two distinct incomparable pairs: a poset with exactly one
incomparable pair is an ordinal sum of a chain, that pair and a chain, and has just
two maximal chains. If $r(p)\geq3$, choose two distinct pairs of
upper covers instead. The late switch of $p$ therefore has two
distinct crossing four-faces $E_0,E'_0$. Each has all its cofaces
crossing. The cofaces of $E_0$ give at least $H_n$; the face-figure
observation applied to $E'_0$ and $E_0$ gives additional crossing
carriers of every dimension $4,\ldots,n-2$. They force excess in
degrees $2,\ldots,n-2$, and facet gap at least two gives excess at
$n-1$. Other switches are nonnegative.

Otherwise all stars have type $(2,2)$ and there are at least two.
If two stars satisfy $p<p'$, the late ideals
$R\setminus{\uparrow} p\subset R\setminus{\uparrow} p'$ are nested.
Order their difference compatibly with $R$, switching $p$ immediately
after its late ideal and $p'$ immediately after its late ideal.
Both switches give at least $H_n$, so $D_R\geq2H_n$.

It remains to treat incomparable stars $p,p'$. Start with
\[I'=R\setminus({\uparrow} p\cup{\uparrow} p'),
\]
then switch $p'$, then the other elements of
$({\uparrow} p')\setminus{\uparrow} p$ in a compatible order, then $p$.
These sets are ideals: a predecessor of an element outside
${\uparrow} p$ cannot belong to ${\uparrow} p$. The later switch of
$p$ has exactly its late ideal and contributes at least $H_n$.

For the earlier switch of $p'$, choose incomparable $a',b'<p'$ and
upper covers $g,h$ of $p'$. Its base has a five-face as follows.
Set all chain coordinates except $a',b'$ to zero, set order coordinates
in $({\uparrow} p')\setminus\{p',g,h\}$ to one, and impose
\[y_v=y_p\quad(v\in K),\qquad
K=({\uparrow} p)\setminus{\uparrow} p'.
\]
These are supporting equalities since $p\leq v$ for every $v\in K$.
The free coordinates are
\[\alpha=x_{a'},\quad\beta=x_{b'},\quad
\gamma=y_g,\quad\eta=y_h,\quad\zeta=y_p.
\]
Besides $0\leq\alpha,\beta\leq\gamma,\eta\leq1$ and
$0\leq\zeta\leq1$, the only effective inequalities are optional
comparisons $\alpha\leq\zeta$ or $\beta\leq\zeta$ when the
corresponding lower element is below some member of $K$, and
$\zeta\leq\gamma$ or $\zeta\leq\eta$ when some member of $K$
is below the corresponding upper cover. Common upper elements of
the two stars have value $1,\gamma$, or $\eta$, not $\zeta$.
No fixed-one coordinate is below $K$, since that would force its
target into ${\uparrow} p'$, and none is below $g$ or $h$, since these
cover $p'$. These facts exclude further nontrivial rows.

At $(\alpha,\beta,\gamma,\eta,\zeta)=(1/4,1/4,3/4,3/4,1/2)$
every surviving inequality is strict. Thus this face $F$ has dimension
five, with $L=\max(\alpha,\beta)$ and $U=\min(\gamma,\eta)$.
Using coordinates $w_v=y_v-y_p$ for $v\in K\setminus\{p\}$,
all active equalities at this point involve only the other coordinates.
The local product argument of Section~\ref{subsec:fourface} therefore applies to every
coface of $F$. Nearby maximizing lower chains contain $a'$ or $b'$,
giving $\max(\alpha+\mu_a(z),\beta+\mu_b(z))$; the only minimizing upper
branches are $\gamma,\eta$. The same generic residual-form argument
as in Lemma~\ref{lem:cofacecrossing} gives an ordinary crossing on
every such coface.

A coface flag supplies a positive carrier contribution in every
dimension $5,\ldots,n-1$. Hence this earlier switch contributes at
least
\[(1+t)^2(t^3+\cdots+t^{n-3}),
\]
which is positive in every degree $3,\ldots,n-1$. The later switch
of $p$ already supplies $H_n$, proving strictness in all those degrees.

Since $R$ contains $X$, it has a star and its facet gap is at least one.
If one middle coefficient is tight, the facet gap is therefore one.
Its tight-index alternatives already proved then force $D_R=H_n$.
The converse is immediate.
\end{proof}

The coefficient of $t^2$ behaves differently. The preceding arguments
for a star $p$ with $d(p)\geq3$ or $r(p)\geq3$ and for comparable stars show that $D_2=1$ requires all stars
to have type $(2,2)$ and to be pairwise incomparable. The posets
attaining the two-face bound, that is, those with $D_2=1$, are
characterized below: Theorem~\ref{thm:gap-one-twofaces} treats facet
gap one, and Theorem~\ref{thm:several-stars-twofaces} treats any number
of stars.

\subsection{The two-face bound when the facet gap is one}
\label{subsec:gap-one-twofaces}
We now distinguish the three tight-index alternatives in
Theorem~\ref{thm:single-equality}. Throughout this subsection $R$ is
an ordinary poset, with only the adjoined marked minimum and maximum
of values $0,1$. We do not allow additional fixed interior marks in
the deformation argument below.

\begin{lemma}[Deforming order levels]\label{lem:order-level-deformation}
Let $I$ be an order ideal of an ordinary poset $R$, let $q\notin I$,
and suppose $I\cup\{q\}$ is an order ideal. Let $\mathcal B$ be the
deleted base of the switch of $q$ at $I$. Take $x\in\relint(E)$ for a
face $E$ of $\mathcal B$, and let $v=T_I^{-1}(x)$ be its standard
inverse-transfer order vector on the augmented poset
$R\setminus\{q\}$. If $v$ has $m$ distinct values strictly between
$0$ and $1$, then independently varying these values a little,
while preserving their order and equality groups and fixing $0,1$,
gives an $m$-dimensional affine patch in $\relint(E)$ after transfer.
\end{lemma}
\begin{proof}
The transfer bijection and inverse are those of
\cite[Theorem 2.1]{FFLP}, applied to the deleted poset itself.
All covers and predecessor maxima in this proof belong to that
augmented deleted poset. For a chain coordinate $p$,
\[x_p=v_p-\max_{r\lessdot p}v_r.
\]
An increasing reassignment of the finite set of order levels preserves
the maximizing predecessor level and whether this difference is zero.

Consider any endpoint-chain inequality with nonempty interior,
$a<p_1<\cdots<p_\ell<b$, and put $p_0=a$ and
$\mu_i=\max_{r\lessdot p_i}v_r$. Its slack is
\begin{equation}\label{eq:order-level-slack}
 x_b-x_a-\sum_{i=1}^{\ell}x_{p_i}
 =v_b-v_{p_\ell}+\sum_{i=1}^{\ell}(\mu_i-v_{p_{i-1}}).
\end{equation}
Every term on the right is nonnegative. Indeed, a predecessor on a
saturated path from $p_{i-1}$ to $p_i$ has value at least
$v_{p_{i-1}}$, even when the chosen chain step is not a cover.
Changing levels strictly increasingly preserves whether each term
is zero or positive, and hence whether the inequality is tight.
The same holds for empty-interior order rows and for chain-coordinate
nonnegativities. Thus the entire defining active-row set is preserved,
including redundant rows, so the new mixed point stays in $\relint(E)$.

Write the interior levels as $0<\rho_1<\cdots<\rho_m<1$.
On this fixed weak ordering, each predecessor maximum is a specified
level, even when several predecessors tie. The map from the nearby
level parameters to mixed coordinates is therefore affine. It is
injective by bijectivity of transfer, since every level is the value
$v_p$ of some element $p$ of the deleted poset. Its image has dimension $m$.
\end{proof}

\begin{theorem}\label{thm:gap-one-twofaces}
Let $R$ be an ordinary $n$-element poset containing $X$, with facet
gap one. Then
\[f_2(\CC(R))-f_2(\OO(R))=1
\]
if and only if conditions (C2) and (C3) of
Theorem~\ref{thm:sharp-equality} hold. Condition (C4) is not required.
More precisely, define the set of tight indices by
\[\mathcal I(R)=
 \left\{k\in\{2,\ldots,n-1\}:
 f_k(\CC(R))-f_k(\OO(R))=\binom{n-3}{k-2}\right\}.
\]
Then
\[
\mathcal I(R)=
\begin{cases}
\{2,\ldots,n-1\},&\text{if conditions (C2)--(C4) hold},\\
\{2,n-1\},&\text{if conditions (C2), (C3) hold and (C4) fails},\\
\{n-1\},&\text{otherwise}.
\end{cases}
\]
Here condition (C1) is automatic from the facet-gap assumption.
\end{theorem}
\begin{proof}
The necessity arguments for conditions (C2) and (C3) in
Theorem~\ref{thm:sharp-equality} use only the unique star and a
two-face gap of one. If the second identity of (C2), the one for ${\uparrow} c$, fails, the dual argument gives $D_2(R)=D_2(R^{\mathrm{op}})\geq2$; the one-star formula in
the original base then gives an extra transverse four-face there.
It remains to prove sufficiency of conditions (C2) and (C3), without
assuming condition (C4).

Use their core $B_0\oplus\{d_1,d_2\}\oplus S
\oplus\{u_1,u_2\}\oplus T_0$, and the notation
\[\alpha=x_{d_1},\quad\beta=x_{d_2},\quad
\gamma=y_{u_1},\quad\eta=y_{u_2}.
\]
The two walls are $H_S=\{\alpha=\beta\}$ and
$H_T=\{\gamma=\eta\}$. The outside attachment types
$\mathcal A_-$ and $\mathcal A_+$ are as above: respectively below
both $u_i$ and above both $d_i$. The ascent observation makes them
disjoint and excludes an element of $\mathcal A_+$ below an element of $\mathcal A_-$. Both types are
incomparable with $S$. No outside element can be below a $d_i$ or
above a $u_i$, since it would then belong to the core.

\paragraph{Three order levels force dimension at least five.}
Let $E$ be transverse and choose
$x\in\relint(E)\cap H_S\cap H_T$. In its inverse order vector $v$,
the two $d_i$ have the same predecessor maximum: the order value at
the top of $B_0$, or zero if $B_0$ is empty. This uses the exact
principal down-set in condition (C2). Hence
\[\alpha-\beta=v_{d_1}-v_{d_2},\qquad
\gamma-\eta=v_{u_1}-v_{u_2}.
\]
Denote the common values at this point by
$D=v_{d_1}=v_{d_2}$ and $G=v_{u_1}=v_{u_2}$.
They satisfy $0<D<G<1$. The common value $\alpha=\beta$ is positive:
otherwise both nonnegativities would be tight on $E$ and its lower
wall could not cut. Thus $D\geq\alpha>0$.
The full prefix $B_0\cup\{d_i\}$ has sum $D$ and is
bounded by both $\gamma$ and $\eta$; equality $D=G$ would make both rows
tight on $E$, forcing $\gamma=\eta$ throughout $E$. Similarly,
$G=1$ would make both upper bounds tight and destroy the upper cut.
We use here the fact that a defining row tight at a relative-interior
point of a face is tight on the whole face.

Every order-level deformation in
Lemma~\ref{lem:order-level-deformation} preserves the equalities
$v_{d_1}=v_{d_2}$ and $v_{u_1}=v_{u_2}$, and thus both walls.
Their restricted normals on $\aff(E)$ are independent by relative
transversality. Consequently their intersection with $\relint(E)$
has dimension $\dim(E)-2$: it is relatively open in the intersection
of two independent affine hyperplanes and contains $x$.
If $v$ has three distinct interior levels, the lemma supplies a
three-dimensional patch in that intersection, so $\dim(E)\geq5$.

\paragraph{A tight chain using both attachment types supplies a third level.}
Suppose an endpoint-chain row involving both types is tight at $x$.
Its lower endpoint is the adjoined minimum, since $I$ is an ideal.
Let $w$ be the last $\mathcal A_-$ element of the chain. After $w$
there is a nonempty suffix of $\mathcal A_+$ elements: no
$\mathcal A_+$ element can precede an $\mathcal A_-$ element,
and no core chain element can lie above the outside element $w$.
Write $P_w$ for the prefix sum through $w$, and $H$ for the suffix sum.
The tight row is
\[P_w+H=y_b,
\]
where $b$ is an order endpoint or the adjoined marked maximum.

Replacing the entire prefix by $B_0\cup\{d_i\}$ gives a valid chain with
the same suffix and endpoint, since every suffix element is above
both $d_i$. Its prefix sum is $v_{d_i}=D$. Thus $D+H\leq y_b$, and $P_w\geq D$ at $x$.
If $P_w=D$, both replacement inequalities are tight on $E$;
subtracting them gives $\alpha=\beta$ throughout $E$, a contradiction.
Therefore $P_w>D$. The original prefix is below both $u_i$, since
it ends at $w\in\mathcal A_-$. Hence $P_w\leq\min(\gamma,\eta)$.
Equality $P_w=G$ would make both inequalities tight on $E$, forcing
$\gamma=\eta$ there. Consequently $P_w<G$.

Every unmarked predecessor of $w$ is in the chain ideal $I$.
The standard inverse recurrence therefore identifies $v_w$ as the
maximum chain sum from the minimum through $w$, so $P_w\leq v_w$.
A maximizing chain through $w$ can be concatenated with the same
suffix and endpoint, giving $v_w+H\leq y_b=P_w+H$.
Thus $v_w=P_w$, and
\[0<D<v_w<G<1.
\]
These three distinct interior order levels force $\dim(E)\geq5$.
The deformation preserves all active rows simultaneously; this
argument does not assume that only one mixed chain row is tight.

\paragraph{Exhausting transverse four-faces.}
The earlier sufficiency proof used condition (C4) only to exclude
chains containing both types. Its other tight-row cases remain valid:
a chain with no $\mathcal A_+$ element is below both $u_i$, so its
tightness forces an upper-wall sign or equality. A chain containing an element of $\mathcal A_+$ but none of $\mathcal A_-$ uses only $B_0$, at most one
$d_i$, and $\mathcal A_+$ elements. Swapping the $d_i$, or inserting
either when absent, forces a lower-wall sign or equality.
Tight nonnegativity at a $d_i$, an order comparison from a $u_i$ to $T_0$ or to $\hat1$, or an order-coordinate lower bound likewise destroys
a crossing. These include the empty-interior endpoint rows.

The remaining rows are the nonnegativities of chain coordinates
other than $d_1,d_2$, the comparisons within $T_0$, and their upper bound $1$. Each is tight on the standard four-face $E_0$.
A transverse four-face cannot have a tight row using both attachment
types by the preceding paragraph. Hence every defining row tight on
it is tight on $E_0$. It contains $E_0$ and, having the same dimension,
equals $E_0$. Formula~\eqref{eq:one-star} now shows that the two-face gap is one.

Finally, if conditions (C2) and (C3) hold but (C4) fails, the previously constructed
extra five-face exists, while no extra four-face exists by this proof.
Thus the least extra dimension is exactly five. Failure of (C2), or
of (C3) once (C2) holds, gives least extra dimension four. When all
conditions hold there are no extra faces. Applying
\eqref{eq:extra-faces} and its support calculation in
Section~\ref{subsec:single-equality} gives the three stated tight-index
sets. The next subsection treats two-face equality with multiple stars.
\end{proof}

\subsection{The two-face bound with several stars}
\label{subsec:several-stars}
We now classify equality in the two-face bound for every ordinary
poset $R$ containing $X$. As in Section~\ref{subsec:gap-one-twofaces},
the only marks are the adjoined extrema of values $0,1$.

Switching the elements in the order of a linear extension switches each element once, admissibly, and
every admissible switch occurs in some linear extension: switch the
elements of $I$ first, then $q$, then the rest. Every switch defect is
coefficientwise nonnegative by Theorem~\ref{thm:marked} (equivalently,
\eqref{eq:carrier} with the relative transversality of
Section~\ref{sec:marked-proof}), and a switch at a
non-star has zero defect at every admissible ideal, by
\cite[Theorem 4.7]{FF} and the fibre identity of
Section~\ref{subsec:two-cuts}.

We say that a star $q$ has the \emph{core shape} if there are chains
$B_0(q),T_0(q)$, a nonempty chain $S(q)$ from an element $c(q)$ to $q$,
and incomparable pairs $d_1(q),d_2(q)$ and $u_1(q),u_2(q)$ with
\[
{\downarrow} q=B_0(q)\oplus\{d_1(q),d_2(q)\}\oplus S(q),\qquad
{\uparrow} c(q)=S(q)\oplus\{u_1(q),u_2(q)\}\oplus T_0(q).
\]
This is condition (C2) of Theorem~\ref{thm:sharp-equality} at $q$. Every
element of $K(q)={\downarrow} q\cup{\uparrow} c(q)$ is comparable with $q$.
Let $\mathcal A_+(q)$ and $\mathcal A_-(q)$ consist of the elements
outside $K(q)$ that lie above both $d_i(q)$, respectively below both
$u_i(q)$. With several stars these sets may meet; an element of
$\mathcal A_+(q)\cap\mathcal A_-(q)$ is \emph{sandwiched} for $q$.
The star $q$ satisfies the \emph{attachment condition} if every element
outside $K(q)$ lies in $\mathcal A_+(q)\cup\mathcal A_-(q)$; this is
condition (C3) of Theorem~\ref{thm:sharp-equality} at $q$. Two stars with
the core shape are \emph{twins} if they have the same pair
$\{d_1,d_2\}$ and the same pair $\{u_1,u_2\}$.
For a star $q$ with the core shape, put $\alpha=x_{d_1(q)}$,
$\beta=x_{d_2(q)}$, $\gamma=y_{u_1(q)}$ and $\eta=y_{u_2(q)}$. The two
walls are $H_S=\{\alpha=\beta\}$ and $H_T=\{\gamma=\eta\}$, and
$E_0=E_0(q)$ is the four-face of the late switch of $q$ obtained by
setting all other chain coordinates to zero and all $T_0(q)$
coordinates to one.

\begin{lemma}\label{lem:any-switch-twofaces}
Let $q$ be a star of type $(2,2)$, and consider an admissible switch
of $q$ with chain ideal $I$ and deleted base $\mathcal B$.
\begin{enumerate}
\item Its defect equals $(1+t)^2\sum_E t^{\dim E-2}$, summed over the
transverse faces $E$ of $\mathcal B$. Every transverse face has
dimension at least four, and the degree-two coefficient of the defect
is the number of transverse four-faces.
\item Suppose that $q$ has the core shape. Let $E$ be transverse, let
$x\in\relint(E)\cap H_S\cap H_T$, and let $v$ be the inverse order
vector of $x$. Then $D=v_{d_1}=v_{d_2}$ and $G=v_{u_1}=v_{u_2}$ satisfy
$0<D<G<1$, and $\dim E\geq2+m$, where $m$ is the number of distinct
values of $v$ in $(0,1)$. In particular, if $\dim E=4$, every value of
$v$ lies in $\{0,D,G,1\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $I$ and $I\cup\{q\}$ are ideals, every element strictly below $q$ is a chain coordinate and every element strictly above $q$ is an order
coordinate. Hence the lower envelope is the maximum of the sums on the two maximal chains below $q$, and the upper envelope is
$\min(y_{u_1},y_{u_2})$, as for the late switch in
Section~\ref{subsec:two-cuts}. Each affinity subdivision is one
hyperplane cut, and the carrier count leading to \eqref{eq:one-star}
applies to this single switch; uniqueness of the star was used there
only to identify one switch with $D_R$. Take a linear extension
containing this switch. Its switch defects are coefficientwise
nonnegative and sum to $D_R$, which vanishes in degrees zero and one
by the vertex and edge equalities quoted after \eqref{eq:one-star}.
So this defect vanishes in those degrees, and there are no transverse
faces of dimension two or three.

For part~(2), the two $d_i$ have the same predecessor maximum, the top of
$B_0(q)$ or zero, so $\alpha-\beta=v_{d_1}-v_{d_2}$. Also
$\gamma-\eta=v_{u_1}-v_{u_2}$, since $u_1,u_2$ are order coordinates.
These identities hold at an arbitrary admissible ideal. Hence every
order-level deformation of Lemma~\ref{lem:order-level-deformation}
preserves both walls. By relative transversality the intersection of
$\relint(E)$ with both walls has dimension $\dim E-2$, and it contains
the $m$-dimensional patch of that lemma. The bounds $0<D<G<1$ follow as
in the proof of Theorem~\ref{thm:gap-one-twofaces}. The rows used
there are the nonnegativities of $\alpha,\beta$, the endpoint rows from
$B_0(q)\cup\{d_i\}$ to $u_j$, and the upper bounds of $y_{u_j}$, and these are
rows of $\mathcal B$ at every admissible ideal.
\end{proof}

\begin{lemma}\label{lem:late-several-stars}
Let $q$ be a star with the core shape and the attachment condition.
Then $E_0$ is the only transverse four-face of the late switch of $q$,
even when $\mathcal A_+(q)$ and $\mathcal A_-(q)$ meet.
\end{lemma}
\begin{proof}
Write $d_i,u_i,B_0,S,T_0$ for the data of $q$. The order coordinates
are $u_1,u_2$ and those of $T_0$. As in the sufficiency proof of
Theorem~\ref{thm:sharp-equality}, the nonnegativities other than at
$d_1,d_2$, the comparisons within $T_0$ and their upper bound $1$ are
tight on $E_0$. A tight nonnegativity at a $d_i$, a tight comparison
from a $u_i$ to $T_0$ or to $\hat1$, or a tight order lower bound destroys
a crossing. Consider a nonempty chain row; its lower endpoint is the
adjoined minimum, since $I$ is an ideal. Let $p$ be the top element of its chain. The chain coordinates in $K(q)$ are those of
${\downarrow} q\setminus\{q\}$.

If $p$ is below both $u_i$, which holds when $p\in{\downarrow} q\setminus\{q\}$ or $p\in\mathcal A_-(q)$, then the
whole chain is below both $u_i$. Tightness forces a sign of
$\gamma-\eta$ at the endpoint $u_j$, and $\gamma=\eta$ at an endpoint in $T_0$ or at $\hat1$.

Otherwise $p$ is outside $K(q)$ and lies in $\mathcal A_+(q)$. If the
chain contains no element of $\mathcal A_-(q)$, it contains no element
of $S$ (else $p$ would be above $c$) and at most one $d_i$, and its
outside elements lie in $\mathcal A_+(q)$. Swapping or inserting a
$d_i$ forces a sign of $\alpha-\beta$ or $\alpha=\beta=0$.

If the chain contains an element of $\mathcal A_-(q)$, let $w$ be the
last one. The elements after $w$ lie above an outside element, hence
outside $K(q)$; they are not in $\mathcal A_-(q)$, so they lie in
$\mathcal A_+(q)$, and $p$ is one of them. The argument in the proof of
Theorem~\ref{thm:gap-one-twofaces} that a tight chain using both
attachment types supplies a third level applies verbatim to this $w$.
It gives $0<D<v_w<G<1$ at a crossing point, so $\dim E\geq5$ by
Lemma~\ref{lem:any-switch-twofaces}. This holds also when $w$ is
sandwiched.

Hence every row tight on a transverse four-face is tight on $E_0$. The
face contains $E_0$ and therefore equals it.
\end{proof}

\begin{lemma}\label{lem:sandwich}
Let $q$ be a star with the core shape and the attachment condition,
and consider an admissible switch of $q$ with order part $O$. The
switch has a transverse four-face if and only if no element of
$O\setminus{\uparrow} q$ is sandwiched for $q$.
\end{lemma}
\begin{proof}
Suppose that $z\in O\setminus{\uparrow} q$ is sandwiched, and let $x$ be a
crossing point of a transverse four-face $E$. The endpoint rows from
$B_0\cup\{d_i\}$ to $z$ and the comparisons $z<u_j$ give $D\leq y_z\leq G$, so
$y_z\in\{D,G\}$ by Lemma~\ref{lem:any-switch-twofaces}. If $y_z=D$, both
endpoint rows from $B_0\cup\{d_i\}$ to $z$ are tight at $x$, hence on $E$, and
subtracting them gives $\alpha=\beta$ on $E$. If $y_z=G$, both
comparisons $y_z\leq y_{u_j}$ are tight on $E$, giving $\gamma=\eta$
there. Either way $E$ is not transverse.

Conversely, suppose that no element of $O'=O\setminus{\uparrow} q$ is
sandwiched. An element of $O'$ is incomparable with $q$, since
${\downarrow} q\setminus\{q\}\subseteq I$, and so lies outside $K(q)$. By
the attachment condition it has exactly one of six types: $P_j$, above
both $d_i$ and below $u_j$ only ($j=1,2$); $P_0$, above both $d_i$ and
below no $u_i$; $M_i$, below both $u_i$ and above $d_i$ only
($i=1,2$); $M_0$, below both $u_i$ and above no $d_i$. Write
$\alpha_1=\alpha$ and $\alpha_2=\beta$. For parameters near
$(\alpha,\beta,\gamma,\eta)=(1/4,1/4,3/4,3/4)$, put $x_{d_1}=\alpha$,
$x_{d_2}=\beta$, all other chain coordinates zero, $y_{u_1}=\gamma$,
$y_{u_2}=\eta$, all $T_0$ coordinates one, and give $z\in O'$ the value
$\gamma,\eta,1,\alpha,\beta,0$ according as its type is
$P_1,P_2,P_0,M_1,M_2,M_0$.

If $z<z'$ in $O'$, the $d_i$ below $z$ lie below $z'$ and the $u_i$
above $z'$ lie above $z$. Hence, with the type of $z$ written first, none of the following pairs of types occurs: the types $P_1$ and $P_2$, in either order; the types $M_1$ and $M_2$, in either order; a type $P_j$ or $P_0$ followed by a type $M_i$ or $M_0$; the type $P_0$ followed by a type $P_j$; and a type $M_i$ followed by the type $M_0$. So the assigned values weakly increase. No element of $O'$ lies above a $u_i$, since it would be
above $q$, or below a $d_i$. A nonempty chain row starts at the adjoined
minimum and has sum $0$, $\alpha$ or $\beta$. If its sum is
$\alpha_i$, it contains $d_i$, so its endpoint lies above $d_i$. Either that endpoint has type $M_i$, and then its value is $\alpha_i$, or its value is one of $\gamma$, $\eta$ and $1$. Thus every defining row holds, and none has
slack $\pm(\alpha-\beta)$ or $\pm(\gamma-\eta)$. Every other slack is
identically zero or a difference of two of the numbers $0,\alpha,\beta,\gamma,\eta,1$, which is positive near the base point, since $0<\alpha,\beta<\gamma,\eta<1$ there.

The following supporting rows are tight on this patch: the
nonnegativities of all chain coordinates other than $d_1,d_2$; the
upper bounds of the $T_0$ and $P_0$ coordinates; the comparisons
$z<u_j$ for $z$ of type $P_j$; the endpoint rows from $B_0\cup\{d_i\}$ to $z$
for $z$ of type $M_i$; and the lower bounds of the $M_0$ coordinates.
They fix every coordinate other than $\alpha,\beta,\gamma,\eta$ as an
affine function of these four, so the face that they cut out has
dimension at most four. It contains the open four-parameter patch, on
which every row keeps its tight or strict status. So it is a four-face,
and the crossing point lies in its relative interior, where both walls
vary independently. The face is transverse.
\end{proof}

\begin{lemma}\label{lem:sandwich-ascent}
Let $q$ be a star with the core shape, and let $z$ be sandwiched for
$q$. Following unique upper covers from $z$ reaches a star $z^*\geq z$
that is sandwiched for $q$. If $z^*$ also has the core shape, then
$z^*$ and $q$ are twins.
\end{lemma}
\begin{proof}
Let $w$ be strictly below both $u_i$ with a unique upper cover $w'$.
Then both $u_i$ lie in ${\uparrow} w'$, and $w'$ is neither $u_1$ nor $u_2$, since $u_1$ and $u_2$ are incomparable. So the walk stays strictly below both $u_i$
and stops at some $z^*$ with $r(z^*)\geq2$. As $z^*$ is above the
incomparable $d_1,d_2$, also $d(z^*)\geq2$, so $z^*$ is a star. It is
not in ${\downarrow} q$, since $z$ is not. It is not above $q$, since it
would then be at or above some $u_i$. Thus $z^*$ is incomparable with
$q$, lies outside $K(q)$, and is sandwiched for $q$. Under the core
shape of $z^*$, the only incomparable pair in ${\downarrow} z^*$ is
$\{d_1(z^*),d_2(z^*)\}$ and the only one in ${\uparrow} z^*$ is
$\{u_1(z^*),u_2(z^*)\}$. The pairs $\{d_1,d_2\}$ and $\{u_1,u_2\}$ of
$q$ are such pairs. Hence $z^*$ and $q$ are twins.
\end{proof}

\begin{theorem}\label{thm:several-stars-twofaces}
Let $R$ be an ordinary poset containing $X$. Then $D_2=1$ if and only
if there are incomparable $d_1,d_2$ and incomparable $u_1,u_2$ such
that the following hold.
\begin{enumerate}
\item Every star $q$ has the core shape with $d_i(q)=d_i$ and
$u_i(q)=u_i$.
\item Every element outside $K=\bigcup_q K(q)$ is above both $d_i$ or
below both $u_i$.
\end{enumerate}
In that case $B_0={\downarrow} d_1\setminus\{d_1\}$ and
$T_0={\uparrow} u_1\setminus\{u_1\}$ are the same for all stars. The stars
$q_1,\ldots,q_m$ have type $(2,2)$ and are pairwise incomparable, and
the facet gap is $m$. The chains $S(q_j)$ are pairwise disjoint and
pairwise incomparable, so that
\[
K=B_0\oplus\{d_1,d_2\}\oplus\bigl(S(q_1)+\cdots+S(q_m)\bigr)
\oplus\{u_1,u_2\}\oplus T_0,
\]
where $+$ denotes disjoint union. No element outside $K$ is
sandwiched. For $m=1$, conditions~(1) and~(2) are conditions (C2) and (C3) of
Theorem~\ref{thm:sharp-equality}.
\end{theorem}
\begin{proof}
Suppose that $D_2=1$. If the facet gap is one, \eqref{eq:facet-star}
gives a unique star of type $(2,2)$. Otherwise the facet-gap-at-least-two
argument of Section~\ref{subsec:single-equality} shows that all stars
have type $(2,2)$ and are pairwise incomparable. Fix a star $q$ and a linear extension that
switches $q$ late. By nonnegativity and
Lemma~\ref{lem:any-switch-twofaces}, the late switch of $q$ has at most
one transverse four-face, and $E_0$ is one. The exclusive-part argument
in the necessity proof of Theorem~\ref{thm:sharp-equality} therefore
gives ${\downarrow} q=B_0(q)\oplus\{d_1(q),d_2(q)\}\oplus S(q)$.

For the upper part, pass to $R^{\mathrm{op}}$, which has the same $D_2$.
There $c(q)$ has the two upper covers $d_1(q),d_2(q)$ and at least two
maximal lower chains, through $q,u_1(q)$ and through $q,u_2(q)$. So it
is a star of $R^{\mathrm{op}}$, of type $(2,2)$ by the first step
applied to $R^{\mathrm{op}}$. The lower exclusive-part argument at $c(q)$
in $R^{\mathrm{op}}$ gives
${\uparrow} c(q)=S(q)\oplus\{u_1(q),u_2(q)\}\oplus T_0(q)$. Thus $q$ has
the core shape. The attachment construction in the necessity proof of
Theorem~\ref{thm:sharp-equality} uses only the core of $q$ and its late
switch, so it gives the attachment condition at $q$.

Now let $q,q'$ be stars that are not twins. Switch the elements of
$R\setminus({\uparrow} q\cup{\uparrow} q')$ first, then $q$, then the rest of
$R\setminus{\uparrow} q'$, then $q'$ late, then the rest. These switches
are admissible, since no predecessor of $q$ lies above $q'$. At the
switch of $q$, every unswitched element not above $q$ lies above $q'$.
If one of them were sandwiched for $q$,
Lemma~\ref{lem:sandwich-ascent} would give a twin $z^*$ of $q$ above
$q'$; as stars are pairwise incomparable, $z^*=q'$, a contradiction.
So Lemma~\ref{lem:sandwich} gives a transverse four-face at the switch
of $q$, and the late switch of $q'$ has $E_0(q')$. By nonnegativity,
$D_2\geq2$. Hence all stars are twins, with common $d_i$ and $u_i$.
Then $B_0(q)={\downarrow} d_1\setminus\{d_1\}$ and
$T_0(q)={\uparrow} u_1\setminus\{u_1\}$ do not depend on $q$, which gives
condition 1. Condition 2 is the attachment condition at any star.

Conversely, assume conditions~(1) and~(2). If $q<q'$ for stars, then
$q'\in{\uparrow} q\setminus\{q\}=\{u_1,u_2\}\oplus T_0$, while condition 1
puts $q'$ strictly below both $u_i$. So the stars are pairwise
incomparable, and they have type $(2,2)$. For a star $q$, an element
outside $K(q)$ lies in some $S(q')$ with $q'\neq q$, where it is
sandwiched, or outside $K$. So $q$ satisfies the attachment condition.
Fix a star $p$ and a linear extension that switches $p$ late. Switches
at non-stars contribute zero. The late switch of $p$ contributes
exactly one in degree two, by Lemmas~\ref{lem:any-switch-twofaces}
and~\ref{lem:late-several-stars}. Every other star $q$ is switched while
$p$ is an order coordinate. Since $p$ is sandwiched for $q$ and is not
above $q$, Lemma~\ref{lem:sandwich} gives no transverse four-face
there. Hence $D_2=1$.

For the structure, the elements of $S(q)$ strictly below $q$ have a
unique upper cover by condition 1. Let $s\in S(q)$ and $s'\in S(q')$
with $s\leq s'$. Then $s\in{\downarrow} q'$ lies above both $d_i$, hence
in $S(q')$. The unique upward path from $s$ reaches its first branching
element, which is both $q$ and $q'$. A sandwiched element outside $K$
would lie below a star by Lemma~\ref{lem:sandwich-ascent}, hence in
$K$. The facet gap is $m$ by \eqref{eq:facet-star}.
\end{proof}

\begin{corollary}\label{cor:tight-index-sets}
Let $R$ be an ordinary $n$-element poset containing $X$, and let $\mathcal I(R)$ be
its set of tight indices, as in Theorem~\ref{thm:gap-one-twofaces}. If
the facet gap is one, $\mathcal I(R)$ is $\{2,\ldots,n-1\}$,
$\{2,n-1\}$ or $\{n-1\}$, as described there. If the facet gap is at
least two, then $\mathcal I(R)=\{2\}$ when the conditions of
Theorem~\ref{thm:several-stars-twofaces} hold, and
$\mathcal I(R)=\varnothing$ otherwise.
\end{corollary}
\begin{proof}
A facet gap of at least two gives strict inequality in every degree
$3,\ldots,n-1$ (Section~\ref{subsec:single-equality}). The degree-two
case is Theorem~\ref{thm:several-stars-twofaces}.
\end{proof}

\begin{example}
Write $A_r$ for an $r$-element antichain.
In $A_2\oplus A_m\oplus A_2$ with $m\geq2$, the middle elements are twin
stars, so $D_2=1$ while the facet gap is $m$. For $m=2$, the switch of
the first middle element after the bottom layer contributes
$t^3(1+t)^2$, and the late switch of the second contributes
$t^2(1+t)^3$. In contrast, take the poset given by $a,b<p<g,h$ and $c,d<p'<g,h$. The stars
$p,p'$ are not twins, so $D_2\geq2$. Indeed, at the switch of $p'$ with
$I=\{a,b,c,d\}$, the face with $y_p=x_a=x_b=0$ and with
$x_c,x_d,y_g,y_h$ free is a transverse four-face.
\end{example}

\subsection{A fixed-facet refinement in the two-face equality class}
\label{subsec:twin-fixed-gap}
For an ordinary $n$-element poset $R$, write
$D_R(t)=F_{\CC(R)}(t)-F_{\OO(R)}(t)$ as above.
We refine the sharp bound within the class of posets with $f_2(\CC(R))-f_2(\OO(R))=1$, classified in
Theorem~\ref{thm:several-stars-twofaces}.

\begin{theorem}\label{thm:twin-fixed-gap}
Suppose $R$ contains $X$ and
$f_2(\CC(R))-f_2(\OO(R))=1$. Let
$m=f_{n-1}(\CC(R))-f_{n-1}(\OO(R))$.
Then $1\leq m\leq n-4$ and, coefficientwise,
\begin{equation}\label{eq:twin-fixed-baseline}
 D_R(t)\ \geq\ B_{n,m}(t)
 :=t^2(1+t)^{n-m-2}\bigl((1+t)^m-t^m\bigr).
\end{equation}
Use the common pairs $d_1,d_2$ and $u_1,u_2$, stars
$q_1,\ldots,q_m$, and the union $K$ of the cores from
Theorem~\ref{thm:several-stars-twofaces}. Put
\[
 \mathcal A_-=
 \{z\in R\setminus K:z<u_1,u_2\},\qquad
 \mathcal A_+=
 \{w\in R\setminus K:d_1,d_2<w\}.
\]
Equality holds in \eqref{eq:twin-fixed-baseline} if and only if
there are no $z\in\mathcal A_-$ and $w\in\mathcal A_+$ with $z<w$.
For every $n,m$ in the stated range the bound is attained.
\end{theorem}
We call the equality condition of Theorem~\ref{thm:twin-fixed-gap}, that no element of $\mathcal A_-$ lies below an element of $\mathcal A_+$, the \emph{outside condition}.
\begin{proof}
The classification gives $m$ pairwise incomparable twin stars,
each of type $(2,2)$, with common chains $B_0,T_0$ and
nonempty, pairwise incomparable middle chains $S(q_j)$.
The latter end at their respective stars. In particular
there are at least $m+4$ elements.
Every element outside $K$ belongs to exactly one of
$\mathcal A_-,\mathcal A_+$, since no outside element lies above both $d_i$ and below both $u_i$.
An outside element is incomparable with every middle-chain
element: lying below such an element puts it in a principal
down-set of a star, and lying above one puts it in the upper
set of the first element of that middle chain. Either would
put it in $K$.

\paragraph{A common switching order.}
Switch all elements of
\[
 I_0=R\setminus
 \bigl(\{q_1,\ldots,q_m,u_1,u_2\}\cup T_0\bigr)
\]
first, in a compatible order, then $q_1,\ldots,q_m$, and
finally $u_1,u_2,T_0$ in a compatible order.
The displayed complement is an up-set: every strict successor
of any star lies in $\{u_1,u_2\}\cup T_0$.
Thus $I_0$ and all the intermediate chain parts are ideals.
Non-star switches have zero defect.

At the switch of $q_j$, let $a=m-j$ be the number of other stars not yet switched. The remaining order coordinates in its deleted base are $u_1,u_2$, those of $T_0$ and those of these $a$ stars. Write $z_1,\ldots,z_a$ for the coordinates of these stars, and put
$\alpha=x_{d_1}$, $\beta=x_{d_2}$,
$\gamma=y_{u_1}$, $\eta=y_{u_2}$.
The two maximal chains below $q_j$ share $B_0$ and its
proper middle prefix, and differ only at $d_1,d_2$.
Their sums therefore differ by $\alpha-\beta$ on the whole
base. The upper envelope is $\min(\gamma,\eta)$.
By Lemma~\ref{lem:any-switch-twofaces}, this switch has defect
\begin{equation}\label{eq:twin-switch-carriers}
 (1+t)^2\sum_{F\text{ transverse}}t^{\dim F-2},
\end{equation}
with two global cuts $\alpha=\beta$ and $\gamma=\eta$.

\paragraph{The active-row certificate.}
In this base, set every chain coordinate other than
$d_1,d_2$ to zero, and every coordinate of $T_0$ to one.
These are supporting conditions and define a face $E_j$.
The remaining effective inequalities are exactly
\[
 0\leq\alpha,\beta\leq\gamma,\eta\leq1,
 \qquad
 \alpha,\beta\leq z_s\leq\gamma,\eta
 \quad(1\leq s\leq a).
\]
Indeed, each chain sum is $0$, $\alpha$, or $\beta$;
an unswitched-star endpoint is above both $d_i$; and the
only other order endpoints are $u_1,u_2,T_0$.
The stars have no mutual comparisons, and outside elements
are incomparable with them. All displayed inequalities are
strict at
\[
 \alpha=\beta=\tfrac14,\qquad
 z_s=\tfrac12,\qquad
 \gamma=\eta=\tfrac34.
\]
Thus $\dim E_j=4+a$ and the two walls cross there.

Let $T_0=\{t_1<\cdots<t_h\}$.
At this witness every nonempty chain row and every order comparison
involving a free order coordinate is strict.
An irredundant active list consists precisely of the
nonnegativities of the other chain coordinates and
\[
 y_{t_1}\leq\cdots\leq y_{t_h}\leq1.
\]
The latter list is empty if $h=0$.
The corresponding slacks are the other chain coordinates,
$y_{t_{i+1}}-y_{t_i}$, and $1-y_{t_h}$.
There are $n-a-h-5$ of the first kind and $h$ of the
second kind, hence $n-a-5$ independent slack coordinates.
Together with the free coordinates they form an affine
coordinate system. All other rows are locally strict or
redundant consequences of these active rows. The normal
cone is therefore simplicial, and the coface interval of
$E_j$ is Boolean of rank $n-a-5$.

Every coface $F$ of $E_j$ is transverse.
For the linear map
$\pi=(\alpha-\beta,\gamma-\eta)$, the image $\pi(E_j)$
contains a neighbourhood of zero in $\mathbb R^2$.
So does $\pi(F)$, and
$\pi(\relint F)=\relint\pi(F)$ gives a crossing in
$\relint F$. The map has rank two on $\dir(F)$.
Consequently the cofaces of $E_j$ contribute exactly
\[
 (1+t)^2t^{a+2}(1+t)^{n-a-5}
 =t^{a+2}(1+t)^{n-a-3}
\]
to \eqref{eq:twin-switch-carriers}.
Other transverse faces only add nonnegative terms.
Summing over $a=0,\ldots,m-1$ gives
\[
 t^2(1+t)^{n-m-2}
 \sum_{a=0}^{m-1}t^a(1+t)^{m-1-a}
 =t^2(1+t)^{n-m-2}\bigl((1+t)^m-t^m\bigr),
\]
which proves the lower bound.

\paragraph{Sufficiency of the outside condition.}
Suppose no element of $\mathcal A_-$ lies below an element
of $\mathcal A_+$. Fix a transverse face $F$ at step $j$,
and choose a crossing point in its relative interior.
A valid affine inequality tight at this point is tight on
all of $F$. In particular, if a tight row forces one sign
of either wall difference, that difference vanishes on
$F$, contradicting transversality.

No order element lies below a chain element of the ideal,
so a nonempty chain row starts at the adjoined minimum.
We exhaust its possible upper endpoints.
If it ends at an unswitched star, its vertices lie in
$B_0$, at most one $d_i$, and that star's proper middle
prefix. When $d_i$ occurs, swapping it for the other one
gives a valid row with the same endpoint and common
summands. Tightness forces one lower-wall sign.
When neither occurs, either can be inserted; tightness
then forces $\alpha=\beta=0$. The proper middle prefix of that star consists of chain coordinates. It contributes the same summands to both rows, so it does not affect these comparisons.

Now suppose the upper endpoint is $u_i$, an element of
$T_0$, or the adjoined maximum. If the top chain element
is below both $u_i$, the entire sum is bounded by both
$\gamma$ and $\eta$. Tightness forces an upper-wall sign
at a $u_i$ endpoint, or equality at a $T_0$ endpoint or at $\hat1$. Otherwise the top is an outside $\mathcal A_+$
element. No $\mathcal A_-$ element can precede it by
assumption, and no middle-chain element can precede it
because it would then lie in a core. Thus the chain
uses only $B_0$, at most one $d_i$, and
$\mathcal A_+$ elements. Swapping or inserting $d_i$
again excludes tightness. These are all-chain rows,
so the replacement chains need not be saturated.

For empty-interior rows, a comparison from an unswitched
star to $u_i$, to $T_0$ or to $\hat1$ forces an upper-wall sign
or equality, since the star is below both $u_i$.
The same applies to comparisons from $u_i$ to $T_0$ or to $\hat1$. Distinct stars are incomparable.
A tight nonnegativity at a $d_i$ excludes a lower crossing.
At a crossing the $d_i$ coordinates are positive, so
the lower bound zero of any remaining order coordinate
is also strict: all are above the lower pair.

The only remaining rows are the chain nonnegativities
away from $d_1,d_2$ and the comparisons and upper bound
within $T_0$. They are all tight on $E_j$.
Therefore every defining row tight on $F$ is tight on $E_j$, so $F$ contains $E_j$ and is a coface of $E_j$. The transverse faces are
exactly those cofaces, proving equality at every step.

\paragraph{Necessity of the outside condition.}
Suppose $z\in\mathcal A_-$, $w\in\mathcal A_+$ and $z<w$.
Use the last star switch, which is a late switch.
Every other star, every proper middle prefix, and every
outside element now lies in the chain part.
Since $z$ is not above both $d_i$, relabel the lower
pair so any $d_i<z$ is $d_1$.
Since $w$ is not below both $u_i$, relabel the upper
pair so $w\not<u_2$.
Put $\varepsilon=\mathbf1_{d_1<z}$ and set
$R_w=\gamma$ if $w<u_1$, and $R_w=1$ otherwise.
Keep $x_z$, $x_w$, $\alpha$, $\beta$, $\gamma$ and $\eta$ free, set the other chain coordinates to zero and the coordinates of $T_0$ to one, and make
the valid endpoint row
\[
 x_z+x_w+\varepsilon\alpha=R_w
\]
tight. This is the extra-five-face construction in the
necessity proof of Theorem~\ref{thm:sharp-equality}.
Its strict witness is
\[
 \alpha=\beta=\tfrac1{20},\qquad x_z=\tfrac15,
 \qquad\gamma=\eta=\tfrac34,\qquad
 x_w=R_w-\tfrac15-\tfrac{\varepsilon}{20}>0.
\]
The other effective bounds involving these outside
coordinates are
\[
 x_z+\varepsilon\alpha\leq\gamma,\eta,
 \qquad x_w+\alpha\leq R_w,\qquad x_w+\beta\leq R_w,
\]
or weaker rows, and all are strict at the witness.
Neither outside element is comparable with any middle
branch, so no chain can combine one of them with an
additional twin branch. Those zeroed branches supply
only the usual core bounds, which are strict as well.
Thus there is exactly one independent equation in six
free coordinates. Eliminating $x_w$ leaves the four
core coordinates free near the witness, so this is a
transverse five-face.

Its mixed endpoint row is strict at the usual interior
point of $E_m$, where $x_z=x_w=0$.
Hence it does not contain $E_m$ and is not one of the
cofaces counted in the lower bound $B_{n,m}$. It contributes an
additional $t^3(1+t)^2$ to the last switch.
All other carrier and switch contributions are
nonnegative, so equality is impossible.

Finally, for any $1\leq m\leq n-4$, take the ordinal sum of a chain with $n-m-4$ elements and $A_2\oplus A_m\oplus A_2$. This poset has exactly the $m$ middle stars, satisfies the conditions of Theorem~\ref{thm:several-stars-twofaces}, and has no outside elements. The equality case just
proved therefore attains the bound.
\end{proof}

\begin{corollary}\label{cor:twin-fixed-strict}
Under the hypotheses of Theorem~\ref{thm:twin-fixed-gap},
if the outside condition there fails, then
$D_R(t)-B_{n,m}(t)$ has positive coefficients exactly
in degrees $3,\ldots,n-2$.
In particular, equality at any one coefficient in that
range is equivalent to equality in the whole bound.
\end{corollary}
\begin{proof}
At each star switch, subtracting the Boolean coface
contribution leaves the sum in
\eqref{eq:twin-switch-carriers} over transverse faces
that do not contain $E_j$.
The necessity proof supplies such a five-face $G$ at
the last switch. Since $G$ does not contain $E_m$,
some facet containing $G$ does not contain $E_m$.
A face flag from $G$ to that facet gives extra faces
of every dimension $5,\ldots,n-2$.
They are all transverse: the image of $G$ under the
two wall differences contains a neighbourhood of zero,
and the same relative-interior image argument applies
to every coface of $G$.
Their contributions give positivity in every degree
$3,\ldots,n-2$.

There is no extra face of dimension $n-1$, because
the whole deleted base contains $E_j$.
Thus the surplus has degree at most $n-2$.
Its degree-two coefficient is zero since both
$D_R$ and $B_{n,m}$ have that coefficient equal to one;
degrees zero and one vanish as well.
All remaining contributions are nonnegative.
The equality alternative follows from
Theorem~\ref{thm:twin-fixed-gap}.
\end{proof}

\section{Comparison, support and equality without marked maxima}
\label{sec:unbounded-directions}
In this section we allow unmarked maximal elements. All minimal
elements remain marked, and the marking may be real and degenerate.
For a polyhedron, $F_Q$ counts its ordinary nonempty faces, including
$Q$ itself; no faces at infinity are added. For a finite polyhedral
complex we count each nonempty geometric cell once, including all
its faces. All dimensions and relative interiors are actual affine
dimensions and relative interiors.

\subsection{Clipping on an unbounded supporting face}
For an unbounded base, the following elementary lemma replaces the comparison of maxima in Section~\ref{subsec:fixed-height-lift}. It needs neither compactness nor an optimization theorem.

\begin{lemma}[A split point on a supporting face]\label{lem:split-support}
Let $B,B^-,B^+$ be nonempty polyhedra with
$B^-+B^+\subseteq B$. Suppose a functional $c$ exposes a nonempty
face $E$ of $B$ at finite value $M$, and
$x=x^-+x^+\in E$ with $x^\pm\in B^\pm$.
Then $x^\pm$ maximize $c$ on $B^\pm$.
Every split $y=y^-+y^+\in E$ with $y^\pm\in B^\pm$ lies in
these same two maximizing faces. In particular,
$y^--x^-\in\dir(E)$.
\end{lemma}
\begin{proof}
For every $a\in B^-$, inclusion gives
$c(a)+c(x^+)\leq M=c(x^-)+c(x^+)$, so $c(a)\leq c(x^-)$.
The other maximum follows in the same way. The two inequalities
for a split $y\in E$ must both be equalities because their sum
is $M$. Thus $y^-+x^+$ and $x^-+x^+$ both belong to $E$,
which proves the direction assertion.
\end{proof}

Now let all minima of $P$ be marked, fix $q\in O$, and assume
that some nontrivial upper endpoint chain runs from $q$ to another
marked or order element and has only chain elements in its
interior. Here nontrivial
means that the endpoints are distinct: the interior may be empty,
so direct covers are included. We call the set of all such chains the \emph{upper endpoint family} of $q$. Use the
induced deletion and the same all-chain endpoint expressions
$B,L,U$ as in Section~\ref{sec:marked-proof}. The lower family is nonempty because
all minima are marked. Both families are finite and nonempty,
so $L,U$ are finite-valued. Concatenating any lower and upper
chain gives a base inequality and proves $L\leq U$ throughout
$B$. Chains avoiding $q$ are exactly those of the induced
deletion, even when its cover relations differ. Hence the old
and new projections are onto $B$, with fibres $[L,U]$ and
$[0,U-L]$ respectively.

The arguments of Sections~\ref{subsec:fixed-height-lift} and~\ref{subsec:carrier-separation} now prove relative transversality over this unbounded base, with two changes. First, the lift goes to the old full polyhedron, through the full partial transfer \eqref{eq:transfer} \cite[Theorem 2.1]{FFLP}; as there, the clipping works for arbitrary real marks. Second, Lemma~\ref{lem:split-support}, applied to the split of $x$ and a functional exposing $E$, replaces the comparison of maxima in Section~\ref{subsec:fixed-height-lift}; it gives $a=y^--x^-\in\dir(E)$. For the whole face $E=B$ one may take the zero functional.

\subsection{The epigraph alternative}
If the upper endpoint family is empty, the same all-chain
argument gives the old polyhedron as $\operatorname{epi}_B(L)$.
The new one is exactly $B\times[0,\infty)$: after the switch,
any chain inequality involving $q$ would require an upper
marked or order endpoint, and the only remaining condition
on that coordinate is nonnegativity. The general counts used for these models are the identities in
Lemma~\ref{lem:epigraph-import}.

\begin{theorem}[Two weak comparison directions]
\label{thm:unbounded-directions}
Let $P$ be finite with all minimal elements marked, let
$\lambda$ be real and order-preserving, and let
$P\setminus A=C\sqcup O$. For the switch of $q\in O$:
\begin{enumerate}
\item If a nontrivial upper endpoint chain from $q$ to
another element of $A\cup O$ exists, with all internal
elements in $C$ (possibly none), then
\[
 F_{Q_C(P,\lambda)}\leq F_{Q_{C\cup\{q\}}(P,\lambda)}.
\]
\item If no such upper chain exists, then
\[
 F_{Q_{C\cup\{q\}}(P,\lambda)}
 -F_{Q_C(P,\lambda)}=F_B-F_{\SSS}\leq0,
\]
where $B$ is the deleted base and $\SSS$ is the effective affinity subdivision of the lower envelope of $q$.
\end{enumerate}
Both inequalities are coefficientwise and count ordinary
nonempty faces, including the whole polyhedron.
\end{theorem}
\begin{proof}
In the first case the fibres are finite intervals, and the
clipping argument above proves relative transversality.
Lemma~\ref{lem:polyhedral-tool} gives the inequality of case~(1).
Lemma~\ref{lem:epigraph-import} and
Proposition~\ref{prop:one-subdivision-quotient} prove the second case.
\end{proof}

We say that the switch of $q$ is in the \emph{increasing regime} if an upper endpoint chain as in Theorem~\ref{thm:unbounded-directions}(1) exists, and in the \emph{decreasing regime} otherwise. An upper endpoint exists exactly when some marked or order element lies strictly above $q$: along a saturated path to one, stop at the first such element. Thus in the decreasing regime $q$ need not be a maximal element of the full poset; its entire strict upper set may already consist of chain elements.
In particular, if every element of a nested switch set lies
strictly below a marked element, an upper endpoint exists at every intermediate step. Every step is then in the increasing regime, and summing gives the weak increase for that nested pair.

\begin{remark}
These alternatives specify weak comparison directions,
not strict increase versus strict decrease. Equality is
possible in either regime. This weak-direction theorem alone does not
classify equality. Section~\ref{subsec:unbounded-equality} treats single-switch equality (Theorem~\ref{thm:unbounded-single-equality}) and full-region incidence (Corollary~\ref{cor:unbounded-full-incidence}) by a separate regularization argument.
\end{remark}

\subsection{Signed support and quotient factors}
\begin{corollary}[Support for a single marked switch]
\label{cor:unbounded-single-support}
Let $P$ be finite, let $A$ contain all its minimal elements,
let $\lambda:A\to\RR$ be order-preserving, and write
$P\setminus A=C\sqcup O$. For $q\in O$, put
\[
 \Delta_q=F_{Q_{C\cup\{q\}}(P,\lambda)}-F_{Q_C(P,\lambda)},
 \qquad N=\dim Q_C(P,\lambda).
\]
Both polyhedra have actual dimension $N$.
\begin{enumerate}
\item If the upper endpoint family of $q$ is nonempty,
then $\Delta_q\in(1+t)^2\mathbb Z_{\geq0}[t]$.
Either $\Delta_q=0$, or its positive coefficients
occur exactly in degrees $r,\ldots,N-1$ with
$0\leq r\leq N-3$.
\item If the upper endpoint family is empty, then
$-\Delta_q\in(1+t)\mathbb Z_{\geq0}[t]$.
Either $\Delta_q=0$, or its negative coefficients occur exactly
in degrees $r,\ldots,N-1$ with $0\leq r\leq N-2$.
\end{enumerate}
In the first case a
nonzero change is strict in the top three proper-face degrees;
in the second it is strict in the top two. In particular the
first case has zero change for $N\leq2$, and the second for
$N\leq1$.
\end{corollary}
\begin{proof}
The dimension argument in the proof of Corollary~\ref{cor:nested-affine} uses only convexity, so it applies to these polyhedra: they have equal actual dimensions, even with fixed coordinates or coincident marks.

In the increasing regime the deleted base $B$ has finite envelopes $L\leq U$ and the old and new fibres
are respectively $[L,U]$ and $[0,U-L]$. Put $e=\dim B$ and
$H=U-L$. If $H\equiv0$, then $L=U$ is both convex and
concave, hence affine on $B$. The old graph and the new
$B\times\{0\}$ are affinely equivalent; here $N=e$ and
$\Delta_q=0$.
Otherwise the nonnegative concave function $H$ is strictly
positive on $\relint(B)$. Indeed, a zero at a relative-interior
point and a short segment extension beyond it would force
$H$ to vanish at every point of $B$. Thus both polyhedra
have positive-length fibres over a relative-interior open
set and $N=e+1$. The supporting-face clipping argument of
Lemma~\ref{lem:split-support} and its subsequent conormal
calculation give relative transversality over $B$, in its actual affine hull. Lemma~\ref{lem:polyhedral-tool}
and Theorem~\ref{thm:polyhedral-terminal-support} therefore
give either zero change or positive support $r,\ldots,e$
with $0\leq r\leq e-2=N-3$. Fibres that collapse only over
proper base faces are already included in that fibre identity.
The same identity and
Theorem~\ref{cor:polyhedral-quotient-positive} give the
nonnegative quotient by $(1+t)^2$.

In the decreasing regime the old polyhedron is
$\operatorname{epi}_B(L)$ and the new one is
$B\times[0,\infty)$. Every fibre is a ray, so $N=e+1$
without a zero-width exception. The epigraph identities give
$-\Delta_q=F_{\SSS}-F_B$. Theorem~\ref{thm:one-envelope-support}
gives either zero or positive support $r,\ldots,e$ with
$0\leq r\leq e-1=N-2$.
Proposition~\ref{prop:one-subdivision-quotient} gives the
nonnegative quotient of $-\Delta_q$ by $1+t$.
This proves the second assertion.
\end{proof}

\begin{corollary}[Nested comparisons with one regime throughout]
\label{cor:unbounded-nested-support}
Under the same minimum-marked hypotheses, let
$C\subseteq C'\subseteq P\setminus A$, and fix an ordering
$q_1,\ldots,q_m$ of $C'\setminus C$. Put
$C_j=C\cup\{q_1,\ldots,q_j\}$ and let $N$ be the common
actual dimension of all $Q_{C_j}(P,\lambda)$.
\begin{enumerate}
\item If at every step the switched element $q_j$ has a
nonempty upper endpoint family for the chain part $C_{j-1}$,
then the total difference $F_{Q_{C'}}-F_{Q_C}$ is zero or
has positive support exactly $r,\ldots,N-1$, where
$0\leq r\leq N-3$.
The total difference belongs to $(1+t)^2\mathbb Z_{\geq0}[t]$.
\item If at every step that upper endpoint family is empty,
then the total difference is zero or has negative support
exactly $r,\ldots,N-1$, where $0\leq r\leq N-2$.
The negative of the total difference belongs to
$(1+t)\mathbb Z_{\geq0}[t]$.
\end{enumerate}
\end{corollary}
\begin{proof}
The dimension argument in the proof of Corollary~\ref{cor:nested-affine} applies to the polyhedra of every intermediate partition. Telescope the
single-switch differences. In the first case they are all
nonnegative and in the second they are all nonpositive.
Their nonnegative quotient polynomials add in the respective
factorizations from Corollary~\ref{cor:unbounded-single-support}.
If some are nonzero, each has an interval of strict support
ending at the same degree $N-1$. The union is the interval
beginning at the least of their starting degrees; changes
of one sign cannot cancel. If all changes are zero, including
the empty-sequence case, the total is zero. The coefficient
in degree $N$ is zero because every whole-polyhedron count
is one.
\end{proof}

\begin{remark}
In a sequence containing both types of switch, changes of
opposite sign can cancel, as Example~\ref{ex:nested-unbounded-cancellation}
shows. Also, in the marked setting the starting degree $r$ can be smaller than two. For an example in the decreasing regime, take marked minima $m,a$ with marks $0,1$, unmarked $p,q$, and covers $m\lessdot p\lessdot q$ and $a\lessdot q$. The base is a ray in the coordinate $x$ of $p$, and $L(x)=\max(x,1)$. The old and new face vectors are respectively
$(2,3,1)$ and $(1,2,1)$, so $\Delta_q=-1-t$ and $r=0$.
For Theorem~\ref{thm:one-envelope-support} itself, $B=\RR^d$ and
$L(x)=\max(0,x_1)$ give
$F_{\SSS}-F_B=t^{d-1}+t^d$ for every $d\geq1$.
Thus its latest possible starting degree is attained even
on a base with lineality.
\end{remark}

\subsection{Single-switch equality without marked maxima}
\label{subsec:unbounded-equality}
We retain the minimum-marked hypotheses of
Theorem~\ref{thm:unbounded-directions}. The common regularization of
Section~\ref{subsec:regularized-test} is available for these polyhedra
by \cite[Propositions 6.1--6.2]{FFLP}: contract constant-interval
blocks, then successively remove currently redundant covers.
Choose one such reduction independently of the partition, and
write $(R,A_R,\lambda_R)$ for its regular output.
Let $J$ be the original unmarked elements in contracted blocks
and $V=(P\setminus A)\setminus J$ the surviving singleton labels.
For $C\subseteq P\setminus A$, put $D=C\cap V$.

The reduced minima are still marked. Indeed, every coordinate
of the original marked order polyhedron has a finite lower bound
from a marked minimum. The coordinate insertion map of the common
reduction retains every coordinate in $V$ identically, so the
reduced order polyhedron has those same lower bounds. An unmarked
minimal element of $R$ would permit its coordinate to decrease
without bound with all other coordinates fixed, a contradiction.
Strictness of the
reduced marking and partial transfer give common actual dimension
$d=|V|$ for all reduced and original mixed polyhedra.

\begin{theorem}[Single-switch facet formula and equality]
\label{thm:unbounded-single-equality}
Fix $q\in P\setminus(A\cup C)$ and suppress the fixed marked
coordinates. If $q\in J$, switching $q$ is the ambient translation
$x\mapsto x-b_qe_q$, where $b_q$ is its contracted block value.
In particular all face numbers are unchanged.

Suppose instead that $q\in V$. Let $k$ count the nontrivial
saturated chains in the final poset $R$ ending at $q$, starting
in $A_R\cup(V\setminus(D\cup\{q\}))$, with all internal elements
in $D$. Define $\ell$ dually for chains starting at $q$ and ending
in that same other-endpoint set. Direct covers are included.
Then $k\geq1$, $\ell\geq0$, $d\geq1$, and
\[
 f_{d-1}(Q_{C\cup\{q\}}(P,\lambda))
 -f_{d-1}(Q_C(P,\lambda))=(k-1)(\ell-1).
\]
The number $k$ is the effective full-region count of the original
lower envelope. The value $\ell=0$ means that the upper envelope
is absent; otherwise $\ell$ is its effective full-region count.
In particular these numbers are independent of the chosen valid
common regularization.

For a positive-dimensional single-switch pair, equality of facet
numbers, equality of all face numbers, and affine equivalence
are equivalent. If $q\in V$, they hold exactly when
$k=1$ or $\ell=1$. Whenever they hold, there is an ambient map
$x\mapsto Mx+b$ with $M\in\operatorname{GL}_{|P\setminus A|}(\mathbb Z)$ and translation in the additive integer span
of the marks. For integral marks this is a lattice equivalence. If the common dimension is zero, the two polyhedra are points that differ by such a translation.
\end{theorem}
\begin{proof}
For each $p\in J$, let $b_p$ be its block value. The common
reduction identifies $Q_D(R,\lambda_R)$ with $Q_C(P,\lambda)$
by the insertion map
\[
 (\Gamma_C y)_p=
 \begin{cases}
 y_p,&p\in V,\\
 b_p,&p\in J\setminus C,\\
 0,&p\in J\cap C.
 \end{cases}
\]
Its inverse on the image is projection to $V$; subsequent cover
deletion changes no coordinates. If $q\in J$, the reduced chain
part is unchanged, and the two insertion maps differ by
$-b_qe_q$. This proves the first assertion, including $d=0$.

Now assume $q\in V$. The insertion maps for the two partitions
are identical and preserve the $q$ coordinate. Their projection
away from $q$ is an affine isomorphism $\Gamma_B$ between the
actual reduced and original bases. In particular the entire
$q$-fibres agree. If an upper endpoint family is nonempty, its
finite collection of affine forms gives a finite upper bound
at each base point. If the family is empty, the fibre is
unbounded above. Equality of the fibres therefore preserves
presence or absence of the upper envelope. It also gives
\[
 L_{\rm original}\circ\Gamma_B=L_{\rm reduced},\qquad
 U_{\rm original}\circ\Gamma_B=U_{\rm reduced}
\]
when the second function exists.

All minima of $R$ are marked, so at least one lower endpoint
chain exists and $k\geq1$. An upper chain need not exist.
Theorem~\ref{thm:regular-tame} applies to this regular
minimum-marked poset, for every partition. Thus its canonical
rows, with fixed equations and constant marked-cover rows
excluded, are distinct facets of a full-dimensional polyhedron.
We use the canonical chain-row count of
\cite[Proposition 7.11]{FFLP}; the case of an empty upper family is included below.
Let $v$ count rows not starting or ending at $q$. The old
facet count is $v+k+\ell$.

On switching $q$, these $k+\ell$ endpoint rows disappear.
Every new endpoint chain involving $q$ has it in its interior
and splits uniquely into a lower and upper old chain.
Conversely each such pair concatenates to a saturated chain
in the same final $R$. Hence $k\ell$ chain rows and one
nonnegativity row appear, giving $v+1+k\ell$ new facets.
If $\ell=0$, there are no concatenated rows and this count
is $v+1$, and the facet change is $1-k$, which may be negative.
Subtraction proves the formula in both cases.
Affine insertion transfers the counts to the original pair.

A lower endpoint row has nonzero $q$ coefficient, so its
facet is a graph over a full-dimensional lower affinity
region of the base. Conversely, the graph of an effective full lower
region is a supporting face of dimension $d-1$, hence a facet.
A supporting canonical row cannot be vertical, since the projection
is full-dimensional. Nor can it be an upper endpoint row: if upper
rows exist, that would force $U=L$ on a full cell, and the concave nonnegative function $U-L$ would vanish everywhere, contrary to full dimension.
If the upper family is empty, there is no upper row to consider.
Thus the supporting row is lower, as in
Lemma~\ref{lem:canonical-propagation}. Distinct canonical facets give distinct
regions. This identifies $k$ with the lower-region count;
the upper argument applies when $\ell>0$. The identities
through $\Gamma_B$ transfer these counts to the original
envelopes and prove their independence of the reduction.

Since $k\geq1$ and $\ell\geq0$, the facet difference vanishes
exactly when $k=1$ or $\ell=1$. In the first case the lower
envelope is affine on the whole actual base, and $(u,z)\mapsto(u,z-L(u))$ is an affine equivalence, whether the upper fibres are finite
or infinite. In the second case the upper envelope is finite
and affine, and the map is $(u,z)\mapsto(u,U(u)-z)$.
These maps are in the original coordinates, since the
envelopes were identified through $\Gamma_B$.

An envelope that is affine on the actual base agrees there
with one of its original endpoint forms. To verify this,
choose an active form at a relative-interior point; its
nonnegative affine deficit vanishes at that point and
therefore on the whole affine hull. Such an endpoint form
has integer coefficients on the other unmarked coordinates
and its constant term is an original mark or zero. Each of these maps thus extends to all $|P\setminus A|$ unmarked coordinates by changing
only row $q$ of the identity, with $q$ coefficient $1$ or
$-1$. Its determinant is correspondingly $1$ or $-1$, and
its translation belongs to the stated mark span.
The fixed-coordinate translation has the same property.
Affine equivalence preserves all faces and hence facets,
which completes the equivalences.
\end{proof}

\begin{corollary}[Full-region incidence]\label{cor:unbounded-full-incidence}
In the setting of Theorem~\ref{thm:unbounded-single-equality}, suppose that $q\in V$ and $\ell>0$. Every effective full lower affinity region
meets every effective full upper affinity region in full
dimension in the common actual base. There are exactly $k\ell$
full cells in their common refinement.
\end{corollary}
\begin{proof}
The reduced old polyhedron is full-dimensional in $\mathbb R^d$.
Consequently its base has dimension $e=d-1$, and some fibre has
positive width. Let $s$ be the number of full refinement cells. The degree-$e$ coefficient of \eqref{eq:identity} is the facet difference $1+s-k-\ell$.
The canonical count in
Theorem~\ref{thm:unbounded-single-equality} identifies this
with $(k-1)(\ell-1)$, so $s=k\ell$. A pair of full convex
affinity regions has at most one full-dimensional intersection,
and every full refinement cell is such an intersection.
There are only $k\ell$ pairs, so every pair occurs.
The base isomorphism transfers this conclusion to the original
envelopes.
\end{proof}

The argument is not circular: the proof of
Theorem~\ref{thm:regular-tame} uses no result of this section, only
earlier results applied to bounded polytopes, results of
\cite{PegelOrder} and the added marked maximum $b_\infty$; the results
of this subsection then rest on that theorem.

\begin{example}[Nested facet changes can cancel]
\label{ex:nested-unbounded-cancellation}
Let $P$ have one marked minimum $m$ of value zero and eight
unmarked elements. Specify the unmarked relations by
\[
 a,b<q<r,s,\qquad c,d<t,
\]
where $a,b$ are incomparable, $r,s$ are incomparable, and
$c,d$ are incomparable. Put $m<a,b,c,d$, with no additional
relations except transitive consequences. The full marked
poset is connected. Its free-coordinate polyhedron is a product
of the two displayed components because their only common
coordinate is the fixed mark $m=0$.

Start with $C=\varnothing$ and compare it with
$C'=\{q,t\}$. In the first component the old cone is
\[
 Q_1=\{(a,b,q,r,s):\ a,b\geq0;\ q\geq a,b;\ r,s\geq q\}.
\]
Subtracting $q$ from $r,s$ identifies $Q_1$ with
$K\times\mathbb R_{\geq0}^{\,2}$, where
\[
 K=\{(a,b,q):0\leq a,b\leq q\}
\]
is the three-dimensional cone over a square.
It has four facets and four rays, so $Q_1$ has six facets
and six rays.

After switching $q$, write its new coordinate as $w$.
The inequalities are $a,b,w\geq0$ and
$a+w,b+w\leq r,s$. Subtracting $w$ from $r,s$ identifies
this cone with $K'\times\mathbb R_{\geq0}$, where
\[
 K'=\{(a,b,r,s):\ a,b\geq0;\ r\geq a,b;\ s\geq a,b\}.
\]
The six displayed inequalities of $K'$ are distinct facets.
For example, $(0,1,2,2)$ makes only $a\geq0$ tight, and
$(2,1,2,3)$ makes only $r\geq a$ tight; the symmetries
$a\leftrightarrow b$ and $r\leftrightarrow s$ handle the rest.
Its five extreme rays, in the displayed coordinate order, are
\[
 (0,0,1,0),\quad(0,0,0,1),\quad
 (1,0,1,1),\quad(0,1,1,1),\quad(1,1,1,1).
\]
They generate $K'$: subtract $\min(a,b)$ times the last ray,
then the excess of $a$ or $b$ using the corresponding ray,
and finally the nonnegative excesses of $r$ and $s$ using
the first two rays. Each listed ray is extreme, since its
tight inequalities have rank three. Thus the switched first
component has seven facets and six rays.

The second component before switching is
$\{(c,d,t):0\leq c,d\leq t\}$, another square cone, with
four facets and four rays. Switching $t$, which has no upper endpoint chain, makes it
the three-dimensional nonnegative orthant, with three facets
and three rays. Products of pointed cones add facet counts
and extreme-ray counts. Therefore the original and final
eight-dimensional polyhedra both have ten facets, but their
ray counts are respectively ten and nine. They cannot have
the same face numbers or be affinely equivalent.

Here the switch in the increasing regime adds one facet and the switch in the decreasing regime removes one. The example shows that the single-switch equality theorem (Theorem~\ref{thm:unbounded-single-equality}) has no unrestricted nested analogue.
The same two cones also arise from the admissible nested chain parts
$C_0=\{a,b,c,d\}$ and $C'_0=C_0\cup\{q,t\}$: each of those four
bottom coordinates has lower envelope zero, so switching it is the identity. Thus the cancellation persists even
along admissible partitions of this connected marked poset.
\end{example}

For a nested sequence retaining an upper endpoint at every
step, suppose first that the common actual dimension is positive.
Theorem~\ref{thm:unbounded-directions} makes all facet increments
nonnegative. A zero total increment forces each increment to
vanish, and the ambient maps from
Theorem~\ref{thm:unbounded-single-equality} compose.
If the common dimension is zero, compose the fixed-coordinate translations instead.
Thus the usual nested equality conclusion remains valid for
such a sequence. This restricted conclusion does not apply
to Example~\ref{ex:nested-unbounded-cancellation}.

\section{Examples and the scope of the comparison}\label{sec:examples}
\begin{example}[Marked vertex numbers can increase]\label{ex:marked}
Let marked elements $m_0<m_1<m_2<m_3$ have values $0,1,2,3$.
Add unmarked $p,q,r$ with
\[m_0<p<q<r<m_3,\qquad m_1<q<m_2,
\]
and no additional comparabilities beyond their consequences. Initially
take $C=\{p\}$ and switch $q$. The old polytope is
\[0\leq p\leq q,\qquad1\leq q\leq2,\qquad q\leq r\leq3.
\]
It is simple with eight vertices, twelve edges and six facets. The
new polytope, with $w=q-\max(p,1)$ and coordinates $(p,w,r)$, has the
seven facet inequalities
\[p,w\geq0,\quad r\leq3,\quad
w+p\leq r,\quad w+p\leq2,\quad w\leq r-1,\quad w\leq1.
\]
Its vertices are
\begin{gather*}
(0,0,1),(1,0,1),(2,0,2),(2,0,3),(0,0,3),\\
(0,1,3),(1,1,3),(0,1,2),(1,1,2).
\end{gather*}
The facets are five quadrilaterals, one pentagon and one triangle,
so it has fourteen edges and seven facets. Thus the two full face
vectors are $(8,12,6,1)$ and $(9,14,7,1)$.

The transfer does not map vertices to vertices: the old vertex $(1,1,3)$ goes
to $(1,0,3)$, the midpoint of a new edge. The proof of monotonicity
compares subdivision cells, not images of individual vertices.
\end{example}

\begin{example}[Merged marks and a nonadmissible switch]\label{ex:degenerate}
Keep the value $0$ of $m_0$ in Example~\ref{ex:marked}, and replace the values $1,2,3$ of $m_1,m_2,m_3$ by $\alpha,\beta,H$, where $0\leq\alpha\leq\beta\leq H$. The old inequalities become
$0\leq p\leq q$, $\alpha\leq q\leq\beta$, $q\leq r\leq H$.
The face vectors in actual affine dimensions are as follows.
\begin{center}\small
\begin{tabular}{@{}lcll@{}}\toprule
Marks&Dimension&Old&New\\\midrule
$0<\alpha<\beta<H$&3&$(8,12,6,1)$&$(9,14,7,1)$\\
$\alpha=0<\beta<H$&3&$(6,9,5,1)$&$(6,9,5,1)$\\
$0<\alpha<\beta=H$&3&$(6,9,5,1)$&$(6,9,5,1)$\\
$\alpha=0<\beta=H$&3&$(4,6,4,1)$&$(4,6,4,1)$\\
$0<\alpha=\beta<H$&2&$(4,4,1)$&$(4,4,1)$\\
$\alpha=\beta=0<H$&1&$(2,1)$&$(2,1)$\\
$0<\alpha=\beta=H$&1&$(2,1)$&$(2,1)$\\
$\alpha=\beta=H=0$&0&$(1)$&$(1)$\\\bottomrule
\end{tabular}
\end{center}
Here the base has $L=\max(p,\alpha)$ and $U=\min(r,\beta)$.
When $\alpha=0$, $L$ is affine; when $\beta=H$, $U$ is affine.
When $\alpha=\beta=c$, the fibre collapses and the remaining polytope
is $[0,c]\times[c,H]$. For $0<\alpha<\beta<H$, the nine new vertices are
\begin{gather*}
(0,0,\alpha),(\alpha,0,\alpha),(\beta,0,\beta),(\beta,0,H),(0,0,H),\\
(0,\beta-\alpha,H),(\alpha,\beta-\alpha,H),
(0,\beta-\alpha,\beta),(\alpha,\beta-\alpha,\beta).
\end{gather*}
These explicit vertices and the preceding boundary descriptions give
the table without a limiting argument.

On the same poset take $C=\{r\}$, and again switch $q$. These chain
parts are not ideals. With $s$ the chain coordinate at $r$, the old
inequalities are $0\leq p\leq q$, $\alpha\leq q\leq\beta$,
$s\geq0$, $q+s\leq H$. The new inequalities are
\[p,w,s\geq0,\quad p+w\leq\beta,\quad w\leq\beta-\alpha,\quad
p+w+s\leq H,\quad w+s\leq H-\alpha.
\]
The affine substitution $r=H-s$ identifies
both old and new polytopes with the preceding family, so the entire
table also supplies nonadmissible examples.
\end{example}

\begin{example}[Boundedness cannot be omitted]\label{ex:cone}
Take $m<a,b<q$ with $a,b$ incomparable and mark only $m$, with value zero.
The all-order polyhedron is the cone $0\leq a,b\leq q$. Its section
$q=1$ is a square, and its face vector is $(1,4,4,1)$.
After switching $q$ alone, the polyhedron is the
nonnegative orthant, with face vector $(1,3,3,1)$. Both ray and facet
counts decrease. The same two polyhedra arise for the admissible chain
parts $\{a,b\}$ and $\{a,b,q\}$, since $a$ and $b$ have lower envelope
zero, so switching them first changes nothing. Thus Theorem~\ref{thm:marked} has no unrestricted unbounded version with the same endpoint definition.
\end{example}

\begin{remark}\label{rem:fflp-footnote}
The footnote in \cite{FFLP} (preprint version) extends \cite[Proposition 2.8]{FFLP} to polyhedra with only the minimal elements marked.
Example~\ref{ex:cone} shows that this extension fails when, in the notation of Theorem~\ref{thm:unbounded-single-equality}, $\ell=0$: the switched element $q$ has $k=2$ and $\ell=0$, so it is not a chain-order star element in the sense of \cite[Definition 2.7]{FFLP}, and the marked poset is regular; yet the face vectors $(1,4,4,1)$ and $(1,3,3,1)$ differ.
The correct condition is $k=1$ or $\ell=1$, as in Theorem~\ref{thm:unbounded-single-equality}; for $\ell=0$ and $k\geq2$ the facet count in the proof of \cite[Proposition 7.11]{FFLP} gives the change $(k-1)(\ell-1)=1-k$, which is negative.
\end{remark}

\begin{remark}
The strict increase of the face numbers given by Theorem~\ref{thm:sharp} need not hold at each intermediate switch. For the
ordinal sum $\{a,b\}\oplus\{p,q\}\oplus\{g,h\}$ of three $2$-element antichains, switch $q$ after switching only $a$ and $b$. Its base is
$0\leq a,b\leq p\leq g,h\leq1$, and its exact difference is
$t^3(1+t)^2$, with no two-face increase. The late ideal used in Section~\ref{sec:ordinary-sharp} is what supplies the four-dimensional face.
\end{remark}

\section{Several switches}\label{sec:several-switches}
The proof of Theorem~\ref{thm:marked} adds the elements of $C'\setminus C$ one at a time. We now switch several pairwise incomparable order elements
together and form the alternating sum of the resulting face
polynomials. It equals the alternating sum defined as in
Proposition~\ref{A-prop:multiple-carrier-euler} for the affinity
subdivisions of the lower and upper envelopes of the switched elements,
and this gives the subdivision sums a poset meaning. Each coincidence among the
envelope subdivisions reverses the sign, so the
sum can be negative. Under mutual transversality, its sign and a power
of $1+t$ dividing it are determined; without transversality both signs
can occur in one polynomial. For layered posets the same conclusion
holds whenever the distinct lower and the distinct upper neighbourhoods
form Berge-acyclic families (Theorem~\ref{thm:ss-hyperforest}; Proposition~\ref{prop:ss-hyperforest-exact} gives the exact value). For
two-element neighbourhoods the sum is, up to sign and a power of $2+t$,
a product of chromatic polynomials at $-t$ (Theorem~\ref{thm:ss-graphs}),
and for neighbourhoods of any size each side (lower or upper) contributes a signed sum
of chromatic polynomials of hypergraphs at $-t$
(Theorem~\ref{thm:ss-chromatic}).

Section~\ref{subsec:ss-crossed}
treats added order relations between lower and upper elements of
different switches (Proposition~\ref{prop:ss-crossed}) and matches the
values in Examples~\ref{ex:ss-mixed} and~\ref{ex:ss-crossed} layer by
layer (Example~\ref{ex:ss-crossed-values}). Section~\ref{subsec:ss-large}
treats neighbourhoods with three or more elements. When every group has
at most two members, it gives an exact value under a pendant-pair condition
(Theorem~\ref{thm:ss-pendant}) and the leading term in powers of $1+t$;
when a signed count is nonzero, this term fixes the order of
vanishing at $t=-1$ (Theorem~\ref{thm:ss-leading}).
If the distinct sets of a side form one three-member core group, the
conclusion of Theorem~\ref{thm:ss-hyperforest} fails in every nonzero coefficient
(Theorem~\ref{thm:ss-three-lambda}). This remains so with one-member groups attached
(Proposition~\ref{prop:ss-three-trees}), and the leading term extends to such
groups (Theorem~\ref{thm:ss-three-leading}). When every group is a one-member group, a two-member group neither of whose members contains the other, or a three-member core group, each core group reverses the sign (Theorem~\ref{thm:ss-trees}).
Finally, suppose that the distinct sets of a side form one four-member
group, that every element of their union lies in at least two of them, and
that none of them is the union of the others inside it. Then the
conclusion of Theorem~\ref{thm:ss-hyperforest} fails on that side unless
its factor is zero (Theorem~\ref{thm:ss-four}).
Section~\ref{subsec:ss-bridge} treats two comparable switches, in three
cases. In the first, they lie across a bridge cover
(Theorem~\ref{thm:ss-bridge}). In the second, only chain elements lie
between them, and every element above the lower one or below the upper one
is comparable with both; then the sum lies in
$(1+t)^3\mathbb Z_{\geq0}[t]$ (Theorem~\ref{thm:ss-triangle}). In the
third, an order element lies strictly between them on every maximal chain;
then Theorem~\ref{thm:ss-identity} carries over, and the sum can be
negative (Proposition~\ref{prop:ss-rectangle} and Example~\ref{ex:ss-rectangle}).

\subsection{Mixed differences and envelopes}\label{subsec:ss-envelopes}
Keep the bounded hypotheses of Section~1. Let
$Y=\{q_1,\ldots,q_r\}\subseteq O$ be an antichain, $r\geq1$. For $J\subseteq[r]=\{1,\ldots,r\}$ put $C_J=C\cup\{q_j:j\in J\}$, and define the
\emph{mixed difference}
\[
 \mathcal M_C(Y)=\sum_{J\subseteq[r]}(-1)^{r-|J|}F_{Q_{C_J}(P,\lambda)}.
\]
For $r=1$ this is the difference $F_{Q'}-F_Q$ of
Section~\ref{sec:marked-proof}.

Every unmarked element lies strictly between two marked ones, so the
induced poset $P\setminus Y$, with the same marking and the partition
$C\sqcup(O\setminus Y)$, again has all its extrema marked. Put
$B=Q_C(P\setminus Y,\lambda)$. For each $i$ define $L_i$ and $U_i$ on
$B$ by the formulas of Section~\ref{subsec:switch-base}, with $q=q_i$,
chains $K,H$ in $C$, and endpoints in $A\cup(O\setminus Y)$. No other
element of $Y$ is comparable with $q_i$, so these are the envelopes of
$q_i$ in $P\setminus(Y\setminus\{q_i\})$, whose deleted base is $B$;
in particular $L_i\leq U_i$ on $B$. We call $L_i,U_i$ the envelopes of the switch of $q_i$. Let $\SSS_i,\TT_i$ be their effective affinity subdivisions of
$B$, and put $Z_i=\{u\in B:L_i(u)=U_i(u)\}$.

\begin{lemma}\label{lem:ss-fibres}
For $J\subseteq[r]$, after reordering coordinates, $Q_{C_J}(P,\lambda)$
is the set of $(u,z)\in B\times\RR^r$ with
\[
 L_i(u)\leq z_i\leq U_i(u)\quad(i\notin J),\qquad
 0\leq z_i\leq U_i(u)-L_i(u)\quad(i\in J).
\]
\end{lemma}
\begin{proof}
A chain of $P$ meets the antichain $Y$ at most once. The inequalities
\eqref{eq:endpoint} whose chains avoid $Y$ are those of $B$. If a chain
meets $Y$ in $q_i$, its other members lie in $P\setminus Y$, and the
argument of Section~\ref{subsec:switch-base} applies verbatim: for
$i\notin J$ the element $q_i$ is an endpoint and these inequalities give
$L_i\leq z_i\leq U_i$; for $i\in J$ it is a chain element and they give
$0\leq z_i\leq U_i-L_i$. Conversely, every lower and every upper chain
of $q_i$, and every concatenation of the two, gives such an inequality.
\end{proof}

For finite polyhedral subdivisions $\mathcal G_1,\ldots,\mathcal G_m$
of $B$, each including all nonempty faces, write
$\mathcal G_J=\bigvee_{j\in J}\mathcal G_j$, with $\mathcal G_\varnothing$
the face complex of $B$, and
\[
 \Delta(\mathcal G_1,\ldots,\mathcal G_m)
 =\sum_{J\subseteq[m]}(-1)^{m-|J|}F_{\mathcal G_J}
 =\sum_E\Delta_E(\mathcal G_1,\ldots,\mathcal G_m),
\]
where $\Delta_E$ is the same alternating sum restricted to the cells with
carrier $E$, as in Proposition~\ref{A-prop:multiple-carrier-euler}. For
$m=2$ this is the defect $F_B+F_{\SSS\vee\TT}-F_\SSS-F_\TT$ of
Section~\ref{sec:imported-tools}. A subdivision is \emph{trivial on} a
face $E$ if its restriction to $E$ is the face complex of $E$, and
\emph{trivial} if it is trivial on $B$.

\begin{lemma}\label{lem:ss-affine-face}
Let $E$ be a face of $B$.
\begin{enumerate}
\item If a finite maximum, or a finite minimum, $g$ of affine
functions is affine on $E$, then its affinity subdivision is trivial
on $E$.
\item If a subdivision $\mathcal G$ is trivial on $E$, then for every
finite polyhedral subdivision $\mathcal X$ of $B$ including all faces,
$\mathcal X$ and $\mathcal X\vee\mathcal G$ have the same cells
contained in $E$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The sets $\{u\in E:g(u)=\ell(u)\}$, for the finitely many affine pieces $\ell$ of
$g$, are closed, convex and cover $E$, so one of them has nonempty
relative interior in $E$. Since $g|_E$ is affine, that piece agrees with
$g$ on all of $E$. The set $D=\{u\in B:g(u)=\ell(u)\}$ is the projection
of the face of the epigraph (for a maximum) or hypograph (for a minimum)
on which the valid inequality given by $\ell$ is tight. That face lies
in the graph of $g$, so $D$ is a cell of the affinity subdivision by
Lemma~\ref{lem:epigraph-import} and the proof of
Lemma~\ref{A-lem:epigraph-faces}. Moreover $E$ is a face of
$D$, cut out by a hyperplane supporting $B$ along $E$. So $E$ is a cell, and the cells
contained in $E$ are its faces.
(2) A cell $X\cap G$ of $\mathcal X\vee\mathcal G$ contained in $E$
equals $X\cap(G\cap E)$, where $G\cap E$ is a face of $E$ and hence of
$B$; so it is a face of $X$, hence a cell of $\mathcal X$. Conversely a
cell $X\subseteq E$ of $\mathcal X$ equals $X\cap E$, and $E\in\mathcal G$.
\end{proof}

\begin{lemma}[Faces of interval fibrations]\label{lem:ss-interval-faces}
For $i\in[r]$ let $a_i\leq b_i$ be functions on $B$, $a_i$ a finite
maximum and $b_i$ a finite minimum of affine functions, with affinity
subdivisions $\mathcal A_i,\mathcal B_i$, and put
$Z'_i=\{u\in B:a_i(u)=b_i(u)\}$. Let
\[
 \Omega=\{(u,z)\in B\times\RR^r:\ a_i(u)\leq z_i\leq b_i(u)\ (i\in[r])\}.
\]
A \emph{type} is a partition $[r]=I_-\sqcup I_+\sqcup I_0$, empty parts
allowed. For a type
put $\mathcal R=\bigvee_{i\in I_-}\mathcal A_i\vee\bigvee_{i\in I_+}\mathcal B_i$,
the face complex of $B$ if $I_-\cup I_+=\varnothing$. For
$\sigma\in\mathcal R$ let $G(\sigma)$ be the set of $(u,z)\in\Omega$ with
$u\in\sigma$, $z_i=a_i(u)$ for $i\in I_-$, and $z_i=b_i(u)$ for
$i\in I_+$. Then $G$ is a bijection from the pairs consisting of a type
and a cell $\sigma\in\mathcal R$ with $\sigma\not\subseteq Z'_i$ for all
$i\in I_+\cup I_0$, onto the nonempty faces of $\Omega$. Moreover
$\dim G(\sigma)=\dim\sigma+|I_0|$.
\end{lemma}
\begin{proof}
Since $B$ is a polytope, so is $\Omega$, and every nonempty face of $\Omega$ is
exposed by a linear functional. Let $\psi(u,z)=c(u)+\sum_i\alpha_iz_i$ be
a linear functional. For fixed
$u\in B$, $\psi$ is maximized on the fibre exactly when $z_i=b_i(u)$ for
$\alpha_i>0$ and $z_i=a_i(u)$ for $\alpha_i<0$, the other coordinates
being arbitrary in their intervals. The maximum is
\[
 \varphi(u)=c(u)+\sum_{\alpha_i>0}\alpha_ib_i(u)+\sum_{\alpha_i<0}\alpha_ia_i(u),
\]
a concave piecewise-affine function. By the Jensen argument in the proof
of Lemma~\ref{A-lem:polyhedral-tool}, a sum of concave functions is
affine on a convex set exactly when every summand is; hence the
affinity subdivision of $\varphi$ is $\mathcal R$ for the type with
$I_\pm=\{i:\pm\alpha_i>0\}$. Write $(u,y)$ for the points of the hypograph of $\varphi$. By Lemma~\ref{lem:epigraph-import} and the proof of Lemma~\ref{A-lem:epigraph-faces}, applied to $-\varphi$, the faces of the hypograph of $\varphi$
over $B$ that lie in its graph are the graphs of $\varphi$ over the cells
of $\mathcal R$, and they are exactly the faces exposed by functionals
$\ell(u)+sy$ with $s>0$.

\emph{Every face is some $G(\sigma)$.} If $\psi$ exposes a nonempty face
of $\Omega$, that face is $G(\sigma)$ for the type above and
$\sigma=\operatorname{argmax}_B\varphi$. This is the projection of the
face of the hypograph exposed by $y$, so $\sigma\in\mathcal R$.

\emph{Every $G(\sigma)$ is a face.} Given a type and $\sigma\in\mathcal R$,
put $\varphi_0=\sum_{i\in I_+}b_i-\sum_{i\in I_-}a_i$, with affinity
subdivision $\mathcal R$, and choose $\ell$ with
$\sigma=\operatorname{argmax}_B(\varphi_0+\ell)$. Then
$\ell(u)+\sum_{i\in I_+}z_i-\sum_{i\in I_-}z_i$ exposes $G(\sigma)$.

\emph{Normal form and dimension.} As in the proof of
Lemma~\ref{A-lem:polyhedral-tool}, each $Z'_i$ is a union of faces
of $B$, on each of which $a_i=b_i$ is affine. If $\sigma\subseteq Z'_i$,
a relative-interior point of $\sigma$ lies in $Z'_i$ and in the relative
interior of the carrier $E$ of $\sigma$, so $E\subseteq Z'_i$. By
Lemma~\ref{lem:ss-affine-face}, $\sigma$ remains a cell when $i$ is moved
to $I_-$, and $G(\sigma)$ does not change, because the fibre in
coordinate $i$ is a point. So every face has a representation with
$\sigma\not\subseteq Z'_i$ for $i\in I_+\cup I_0$. In such a
representation $\sigma$ is the projection of the face, and $a_i<b_i$ on
$\relint(\sigma)$ for $i\in I_+\cup I_0$, by the argument just given.
Hence $i$ lies in $I_-$, in $I_+$ or in $I_0$ according as the face lies
in $\{z_i=a_i(u)\}$, lies in $\{z_i=b_i(u)\}$ but not in
$\{z_i=a_i(u)\}$, or lies in neither; the representation is unique.
Finally, $a_i$ for $i\in I_-$ and $b_i$ for $i\in I_+$ are affine on
$\sigma$, so $G(\sigma)$ is affinely isomorphic to
$\{(u,z_{I_0}):u\in\sigma,\ a_i(u)\leq z_i\leq b_i(u)\ (i\in I_0)\}$,
of dimension $\dim\sigma+|I_0|$.
\end{proof}

\begin{theorem}[Mixed differences as higher-order defects]\label{thm:ss-identity}
For every antichain $Y=\{q_1,\ldots,q_r\}$ in the order part $O$,
\[
 \mathcal M_C(Y)=\Delta(\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r).
\]
No transversality is assumed.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:ss-fibres}, $Q_{C_J}(P,\lambda)$ is the set $\Omega$ of
Lemma~\ref{lem:ss-interval-faces} with $(a_i,b_i)=(L_i,U_i)$ for
$i\notin J$ and $(a_i,b_i)=(0,U_i-L_i)$ for $i\in J$. In the second case
$U_i-L_i$ is the minimum, over pairs of an upper and a lower branch, of
their differences, hence a finite minimum of affine functions as
Lemma~\ref{lem:ss-interval-faces} requires; $\mathcal A_i$ is the face
complex of $B$, and $\mathcal B_i=\SSS_i\vee\TT_i$ by the Jensen argument.
In both cases $Z'_i=Z_i$. So
Lemma~\ref{lem:ss-interval-faces} expresses $\mathcal M_C(Y)$ as a signed
sum over $J$, types and cells, and the contribution of each index $i$
depends only on its state (order, sign $-1$; chain, sign $+1$) and its
type.

For $i\in I_0$, both states add nothing to the refinement, impose
$\sigma\not\subseteq Z_i$, and add one to the dimension; so the terms
with $I_0\neq\varnothing$ cancel in pairs. For $i\in I_-$, the order
state adds $\SSS_i$ with sign $-1$ and the chain state adds nothing with
sign $+1$. For $i\in I_+$, the order state adds $\TT_i$ with sign $-1$
and the chain state adds $\SSS_i\vee\TT_i$ with sign $+1$, both under
the condition $\sigma\not\subseteq Z_i$. Without these conditions, the
four choices for each $i$ are the four subsets of $\{\SSS_i,\TT_i\}$,
with the signs they have in $\Delta$, and the whole sum is
$\Delta(\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r)$.

We remove the conditions one index at a time. For index $i$ and a fixed
choice at the other indices, with refinement $\mathcal X$ and conditions
that depend only on $\sigma$, this adds the cells $\sigma\subseteq Z_i$ of
$\mathcal X\vee\SSS_i\vee\TT_i$ with sign $+1$ and those of
$\mathcal X\vee\TT_i$ with sign $-1$. Since $Z_i$ is a union of faces of $B$
and the relative interior of a cell lies in the relative interior of
its carrier, the carrier of such a cell lies in $Z_i$, as in the proof of
Lemma~\ref{lem:ss-interval-faces}. There $L_i$ is affine, so by Lemma~\ref{lem:ss-affine-face} the
two sets of cells coincide, and the added terms cancel.
\end{proof}

\begin{lemma}[Collapse]\label{lem:ss-collapse}
Let $\mathcal G_1,\ldots,\mathcal G_m$ be as in the definition of $\Delta$.
\begin{enumerate}
\item If $\mathcal G_i$ is trivial on a face $E$, then
$\Delta_E(\mathcal G_1,\ldots,\mathcal G_m)=0$. If $\mathcal G_i$ is
trivial, then $\Delta(\mathcal G_1,\ldots,\mathcal G_m)=0$.
\item $\Delta(\mathcal G_1,\mathcal G_1,\mathcal G_3,\ldots,\mathcal G_m)
=-\Delta(\mathcal G_1,\mathcal G_3,\ldots,\mathcal G_m)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By Lemma~\ref{lem:ss-affine-face}(2), $\mathcal G_J$ and
$\mathcal G_J\vee\mathcal G_i$ have the same cells with carrier $E$, so
the terms for $J$ and $J\triangle\{i\}$ cancel.
(2) Group the subsets $J\subseteq[m]$ by $J'=J\setminus\{1,2\}$. The
choice $J\cap\{1,2\}=\varnothing$ gives $\mathcal G_{J'}$ with sign
$(-1)^{m-|J'|}$. The other three choices give
$\mathcal G_{J'}\vee\mathcal G_1$, with total sign
$2(-1)^{m-|J'|-1}+(-1)^{m-|J'|}=(-1)^{m-1-|J'|}$. Both signs are the
negatives of those in $\Delta(\mathcal G_1,\mathcal G_3,\ldots,\mathcal G_m)$.
\end{proof}
The lemma holds verbatim for subdivisions of any polyhedron. Part (2)
uses only that the join is associative, commutative and idempotent,
$\mathcal G\vee\mathcal G=\mathcal G$; we apply it below also to fans.

\begin{corollary}\label{cor:ss-collapse}
If one of the $2r$ envelopes is affine on $B$, then $\mathcal M_C(Y)=0$.
Otherwise let $\mathcal G_1,\ldots,\mathcal G_k$ be the distinct
subdivisions among $\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r$. Then
\[
 \mathcal M_C(Y)=(-1)^k\Delta(\mathcal G_1,\ldots,\mathcal G_k).
\]
\end{corollary}
\begin{proof}
An envelope is affine on $B$ exactly when its subdivision is trivial.
In the first case, Theorem~\ref{thm:ss-identity} and Lemma~\ref{lem:ss-collapse}(1) give $\mathcal M_C(Y)=0$. Otherwise, apply Theorem~\ref{thm:ss-identity} and then Lemma~\ref{lem:ss-collapse}(2) a total of $2r-k$ times. This gives the sign $(-1)^{2r-k}=(-1)^k$.
\end{proof}

\subsection{The sign rule}\label{subsec:ss-sign}
Following Proposition~\ref{A-prop:multiple-carrier-euler}, subdivisions
$\mathcal G_1,\ldots,\mathcal G_k$ of $B$ are \emph{mutually transverse
relative to every face} if for every face $E$, of dimension $e$, and every
$x\in\relint(E)$, the minimal cells $A_i$ of the restrictions of the
$\mathcal G_i$ to $E$ containing $x$ satisfy
$\dim\bigcap_iA_i=e-\sum_i(e-\dim A_i)$. Equivalently, the conormal
spaces of the $A_i$ in $\dir(E)^*$ form a direct sum. For $k=2$ this is
the relative transversality of Section~\ref{sec:imported-tools}.

\begin{theorem}[Sign rule]\label{thm:ss-sign}
Suppose that the $k$ distinct subdivisions among
$\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r$ are mutually transverse relative to
every face of $B$. Then
\[
 (-1)^k\mathcal M_C(Y)\in(1+t)^k\mathbb Z_{\geq0}[t].
\]
In particular $\mathcal M_C(Y)=0$ if $k>\dim B$.
\end{theorem}
\begin{proof}
If an envelope is affine on $B$, then $\mathcal M_C(Y)=0$ by
Corollary~\ref{cor:ss-collapse}. Otherwise that corollary gives
$(-1)^k\mathcal M_C(Y)=\Delta(\mathcal G_1,\ldots,\mathcal G_k)$. Apply
Corollary~\ref{A-cor:polyhedral-multi-quotient}; the vanishing is part of
Proposition~\ref{A-prop:multiple-carrier-euler}.
\end{proof}

\begin{corollary}[Binomial bound]\label{cor:ss-binomial}
Under the hypotheses of Theorem~\ref{thm:ss-sign}, suppose
$\mathcal M_C(Y)\neq0$, and let $\rho$ be the least degree in which it
has a nonzero coefficient. Then $\rho\leq\dim B-k$ and
\[
 (-1)^k\mathcal M_C(Y)\geq t^\rho(1+t)^{\dim B-\rho}.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{A-thm:multi-binomial}, which assumes no
regularity, to $\Delta(\mathcal G_1,\ldots,\mathcal G_k)=(-1)^k\mathcal M_C(Y)$.
\end{proof}

\subsection{A poset criterion for transversality}\label{subsec:ss-product}
Let $P^\circ=P\setminus(A\cup Y)$, the coordinate set of $B$, and let
$\Gamma$ be the graph on $P^\circ$ whose edges are the cover relations of
$P$ between elements of $P^\circ$. Let $\kappa^-(q_i)$ and $\kappa^+(q_i)$
be the sets of connected components of $\Gamma$ that contain a lower,
respectively an upper, cover of $q_i$. For each nontrivial subdivision
$\mathcal G$ among $\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r$, let
$\kappa(\mathcal G)$ be the union of the sets $\kappa^-(q_i)$ with
$\SSS_i=\mathcal G$ and $\kappa^+(q_i)$ with $\TT_i=\mathcal G$. The pair
$\SSS_i,\TT_i$ is \emph{isolated} if neither of them equals $\SSS_j$ or $\TT_j$ for any $j\neq i$. Consider the condition
\begin{itemize}
\item[(PC)] for distinct nontrivial subdivisions $\mathcal G\neq\mathcal G'$
among the $\SSS_i,\TT_i$, the sets $\kappa(\mathcal G)$ and
$\kappa(\mathcal G')$ are disjoint, unless
$\{\mathcal G,\mathcal G'\}=\{\SSS_i,\TT_i\}$ for an isolated pair.
\end{itemize}

\begin{proposition}[Product criterion]\label{prop:ss-product}
Suppose that no envelope of a switch in $Y$ is affine on $B$, and that
(PC) holds. Then the distinct subdivisions among
$\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r$ are mutually transverse relative to
every face of $B$.
\end{proposition}
\begin{proof}
Fix a face $E$ of $B$, a point $x\in\relint(E)$, and put $V=\dir(E)$. For
each subdivision $\mathcal G$ let $N(\mathcal G)\subseteq V^*$ be the
conormal space of its minimal restricted cell at $x$. We show that these
spaces form a direct sum.

\emph{Degenerate switches.} Let $Y_d=\{q_j\in Y:L_j(x)=U_j(x)\}$ and
$Y_n=Y\setminus Y_d$. For $q_j\in Y_d$, the set $Z_j$ contains $E$, as in
the proof of Lemma~\ref{lem:ss-interval-faces}, so $L_j=U_j$ is affine on
$E$. By Lemma~\ref{lem:ss-affine-face}(1), every subdivision equal to
$\SSS_j$ or $\TT_j$ is trivial on $E$, and its conormal space is zero. We
discard these. Every remaining subdivision differs from $\SSS_j$ and
$\TT_j$ for all $q_j\in Y_d$.

\emph{A local product.} For $q_i\in Y_n$ choose $\eta_i$ with
$L_i(x)<\eta_i<U_i(x)$. Let $P_n$ be the poset $P$ in which each
$q_i\in Y_n$ is marked by $\eta_i$, with this extended marking $\lambda_n$,
and each $q_j\in Y_d$ remains an order
element. The marking stays order-preserving: for marked $a<q_i<b$, the
branches with empty chains give
$\lambda(a)\leq L_i(x)<\eta_i<U_i(x)\leq\lambda(b)$, and the elements of $Y$
are pairwise incomparable. As in Lemma~\ref{lem:ss-fibres}, the polytope
$\Pi=Q_C(P_n,\lambda_n)$, with coordinates $P^\circ\cup Y_d$, is the set of
$(u,z)$ with $u\in B$, $L_j(u)\leq z_j\leq U_j(u)$ for $q_j\in Y_d$, and
$L_i(u)\leq\eta_i\leq U_i(u)$ for $q_i\in Y_n$; here a chain meeting a
marked $q_i$ has it as an endpoint, and these inequalities say exactly
$L_i(u)\leq\eta_i\leq U_i(u)$. By the saturated-chain form
of \eqref{eq:endpoint} in Section~\ref{subsec:switch-base}, $\Pi$ is
defined by nonnegativity and by inequalities whose unmarked members are
consecutive in a saturated chain. Each of these involves the coordinates
of one connected component of the graph $\Gamma_n$ on $P^\circ\cup Y_d$
whose edges are the cover relations of $P$. Hence $\Pi$ is the product,
over the components $R$ of $\Gamma_n$, of polytopes $\Pi_R\subseteq\RR^R$.
If $c$ exposes $E$ in $B$, then $c(u)$ exposes the face
$F=\{(u,z)\in\Pi:u\in E\}$ of $\Pi$. Its projection is the set of
$u\in E$ satisfying the inequalities $L_i(u)\leq\eta_i\leq U_i(u)$ ($q_i\in Y_n$), which are strict at $x$; so the
projection agrees with $E$ near $x$, and $V$ is the projection of
$\dir(F)$. A face of a product is a product of faces, so
$V=\bigoplus_RV_R$, where $V_R\subseteq\RR^{R\setminus Y_d}$ is the
projection of $\dir(F_R)$. Consequently, restrictions to $V$ of linear
forms supported on disjoint sets of components of $\Gamma_n$ span
subspaces of $V^*$ whose sum is direct.

\emph{Envelope conormals.} Every lower branch $y_a+\sum_{c\in K}u_c$ of
$q_i$ is dominated on $B$ by the branch of a saturated chain
$a'\lessdot c_1\lessdot\cdots\lessdot c_s\lessdot q_i$ with all $c_j\in C$.
Indeed, refine the
chain: an added chain element adds a nonnegative coordinate, and at an
added marked or order element $p$ the inequality of $B$ for the part of
the chain below $p$ replaces that part by $y_p$. So $L_i$ is the maximum
of its saturated branches. The linear part of a saturated branch is zero,
or supported on the unmarked elements among $a',c_1,\ldots,c_s$; these
form a path in $\Gamma$ ending at a lower cover of $q_i$. As in
Section~\ref{subsec:carrier-separation}, $N(\SSS_i)$ is spanned by the
restrictions to $V$ of differences of linear parts of branches active at
$x$. This holds for any representation of $L_i$ as a maximum: for
$v\in V$, all active linear parts agree at $v$ exactly when the
one-sided derivatives of $L_i$ at $x$ in the directions $v$ and $-v$ add
to zero, a condition on $L_i$ alone. Thus $N(\SSS_i)$ consists of restrictions of
forms supported on the components in $\kappa^-(q_i)$, and likewise
$N(\TT_i)$ for $\kappa^+(q_i)$.

\emph{Gluing.} The graph $\Gamma_n$ arises from $\Gamma$ by adding the
vertices $q_j\in Y_d$, each joined to its covers in $P^\circ$. So a
component of $\Gamma$ lies in a larger component of $\Gamma_n$ only if it
belongs to $\kappa^-(q_j)\cup\kappa^+(q_j)\subseteq
\kappa(\SSS_j)\cup\kappa(\TT_j)$ for some $q_j\in Y_d$; here
$\SSS_j,\TT_j$ are nontrivial by hypothesis. Let $\mathcal G$ be a
remaining subdivision and $q_j\in Y_d$. Since $\mathcal G\neq\SSS_j$,
(PC) gives $\kappa(\mathcal G)\cap\kappa(\SSS_j)=\varnothing$ unless
$\{\mathcal G,\SSS_j\}$ is an isolated pair $\{\SSS_i,\TT_i\}$. Such a
pair contains $\SSS_j$, so $i=j$ by isolation and $\mathcal G=\TT_j$,
which was discarded. The same holds for $\TT_j$. Hence every component
in $\kappa(\mathcal G)$ is a component of $\Gamma_n$, and by (PC) two
remaining subdivisions that do not form an isolated pair use disjoint
sets of components of $\Gamma_n$.

\emph{Independence.} Group the remaining subdivisions into isolated
pairs and single subdivisions; an isolated pair is either discarded as a
whole or remains as a whole. Conormal spaces of different groups lie in
restrictions of forms supported on disjoint sets of components, so their
sum is direct. For an isolated pair $\{\SSS_i,\TT_i\}$ we have
$q_i\in Y_n$, and $N(\SSS_i)\cap N(\TT_i)=0$ by
Section~\ref{subsec:carrier-separation}, applied to $q_i$ in
$P\setminus(Y\setminus\{q_i\})$, whose deleted base is $B$ and whose
envelopes are $L_i,U_i$. Hence all the conormal spaces form a direct sum.
\end{proof}

The hypothesis that no envelope is affine is used only in the gluing
step of the proof. Still, (PC) alone implies the conclusions of
Theorem~\ref{thm:ss-sign} and Corollary~\ref{cor:ss-binomial}, because
if an envelope is affine, then $\mathcal M_C(Y)=0$ by
Corollary~\ref{cor:ss-collapse}.

\subsection{Layered posets}\label{subsec:ss-layered}
Let $P=\{\hat0\}\sqcup P^-\sqcup Y\sqcup P^+\sqcup\{\hat1\}$ with marks
$\lambda(\hat0)=0$ and $\lambda(\hat1)=1$, chain part $C=P^-\cup P^+$ and
$O=Y=\{q_1,\ldots,q_r\}$. Its order is generated by $\hat0<p<\hat1$ for
every $p$, by $l<q_i$ for $l\in N_i^-$, and by $q_i<u$ for $u\in N_i^+$,
where $N_i^-\subseteq P^-$ and $N_i^+\subseteq P^+$ are nonempty. Thus
$P^-$, $Y$ and $P^+$ are antichains, and $l<u$ exactly when $l\in N_i^-$
and $u\in N_i^+$ for some $i$. The elements of $P^-$ outside
$\bigcup_iN_i^-$, and of $P^+$ outside $\bigcup_iN_i^+$, are \emph{free}. We call such a marked poset \emph{layered}, and $N_i^-$ and $N_i^+$ the \emph{lower} and \emph{upper neighbourhoods} of $q_i$.
Here
\[
 B=\{(x,y)\in[0,1]^{P^-}\times[0,1]^{P^+}:x_l+y_u\leq1\text{ whenever }l<u\},
\]
$L_i=\max(0,x_l:l\in N_i^-)$ and $U_i=1-\max(0,y_u:u\in N_i^+)$.

For a finite set $W$ and subsets $D_j\subseteq W$, $j\in J$, let
$\Phi_W(D_j:j\in J)=\sum_\sigma t^{\dim\sigma}$, the sum over the cones $\sigma$ of the common refinement, in $\RR^W$, of the fans of the functions
$\max_{b\in D_j}x_b$. A set with at most one element gives the trivial
fan $\{\RR^W\}$, and $J=\varnothing$ gives $t^{|W|}$. For subsets
$N_1,\ldots,N_r$ of a finite set $N$, with union $N'$, define the
\emph{lower polynomial}
\[
 \Lambda(N_1,\ldots,N_r;N)=(2+t)^{|N\setminus N'|}
 \sum_{Z\subseteq N'}\ \sum_{J\subseteq[r]}(-1)^{r-|J|}
 \Phi_{N'\setminus Z}(N_j\setminus Z:j\in J).
\]

\begin{theorem}[Layered factorization]\label{thm:ss-layered}
For a layered poset as above,
\[
 \mathcal M_C(Y)=\Lambda(N_1^-,\ldots,N_r^-;P^-)\cdot
 \Lambda(N_1^+,\ldots,N_r^+;P^+).
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:ss-identity},
$\mathcal M_C(Y)=\sum_E\Delta_E(\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r)$.

\emph{Faces that contribute.} Suppose $x_l+y_u=1$ on $E$, where
$l\in N_i^-$ and $u\in N_i^+$. For $l'\in N_i^-$ and $u'\in N_i^+$ the
inequalities $x_{l'}+y_u\leq1$ and $x_l+y_{u'}\leq1$ give
$x_{l'}\leq x_l$ and $y_{u'}\leq y_u$ on $E$. So $L_i=x_l$, one of its
pieces, on $E$; by Lemma~\ref{lem:ss-affine-face}(1), $\SSS_i$ is trivial
on $E$, and $\Delta_E=0$ by Lemma~\ref{lem:ss-collapse}(1). If $x_l=1$ on
$E$ for some $l\in N_i^-$, then $y_u=0$ and so $x_l+y_u=1$ on $E$
for $u\in N_i^+$; the same holds if $y_u=1$ on $E$ for some
$u\in N_i^+$. The remaining faces are the faces
$E=E(Z,\varepsilon,Z',\varepsilon')$, where $Z\subseteq\bigcup_iN_i^-$ is
the set of non-free $l$ with $x_l=0$ on $E$, $\varepsilon$ assigns to each free $l$ one of the states $0$, $1$ or open, and $Z'$ and $\varepsilon'$ are the same data for $P^+$. On such a face every other coordinate is nonconstant; we call these coordinates \emph{moving}. No inequality $x_l+y_u\leq1$ is tight on $E$. Each such choice is realized by exactly
one face: the point with value $1/4$ in every moving coordinate lies in
its relative interior.

\emph{Cells.} Fix such a face $E$, let $W^-=\bigcup_iN_i^-\setminus Z$
and $W^+=\bigcup_iN_i^+\setminus Z'$, and let $o_E$ be the number of open
free coordinates. On $E$ all coordinates are nonnegative and $x_l=0$ for
$l\in Z$, so $L_i=\max(x_l:l\in N_i^-\setminus Z)$ there, and $L_i=0$
if $N_i^-\subseteq Z$; likewise for $U_i$. Hence on $E$ each $\SSS_i$ is
the pullback of the fan of $\max_{l\in N_i^-\setminus Z}x_l$ on
$\RR^{W^-}$, and each $\TT_i$ the pullback of a fan on $\RR^{W^+}$. The
cones of these fans and of their common refinements are invariant under
adding multiples of $(1,\ldots,1)$ and under positive scaling, so every
such cone meets $(0,1/2)^{W^\pm}$ in its relative interior. A point of
$\aff(E)$ whose moving coordinates lie in $(0,1/2)$ lies in $\relint(E)$,
since then every sum $x_l+y_u$ is less than $1$. (The set $\relint(E)$
itself is not a product of an $x$-part and a $y$-part.) Choosing the two
parts of a point in this way shows that, for $J,J'\subseteq[r]$, the
cells of $\SSS_J\vee\TT_{J'}$ with carrier $E$ are the sets
$(\sigma\times\tau\times\RR^{o_E})\cap E$, one for each cone $\sigma$ of
the refinement on $\RR^{W^-}$ and each cone $\tau$ of the refinement on
$\RR^{W^+}$, of dimension $\dim\sigma+\dim\tau+o_E$. So their polynomial
is $t^{o_E}\Phi_{W^-}(N_j^-\setminus Z:j\in J)\,
\Phi_{W^+}(N_j^+\setminus Z':j\in J')$.

\emph{Factorization.} The sign of the subfamily
$\{\SSS_j:j\in J\}\cup\{\TT_j:j\in J'\}$ in $\Delta$ is
$(-1)^{r-|J|}(-1)^{r-|J'|}$. So $\Delta_E$ is $t^{o_E}$ times the
product of the alternating sums over $J$ and over $J'$. The data
$(Z,\varepsilon)$ and $(Z',\varepsilon')$ are chosen independently, and
each free coordinate contributes $1+1+t$ for its three states. Summing
over the faces gives the product of the lower polynomials of the two families.
\end{proof}

\begin{corollary}[Equal or disjoint neighbourhoods]\label{cor:ss-layered-formula}
In the layered setting, suppose that any two of the sets $N_i^-$ are
equal or disjoint, and likewise any two of the sets $N_i^+$. Let $k$ be
the number of distinct sets among all $N_i^-$ and $N_i^+$, and $f$ the
number of free elements. Then
\[
 \mathcal M_C(Y)=(-1)^k(2+t)^f\prod_D H_{|D|}(t),\qquad
 H_s(t)=t\sum_{j=2}^s\binom sj h_j(t),
\]
the product over the $k$ distinct sets, where
$h_j(t)=(1+t)^j-t^j-t^{j-1}=(1+t)\bigl((1+t)^{j-1}-t^{j-1}\bigr)$ for
$j\geq2$. In closed form, $H_s(t)=t(2+t)^s-(1+t)^{s+1}+1$.
Every $H_s$ with $s\geq2$ is a nonzero element of $t(1+t)\mathbb Z_{\geq0}[t]$,
and $H_1=0$. For example $H_2=t(1+t)$, $H_3=2t(1+t)(2+t)$ and
$H_4=t(1+t)(11+11t+3t^2)$.
\end{corollary}
\begin{proof}
Consider the lower polynomial; the upper one is treated in the same way. For fixed
$Z$, equal sets give equal fans, and Lemma~\ref{lem:ss-collapse}(2),
which uses only the equality of the complexes, reduces the alternating
sum over $J$ to the $k^-$ distinct lower sets, with sign
$(-1)^{r-k^-}$. Distinct sets are disjoint, so their fans live on
disjoint blocks of coordinates, the refinement for a subfamily is a
product, and the alternating sum is the product over the distinct sets
$D$ of $\Phi_{D\setminus Z}(D\setminus Z)-t^{|D\setminus Z|}$. The sum
over $Z$ factors over the blocks as well. The cones of the fan of
$\max(x_1,\ldots,x_j)$ correspond to the nonempty argmax sets $I$, of
dimension $j-|I|+1$. So for $j\geq2$ the factor is
$t((1+t)^j-t^j)-t^j=t\,h_j$; for $j\leq1$ the fan is trivial and the
factor is $0$. Summing over $Z\cap D$ gives $H_{|D|}$. The two signs
multiply to $(-1)^{2r-k}=(-1)^k$. Positivity holds because
$(1+t)^{j-1}-t^{j-1}$ is a nonzero element of $\mathbb Z_{\geq0}[t]$ for
$j\geq2$. For the closed form, the binomial theorem gives
$\sum_{j=0}^s\binom sj\bigl((1+t)^j-t^j-t^{j-1}\bigr)=(2+t)^s-(1+t)^s-(1+t)^s/t$,
where the terms $j=0$ and $j=1$ are $-1/t$ and $0$; removing the term
$j=0$ and multiplying by $t$ gives $H_s(t)=t(2+t)^s-(1+t)^{s+1}+1$.
\end{proof}

The hypothesis of Corollary~\ref{cor:ss-layered-formula} implies (PC):
$\Gamma$ has no edges, every element of $P^\circ$ is its own component,
and distinct neighbourhoods are disjoint. So the corollary is a special case of Theorem~\ref{thm:ss-sign}, with the exact value added; a set with one element
gives an affine envelope and $H_1=0$. Equality holds in
Corollary~\ref{cor:ss-binomial} when $f=0$ and all distinct sets have two
elements, with $\rho=k=\dim B/2$.

A family of finite sets (an indexed family; repeated members are
separate vertices) is \emph{Berge-acyclic} if its incidence graph,
the bipartite graph joining each element to the members containing it,
is a forest. In a Berge-acyclic family, two distinct members share at most one element, and
choosing one subset of each member gives again a Berge-acyclic family,
since its incidence graph is a subgraph.

\begin{lemma}[Cut spaces]\label{lem:ss-cut-spaces}
Let $I_1,\ldots,I_k$ be nonempty subsets of a finite set $W$, and let
$K_j\subseteq(\RR^W)^*$ be spanned by the forms $x_a-x_b$ with
$a,b\in I_j$. Then the sum $K_1+\cdots+K_k$ is direct if and only if the
family $I_1,\ldots,I_k$ is Berge-acyclic.
\end{lemma}
\begin{proof}
Here $\dim K_j=|I_j|-1$. Let $W_0=\bigcup_jI_j$, and let $\omega$ be the
number of components of the graph on $W_0$ joining $a$ and $b$ when they
lie in a common $I_j$; it has the same components as the incidence graph.
The sum $\sum_jK_j$ is spanned by the forms $x_a-x_b$ over the edges of
this graph, so its dimension is $|W_0|-\omega$. The incidence graph has
$|W_0|+k$ vertices, $\sum_j|I_j|$ edges and $\omega$ components, so it is
a forest exactly when $\sum_j(|I_j|-1)=|W_0|-\omega$, that is, when the
sum is direct.
\end{proof}
In the language of hypergraphic polytopes, Lemma~\ref{lem:ss-cut-spaces}
says that the Minkowski sum of the simplices
$\operatorname{conv}\{e_a:a\in I_j\}$ has dimension $\sum_j(|I_j|-1)$ exactly when the family is Berge-acyclic; for
such a family the sum is the product of the simplices \cite[Section 2.5]{BBM}, using the edge ordering of \cite[Lemma 3]{TaylorHypertrees}.

\begin{theorem}[Hyperforest sign rule]\label{thm:ss-hyperforest}
In the layered setting, suppose that the distinct sets among
$N_1^-,\ldots,N_r^-$ form a Berge-acyclic family, and so do the distinct
sets among $N_1^+,\ldots,N_r^+$. Let $k$ be the number of distinct sets
among all of them, and $f$ the number of free elements. Then
\[
 (-1)^k\mathcal M_C(Y)\in(2+t)^f(1+t)^k\mathbb Z_{\geq0}[t].
\]
\end{theorem}
\begin{proof}
Consider the lower polynomial, with $k^-$ distinct sets and $f^-$ free
elements of $P^-$; the upper one is treated in the same way. Fix $Z$ and put
$W=\bigcup_iN_i^-\setminus Z$. If some $N_i^-\setminus Z$ has at most one
element, its fan is trivial and the inner sum vanishes by
Lemma~\ref{lem:ss-collapse}(1); this covers a distinct set with one
element, for which $\mathcal M_C(Y)=0$. Otherwise, if
$N_i^-\setminus Z=N_j^-\setminus Z$, the two sets share at least two
elements, so $N_i^-=N_j^-$. Fans of maxima over sets with at least two
elements coincide exactly when the sets do, so
Lemma~\ref{lem:ss-collapse}(2) applies exactly $r-k^-$ times and turns the inner sum into $(-1)^{r-k^-}$ times the value of $\Delta$ on the fans of $\max_{b\in D\setminus Z}x_b$ over the $k^-$ distinct sets $D$. At a
point $v\in\RR^W$, the minimal cone of such a fan containing $v$ is the
cone of the argmax set $I=\operatorname{argmax}_{D\setminus Z}v$, which
contains $v$ in its relative interior; its conormal space is spanned by
the forms $x_a-x_b$ with $a,b\in I$. These sets $I$ are subsets of the
members of a Berge-acyclic family, so by Lemma~\ref{lem:ss-cut-spaces}
the conormal spaces form a direct sum. Thus the fans are mutually
transverse relative to the only face of $\RR^W$, namely $\RR^W$ itself,
where the empty refinement is the single cell $\RR^W$. By
Corollary~\ref{A-cor:polyhedral-multi-quotient}, which requires neither
boundedness nor pointedness, this $\Delta$ lies in
$(1+t)^{k^-}\mathbb Z_{\geq0}[t]$. Summing over $Z$ gives
$(-1)^{r-k^-}\Lambda(N_1^-,\ldots,N_r^-;P^-)\in
(2+t)^{f^-}(1+t)^{k^-}\mathbb Z_{\geq0}[t]$. By Theorem~\ref{thm:ss-layered}, $\mathcal M_C(Y)$ is the product of the two factors, and $(-1)^{r-k^-}(-1)^{r-k^+}=(-1)^k$.
\end{proof}

The proof of Theorem~\ref{thm:ss-hyperforest} can be made exact. For
$s\geq2$ let $h_s$ be as in Corollary~\ref{cor:ss-layered-formula}, and
put $h_0=h_1=0$.

\begin{proposition}[Exact value for Berge-acyclic families]\label{prop:ss-hyperforest-exact}
Let $N_1,\ldots,N_r$ be subsets of a finite set $N$ with union $N'$, and
suppose that the distinct sets $D_1,\ldots,D_k$ among them form a
Berge-acyclic family. For $Z\subseteq N'$ let $\omega(Z)$ be the number of
components of the graph on $N'\setminus Z$ joining $a$ and $b$ when they
lie in a common set $D_j\setminus Z$. Then
\[
 \Lambda(N_1,\ldots,N_r;N)=(-1)^{r-k}(2+t)^{|N\setminus N'|}
 \sum_{Z\subseteq N'}t^{\omega(Z)}\prod_{j=1}^kh_{|D_j\setminus Z|}.
\]
\end{proposition}
\begin{proof}
Fix $Z$ and put $W=N'\setminus Z$ and $s_j=|D_j\setminus Z|$. If some
$s_j\leq1$, the inner sum of $\Lambda$ and the term of $Z$ both vanish,
as in the proof of Theorem~\ref{thm:ss-hyperforest}. Otherwise, as
there, the inner sum is $(-1)^{r-k}\Delta$ of the fans of the maxima
over the sets $D_j\setminus Z$, which are distinct and form a
Berge-acyclic family. By Lemma~\ref{lem:ss-cut-spaces} the map
$\rho\colon\RR^W\to\prod_j\RR^{D_j\setminus Z}/\RR(1,\ldots,1)$, given by
restriction, is onto, since its dual map is the sum map of the spaces
$K_j$. For $\varnothing\neq I\subseteq D\subseteq W$, the cone of the fan
of $\max_{b\in D}x_b$ with argmax set $I$ has the relative interior
$\{x:\operatorname{argmax}_Dx=I\}$, whose image in
$\RR^D/\RR(1,\ldots,1)$ is a relatively open cone of dimension
$|D|-|I|$. Hence, for $J\subseteq[k]$ and nonempty sets
$I_j\subseteq D_j\setminus Z$ $(j\in J)$, the set of $x$ with
$\operatorname{argmax}_{D_j\setminus Z}x=I_j$ for all $j\in J$ is the
preimage of a product: it is nonempty, relatively open, of dimension
$|W|-\sum_{j\in J}(|I_j|-1)$, and its closure is a cone of the
refinement; every cone arises once. So
$\Phi_W(D_j\setminus Z:j\in J)=t^{|W|}\prod_{j\in J}a_j$ with
$a_j=\sum_{\varnothing\neq I\subseteq D_j\setminus Z}t^{1-|I|}$, and
\[
 \Delta=t^{|W|}\prod_{j=1}^k(a_j-1),\qquad
 a_j-1=t^{1-s_j}\bigl((1+t)^{s_j}-t^{s_j}\bigr)-1=t^{1-s_j}h_{s_j}.
\]
Finally $|W|-\sum_j(s_j-1)=\omega(Z)$, by the proof of
Lemma~\ref{lem:ss-cut-spaces}.
\end{proof}

Each $h_s$ with $s\geq2$ is $1+t$ times a nonzero polynomial with
nonnegative coefficients, so Proposition~\ref{prop:ss-hyperforest-exact}
gives Theorem~\ref{thm:ss-hyperforest} again, without
Corollary~\ref{A-cor:polyhedral-multi-quotient}, and with
Theorem~\ref{thm:ss-layered} the exact value of $\mathcal M_C(Y)$. For disjoint sets, $\omega(Z)=k$ whenever the term is nonzero, the sum over $Z$
factors, and Corollary~\ref{cor:ss-layered-formula} follows. For pairs forming a forest, only $Z=\varnothing$ contributes, which gives the
forest case of Theorem~\ref{thm:ss-graphs}. Since $h_s(0)=1$ for
$s\geq2$, and $\omega(Z)\geq\omega(\varnothing)$ for every nonzero term, the lowest term of $(-1)^k\mathcal M_C(Y)$ has degree equal to the total number of components of the two families, if every distinct set has at least two elements. Indeed, $\omega(Z)\geq\omega(\varnothing)$, since each component of the family keeps a reduced member, and a reduced member lies in one component. The power of $1+t$ can exceed the number of distinct sets. For the lower sets $\{c_1,c_2,c_3\}$ and $\{c_3,c_4,c_5\}$, the set $Z=\varnothing$, the four sets $Z=\{c_i\}$ with $i\neq3$, the four sets $Z=\{c_i,c_j\}$ with $i\leq2<j$ and $j\neq3$, and the set $Z=\{c_3\}$ give $t\,h_3^2+4t\,h_2h_3+4t\,h_2^2+t^2h_2^2=t(1+t)^3(4t+9)$. With one common upper pair, $\mathcal M_C(Y)=-t^2(1+t)^4(4t+9)$, while $k=3$.

Theorem~\ref{thm:ss-hyperforest} needs no transversality of the
envelopes on the faces of $B$: by the proof of
Theorem~\ref{thm:ss-layered}, on every face that contributes, the
envelope subdivisions are pullbacks of the fans in the proof of
Theorem~\ref{thm:ss-hyperforest}. For example, the
neighbourhoods $\{c_1,c_2\}$, $\{c_2,c_3\}$ below and $\{d_1,d_2\}$,
$\{d_2,d_3\}$ above are Berge-acyclic, (PC) fails, and
Theorem~\ref{thm:ss-layered} gives $\mathcal M_C(Y)=t^2(1+t)^4$ with
$k=4$: on each side only $Z=\varnothing$ contributes, and the two walls
give $(4t^3+4t^2+t)-2(2t^3+t^2)+t^3=t(1+t)^2$. When a family contains a
Berge cycle, the conclusion can fail: see Example~\ref{ex:ss-mixed},
whose lower sets share two elements. For three switches whose lower
neighbourhoods are the edges of a triangle and whose upper
neighbourhoods are one common pair, with $P^-=\{c_1,c_2,c_3\}$ and
$P^+=\{d_1,d_2\}$, Theorem~\ref{thm:ss-layered} gives
$\mathcal M_C(Y)=-t^2(1+t)^2(2+t)$, although $k=4$: the upper factor is
$t(1+t)$, and the lower factor uses only $Z=\varnothing$ and the braid fan on $\RR^3$, which give $(6t^3+6t^2+t)-3(4t^3+4t^2+t)+3(2t^3+t^2)-t^3=-t(1+t)(2+t)$.
The next theorem explains this value.

For a finite multigraph $G$ (loops and parallel edges allowed), let
$c(G)$ be its number of components and $\beta(G)=|E(G)|-|V(G)|+c(G)$ its
cycle rank. For a finite graph $G$ without loops or multiple edges, let
$T_G$ be its Tutte polynomial and $\chi_G$ its chromatic polynomial, and for
$A\subseteq E(G)$ let $c(A)$ be the number of components of the spanning
subgraph $(V(G),A)$. We use the subset expansion
$T_G(x,y)=\sum_{A\subseteq E(G)}(x-1)^{c(A)-c(G)}(y-1)^{|A|-|V(G)|+c(A)}$
and the relation $\chi_G(q)=(-1)^{|V(G)|-c(G)}q^{c(G)}T_G(1-q,0)$
\cite{BrylawskiOxley}; thus $t^{c(G)}T_G(1+t,0)=(-1)^{|V(G)|}\chi_G(-t)$.

\begin{theorem}[Two-element neighbourhoods]\label{thm:ss-graphs}
In the layered setting, suppose that every $N_i^-$ and every $N_i^+$ has
two elements. Let $G^-$ be the graph on $\bigcup_iN_i^-$ whose edges are
the distinct sets $N_i^-$, define $G^+$ likewise, and let $k$ be the
total number of edges and $f$ the number of free elements. Then
\begin{align*}
 \mathcal M_C(Y)&=(-1)^{k+\beta(G^-)+\beta(G^+)}(2+t)^f\,
 t^{c(G^-)+c(G^+)}\,T_{G^-}(1+t,0)\,T_{G^+}(1+t,0)\\
 &=(-1)^{c(G^-)+c(G^+)}(2+t)^f\chi_{G^-}(-t)\,\chi_{G^+}(-t).
\end{align*}
In particular $\mathcal M_C(Y)\neq0$, all its nonzero coefficients have
the sign $(-1)^{k+\beta(G^-)+\beta(G^+)}$, and
$(-1)^k\mathcal M_C(Y)\in(1+t)^k\mathbb Z_{\geq0}[t]$ holds if and only
if $G^-$ and $G^+$ are forests.
\end{theorem}
Distinct pairs give distinct nontrivial subdivisions of $B$, with the
walls $x_a=x_b$ and $y_a=y_b$, so $k$ is also the number of distinct
envelope subdivisions, as in Theorem~\ref{thm:ss-sign}.
\begin{proof}
Consider the lower polynomial. Write $G=G^-$, $V=V(G)$ and $k^-=|E(G)|$. Every element of $V$ lies in a pair, so a nonempty $Z$ meets a
pair, whose fan becomes trivial; by Lemma~\ref{lem:ss-collapse}(1) only
$Z=\varnothing$ contributes, and Lemma~\ref{lem:ss-collapse}(2) removes
the repeated pairs with the sign $(-1)^{r-k^-}$. The fan of
$\max(x_a,x_b)$ is the hyperplane $x_a=x_b$ with its two half-spaces, so
for $J\subseteq E(G)$ the refinement is the graphic arrangement of $J$ in
$\RR^V$, and the face of a point $x$ is fixed by the signs of $x_a-x_b$,
$ab\in J$. The components of the graph on $V$ formed by the edges $ab\in J$ with $x_a=x_b$ are the parts of a partition $\pi$ of $V$; the
other edges of $J$ join different parts and are oriented from the
smaller to the larger value, acyclically. The face determines $\pi$ and
this orientation. Conversely, every partition $\pi$ of $V$ into parts
connected by edges of $J$, with an acyclic orientation of the
multigraph $J/\pi$ on the parts formed by the edges of $J$ between
different parts, arises from exactly one open cone, of dimension
$|\pi|$; two parts not joined by an edge of $J$ may take equal values.
(Multigraphs may have loops and parallel edges; a loop admits no
acyclic orientation, and parallel edges must be oriented alike.)
Splitting $J$ into its edges inside and between the parts gives
\[
 \sum_{J\subseteq E(G)}(-1)^{|E(G)|-|J|}\Phi_V(J)
 =\sum_\pi t^{|\pi|}\prod_{D\in\pi}\operatorname{cs}(G[D])\cdot\operatorname{ac}^\pm(G/\pi),
\]
the sum over the partitions $\pi$ of $V$ into parts $D$ with $G[D]$
connected, with $G/\pi$ formed like $J/\pi$, where
\[
 \operatorname{cs}(H)=\sum_A(-1)^{|E(H)|-|A|},\qquad
 \operatorname{ac}^\pm(H)=\sum_{A\subseteq E(H)}(-1)^{|E(H)|-|A|}\operatorname{ac}(V(H),A);
\]
the first sum is over the edge sets $A$ of the connected spanning
subgraphs of $H$, and $\operatorname{ac}$ is the number of acyclic orientations. For a
non-loop edge $e$,
deletion and contraction give
$\operatorname{ac}(H)=\operatorname{ac}(H-e)+\operatorname{ac}(H/e)$, where $H/e$ keeps
all edges other than $e$; hence
$\operatorname{ac}^\pm(H)=\operatorname{ac}^\pm(H/e)$; a loop reverses the sign. Contracting a
spanning forest therefore gives $\operatorname{ac}^\pm(H)=(-1)^{\beta(H)}$. (Equivalently, this
inverts Stanley's formula $\operatorname{ac}(H)=(-1)^{|V(H)|}\chi_H(-1)$
\cite{StanleyAcyclic}, written with Whitney's expansion of $\chi_H$
\cite{Whitney}; for arrangements, compare Zaslavsky's count of regions
\cite{Zaslavsky}.) Moreover
$\operatorname{cs}(G[D])=(-1)^{\beta(G[D])}\sum_A(-1)^{|A|-|D|+1}$, and
$\sum_D\beta(G[D])+\beta(G/\pi)=\beta(G)$. A partition $\pi$ together
with connected spanning edge sets of the $G[D]$ is the same as one set
$A\subseteq E(G)$, with $\pi$ the components of $(V,A)$. So the sum equals
\[
 (-1)^{\beta(G)}\sum_{A\subseteq E(G)}t^{c(A)}(-1)^{|A|-|V|+c(A)}
 =(-1)^{\beta(G)}t^{c(G)}T_G(1+t,0), \] and the lower polynomial is
$(-1)^{r-k^-+\beta(G)}(2+t)^{f^-}t^{c(G)}T_G(1+t,0)$, with $f^-$ the
number of free elements of $P^-$, and
Theorem~\ref{thm:ss-layered} gives the first formula. The second
follows from $t^{c(G)}T_G(1+t,0)=(-1)^{|V(G)|}\chi_G(-t)$ and
$|E(G)|+\beta(G)+|V(G)|\equiv c(G)\pmod2$.

The polynomial $T_G(x,0)$ has nonnegative coefficients and degree
$|V(G)|-c(G)=|E(G)|-\beta(G)$, with leading coefficient $1$ (the term
$A=\varnothing$); this gives $\mathcal M_C(Y)\neq0$ and the sign. For a
forest, $T_G=x^{|E(G)|}$; so if both graphs are forests, then
$(-1)^k\mathcal M_C(Y)=(2+t)^ft^{c(G^-)+c(G^+)}(1+t)^k$. If
$\beta(G^-)+\beta(G^+)\geq1$ and
$(1+t)^k$ divided $\mathcal M_C(Y)$, then, as $1+t$ is prime to $t$
and to $2+t$, the power $(1+t)^k$ would divide $T_{G^-}(1+t,0)\,T_{G^+}(1+t,0)$, a
nonzero polynomial of degree $k-\beta(G^-)-\beta(G^+)<k$.
\end{proof}

The alternating sum over $J$ in this proof is the graphic case of
Remark~\ref{A-rem:arrangement-tutte}, which gives
$(-1)^{m-\operatorname{rk}}t^{\,d-\operatorname{rk}}T(1+t,0)$ for $m$ linear
hyperplanes of $\RR^d$, where $\operatorname{rk}$ is the rank of their normal
vectors and $T$ the Tutte polynomial of their matroid; here $m=|E(G)|$,
$d=|V(G)|$ and $\operatorname{rk}=|V(G)|-c(G)$.
The constant term $T_G(1,0)$ of $T_G(1+t,0)$ is the product, over the components of
$G$, of the numbers of acyclic orientations with a unique source at a
fixed vertex \cite[Theorem 7.3]{GreeneZaslavsky}; so the lowest term of
$\mathcal M_C(Y)$ is
$\pm2^fT_{G^-}(1,0)\,T_{G^+}(1,0)\,t^{c(G^-)+c(G^+)}$. For the triangle
above, $T_{K_3}(x,0)=x^2+x$ gives the lower factor $-t(1+t)(2+t)$ again.
A $4$-cycle below and one common pair above, with no free elements, give
$T_{C_4}(x,0)=x^3+x^2+x$ and
$\mathcal M_C(Y)=t^2(1+t)^2(t^2+3t+3)$, whereas $k=5$.

For a hypergraph $\mathcal H$ on a finite set $V$, that is, a family of
subsets of $V$ (its edges; repetitions allowed), let $\chi_{\mathcal H}(\nu)$
be the number of maps $V\to\{1,\ldots,\nu\}$ under which no edge is
monochromatic. By inclusion--exclusion,
$\chi_{\mathcal H}(\nu)=\sum_J(-1)^{|J|}\nu^{c(J)}$, the sum over the
subfamilies $J$ of edges, where $c(J)$ is the number of components of the
graph on $V$ that joins two elements lying in a common edge of $J$; so
$\chi_{\mathcal H}$ is a polynomial. An edge with one element gives
$\chi_{\mathcal H}=0$, and an edge that contains another edge, or repeats
it, can be omitted.

\begin{theorem}[Chromatic form of the lower polynomial]\label{thm:ss-chromatic}
Let $N_1,\ldots,N_r$ be nonempty subsets of a finite set $N$, with union
$N'$. For $x\in\RR^{N'}_{\geq0}$ let $Z(x)=\{a:x_a=0\}$ and
$I_j(x)=\operatorname{argmax}_{b\in N_j}x_b$. The nonempty sets
\[
 \sigma=\{x\in\RR^{N'}_{\geq0}:Z(x)=Z,\ I_j(x)=I_j\text{ for }j\in[r]\}
\]
are relatively open convex cones. Call $\sigma$ \emph{nonvanishing} if no
$N_j$ lies in $Z$, that is, if no $\max_{b\in N_j}x_b$ vanishes on $\sigma$, and let $\mathcal H_\sigma$ be the hypergraph on $N'\setminus Z$
with the edges $I_1,\ldots,I_r$. Then
\[
 \Lambda(N_1,\ldots,N_r;N)=(-1)^r(2+t)^{|N\setminus N'|}
 \sum_\sigma(-1)^{\dim\sigma}\chi_{\mathcal H_\sigma}(-t),
\]
the sum over the nonvanishing cones $\sigma$.
\end{theorem}
\begin{proof}
For $J\subseteq[r]$ let $\mathcal O_J$ be the
partition of $\RR^{N'}_{\geq0}$ into the nonempty sets
$\{x\in\RR^{N'}_{\geq0}:Z(x)=Z,\ I_j(x)=I_j\text{ for }j\in J\}$, which are relatively
open convex cones. On the relatively open face
$\{x_a=0\text{ for }a\in Z,\ x_a>0\text{ for }a\notin Z\}$ of $\RR^{N'}_{\geq0}$ we have
$\max_{b\in N_j}x_b=\max_{b\in N_j\setminus Z}x_b$ if
$N_j\not\subseteq Z$, and $\max_{b\in N_j}x_b=0$ otherwise. Every cone of
the common refinement of the fans of $\max_{b\in N_j\setminus Z}x_b$,
$j\in J$, on $\RR^{N'\setminus Z}$ is invariant under adding multiples
of $(1,\ldots,1)$, so it meets the open positive orthant in its relative
interior, with the same dimension. Hence the cells of $\mathcal O_J$ in
this face correspond one to one, with the same dimensions, to these
cones, and
\begin{gather*}
 F_J(t):=\sum_{\sigma\in\mathcal O_J}t^{\dim\sigma}
 =\sum_{Z\subseteq N'}\Phi_{N'\setminus Z}(N_j\setminus Z:j\in J),\\
 \Lambda(N_1,\ldots,N_r;N)=(2+t)^{|N\setminus N'|}
 \sum_{J\subseteq[r]}(-1)^{r-|J|}F_J(t).
\end{gather*}
The \emph{braid cells} of $\RR^{N'}_{\geq0}$, the sets of points with a given zero set
and a given weak order of the remaining coordinates, partition $\RR^{N'}_{\geq0}$. Each
cell of $\mathcal O_J$ is a union of braid cells, since $Z(x)$ and the
sets $I_j(x)$ are read off from the weak order. A relatively open
polyhedral cone of dimension $d$ is homeomorphic to $\RR^d$, so its
Euler characteristic with compact supports is $(-1)^d$, and this
characteristic is additive over finite partitions into such cones (it is
the o-minimal Euler characteristic, which is additive over finite
partitions into definable sets \cite{vandenDries}). So
$\sum_{\beta\subseteq\sigma}(-1)^{\dim\beta}=(-1)^{\dim\sigma}$ for
$\sigma\in\mathcal O_J$, the sum over the braid cells $\beta$ in
$\sigma$, and
\[
 F_J(t)=\sum_\beta(-1)^{\dim\beta}(-t)^{\dim\sigma_J(\beta)},
\]
where $\sigma_J(\beta)$ is the cell of $\mathcal O_J$ that contains
$\beta$. Let $\beta$ have the zero set $Z$ and the argmax sets $I_j$. The
cell $\sigma_J(\beta)$ is cut out of the linear space
$\{x_a=0\text{ for }a\in Z,\ x_a=x_b\text{ for }a,b\in I_j,\ j\in J\}$ by
strict inequalities and contains $\beta$, so its dimension is the number
$c_J(\beta)$ of components of the graph on $N'\setminus Z$ that joins
$a$ and $b$ when $a,b\in I_j$ for some $j\in J$ with $N_j\not\subseteq Z$
(compare Lemma~\ref{lem:ss-cut-spaces}). If some $N_j$ lies in $Z$, then
$c_J(\beta)$ does not depend on whether $j\in J$, and
$\sum_J(-1)^{r-|J|}(-t)^{c_J(\beta)}=0$. Otherwise this sum is
$(-1)^r\chi_{\mathcal H_\beta}(-t)$ by the inclusion--exclusion formula for
$\chi$, where $\mathcal H_\beta$ has the edges $I_1,\ldots,I_r$. Finally, $Z$ and
the sets $I_j$, $j\in[r]$, are constant on each cell $\sigma$ of
$\mathcal O_{[r]}$; grouping the braid cells by these cells and using the
Euler characteristic once more proves the theorem.
\end{proof}

For two-element sets, a nonvanishing cone with $\chi_{\mathcal H_\sigma}\neq0$ has
$x_a=x_b>0$ for every pair $\{a,b\}$, so there is exactly one, the set of
positive $x$ that are constant on the components of $G^-$, and
Theorem~\ref{thm:ss-chromatic} gives the lower factor
$(-1)^{r+c(G^-)}(2+t)^{f^-}\chi_{G^-}(-t)$ of
Theorem~\ref{thm:ss-graphs}, with $f^-$ the number of free elements of
$P^-$. For a Berge-acyclic family with $k^-$ distinct sets, the distinct edges of each $\mathcal H_\sigma$ with $\chi_{\mathcal H_\sigma}\neq0$ are $k^-$ sets, one inside each distinct $N_j$, and they again form a Berge-acyclic family; repeated edges do not change $\chi$. For such a hypergraph, $\chi_{\mathcal H}(\nu)=\nu^{\omega}\prod_e\bigl(\nu^{|e|-1}-1\bigr)$, where the product is over the distinct edges and $\omega$ is the number of components, isolated vertices included. This follows by removing, one at a time, an edge that meets the other edges in at most one vertex. Since $\nu-1$ divides $\nu^{s-1}-1$, every
term of Theorem~\ref{thm:ss-chromatic} is divisible by $(1+t)^{k^-}$:
this is the divisibility in Theorem~\ref{thm:ss-hyperforest}, term by
term; compare Proposition~\ref{prop:ss-hyperforest-exact}.

\begin{example}[Berge cycles that keep the sign rule]\label{ex:ss-not-necessary}
Take three switches with one common upper pair $P^+=\{d_1,d_2\}$, so that
$\Lambda(N_1^+,N_2^+,N_3^+;P^+)=(-1)^{3-1}H_2=t(1+t)$ (see the proof of
Corollary~\ref{cor:ss-layered-formula}),
and write the lower elements as $1,2,\ldots$; $P^-$ is the union of the
lower sets, so there are no free elements. In
Theorem~\ref{thm:ss-chromatic} only nonvanishing cones with
$|I_j|\geq2$ for all $j$ contribute.
\begin{enumerate}
\item[(a)] Lower sets $\{1,2\}$, $\{1,2,3\}$, $\{3,4\}$, not
Berge-acyclic. A contributing cone has $x_1=x_2=\alpha>0$ and
$x_3=x_4=\mu>0$, and $\{1,2,3\}$ has at least two elements at its
maximum, so $\alpha\geq\mu$. There are two such cones, $\alpha>\mu$
of dimension $2$ and $\alpha=\mu$ of dimension $1$. In both, the edge
$I_2$ contains $\{1,2\}$, so $\chi_{\mathcal H_\sigma}(-t)=t^2(1+t)^2$, and the two
terms cancel: $\Lambda(N_1^-,N_2^-,N_3^-;P^-)=0$, hence
$\mathcal M_C(Y)=0$.
\item[(b)] Lower sets $\{1,2\}$, $\{1,2,3,4\}$, $\{3,5\}$, not
Berge-acyclic. A contributing cone has $x_1=x_2=\alpha>0$,
$x_3=x_5=\mu>0$ and $x_4=\delta\geq0$, and $\{1,2,3,4\}$ has at least
two elements at its maximum: either $\alpha=\max(\alpha,\mu,\delta)$,
or $\mu=\delta>\alpha$. In the first case $I_2$ contains $\{1,2\}$, and
$\chi_{\mathcal H_\sigma}(-t)$ is $-t^3(1+t)^2$ if $\delta>0$ and $t^2(1+t)^2$ if
$\delta=0$. There are six such cones: $I_2=\{1,2\}$ with $\delta>0$ (dimension
$3$) or $\delta=0$ (dimension $2$), $I_2=\{1,2,3\}$ with $\delta>0$
(dimension $2$) or $\delta=0$ (dimension $1$), $I_2=\{1,2,4\}$ (dimension
$2$) and $I_2=\{1,2,3,4\}$ (dimension $1$). Their terms $(-1)^{\dim\sigma}\chi_{\mathcal H_\sigma}(-t)$ add up to
$t^3(1+t)^2(1-1-1+1)+t^2(1+t)^2(1-1)=0$. In the second case there is one
cone, $x_3=x_4=x_5>x_1=x_2>0$, of dimension $2$, with the edges
$\{1,2\}$, $\{3,4\}$, $\{3,5\}$ and $\chi_{\mathcal H_\sigma}(-t)=-t^2(1+t)^3$. So
$\Lambda(N_1^-,N_2^-,N_3^-;P^-)=(-1)^3\bigl(-t^2(1+t)^3\bigr)=t^2(1+t)^3$
and $\mathcal M_C(Y)=t^3(1+t)^4$, with $k=4$: the conclusion of
Theorem~\ref{thm:ss-hyperforest} holds.
\end{enumerate}
So Berge-acyclicity is not necessary in
Theorem~\ref{thm:ss-hyperforest} once neighbourhoods may have three or
more elements, even when $\mathcal M_C(Y)\neq0$, as part~(b) shows.
\end{example}

\begin{example}[Common lower and upper neighbourhoods]\label{ex:ss-common}
Let $c_1,c_2<q_1,q_2<d_1,d_2$, with $C=\{c_1,c_2,d_1,d_2\}$ and
$Y=\{q_1,q_2\}$. Here $\SSS_1=\SSS_2$, $\TT_1=\TT_2$, $k=2$, and
Corollary~\ref{cor:ss-layered-formula} gives
$\mathcal M_C(Y)=H_2^2=t^2(1+t)^2$. Thus the mixed differences of $f_2$,
$f_3$, $f_4$ are $1$, $2$, $1$.
\end{example}

\begin{example}[A negative mixed difference]\label{ex:ss-negative}
Let $c_1,c_2<q_1$ and $c_3,c_4<q_2$, and let $q_1,q_2<d_1,d_2$, with all
$c_i,d_j$ in $C$. Here $\TT_1=\TT_2$ and $k=3$, so
\[
 \mathcal M_C(Y)=-H_2^3=-t^3(1+t)^3:
\]
the mixed differences of $f_3,\ldots,f_6$ are $-1,-3,-3,-1$. This can
also be read off from Proposition~\ref{A-prop:multiple-carrier-euler}
directly, applied to $\Delta(\SSS_1,\SSS_2,\TT_1)=-\mathcal M_C(Y)$; the
three subdivisions are mutually transverse by
Proposition~\ref{prop:ss-product}, as noted after
Corollary~\ref{cor:ss-layered-formula}. Only cells that lie, within their carrier, in a wall of each of the three subdivisions contribute; in the notation of Proposition~\ref{A-prop:multiple-carrier-euler}, these are the cells with every $\alpha_i\geq1$. The three walls $x_{c_1}=x_{c_2}$, $x_{c_3}=x_{c_4}$ and
$y_{d_1}=y_{d_2}$ meet in a single cell with carrier $B$, of dimension $3$, in the
$6$-dimensional base, and it contributes $t^3(1+t)^3$. Every facet of $B$
makes one envelope affine: $x_{c_1}=0$ gives $L_1=x_{c_2}$, and similarly
for the other $x_{c_i}$; $y_{d_j}=0$ makes $U_1=U_2$ affine; and the
facets $x_{c_i}+y_{d_j}=1$ are treated in the proof of
Theorem~\ref{thm:ss-layered}. By Lemma~\ref{lem:ss-collapse}(1), no
proper face contributes.
\end{example}

\begin{example}[Mixed signs]\label{ex:ss-mixed}
Let $c_1,c_2<q_1$ and $c_1,c_2,c_3,c_4<q_2$, and let $q_1<d_1,d_2$ and $q_2<d_3,d_4$, with all $c_i,d_j$ in $C$. The lower sets $\{1,2\}$ and
$\{1,2,3,4\}$ (indices of the $c_i$) are nested. The upper neighbourhoods are disjoint, and the proof of
Corollary~\ref{cor:ss-layered-formula} gives
$\Lambda(N_1^+,N_2^+;P^+)=H_2^2=t^2(1+t)^2$. In
$\Lambda(N_1^-,N_2^-;P^-)$, each $Z$
meeting $\{1,2\}$ leaves at most one element of the first set and
contributes $0$. For $Z=\{3\}$, the fans of $\max(x_1,x_2)$ and
$\max(x_1,x_2,x_4)$ on $\RR^3$ give
$(t+4t^2+4t^3)-(t^2+2t^3)-(t+3t^2+3t^3)+t^3=0$, and $Z=\{4\}$ is the
same. For $Z=\{3,4\}$ the two fans coincide on $\RR^2$, giving
$(t+2t^2)-2(t+2t^2)+t^2=-t(1+t)$. For $Z=\varnothing$, the wall
$x_1=x_2$ cuts exactly the cones of the fan of $\max(x_1,\ldots,x_4)$
whose argmax set lies in $\{3,4\}$, each into three cells; the refinement
therefore has $2t^4+3t^3+t^2$ more cells than the second fan, and the
alternating sum is $(2t^4+3t^3+t^2)-(2t^4+t^3)+t^4=t^2(1+t)^2$. So
$\Lambda(N_1^-,N_2^-;P^-)=t^2(1+t)^2-t(1+t)=t(1+t)(t^2+t-1)$, and
\[
 \mathcal M_C(Y)=t^3(1+t)^3(t^2+t-1)=-t^3-2t^4+t^5+5t^6+4t^7+t^8.
\]
Both signs occur. By Theorem~\ref{thm:ss-sign}, the four envelope
subdivisions of this example are not mutually transverse; the lower
sets are not Berge-acyclic, and (PC) fails, since $\SSS_1$ and $\SSS_2$ share the components $\{c_1\}$ and
$\{c_2\}$.
\end{example}

\begin{example}[A poset with crossed covers]\label{ex:ss-crossed}
Let $c_1,c_2<q_1<d_3,d_4$ and $c_3,c_4<q_2<d_1,d_2$, add the covers
$c_1<d_1$ and $c_2<d_2$, and take all $c_i,d_j$ in $C$. This poset is
not layered, and (PC) fails: the component $\{c_1,d_1\}$ of $\Gamma$ is
used by $\SSS_1$ and by $\TT_2$. Example~\ref{ex:ss-crossed-values}(a) below
proves that its mixed difference is $t^3(1+t)^3(t^2+t-1)$, the value of
Example~\ref{ex:ss-mixed}. Hence, by
Theorem~\ref{thm:ss-sign}, its four envelope subdivisions are not
mutually transverse either.
\end{example}

\subsection{Crossed covers}\label{subsec:ss-crossed}
We add relations between lower and upper elements of different switches
to a layered poset and follow the faces of the base. For a poset $X$ of
this kind, with the same $C$, $Y$ and marks, we write $B(X)$ for its base and $\mathcal M_C(X)$ for its mixed difference. Here $X$ is a general poset of this kind, not the five-element poset of Section~\ref{sec:results}.

\begin{lemma}[Cuts that do not meet]\label{lem:ss-nonmeeting}
Let $E$ be a face of $B$, and let $\mathcal G_1,\mathcal G_2$ be
subdivisions of $B$, each trivial or a single cut by a hyperplane
$\{w_k=0\}$. If no point of $\relint(E)$ has $w_1=w_2=0$, then
$\Delta_E(\mathcal G_1,\mathcal G_2,\mathcal G_3,\ldots,\mathcal G_m)=0$
for all subdivisions $\mathcal G_3,\ldots,\mathcal G_m$.
\end{lemma}
\begin{proof}
Group the subsets $J\subseteq[m]$ by $J'=J\setminus\{1,2\}$. The
relatively open cells of a join are the nonempty intersections of
relatively open cells of its factors. So the cells with carrier $E$ of
$\mathcal G_{J'}\vee\mathcal G_K$, $K\subseteq\{1,2\}$, are those of
$\tau\vee\mathcal G_K$, over the relatively open cells $\tau$ of
$\mathcal G_{J'}$ with carrier $E$. Fix such a cell $\tau$, of dimension $v$. If
$\mathcal G_1$ is trivial or $w_1$ has constant sign on $\tau$ (possibly $0$
on all of $\tau$), joining with
$\mathcal G_1$ changes no cell inside $\tau$, and the four terms for $\tau$
cancel in pairs; likewise for $w_2$. Otherwise both walls cut $\tau$ and do
not meet in it. The wall of $w_2$ in $\tau$ is convex and misses the wall
of $w_1$, so it lies in one of the two halves of $\tau$ and cuts it, and
$w_2$ has constant sign on the other half and on the wall of $w_1$ in
$\tau$. Then $\tau\vee\mathcal G_1\vee\mathcal G_2$ has three cells
of dimension $v$ and two of dimension $v-1$, and
$(3t^v+2t^{v-1})-2(2t^v+t^{v-1})+t^v=0$, as in Section~\ref{subsec:two-cuts}.
\end{proof}

\begin{proposition}[Crossed covers]\label{prop:ss-crossed}
Let $X_0$ be a layered poset as in Section~\ref{subsec:ss-layered},
and let $X$ be obtained by adding relations $c_k<d_k$
$(k=1,\ldots,s)$, where $c_k\in\bigcup_iN_i^-$, $d_k\in\bigcup_jN_j^+$
and $c_k\not<d_k$ in $X_0$.
\begin{enumerate}
\item The faces of $B(X)$ on which no inequality
$x_{c_k}+y_{d_k}\leq1$ is tight contribute $\mathcal M_C(X_0)$ to the
face sum of Theorem~\ref{thm:ss-identity}.
\item If $s=2$, $N_a^-=\{c_1,c_2\}$ and $N_b^+=\{d_1,d_2\}$ with $a\neq b$,
the faces on which exactly one of the two inequalities is tight
contribute $0$, and
\[
 \mathcal M_C(X)=\mathcal M_C(X_0)-\sum_{E\subseteq B_{12}}\Delta_E(\mathcal G:\mathcal G\neq\TT_b),
\]
where $B_{12}$ is the face of $B(X)$ on which both are tight, $E$ runs
over its faces, and $\mathcal G$ runs over the entries
$\SSS_1,\TT_1,\ldots,\SSS_r,\TT_r$ except the one entry $\TT_b$ (an
entry $\TT_j$ with $j\neq b$ stays even if $\TT_j=\TT_b$).
\end{enumerate}
\end{proposition}
\begin{proof}
No element of $Y$ gains a lower or an upper cover, so the envelopes are
those of $X_0$, and $B(X)=B(X_0)\cap\overline R$ with
$R=\{x_{c_k}+y_{d_k}<1\text{ for all }k\}$.

(1) Let $E$ be such a face and $F$ the face of $B(X_0)$ with the same
tight inequalities. Then $\relint(E)=\relint(F)\cap R$ and
$\dim E=\dim F$, and the cells with carrier $E$ of every join are the
nonempty sets $\sigma\cap R$ over its cells $\sigma$ with carrier $F$.
If $F$ is not one of the faces $E(Z,\varepsilon,Z',\varepsilon')$ of
the proof of Theorem~\ref{thm:ss-layered}, some envelope is affine on
$F$, hence on $E$, and $\Delta_E=\Delta_F=0$ by
Lemmas~\ref{lem:ss-affine-face}(1) and~\ref{lem:ss-collapse}(1). If it is one of them, scaling the
coordinates of $\bigcup_iN_i^-\cup\bigcup_iN_i^+$ of a point of $\sigma$ by $\theta\in(0,1]$ keeps it in $\relint(F)$ and in $\sigma$. Indeed, by the Cells step of the proof of Theorem~\ref{thm:ss-layered}, these cells are given by cones, which are invariant under positive scaling. For small $\theta$ the scaled point also lies in $R$. So every such $\sigma$ meets $R$, and
$\Delta_E=\Delta_F$. The same scaling of a point of $\relint(F)$ shows
that each face $F=E(Z,\varepsilon,Z',\varepsilon')$ of $B(X_0)$ meets
$R$, so it arises from exactly one such face $E$.
Theorem~\ref{thm:ss-identity} for $X_0$ gives the sum.

(2) $\SSS_a$ and $\TT_b$ are single cuts by the walls of
$w_S=x_{c_1}-x_{c_2}$ and $w_T=y_{d_1}-y_{d_2}$, and
\[
 w_S+w_T=(x_{c_1}+y_{d_1})-(x_{c_2}+y_{d_2}).
\]
If exactly one inequality is tight on $E$, the other is strict on
$\relint(E)$, so the walls do not meet there, and $\Delta_E=0$ by
Lemma~\ref{lem:ss-nonmeeting}. On $B_{12}$ we have $w_T=-w_S$, so
$\SSS_a$ and $\TT_b$ have the same cells contained in $B_{12}$. For a
face $E$ of $B_{12}$, a hyperplane supporting $B$ along $E$ supports every cell. So a cell of a join contained in $E$ is an intersection of cells of the factors contained in $E$. Hence the joins of any $\mathcal G_{J'}$ with $\SSS_a$, with
$\TT_b$ and with both have the same cells contained in $E$, and the
proof of Lemma~\ref{lem:ss-collapse}(2) gives
$\Delta_E(\ldots,\SSS_a,\ldots,\TT_b,\ldots)
=-\Delta_E(\ldots\text{ without }\TT_b)$. Sum over the faces of $B_{12}$ and use part~(1).
\end{proof}

\begin{example}[Three layers]\label{ex:ss-crossed-values}
Write $H=t(1+t)$; this is $H_2$ of Corollary~\ref{cor:ss-layered-formula}.
\begin{enumerate}
\item[(a)] In Example~\ref{ex:ss-crossed}, $X_0$ has
$c_1,c_2<q_1<d_3,d_4$ and $c_3,c_4<q_2<d_1,d_2$, so
$\mathcal M_C(X_0)=H^4$ by Corollary~\ref{cor:ss-layered-formula};
Proposition~\ref{prop:ss-crossed}(2) applies with $a=1$, $b=2$. On
$B_{12}$ put $y_{d_i}=1-x_{c_i}$ $(i=1,2)$; then
$B_{12}$ is the $6$-dimensional polytope given by
$0\leq x_{c_3},x_{c_4}\leq x_{c_1},x_{c_2}\leq1$; $y_{d_3},y_{d_4}\geq0$; and $x_{c_i}+y_{d_j}\leq1$ $(i=1,2,\ j=3,4)$. Where one of these
inequalities is tight, an envelope is affine: $L_2$ on each of $x_{c_3}=0$, $x_{c_4}=0$, $x_{c_3}=x_{c_i}$ and $x_{c_4}=x_{c_i}$; $L_1$ on each of $x_{c_i}=0$, $x_{c_i}=1$ and $x_{c_i}+y_{d_j}=1$; and $U_1$ on $y_{d_j}=0$ $(i=1,2,\ j=3,4)$. So, by Lemmas~\ref{lem:ss-affine-face}(1)
and~\ref{lem:ss-collapse}(1), only cells with carrier $B_{12}$ count. There the walls
$x_{c_1}=x_{c_2}$, $y_{d_3}=y_{d_4}$, $x_{c_3}=x_{c_4}$ are independent
and meet at $x_{c_1}=x_{c_2}=\frac12$,
$x_{c_3}=x_{c_4}=y_{d_3}=y_{d_4}=\frac14$; every sign region in
$\relint(B_{12})$ is convex
and nonempty, so $\Delta_{B_{12}}(\SSS_1,\TT_1,\SSS_2)=t^6(1+t^{-1})^3=t^3(1+t)^3=H^3$.
By Proposition~\ref{prop:ss-crossed}, the faces with no, one, or two
tight cross inequalities give $H^4$, $0$ and $-H^3$, and
$\mathcal M_C(X)=H^4-H^3$.
\item[(b)] By the proof of Theorem~\ref{thm:ss-layered}, the faces of
Example~\ref{ex:ss-mixed} with lower zero set $Z$ give the $Z$-term of
$\Lambda(N_1^-,N_2^-;P^-)$ times $\Lambda(N_1^+,N_2^+;P^+)=H^2$.
Example~\ref{ex:ss-mixed} computes these terms: $Z=\varnothing$ gives
$H^2$; $Z$ meeting $\{1,2\}$ gives $0$; $Z=\{3\}$ or $Z=\{4\}$ gives
$0$; and $Z=\{3,4\}$ gives $-H$, since on $x_{c_3}=x_{c_4}=0$ we have
$L_2=L_1$ and Lemma~\ref{lem:ss-collapse}(2) removes $\SSS_2$ with a
minus sign. So both mixed differences split into the same three layers
$H^4$, $0$, $-H^3$; in particular they are equal.
\item[(c)] For the poset with $c_1,c_2<q_1<d_1,d_2$ and $c_3,c_4<q_2<d_3,d_4$ and the one added
cover $c_3<d_1$ (it returns in Remark~\ref{rem:ss-open}), Proposition~\ref{prop:ss-crossed}(1) gives $H^4$. On
the facet $B'=\{x_{c_3}+y_{d_1}=1\}$, of dimension $7$, an envelope is
affine wherever one of its inequalities is tight: $L_1$ for $x_{c_1}=0$,
$x_{c_2}=0$, $x_{c_3}=0$ and the rows of $c_1,c_2<d_1,d_2$; $L_2$ for
$x_{c_4}=0$ and the rows of $c_4<d_3,d_4$; $U_1$ for $y_{d_2}=0$; $U_2$
for $y_{d_1}=0$, $y_{d_3}=0$, $y_{d_4}=0$ and the rows of
$c_3<d_3,d_4$. The four walls $x_{c_1}=x_{c_2}$, $x_{c_3}+y_{d_2}=1$,
$x_{c_3}=x_{c_4}$, $y_{d_3}=y_{d_4}$ are independent and meet in its
relative interior, at $(x_{c_1},\ldots,x_{c_4})=(\frac14,\frac14,\frac12,\frac12)$ and $(y_{d_1},\ldots,y_{d_4})=(\frac12,\frac12,\frac14,\frac14)$. As in (a), only the cells with
carrier $B'$ count, and each sign region of the four walls in
$\relint(B')$ is convex and nonempty. So
$\mathcal M_C(X)=H^4+t^{7-4}(1+t)^4=t^3(1+t)^5$.\qedhere
\end{enumerate}
\end{example}

\subsection{Neighbourhoods with three or more elements}\label{subsec:ss-large}
Fix one side of the layered setting: subsets $N_1,\ldots,N_r$ of a finite
set $N$ with union $N'$, the distinct sets $D_1,\ldots,D_k$ among them,
and $f=|N\setminus N'|$. Call $Z\subseteq N'$ \emph{allowed} if
$|D_j\setminus Z|\geq2$ for all $j$. For an indexed family
$F=(F_1,\ldots,F_m)$ of subsets of a finite set $W$ put
\[
 \Delta_W(F)=\sum_{J\subseteq[m]}(-1)^{m-|J|}\Phi_W(F_j:j\in J).
\]
As in the proof of Theorem~\ref{thm:ss-hyperforest},
Lemma~\ref{lem:ss-collapse} gives
\begin{equation}\label{eq:ss-admissible}
 \Lambda(N_1,\ldots,N_r;N)=(-1)^{r-k}(2+t)^f\sum_{Z\text{ allowed}}
 \Delta_{N'\setminus Z}(D_1\setminus Z,\ldots,D_k\setminus Z),
\end{equation}
where now the sets $D_j\setminus Z$ may coincide. For an indexed family
of sets with at least two elements, call two members \emph{linked} if
they lie in a common $2$-connected block of the incidence graph; the classes of the equivalence relation generated by linkage are the
\emph{groups}, and $V_g$ is the union of the members of a group $g$. A
member forms a group alone exactly when it lies on no cycle of the
incidence graph, and the two members of a group with two members share
at least two elements.

\begin{lemma}[Blocks]\label{lem:ss-blocks}
Let $F$ be an indexed family of subsets of a finite set $W$ such that the union of $F$ is $W$ and each member of $F$ has at least two elements, and let $\omega$ be the number of
components of its incidence graph. Then the sets $V_g$ form a
Berge-acyclic family, $|W|=\omega+\sum_g(|V_g|-1)$, and
\[
 \Delta_W(F)=t^\omega\prod_g\delta_g,\qquad
 \delta_g=t^{-1}\Delta_{V_g}(\text{the members of }g).
\]
\end{lemma}
\begin{proof}
In the block-cut forest of the incidence graph, contract each member
that is a cut vertex together with the blocks containing it; a block
containing no such member stays a single node. This gives a forest whose
nodes are the groups and the elements that are cut vertices, and such
an element $e$ is joined exactly to the groups $g$ with $e\in V_g$;
every other element lies in exactly one $V_g$. So the
incidence graph of the family $(V_g)_g$ is a forest. By
Lemma~\ref{lem:ss-cut-spaces} and its proof, the restriction map
$\rho\colon\RR^W\to\prod_g\RR^{V_g}/\RR(1,\ldots,1)$ is onto, and its
kernel has dimension $|W|-\sum_g(|V_g|-1)=\omega$. For a member $D$ of $g$,
the fan of $\max_{b\in D}x_b$ is the preimage under $\rho$ of a fan on
the factor of $g$, and every cone of a refinement of such fans on
$\RR^{V_g}$ contains $\RR(1,\ldots,1)$. Hence, for every subfamily
$F_J$, the cones of its refinement are the preimages of the products of
the cones of the refinements of the subfamilies $F_{J\cap g}$, and
$\Phi_W(F_J)=t^\omega\prod_gt^{-1}\Phi_{V_g}(F_{J\cap g})$. So the
alternating sum over $J$ factors over the groups.
\end{proof}

For $n\geq1$ put $e_n=(1+t)^n-t^n$ and $\gamma_n=(1+t)^{n-1}-t^{n-1}$, so that
$h_n=(1+t)\gamma_n$ and $\gamma_n\in\mathbb Z_{\geq0}[t]$.

\begin{lemma}[Two-member groups]\label{lem:ss-two-member}
Let $A\neq B$ be finite sets with $c=|A\cap B|\geq2$,
$p=|A\setminus B|\leq q=|B\setminus A|$ and $W=A\cup B$. Then
\[
 t^{-1}\Delta_W(A,B)=
 \begin{cases}
 t\,h_ch_q, & p=0,\\
 (1+t)^2\bigl(e_pe_qe_c-t^2(1+t)\gamma_p\gamma_q\gamma_c\bigr), & p\geq1,
 \end{cases}
\]
which for $p\geq1$ is a nonzero element of
$(1+t)^2\mathbb Z_{\geq0}[t]$, and for $p=0$ lies in
$t(1+t)^2\mathbb Z_{\geq0}[t]$ and vanishes exactly when $q=1$.
Moreover $t^{-1}\Delta_A(A,A)=-h_{|A|}$.
\end{lemma}
\begin{proof}
For $n\geq0$ let $a_n=\sum_St^{1-|S|}$ over the nonempty subsets $S$ of an
$n$-element set; so $a_0=0$, and $a_n=t^{1-n}e_n$, $a_n-1=t^{1-n}h_n$
for $n\geq1$. For $x\in\RR^W$ let $\alpha,\theta,\beta$ be the maxima of
$x$ over $A\setminus B$, $A\cap B$, $B\setminus A$ (with $\alpha=-\infty$
if $p=0$). The pair $(\operatorname{argmax}_Ax,\operatorname{argmax}_Bx)$
determines, and is determined by, the position of $\theta$ relative to
$\alpha$ and $\beta$ and the argmax sets $S$ of $x$ in the parts that
attain $\max_Ax$ or $\max_Bx$; its cone has dimension $|W|$ minus
$\sum(|S|-1)$ minus the number of equalities $\theta=\alpha$,
$\theta=\beta$. With $X=a_p$, $U=a_c$, $Y=a_q$ and $w=t^{|W|}$, the nine
positions give
\[
 \Phi_W(A,B)=w\bigl(U+(1+t^{-1})(XU+UY)+(t^{-2}+2t^{-1})XUY+XY\bigr),
\]
and likewise $\Phi_W(A)=w(X+U+t^{-1}XU)$, $\Phi_W(B)=w(U+Y+t^{-1}UY)$.
Hence
\[
 \Delta_W(A,B)=w\bigl(XYU(1+t^{-1})^2-(X-1)(Y-1)(U-1)\bigr).
\]
For $p=0$ this is $t^2h_qh_c=t^2(1+t)^2\gamma_q\gamma_c$; for $p\geq1$ it is
$t(1+t)^2e_pe_qe_c-t^3h_ph_qh_c$, and $h_n=(1+t)\gamma_n$ gives the formula.
Since $e_n=(1+t)\gamma_n+t^{n-1}$, the polynomial
$e_pe_qe_c-(1+t)^3\gamma_p\gamma_q\gamma_c-t^{p+q+c-3}$ has nonnegative coefficients,
and $(1+t)^3-t^2(1+t)=(1+t)(1+2t)$; so the bracket has nonnegative
coefficients and contains $t^{p+q+c-3}$. The last claim follows from
Lemma~\ref{lem:ss-collapse}(2) and
Proposition~\ref{prop:ss-hyperforest-exact} for one set.
\end{proof}

\begin{theorem}[Pendant pairs]\label{thm:ss-pendant}
Suppose that the distinct sets $D_1,\ldots,D_k$ of one side, each with at
least two elements, satisfy:
\begin{enumerate}
\item[(i)] every group $\{A,B\}$ with two members has a \emph{pendant
pair}: a set $D_j=\{x,y\}$ with $x\in A\triangle B$ and $y\notin A\cup B$;
\item[(ii)] every group has at most two members.
\end{enumerate}
For allowed $Z$ let $\omega(Z)$ be as in
Proposition~\ref{prop:ss-hyperforest-exact}, and for a group $g$ of the
family $(D_j\setminus Z)_j$ let $\delta_g(Z)=h_s$ if $g$ consists of
one set with $s$ elements, and $\delta_g(Z)=t^{-1}\Delta_{V_g}(A,B)$, as
in Lemma~\ref{lem:ss-two-member}, if $g=\{A,B\}$. Then
\[
 \Lambda(N_1,\ldots,N_r;N)=(-1)^{r-k}(2+t)^f\sum_{Z\text{ allowed}}
 t^{\omega(Z)}\prod_g\delta_g(Z),
\]
and $(-1)^{r-k}\Lambda(N_1,\ldots,N_r;N)\in(2+t)^f(1+t)^k
\mathbb Z_{\geq0}[t]$. If both sides satisfy (i) and (ii), then
$(-1)^k\mathcal M_C(Y)\in(2+t)^f(1+t)^k\mathbb Z_{\geq0}[t]$, where now $k$ and $f$ are counted over both sides, as in Theorem~\ref{thm:ss-hyperforest}.
\end{theorem}
\begin{proof}
Fix an allowed $Z$. We first use only (ii). Call $(D_j\setminus Z)_j$ the \emph{reduced family}. A $2$-connected block of a subgraph lies in a $2$-connected block of the graph, and two $2$-connected blocks of the reduced family that share a member lie in $2$-connected blocks of the family that share it. So the groups of the reduced family have at most two members. If
$D_a\setminus Z=D_b\setminus Z$ with $a\neq b$, then
$|D_a\cap D_b|\geq2$, so $\{D_a,D_b\}$ is a group; thus two reduced sets
coincide exactly when they come from a group $\{A,B\}$ and $Z$ contains
$A\triangle B$. By (i), $Z$ then contains the element $x$ of the pendant
pair $\{x,y\}$ of $\{A,B\}$, so $|\{x,y\}\setminus Z|\leq1$ and $Z$ is
not allowed. So the reduced sets are distinct, and by
Lemma~\ref{lem:ss-blocks} the term of $Z$ in~\eqref{eq:ss-admissible} is
$t^{\omega(Z)}\prod_g\delta_g(Z)$, where a one-member group gives $h_s$ by
Proposition~\ref{prop:ss-hyperforest-exact}. By that proposition and
Lemma~\ref{lem:ss-two-member}, each $\delta_g(Z)$ lies in
$(1+t)^{|g|}\mathbb Z_{\geq0}[t]$. By Theorem~\ref{thm:ss-layered}, $\mathcal M_C(Y)$ is the product of the lower and the upper factor, and the claim follows.
\end{proof}

Under (ii), a set other than $A$ and $B$ meets $A\cup B$ in at most one
element, so if it keeps at most one element when $A\triangle B$ is
deleted, it is a pair as in (i). So (i) says exactly that the deletion
$Z=A\triangle B$ is not allowed; this deletion makes $A$ and $B$
equal, and Lemma~\ref{lem:ss-two-member} gives $-h_c$, with a single
factor $1+t$ and the wrong sign, that is, the sign opposite to that in
Theorem~\ref{thm:ss-hyperforest}. Theorem~\ref{thm:ss-pendant} explains
Example~\ref{ex:ss-not-necessary}: the pendant pairs are $\{3,4\}$
in~(a), where every term vanishes, and $\{3,5\}$ in~(b), where only $Z=\varnothing$ contributes, and its term is $t\cdot t\,h_2h_2\cdot h_2=t^2(1+t)^3$.

\begin{lemma}[Unions]\label{lem:ss-union}
If $N_b$ is the union of the sets $N_j$ with $N_j\subsetneq N_b$, then
$\Lambda(N_1,\ldots,N_r;N)=-\Lambda(N_j:j\neq b;N)$.
\end{lemma}
\begin{proof}
Both families have the union $N'$. A cone as in Theorem~\ref{thm:ss-chromatic} is nonvanishing for one family exactly when it is nonvanishing for the other, since $N_b\subseteq Z$ forces $N_j\subseteq Z$ for
the sets $N_j$ inside $N_b$. At a point $x$ of a cone $\sigma$, the
maximum over $N_b$ is attained on some $N_a\subsetneq N_b$, so
$I_a=I_b\cap N_a\subseteq I_b$. The edge $I_b$ contains the edge $I_a$
and can be omitted, so $\chi_{\mathcal H_\sigma}=\chi_{\mathcal H'_{\sigma'}}$,
where $\sigma'\supseteq\sigma$ is the cone of the family without $N_b$
and $\mathcal H'_{\sigma'}$ its hypergraph. Each $\sigma'$ is the
disjoint union of the cones $\sigma$ in it, which are relatively open
polyhedral cones, so
$\sum_{\sigma\subseteq\sigma'}(-1)^{\dim\sigma}=(-1)^{\dim\sigma'}$, by
the additivity of the Euler characteristic, as in the proof of
Theorem~\ref{thm:ss-chromatic}. Hence
the sums in Theorem~\ref{thm:ss-chromatic} for the two families agree,
and only the sign $(-1)^r$ changes.
\end{proof}

\begin{lemma}[Private elements]\label{lem:ss-pendant-ext}
Suppose that $N_b=N_a\cup P$ for some $a\neq b$, where $P$ is nonempty
and meets no $N_j$ with $j\neq b$, and put $p=|P|$. Then
\[
 (2+t)^p\Lambda(N_1,\ldots,N_r;N)
 =\bigl(t(2+t)^p-(1+t)^{p+1}\bigr)\Lambda(N_j:j\neq b;N).
\]
\end{lemma}
\begin{proof}
Let $W$ be a finite set, $P'$ any nonempty subset of $W$, $p'=|P'|$,
$W'=W\setminus P'$, $\mathcal G$ an indexed family of subsets of $W'$, and $A'$ a
member of $\mathcal G$. We first show
\begin{equation}\label{eq:ss-private}
 \Delta_W(\mathcal G,A'\cup P')=t\,h_{p'}\,\Delta_{W'}(\mathcal G).
\end{equation}
If $A'$ is empty, both sides vanish by Lemma~\ref{lem:ss-collapse}(1).
Otherwise let $m(y)=\max_{e\in A'}y_e$ for $y\in\RR^{W'}$. For
$J\subseteq \mathcal G$, the cones of the refinement of $J$ in
$\RR^W=\RR^{W'}\times\RR^{P'}$ are the sets $\sigma\times\RR^{P'}$, over
the cones $\sigma$ of its refinement in $\RR^{W'}$, so
$\Phi_W(J)=t^{p'}\Phi_{W'}(J)$. Adding the fan of $\max_{A'\cup P'}x$ replaces them by the following relatively open cones, where $(y,s)\in\RR^{W'}\times\RR^{P'}$.
\begin{itemize}
\item[(a)] For each nonempty $I\subseteq P'$: the set where $y\in\sigma$, $\operatorname{argmax}_{e\in P'}s_e=I$ and $s_e>m(y)$ for $e\in I$, of dimension $\dim\sigma+p'-|I|+1$.
\item[(b)] For each cone $\tau$ of the refinement of $J\cup\{A'\}$ in $\RR^{W'}$, on which $m$ is linear: for each nonempty $I\subseteq P'$, the set where $y\in\tau$, $\operatorname{argmax}_{e\in P'}s_e=I$ and $s_e=m(y)$ for $e\in I$, of dimension $\dim\tau+p'-|I|$; and the set where $y\in\tau$ and $s_e<m(y)$ for all $e\in P'$, of dimension $\dim\tau+p'$.
\end{itemize}
 These
sets are nonempty and partition each $\sigma\times\RR^{P'}$; each is the
intersection of $\sigma\times\RR^{P'}$ with one cone of the fan of
$\max_{A'\cup P'}x$ (argmax $I$ in case (a), and the argmax over $A'$ on $\tau$ together with $I$ in case (b)), so it is one cone of the refinement. Over each $\sigma$ the sets in (a) give
$\sum_{\varnothing\neq I\subseteq P'}t^{\dim\sigma+p'-|I|+1}
=t^{\dim\sigma}\,t\bigl((1+t)^{p'}-t^{p'}\bigr)$, and over each $\tau$ the sets in (b) give $\sum_{I\subseteq P'}t^{\dim\tau+p'-|I|}
=t^{\dim\tau}(1+t)^{p'}$ (the last set is the term $I=\varnothing$).
Subtracting $\Phi_W(J)=t^{p'}\Phi_{W'}(J)$, we get
\[
 \Phi_W(J\cup\{A'\cup P'\})-\Phi_W(J)
 =t\bigl((1+t)^{p'}-t^{p'}-t^{p'-1}\bigr)\Phi_{W'}(J)
 +(1+t)^{p'}\,\Phi_{W'}(J\cup\{A'\}),
\]
and $(1+t)^{p'}-t^{p'}-t^{p'-1}=h_{p'}$, with $h_1=0$. Now
\[
 \Delta_W(\mathcal G,A'\cup P')=\sum_{J\subseteq\mathcal G}(-1)^{|\mathcal G|-|J|}
 \bigl(\Phi_W(J\cup\{A'\cup P'\})-\Phi_W(J)\bigr),
\]
and in this sum the second parts of the terms for $J$ and $J\triangle\{A'\}$ cancel, since $A'$ is a member of
$\mathcal G$; this gives \eqref{eq:ss-private}.

Now write each $Z$ in the definition of $\Lambda$ as $Z'\cup Q$ with $Z'=Z\setminus P$ and $Q=Z\cap P$, and put $W'=(N'\setminus P)\setminus Z'$,
$\mathcal G=(N_j\setminus Z')_{j\neq b}$ and $A'=N_a\setminus Z'$. If $Q=P$, then
$N_b\setminus Z=A'$, and Lemma~\ref{lem:ss-collapse}(2) turns the inner
sum into $-\Delta_{W'}(\mathcal G)$. If $Q\neq P$, the inner sum is
$\Delta_W(\mathcal G,A'\cup(P\setminus Q))$ with $W=W'\cup(P\setminus Q)$, which
is $t\,h_{|P\setminus Q|}\Delta_{W'}(\mathcal G)$ by \eqref{eq:ss-private} with
$P'=P\setminus Q$. By Corollary~\ref{cor:ss-layered-formula},
$\bigl(\sum_{Q\subsetneq P}t\,h_{|P\setminus Q|}\bigr)-1=H_p-1=t(2+t)^p-(1+t)^{p+1}$.
The family without $N_b$ has the union $N'\setminus P$, so on $N$ it has
$p$ more free elements, which gives the factor $(2+t)^p$.
\end{proof}

\begin{corollary}[Unions and private elements]\label{cor:ss-union-private}
Let $U$ be the union of the sets $N_j\subseteq N_b$ with $j\neq b$, and
suppose that $U\neq\varnothing$ and that $P=N_b\setminus U$ meets no
$N_j$ with $j\neq b$. Then the identity of
Lemma~\ref{lem:ss-pendant-ext} holds with $p=|P|$.
\end{corollary}
\begin{proof}
If $P=\varnothing$, this is Lemma~\ref{lem:ss-union}, or
Lemma~\ref{lem:ss-collapse}(2) if $N_b$ equals another set. If $U$ is
one of the sets, it is Lemma~\ref{lem:ss-pendant-ext}. Otherwise add $U$
as a new set. In the families with and without $N_b$, the set $U$ is the
union of the sets strictly inside it, so Lemma~\ref{lem:ss-union}
changes the sign of both sides, and Lemma~\ref{lem:ss-pendant-ext}
applies with $N_a=U$.
\end{proof}

If $U=\varnothing$ and, as in the corollary, $P$ meets no other $N_j$,
then $N_b=P$ meets no other set. Since $\Lambda$ is multiplicative over families on disjoint sets (for such families
the refinements in~\eqref{eq:ss-admissible} are products), the same
identity holds with the factor $H_p=t(2+t)^p-(1+t)^{p+1}+1$ instead.
The factor $t(2+t)^p-(1+t)^{p+1}$ equals $-1$ for $p\leq1$ and takes the
value $-1$ at $t=-1$; for $p\geq2$ it has constant term $-1$ and leading
term $(p-1)t^p$, for instance $t^2+t-1$ for $p=2$. In the setting of
Corollary~\ref{cor:ss-union-private} (so $U\neq\varnothing$), suppose
that $N_b$ differs from the other sets, and let $r'$, $k'$, $f'$ and
$\Lambda'$ be
$r$, $k$, $f$ and $\Lambda$ for the smaller family, so that
$r'-k'=r-k$, $k'=k-1$ and $f'=f+p$. For $p\leq1$, the larger family
satisfies the conclusion of Theorem~\ref{thm:ss-hyperforest} for its
side, $(-1)^{r-k}\Lambda\in(2+t)^f(1+t)^k\mathbb Z_{\geq0}[t]$, if and
only if
$(-1)^{r'-k'}\Lambda'\in-(2+t)^{f'}(1+t)^{k'+1}\mathbb Z_{\geq0}[t]$.
For $p\geq2$, if $\Lambda'$ is nonzero with coefficients of one sign, then $\Lambda$ has coefficients of both signs: its lowest coefficient has the sign opposite to that of $\Lambda'$, and its highest coefficient has the same sign as $\Lambda'$. For
instance, the lower sets $\{1,2\}$ and $\{1,2,3,4\}$ of
Example~\ref{ex:ss-mixed}, where $3$ and $4$ are free for $\{1,2\}$,
give $(t^2+t-1)H_2=t(1+t)(t^2+t-1)$. The lower sets $\{1,2,3\}$,
$\{1,4,5\}$, $\{1,2,3,4,5\}$ give $-t(1+t)^3(4t+9)$, with the wrong sign,
by Lemma~\ref{lem:ss-union} and Proposition~\ref{prop:ss-hyperforest-exact},
but two copies of this family on disjoint sets give
$t^2(1+t)^6(4t+9)^2$ with $r=k=6$. The two copies together contain a union and satisfy
the conclusion of Theorem~\ref{thm:ss-hyperforest} for their side,
although neither copy does on its own.

When every group has at most two members, the values of
Lemma~\ref{lem:ss-two-member} determine the order of vanishing of $\Lambda$ at $t=-1$, provided that a signed count $E$, defined below, is nonzero. A two-member group
$\{A,B\}$ \emph{collapses} under an allowed $Z$ if
$A\triangle B\subseteq Z$, that is, if $A\setminus Z=B\setminus Z$; let
$\kappa(Z)$ be the number of collapsing groups. Put
$T_Z=\Delta_{N'\setminus Z}(D_1\setminus Z,\ldots,D_k\setminus Z)$, the
term of $Z$ in \eqref{eq:ss-admissible}, let $\kappa^*$ be the largest
$\kappa(Z)$ over the allowed $Z$ with $T_Z\neq0$, and let
$E=\sum(-1)^{|Z|}$, the sum over the allowed $Z$ with $T_Z\neq0$ and $\kappa(Z)=\kappa^*$. If every $T_Z$ vanishes, put $\kappa^*=0$ and $E=0$.

\begin{theorem}[The leading term at $t=-1$]\label{thm:ss-leading}
Suppose that $D_1,\ldots,D_k$ each have at least two elements and that
every group has at most two members (condition (ii) of
Theorem~\ref{thm:ss-pendant}). Then
\[
 \Lambda(N_1,\ldots,N_r;N)=(-1)^{r-k}(2+t)^f(1+t)^{k-\kappa^*}R(t),
 \qquad R\in\mathbb Z[t],\quad R(-1)=(-1)^{|N'|+k}E.
\]
If $\kappa^*=0$, then $(-1)^{r-k}\Lambda(N_1,\ldots,N_r;N)\in
(2+t)^f(1+t)^k\mathbb Z_{\geq0}[t]$. If $E\neq0$, the order of vanishing
of $\Lambda$ at $t=-1$ is exactly $k-\kappa^*$; in particular, if
$\kappa^*\geq1$ and $E\neq0$, then $(1+t)^k$ does not divide $\Lambda$.
If $E=0$, the order is at least $k-\kappa^*+1$.
\end{theorem}
\begin{proof}
As in the proof of Theorem~\ref{thm:ss-pendant}, every group of a
reduced family $(D_j\setminus Z)_j$ has at most two members, and two
reduced members coincide only in a collapsing group. By
Proposition~\ref{prop:ss-hyperforest-exact} and
Lemma~\ref{lem:ss-two-member}, a nonzero $\delta_g$ equals
$\varepsilon_g(1+t)^{v_g}\psi_g$ with $\psi_g\in\mathbb Z_{\geq0}[t]$: for one member
of size $s$, $\varepsilon_g=v_g=1$ and $\psi_g=\gamma_s$; for two distinct members,
$\varepsilon_g=1$, $v_g=2$, and $\psi_g=e_pe_qe_c-t^2(1+t)\gamma_p\gamma_q\gamma_c$ or
$\psi_g=t\gamma_c\gamma_q$; for a collapsing group with $|A\setminus Z|=s$,
$\varepsilon_g=-1$, $v_g=1$ and $\psi_g=\gamma_s$. Since $\gamma_n(-1)=(-1)^n$ for $n\geq2$
and $e_n(-1)=(-1)^{n+1}$ for $n\geq1$, in every case
$\psi_g(-1)=(-1)^{|V_g|+v_g+1}$. The numbers $v_g$ add up to
$k-\kappa(Z)$, and Lemma~\ref{lem:ss-blocks} gives
$|N'\setminus Z|=\omega(Z)+\sum_g(|V_g|-1)$. Hence every nonzero term is
\[
 T_Z=(-1)^{\kappa(Z)}(1+t)^{k-\kappa(Z)}P_Z,\qquad
 P_Z=t^{\omega(Z)}\prod_g\psi_g\in\mathbb Z_{\geq0}[t],\qquad
 P_Z(-1)=(-1)^{|N'\setminus Z|+k-\kappa(Z)}.
\]
If $\kappa^*=0$, every term lies in $(1+t)^k\mathbb Z_{\geq0}[t]$. In
general the terms with $\kappa(Z)<\kappa^*$ are divisible by
$(1+t)^{k-\kappa^*+1}$, and each of the others contributes
$(-1)^{\kappa^*}P_Z(-1)=(-1)^{|N'|+k+|Z|}$ to $R(-1)$. The factor
$(2+t)^f$ is $1$ at $t=-1$.
\end{proof}
So, if no allowed $Z$ with $T_Z\neq0$ collapses a group (for
instance, under condition (i) of Theorem~\ref{thm:ss-pendant}, or for a
Berge-acyclic family), the order of vanishing is $k$ when $E\neq0$ and
larger otherwise. For the lower sets $\{c_1,c_2,c_3\}$ and $\{c_3,c_4,c_5\}$ of the computation after Proposition~\ref{prop:ss-hyperforest-exact}, the ten allowed $Z$ give
$E=1-5+4=0$, consistent with the order of vanishing of $t(1+t)^3(4t+9)$ at $t=-1$, which is $3>k=2$.

\begin{lemma}[Surplus]\label{lem:ss-surplus}
In the setting of Theorem~\ref{thm:ss-leading}, let $z$ lie in
exactly one $D_j$, which forms a group by itself, such that
$|D_j\setminus(Z\cup\{z\})|\geq2$ for every allowed $Z$. Then for
every allowed $Z\not\ni z$ the set $Z\cup\{z\}$ is allowed, and
$T_Z+T_{Z\cup\{z\}}\in(-1)^{\kappa(Z)}(1+t)^{k-\kappa(Z)+1}
\mathbb Z_{\geq0}[t]$. In particular $E=0$.
\end{lemma}
\begin{proof}
As $z$ lies only in $D_j$, deleting it changes neither the groups, nor
the components, nor $\kappa$ (it removes only the bridge block
$\{D_j\setminus Z,z\}$ of the incidence graph); only the factor
$\delta_g=h_s$ of the group $\{D_j\}$ changes, to $h_{s-1}$, where
$s=|D_j\setminus Z|\geq3$. So $T_Z$ and $T_{Z\cup\{z\}}$ vanish together,
and the toggle $Z\mapsto Z\triangle\{z\}$ gives $E=0$. Now
$h_s+h_{s-1}=(1+t)^2\bigl((1+t)^{s-3}+(1+t)^{s-2}-t^{s-2}\bigr)$, and,
as in the proof of Theorem~\ref{thm:ss-leading}, the other factors of
$T_Z$ multiply to $(-1)^{\kappa(Z)}(1+t)^{k-\kappa(Z)-1}$ times a
polynomial with nonnegative coefficients.
\end{proof}

\begin{example}[Conditions on the groups are not sharp]\label{ex:ss-local}
Write the lower elements as $1,2,\ldots$; there are no free elements and
$r=k$.
\begin{enumerate}
\item[(a)] Take $\{1,2,3\}$, $\{1,2,4\}$, $\{1,5\}$, $\{5,6,7\}$,
$\{6,8\}$. The groups have at most two members, and the group
$\{\{1,2,3\},\{1,2,4\}\}$ has no pendant pair. The elements $1,5,6,8$ lie in two-element sets. The allowed $Z$ are the subsets of $\{2,3,4,7\}$ containing neither $\{2,3\}$ nor $\{2,4\}$. The reduced families are connected, and the choices on $\{2,3,4\}$ and on $7$ are independent;
so $\Lambda=t\,h_2^2\,S\,(h_3+h_2)$, where the factor $S$ is the sum of the contributions of the choices of $Z\cap\{2,3,4\}$. By Lemma~\ref{lem:ss-two-member}, the choices $Z\cap\{2,3,4\}=\varnothing$, $\{2\}$ and $\{3,4\}$ give $(1+t)^2(1+2t)$, $h_2^2$ and $-h_2$, respectively, and the choices $\{3\}$ and $\{4\}$ leave a nested pair with $q=1$; so $S=(1+t)(2t^2+4t+1)$. Since
$h_3+h_2=2(1+t)^2$ (Lemma~\ref{lem:ss-surplus} with $z=7$),
$\Lambda=2t(1+t)^5(2t^2+4t+1)$ with $k=5$: the conclusion of
Theorem~\ref{thm:ss-hyperforest} holds for this side, although the
pendant-pair condition fails. Here $\kappa^*=1$ and $E=1-1=0$, from
$Z=\{3,4\}$ and $Z=\{3,4,7\}$.
\item[(b)] If $\{1,2\}$ and $\{1,2,3,4\}$ replace $\{1,2,3\}$ and $\{1,2,4\}$, then the elements $3,4,7$ can be deleted freely, and the same
computation gives $S=t\,h_2^2-h_2=(1+t)(t^2+t-1)$ and
$\Lambda=2t(1+t)^5(t^2+t-1)$. The order of vanishing is again $k=5$ and
$E=0$, but both signs occur. This is Lemma~\ref{lem:ss-pendant-ext} with $P=\{3,4\}$: the family
$\{1,2\}$, $\{1,5\}$, $\{5,6,7\}$, $\{6,8\}$ is Berge-acyclic, and Proposition~\ref{prop:ss-hyperforest-exact} gives its sum $t\,h_2^3h_3+t\,h_2^4=2t(1+t)^5$.
\item[(c)] For $\{1,4\}$, $\{1,2,4\}$, $\{1,3,5\}$, $\{3,6\}$,
Lemma~\ref{lem:ss-pendant-ext} with $P=\{2\}$ and
Proposition~\ref{prop:ss-hyperforest-exact} for the Berge-acyclic family
$\{1,4\}$, $\{1,3,5\}$, $\{3,6\}$, whose sum is
$t\,h_2^2h_3+t\,h_2^3=2t(1+t)^4$, give $\Lambda=-2t(1+t)^4$ with $k=4$:
the order is $k$, and the sign is wrong. Only $Z=\{2\}$ and $Z=\{2,5\}$
give nonzero terms, so $\kappa^*=1$ and $E=0$.
\end{enumerate}
In (a) and (b) the groups
have the same unions $V_g$, namely $\{1,2,3,4\}$, $\{1,5\}$,
$\{5,6,7\}$ and $\{6,8\}$, and in neither has the two-member group a
pendant pair, but only (a) satisfies the conclusion of
Theorem~\ref{thm:ss-hyperforest}.
\end{example}
When every group has at most two members and neither member of any two-member group lies inside the other, the coefficients have the sign of Theorem~\ref{thm:ss-hyperforest} by
Corollary~\ref{cor:ss-incomparable}, although the factor $(1+t)^k$ may
be lost; in (b) and (c) the member $\{1,2\}$, respectively $\{1,4\}$,
lies inside the other member.

\paragraph{Groups with three members.}
We now allow groups with three members. In the rest of this subsection, $A$, $B$, $C$, $Y$, $P$ and $Q$ denote sets of elements, with two exceptions: $Q$ also denotes the polynomial of~\eqref{eq:ss-three-Q}, and $C$ and $Y$ keep their meaning in the mixed difference $\mathcal M_C(Y)$.
For nonempty subsets $N_1,\ldots,N_r$ of a finite set $W$, the proof of
Theorem~\ref{thm:ss-chromatic}, restricted to the cells with $Z(x)=\varnothing$,
gives
\begin{equation}\label{eq:ss-cone-form}
 \Delta_W(N_1,\ldots,N_r)=(-1)^r\sum_\sigma(-1)^{\dim\sigma}\chi_{\mathcal H_\sigma}(-t),
\end{equation}
the sum over the cones $\sigma=\{x\in\RR^W:\operatorname{argmax}_{b\in N_j}x_b=I_j\text{ for }j\in[r]\}$
of the common refinement, where $\mathcal H_\sigma$ is the hypergraph on $W$
with the edges $I_1,\ldots,I_r$. Indeed, each such cone is invariant
under adding multiples of $(1,\ldots,1)$, so it meets the open positive orthant in its relative
interior, with the same dimension; the braid cells and both uses of the
Euler characteristic stay inside the open positive orthant. A cone with a one-element
edge contributes $0$, since such an edge does not change the number of
components in the inclusion--exclusion formula for $\chi$. The proof of
Lemma~\ref{lem:ss-union} runs cone by cone in~\eqref{eq:ss-cone-form}, so
$\Delta_W(\mathcal G,U)=-\Delta_W(\mathcal G)$ for an indexed family
$\mathcal G$ of subsets of $W$ and a union $U$ of members of $\mathcal G$.
From now on we put $e_0=0$ and $e_{-1}=\gamma_0=-1/(t(1+t))$; then
$e_n=(1+t)e_{n-1}+t^{n-1}$ for all $n\geq0$. A condition in square
brackets, such as $[y=0]$, stands for $1$ if it holds and $0$ otherwise.

\begin{lemma}[Blocks of equal membership]\label{lem:ss-equal-blocks}
Let $\mathcal F$ be an indexed family of subsets of a finite set $V$, and
let $X\subseteq V$ consist of $a\geq1$ elements that lie in exactly the
members of a nonempty subfamily $\mathcal S$, each member of $\mathcal S$
having an element outside $X$. For $0\leq i\leq a$ let $\Delta(i)$ be the value of $\Delta$ for the family obtained by deleting $a-i$ elements of $X$ from
$V$ and from the members. Then
$\Delta(a)=e_a\Delta(1)+(t^a-t\,e_a)\Delta(0)$.
\end{lemma}
\begin{proof}
Fix $J\subseteq\mathcal F$ and let $a\geq1$. Write $x\in\RR^V$ as $(y,x_X)$
and put $\mu=\max_{i\in X}x_i$. The quotient family replaces $X$ by one
element $\xi$; the map $(y,x_X)\mapsto(y,\mu)$ preserves the argmax data,
with $\xi$ standing for $I=\operatorname{argmax}_{i\in X}x_i$. Call a cell
$\sigma$ of the quotient \emph{on} if $\xi$ lies in the argmax set of some
member of $J$, and \emph{off} otherwise; if $\mathcal S\cap J=\varnothing$, every cell is off. For $0\leq i\leq a$, write $\Phi_i(J)$ for $\Phi(J)$ in the family of $\Delta(i)$. Write $\Phi_{\mathrm{on}}(J)$ and $\Phi_{\mathrm{off}}(J)$ for the sums of $t^{\dim\sigma}$ over the on cells and over the off cells $\sigma$ of the quotient. Over an on cell $\sigma$ and a nonempty $I\subseteq X$,
the points with $(y,\mu)\in\sigma$, $x_i=\mu$ for $i\in I$ and $x_i<\mu$
otherwise form one cell, of dimension $\dim\sigma+a-|I|$; different $I$
give different cells, and their sum is $t^{\dim\sigma}e_a$. An off cell
is determined by a cell $\sigma'$ of the family with $X$ deleted (each
member of $\mathcal S$ keeps an element outside $X$), on which the maxima
$m_j$ of the members of $\mathcal S\cap J$ are linear: it is $\{(y,\mu):y\in\sigma',\ \mu<m_j(y)\text{ for all }j\}$, of dimension $\dim\sigma'+1$, and its
preimage $\{y\in\sigma',\ x_i<m_j(y)\text{ for all }i\in X\text{ and }j\}$
is one cell of dimension $\dim\sigma'+a$. So
$\Phi_a(J)=e_a\Phi_{\mathrm{on}}(J)+t^{a-1}\Phi_{\mathrm{off}}(J)$. The
off cells correspond one to one to the cells $\sigma'$ (each set above is
nonempty), with dimension $\dim\sigma'+1$, so
$\Phi_{\mathrm{off}}(J)=t\,\Phi_0(J)$, and $a=1$ gives
$\Phi_{\mathrm{on}}(J)=\Phi_1(J)-t\,\Phi_0(J)$; hence
$\Phi_a(J)=e_a(\Phi_1(J)-t\,\Phi_0(J))+t^a\Phi_0(J)$ for all $a\geq0$.
Take the alternating sum over $J$.
\end{proof}
We call a set such as $X$ in Lemma~\ref{lem:ss-equal-blocks}, whose elements lie in exactly the same members, a \emph{block of equal membership}, or simply a \emph{block}. To avoid a clash, we call the blocks of an incidence graph, as in Lemma~\ref{lem:ss-blocks}, \emph{$2$-connected blocks} from now on.
As a function of $a$, every $K e_a+K't^a$ with $K,K'\in\mathbb Q(t)$
satisfies this relation, and its values at $a=0,1$ determine it. For
$p,q\geq1$ the formula of Lemma~\ref{lem:ss-two-member} holds also for
$c\in\{0,1\}$ with these conventions:
\begin{equation}\label{eq:ss-two-small}
 t^{-1}\Delta_W(A,B)=(1+t)^2\bigl(e_pe_qe_c-t^2(1+t)\gamma_p\gamma_q\gamma_c\bigr),
\end{equation}
since for $c=0$ both sides are $t\,h_ph_q$, and for $c=1$
Lemma~\ref{lem:ss-blocks} gives $h_{p+1}h_{q+1}=(1+t)^2e_pe_q$.

Let $A,B,C$ be distinct sets, none inside another, such that every
element of $V=A\cup B\cup C$ lies in at least two of them. Let $X_A=(B\cap C)\setminus A$, $X_B=(A\cap C)\setminus B$, $X_C=(A\cap B)\setminus C$ and $Y=A\cap B\cap C$, with sizes $a,b,c,y$ and $n=a+b+c+y$. Then
$A=X_B\cup X_C\cup Y$, and so on, and $a,b,c\geq1$, since $a=0$ would give
$B\subseteq A$. The incidence graph has a cycle through one element of
each of $X_A,X_B,X_C$, so $\{A,B,C\}$ is a group; we call it a
\emph{three-member core group} of shape $(a,b,c,y)$. With $u=1+t$ and
$\tau_k=t^{k-1}$ put
\begin{align}
 Q&=(2e_{y+2}-3t^{y+1})e_ae_be_c-t\,u^2e_y(e_ae_b\gamma_c+e_a\gamma_be_c+\gamma_ae_be_c)
 +t^3u^3e_{y-1}\gamma_a\gamma_b\gamma_c\label{eq:ss-three-Q}\\
 &=u^3(2+3t)u^{y-1}\gamma_a\gamma_b\gamma_c+u^2\bigl(2u\,e_y+(2+t)t^y\bigr)
 (\tau_a\gamma_b\gamma_c+\gamma_a\tau_b\gamma_c+\gamma_a\gamma_b\tau_c)\notag\\
 &\quad+u(2+t)e_{y+1}(\gamma_a\tau_b\tau_c+\tau_a\gamma_b\tau_c+\tau_a\tau_b\gamma_c)
 +\bigl(2u^2e_y+(2+t)t^y\bigr)\tau_a\tau_b\tau_c.\label{eq:ss-three-positive}
\end{align}

\begin{theorem}[Three-member core groups]\label{thm:ss-three-core}
For a three-member core group of shape $(a,b,c,y)$,
$\Delta_V(A,B,C)=-t(1+t)Q$. The polynomial $Q$ has degree $n-2$ and positive coefficients in all degrees $0,\ldots,n-2$, and $Q(0)=2$ and $Q(-1)=(-1)^{n+1}$; so $t^{-1}\Delta_V(A,B,C)$ has the wrong sign in every coefficient and vanishes to order exactly $1$ at $t=-1$.
\end{theorem}
\begin{proof}
Let $F(a,b,c,y)$ be $-t(1+t)$ times~\eqref{eq:ss-three-Q}, defined for
$a,b,c,y\geq0$. In each variable it has the form $Ke_a+K't^a$, since
$e_{n-1}=(e_n-t^{n-1})/(1+t)$ and $e_{y+2}=u^2e_y+u\,t^y+t^{y+1}$. By
Lemma~\ref{lem:ss-equal-blocks} applied to $X_A$ (the members $B$ and $C$
have the elements of $X_C$ and $X_B$ outside it), it suffices to show
$\Delta=F$ at $a=0$ and $a=1$. If $a=0$, then $A=B\cup C$, and
$\Delta=-\Delta(B,C)$ by the remark after~\eqref{eq:ss-cone-form};
by~\eqref{eq:ss-two-small}, with $|B\setminus C|=c$, $|C\setminus B|=b$ and
$|B\cap C|=y$, this is $F(0,b,c,y)$, as $e_0=0$ and $\gamma_0=e_{-1}$. For
$a=1$, apply the lemma to $X_B$ ($A$ and $C$ have the elements of $X_C$ and
$X_A$ outside it); if $b=0$, then again $B$ is a union: $B=A\cup C$ with $A=X_C\cup Y$
and $C=X_A\cup Y$, and~\eqref{eq:ss-two-small} applies to $A,C$. For
$a=b=1$, apply the lemma to $X_C$ in the same way. For $a=b=c=1$, apply it
to $Y$ (each member has two elements outside $Y$). The two remaining values follow
from~\eqref{eq:ss-cone-form}. For $y=0$, only the cone where the three
coordinates are equal has all edges of size two, and
$\Delta=\chi_{K_3}(-t)=-t(1+t)(2+t)=F(1,1,1,0)$. For $y=1$, with
$V=\{1,2,3,4\}$ and $Y=\{4\}$, the cones with all edges of size at least two
are: all coordinates equal (dimension $1$, $\chi=\nu^4-3\nu^2+2\nu$); $4$
and two of $1,2,3$ on top (three cones of dimension $2$,
$\chi=\nu^2(\nu-1)^2$); and $1,2,3$ equal and above $4$ (dimension $2$,
$\chi=\nu^2(\nu-1)(\nu-2)$). So
$\Delta=(t^4-3t^2-2t)-3t^2(1+t)^2-t^2(1+t)(2+t)=-t(1+t)(3t^2+6t+2)=F(1,1,1,1)$.

The equality of the two expressions~\eqref{eq:ss-three-Q} and~\eqref{eq:ss-three-positive} for $Q$ follows from $e_k=u\,\gamma_k+\tau_k$, $2e_{y+2}-3t^{y+1}=2u^2e_y+(2+t)t^y$
and $e_y=u\,e_{y-1}+t^{y-1}$ (for $y=0$, $u^3u^{y-1}=u^2$). Each factor
in~\eqref{eq:ss-three-positive} has positive coefficients in every degree
from its lowest to its top, and $\gamma_k=0$ only for $k=1$. Consider the term of~\eqref{eq:ss-three-positive} with $\gamma$ at the blocks of size at least two and $\tau$ at the blocks of size
one. If one of $a,b,c$ equals $1$, it has degree $n-2$ and positive
coefficients in all degrees $0,\ldots,n-2$. If $a,b,c\geq2$, the first term
has positive coefficients in degrees $0,\ldots,n-3$, and
$u^2(2u\,e_y+(2+t)t^y)\tau_a\gamma_b\gamma_c$ in degrees $a-1,\ldots,n-2$; as
$a-1\leq n-3$, together they cover $0,\ldots,n-2$. The other terms add
nonnegative coefficients, and no term has degree above $n-2$. At $t=0$
only the first term
of~\eqref{eq:ss-three-Q} survives and gives $2$; at $t=-1$ only the first
term survives, with $2e_{y+2}(-1)-3(-1)^{y+1}=(-1)^y$ and
$e_k(-1)=(-1)^{k+1}$ for $k\geq1$.
\end{proof}

\begin{theorem}[A side formed by a three-member core group]\label{thm:ss-three-lambda}
Suppose that the distinct sets of one side form a three-member core group
of shape $(a,b,c,y)$, so $k=3$ and $N'=V$. Put $\hat e_x=(2+t)^x-u^x$,
recall $H_x-1=t(2+t)^x-u^{x+1}$ (Corollary~\ref{cor:ss-layered-formula}),
and let $\widetilde\Lambda=(-1)^{r-3}(2+t)^{-f}\Lambda(N_1,\ldots,N_r;N)$. Then
\begin{align*}
 \widetilde\Lambda&=-t\,u\bigl(2u^2\hat e_y+(2+t)u^y\bigr)\hat e_a\hat e_b\hat e_c
 +t\,u^2\hat e_y\bigl(\hat e_a\hat e_b(H_c-1)+\hat e_a(H_b-1)\hat e_c+(H_a-1)\hat e_b\hat e_c\bigr)\\
 &\quad-(H_y-1)(H_a-1)(H_b-1)(H_c-1)-(H_a+H_b+H_c-1),
\end{align*}
and $\widetilde\Lambda=-t(1+t)\Theta$ with $\Theta\in\mathbb Z[t]$ of degree
$n-2$ and positive coefficients in all degrees $0,\ldots,n-2$. So
$(-1)^{r-3}\Lambda$ has negative coefficients in degrees $1,\ldots,n+f$,
and the conclusion of Theorem~\ref{thm:ss-hyperforest} fails for this
side in every nonzero coefficient. Moreover $\Theta(-1)=1-y$, so $\widetilde\Lambda$
vanishes to order exactly $1$ at $t=-1$ if $y\neq1$; if $y=1$, the coefficient of
$(1+t)^2$ in $\widetilde\Lambda$ is $4-s_2$ with
$s_2=(a-1)(b-1)+(b-1)(c-1)+(c-1)(a-1)$.
\end{theorem}
The family is not Berge-acyclic, so this does not contradict
Theorem~\ref{thm:ss-hyperforest}. For the triangle (the shape $(1,1,1,0)$),
$\widetilde\Lambda=-t(1+t)(2+t)$; for the shape $(1,1,1,1)$,
$\widetilde\Lambda=-t(1+t)^2(3t+7)$.
\begin{proof}
For a $Z$ that is not allowed, put $T_Z=0$. By~\eqref{eq:ss-admissible},
$\widetilde\Lambda=\sum_Z T_Z$ over all $Z\subseteq V$, where $T_Z$ depends only on the
numbers $(a',b',c',y')$ of elements of $X_A,X_B,X_C,Y$ outside $Z$.
Write $A'=A\setminus Z$, $B'=B\setminus Z$, $C'=C\setminus Z$ and $Y'=Y\setminus Z$, and let $F$ be as in the proof of Theorem~\ref{thm:ss-three-core}. Then $T_Z=F(a',b',c',y')$ for all shapes except those with $y'=0$ and at least two of $a',b',c'$ zero. At these shapes a set is empty and $T_Z=0$, while $F=t\,h_x$ for the remaining one $x$ of $a',b',c'$ if $x\geq1$, and $F=-1$ if $x=0$. For the other shapes the equality holds as follows. For $a',b',c'\geq1$, it is Theorem~\ref{thm:ss-three-core}. For the shapes with one zero, one set is the union of the other two, as in the proof of Theorem~\ref{thm:ss-three-core}. For $a'=b'=0<c'$, Lemma~\ref{lem:ss-collapse}(2) and~\eqref{eq:ss-private} give
$T_Z=-t^2h_{c'}h_{y'}$. Finally, $a'=b'=c'=0$ gives
$\Delta(Y',Y',Y')=t\,h_{y'}$. In each variable,
$\sum_{x'}\binom{x}{x'}e_{x'}=\hat e_x$,
$\sum_{x'}\binom{x}{x'}t^{x'}=u^x$ and
$\sum_{x'}\binom{x}{x'}e_{x'-1}=(H_x-1)/(t\,u)$, which turns the sum of
$\binom{a}{a'}\binom{b}{b'}\binom{c}{c'}\binom{y}{y'}F(a',b',c',y')$ over
all shapes into the first three terms. From this we subtract the values
of $F$ at the exceptional shapes: by Corollary~\ref{cor:ss-layered-formula}
they add up to $H_a-1$ on the shapes $(a',0,0,0)$, and likewise for $b$
and $c$; the shape $(0,0,0,0)$, with value $-1$, lies on all three and is
subtracted only once, so the total is $H_a+H_b+H_c-1$.

Every $T_Z$ is divisible by $t\,u$, and only the shapes with
$a'=b'=c'=0$, $y'\geq2$ give positive terms $t\,h_{y'}$: the shapes with
$a',b',c'\geq1$ give $-t\,uQ$, those with one zero give
$-\Delta(B',C')\in-t\,u^2\mathbb Z_{\geq0}[t]$ by~\eqref{eq:ss-two-small}
and Lemma~\ref{lem:ss-two-member}, and those with two zeros give
$-t^2h_{c'}h_{y'}$. Fix $\xi_A\in X_A$, $\xi_B\in X_B$, $\xi_C\in X_C$, and
pair $Z=X_A\cup X_B\cup X_C\cup(Y\setminus Y')$ with
$Z\setminus\{\xi_A,\xi_B,\xi_C\}$, of shape $(1,1,1,y')$. Since $\gamma_1=0$,
the sum of the two terms is
$-t\,u\bigl(2e_{y'+2}-3t^{y'+1}-e_{y'-1}\bigr)$, and the coefficient of
$t^j$ in the bracket is $2\binom{y'+2}{j}-\binom{y'-1}{j}>0$ for
$j\leq y'-2$, $2\binom{y'+2}{j}>0$ for $j=y'-1,y'$, and $2(y'+2)-3>0$
for $j=y'+1$. So $\Theta$ has nonnegative
coefficients. The contribution of $Z=\varnothing$ to $\Theta$, or of the
pair containing it, is positive in all degrees $0,\ldots,n-2$, and only
$Z=\varnothing$ reaches degree $n$.

At $t=-1$, the terms of the shapes with one or two zeros are divisible by $u^2$. The
shapes with $a',b',c'\geq1$ contribute $Q(-1)=(-1)^{n'+1}$ each to
$\Theta(-1)$, where $n'=|V\setminus Z|$, in total $[y=0]$; the shapes
$(0,0,0,y')$ with $y'\geq2$ contribute $(-1)^{y'+1}$ each, in total
$1-y-[y=0]$. For $y=1$, the coefficient of $u^2$ in $\widetilde\Lambda$ is
$1$ from the shapes with $a',b',c'\geq1$, and
$1-(b-1)(c-1)$ from the shapes with $a'=0$, and likewise for $b'=0$ and
$c'=0$; in total $4-s_2$. Here each shape with $a',b',c'\geq1$ contributes $(dQ/dt)(-1)-Q(-1)$, and $(de_x/dt)(-1)/e_x(-1)$ is $-x$ for $x\geq2$ and $0$ for $x=1$.
\end{proof}

\begin{proposition}[Hanging one-member groups]\label{prop:ss-three-trees}
Suppose that the distinct sets $D_1,\ldots,D_k$ of one side each have at
least two elements, that three of them form a three-member core group
$g=\{A,B,C\}$ of shape $(a,b,c,y)$, that each of the others forms a group
alone, and that the incidence graph is connected. Let
$\widetilde\Lambda=(-1)^{r-k}(2+t)^{-f}\Lambda(N_1,\ldots,N_r;N)$. Then
$\widetilde\Lambda=-t(1+t)M$ with $M\in\mathbb Z[t]$ of degree $|N'|-2$
and positive coefficients in all degrees $0,\ldots,|N'|-2$. So the
conclusion of Theorem~\ref{thm:ss-hyperforest} fails for this side in
every nonzero coefficient.
\end{proposition}
\begin{proof}
Here $h_0=h_1=0$, as before Proposition~\ref{prop:ss-hyperforest-exact}.
Let $V=V_g$, and let $S_1,\ldots,S_m$ be the other sets. Every element
of $V$ lies on a cycle through $A$, $B$ and $C$: for $x\in A\cap B$ take
$A,x,B,\xi_A,C,\xi_B,A$ with $\xi_A\in X_A$ and $\xi_B\in X_B$, and
likewise for $x\in B\cap C$ and $x\in A\cap C$. As $S_i$ lies on no cycle, the tree in the
proof of Lemma~\ref{lem:ss-blocks} gives $S_i$ one element $r_i$ on the
path from $S_i$ to $g$. The other elements, $P_i=S_i\setminus\{r_i\}$,
lie in no member of $g$; the sets $P_i$ are pairwise disjoint and
disjoint from $V$, and $r_i$ lies in $V$ or in one $P_j$.

Let $T_Z$ be the term of $Z$ in~\eqref{eq:ss-admissible}, with $T_Z=0$
for a $Z$ that is not allowed, and put $X=Z\cap V$; let $a',b',c',y'$ be the
numbers of elements of $X_A,X_B,X_C,Y$ outside $Z$, as in the proof of
Theorem~\ref{thm:ss-three-lambda}. For an allowed $Z$ the
sets $A\setminus Z$, $B\setminus Z$, $C\setminus Z$ have a connected
incidence graph: by the cycle if $a',b',c'\geq1$, and otherwise one of
them contains the other two. The set $S_i\setminus Z$ loses its link
towards $g$ exactly when $r_i\in Z$, so Lemma~\ref{lem:ss-blocks} gives
\[
 T_Z=T_g(X)\prod_{i=1}^m t^{[r_i\in Z]}h_{|S_i\setminus Z|},\qquad
 T_g(X)=\Delta_{V\setminus X}(A\setminus X,B\setminus X,C\setminus X),
\]
with $T_g(X)=0$ if one of $A\setminus X$, $B\setminus X$, $C\setminus X$ has
at most one element; both sides vanish for a $Z$ that is not allowed. We sum
over the elements
outside $V$ first, recursively from the leaves of the tree. For an element $p$ let $W_p(0)$ and $W_p(1)$ be the
products of $\alpha_{S_i}$, respectively $\beta_{S_i}$, over the $i$ with
$r_i=p$ (empty products are $1$), where for $S=\{r\}\cup P$
\[
 \alpha_S=\sum_{K\subseteq P}h_{1+|K|}W_K,\qquad
 \beta_S=\sum_{\varnothing\neq K\subseteq P}t\,h_{|K|}W_K,\qquad
 W_K=\prod_{p\in K}W_p(0)\prod_{p\in P\setminus K}W_p(1);
\]
here $K$ is the set of elements of $P$ outside $Z$, and $\alpha_S$,
$\beta_S$ collect the terms with $r\notin Z$, respectively $r\in Z$. Then
$\widetilde\Lambda=\sum_{X\subseteq V}T_g(X)\prod_{v\in V}W_v([v\in X])$.
By induction from the leaves, $W_p(0)\geq W_p(1)\geq0$ coefficientwise:
if this holds on $P$, then $\alpha_S,\beta_S\geq0$, and as
$h_{j+1}-t\,h_j=(1+t)^j$ for $j\geq1$,
$\alpha_S-\beta_S=\sum_{\varnothing\neq K\subseteq P}(1+t)^{|K|}W_K\geq0$;
products keep the order, as
$w_1w_2-w_1'w_2'=w_1(w_2-w_2')+(w_1-w_1')w_2'$.

By the proof of Theorem~\ref{thm:ss-three-lambda}, $T_g(X)$ lies in
$-t(1+t)\mathbb Z_{\geq0}[t]$, except for the full collapses
$X=X_A\cup X_B\cup X_C\cup(Y\setminus Y')$ with $|Y'|=y'\geq2$, where
$T_g(X)=t\,h_{y'}$. Pair each full collapse $X$ with
$X\setminus\{\xi_A,\xi_B,\xi_C\}$, of shape $(1,1,1,y')$, for fixed
$\xi_A,\xi_B,\xi_C$ as there. The two terms share the factor
$W^*=\prod_{v\in V\setminus\{\xi_A,\xi_B,\xi_C\}}W_v([v\in X])\geq0$,
and their sum is
\[
 -t(1+t)W^*\Bigl(\bigl(2e_{y'+2}-3t^{y'+1}\bigr)\prod_\xi W_\xi(0)
 -e_{y'-1}\prod_\xi W_\xi(1)\Bigr),
\]
where the bracket is at least
$\bigl(2e_{y'+2}-3t^{y'+1}-e_{y'-1}\bigr)\prod_\xi W_\xi(0)\geq0$. So $\widetilde\Lambda=-t(1+t)M$, where $M$ is the sum of $-T/(t(1+t))$ over the unpaired terms $T$ and over the sums $T$ of the pairs; each of these summands has nonnegative coefficients. The contribution of $X=\varnothing$ is
$Q\prod_{v\in V}W_v(0)$, with $Q$ as in
Theorem~\ref{thm:ss-three-core}; if $a=b=c=1$ and $y\geq2$, then
$X=\varnothing$ is paired, and the pair contributes at least
$\bigl(2e_{y+2}-3t^{y+1}-e_{y-1}\bigr)\prod_{v\in V}W_v(0)$. As
$\alpha_S\geq h_{|S|}\prod_{p\in P}W_p(0)$ (its term $K=P$), induction
gives $\prod_{v\in V}W_v(0)\geq\prod_ih_{|S_i|}$. Here $Q$ and
$2e_{y+2}-3t^{y+1}-e_{y-1}$ have positive coefficients in all degrees from $0$ to $n-2$, and $h_s$ in all degrees from $0$ to $s-1$. So $M$ has positive coefficients in all degrees $0,\ldots,n-2+\sum_i(|S_i|-1)=|N'|-2$, by
Lemma~\ref{lem:ss-blocks}. Finally $\deg T_Z\leq|N'\setminus Z|$, so
$\deg M\leq|N'|-2$.
\end{proof}

When some groups are three-member core groups, Theorem~\ref{thm:ss-leading} keeps
its form if $\kappa(Z)$ is defined as $k$ minus the order of $T_Z$ at $t=-1$.

\begin{theorem}[The leading term with three-member groups]\label{thm:ss-three-leading}
Suppose that $D_1,\ldots,D_k$ each have at least two elements and that
every group has at most two members or is a three-member
core group (that is, every element of $V_g$ lies in at least two members of $g$). For an allowed $Z$ with $T_Z\neq0$ let
$\kappa(Z)=k-\operatorname{ord}_{t=-1}T_Z$, let $\kappa^*$ be the largest
$\kappa(Z)$, and let $E=\sum(-1)^{|Z|}$ over the $Z$ with $T_Z\neq0$ and
$\kappa(Z)=\kappa^*$ ($\kappa^*=E=0$ if every $T_Z$ vanishes). Then:
\begin{enumerate}
\item[(1)] $T_Z=(1+t)^{k-\kappa(Z)}P_Z$ with $P_Z(-1)=(-1)^{|N'\setminus Z|+k}$;
\item[(2)] $\kappa(Z)$ is the sum, over the groups, of the following numbers: $1$ for a collapsing two-member group; $0$ for any other group with at most two members, also when its two reduced sets meet in at most one element, so that the group splits into two one-member groups;
and, for a three-member core group of shape $(a',b',c',y')$ after
deleting $Z$, $2$ if $a',b',c'\geq1$ or $a'=b'=c'=0$, and $1$ otherwise;
\item[(3)] $\Lambda(N_1,\ldots,N_r;N)=(-1)^{r-k}(2+t)^f(1+t)^{k-\kappa^*}R$
with $R\in\mathbb Z[t]$ and $R(-1)=(-1)^{|N'|+k}E$. If $E\neq0$ the order of
vanishing at $t=-1$ is exactly $k-\kappa^*$, and otherwise at least
$k-\kappa^*+1$.
\end{enumerate}
If some group has three members and some $T_Z\neq0$, then
$\kappa^*\geq1$, so if moreover $E\neq0$, the conclusion of
Theorem~\ref{thm:ss-hyperforest} fails for this side.
\end{theorem}
\begin{proof}
As in the proof of Theorem~\ref{thm:ss-pendant}, the groups of
$(D_j\setminus Z)_j$ refine those of the family. For a three-member core
group with $T_Z\neq0$, the reduced sets cover $V_g\setminus Z$ and form one
reduced group: for $a',b',c'\geq1$ by the cycle, and otherwise each case
($A'=B'\cup C'$, or $A'=B'\supseteq C'=Y'$, or $A'=B'=C'$) gives two pairs
that share at least two elements. Let $m(g')$ be the number of indices $j$
with $D_j\setminus Z$ in the reduced group $g'$, so $\sum m(g')=k$. By Lemma~\ref{lem:ss-blocks}, $T_Z=t^{\omega(Z)}\prod\delta_{g'}$. In every case $\delta_{g'}=\varepsilon(1+t)^{v(g')}\psi$ with $\varepsilon=\pm1$ and $|\psi(-1)|=1$; the sum of $m(g')-v(g')$ over the reduced groups $g'$ of one group equals its number in (2); and $\varepsilon\psi(-1)=(-1)^{|V_{g'}|-1+m(g')}$. For one or two members, this follows from the proof of Theorem~\ref{thm:ss-leading}. For three members, it follows from the values in the proof of Theorem~\ref{thm:ss-three-lambda} ($-(1+t)Q$, the union
case by~\eqref{eq:ss-two-small}, $-t\,h_xh_{y'}$ with $x\geq2$, and
$h_{y'}$), where $\varepsilon\psi(-1)=(-1)^{|V_{g'}|}$. With
$|N'\setminus Z|=\omega(Z)+\sum(|V_{g'}|-1)$ this gives (1) and (2), and (3)
follows as in the proof of Theorem~\ref{thm:ss-leading}.
\end{proof}
For one three-member core group, $\kappa^*=2$ and $E=(-1)^n(y-1)$, which
gives $\Theta(-1)=1-y$ in Theorem~\ref{thm:ss-three-lambda}. The core condition is needed in (1): for the sets $\{1,2,3\}$, $\{0,2\}$ and $\{0,1\}$, the term
of $Z=\varnothing$ is $-t(1+t)^2$, with the sign opposite to (1).
Three-member groups with an element in only one member are not covered.

\paragraph{Trees of groups.}
Theorems~\ref{thm:ss-pendant} and~\ref{thm:ss-three-lambda}, and Proposition~\ref{prop:ss-three-trees}, concern special trees of groups.
We now allow any side whose groups are single sets, two-member groups or three-member core groups. Let the distinct sets $D_1,\ldots,D_k$ of
one side each have at least two elements, and put
$\widetilde\Lambda=(-1)^{r-k}(2+t)^{-f}\Lambda(N_1,\ldots,N_r;N)$, so that
$\widetilde\Lambda=\sum_ZT_Z$ over all $Z\subseteq N'$
by~\eqref{eq:ss-admissible}, with $T_Z=0$ for a $Z$ that is not
allowed. As $\Lambda$ is multiplicative over families on disjoint
sets, we assume that the incidence graph is connected. By
Lemma~\ref{lem:ss-blocks} and its proof, the graph whose nodes are the
groups and the elements lying in at least two sets $V_g$ is then a tree. Fix a
group $g_0$. Every other group $g$ has a \emph{root} $r_g\in V_g$, the
element of $V_g$ on the path from $g$ to $g_0$. For $X\subseteq V_g$ let
$T_g(X)=\Delta_{V_g\setminus X}\bigl((D\setminus X)_{D\in g}\bigr)$, with
$T_g(X)=0$ if a member keeps at most one element; for a one-member group $\{S\}$, $T_g(X)=t\,h_{|S\setminus X|}$ by Proposition~\ref{prop:ss-hyperforest-exact}.

\begin{lemma}[Tree sum]\label{lem:ss-tree-sum}
For a group $g\neq g_0$ and polynomials $W_v(0),W_v(1)$ at the elements
$v\in V_g\setminus\{r_g\}$ put
\[
 W_g(0)=\sum_{X}t^{-1}T_g(X)\prod_{v}W_v([v\in X]),\qquad
 W_g(1)=\sum_{X}T_g(X\cup\{r_g\})\prod_{v}W_v([v\in X]),
\]
summed over $X\subseteq V_g\setminus\{r_g\}$, with $v$ in
$V_g\setminus\{r_g\}$. For an element $v$ let $W_v(0)$ and $W_v(1)$ be
the products of the $W_g(0)$, respectively $W_g(1)$, over the groups $g$
with $r_g=v$ (empty products are $1$); this defines them recursively from
the leaves of the tree. Then
\[
 \widetilde\Lambda=\sum_{X\subseteq V_{g_0}}T_{g_0}(X)\prod_{v\in V_{g_0}}W_v([v\in X]).
\]
\end{lemma}
For a one-member group $g=\{S\}$ these are the $\alpha_S$ and $\beta_S$ of the proof of Proposition~\ref{prop:ss-three-trees}; that proposition is the case of
a three-member core group $g_0$ with one-member groups below it.
\begin{proof}
First,
$T_Z=T_{g_0}(Z\cap V_{g_0})\prod_{g\neq g_0}t^{-[r_g\notin Z]}T_g(Z\cap V_g)$.
If $Z$ is not allowed, some $D_j\setminus Z$ has at most one element,
and $D_j$ lies in one group, so both sides vanish. Otherwise, a
$2$-connected block of the incidence graph of $(D_j\setminus Z)_j$ is a
$2$-connected subgraph of the incidence graph of $(D_j)_j$, so it lies in one of its $2$-connected blocks, and the groups of $(D_j\setminus Z)_j$ refine those of
$(D_j)_j$. Lemma~\ref{lem:ss-blocks}, applied to $(D_j\setminus Z)_j$ and
to the members of each $g$ minus $Z$, gives
$T_Z=t^{\omega(Z)-\sum_g\omega_g(Z)}\prod_gT_g(Z\cap V_g)$, with
$\omega_g(Z)$ the number of components for the members of $g$ minus $Z$.
Add the groups, starting with $g_0$, in an order in which each $g\neq g_0$
meets the earlier ones only in $r_g$: if $r_g\notin Z$, it joins a
component of $g$ to an earlier one, and otherwise nothing is joined; so
$\omega(Z)=\sum_g\omega_g(Z)-|\{g\neq g_0:r_g\notin Z\}|$. Second, every
element lies in exactly one of the sets $V_{g_0}$ and $V_g\setminus\{r_g\}$,
$g\neq g_0$; split $Z$ accordingly and sum from the leaves to $g_0$.
\end{proof}

\begin{lemma}[A cone]\label{lem:ss-cone}
Let $\mathcal K$ be the set of pairs $x_1(1,1)+x_2(1,0)+x_3(1+t,-t)$ with
$x_1,x_2,x_3\in\mathbb Z_{\geq0}[t]$. Then $\mathcal K$ is closed under
sums, under multiplication by $\mathbb Z_{\geq0}[t]$ and under the
componentwise product. A pair $(w_0,w_1)$ of polynomials lies in
$\mathcal K$ if and only if $w_1$ has a nonnegative constant term and
$w_0-w_1-(1+2t)x\geq0$, where $-t\,x$ is the sum of the terms of $w_1$
with negative coefficients.
\end{lemma}
\begin{proof}
The pair $(1,1)$ is the unit, $(1,0)(w_0,w_1)=w_0(1,0)$, and
$(1+t,-t)^2=t^2(1,1)+(1+2t)(1,0)$; the rest is bilinearity. If
$(w_0,w_1)=x_1(1,1)+x_2(1,0)+x_3(1+t,-t)$, then $x_1=w_1+t\,x_3$ and
$x_2=w_0-w_1-(1+2t)x_3$; the least $x_3\geq0$ with $w_1+t\,x_3\geq0$ is
$x$, and $x_2$ decreases in $x_3$. (The representation is not unique, as
$(1+t,-t)+t(1,1)=(1+2t)(1,0)$.)
\end{proof}

\begin{proposition}[Reduction]\label{prop:ss-reduction}
Put $s_g=1$ if $g$ is a three-member core group and $s_g=0$ otherwise,
and $s=\sum_gs_g$. Suppose that $(-1)^{s_g}(W_g(0),W_g(1))\in\mathcal K$
for every group $g\neq g_0$ whenever the pairs $(W_v(0),W_v(1))$ with $v\in V_g\setminus\{r_g\}$ all lie in $\mathcal K$, and that
$(-1)^{s_{g_0}}\sum_{X}T_{g_0}(X)\prod_vW_v([v\in X])\geq0$ whenever the pairs $(W_v(0),W_v(1))$ with $v\in V_{g_0}$ all lie in $\mathcal K$. Then
$(-1)^s\widetilde\Lambda\geq0$. Each condition holds for all pairs in
$\mathcal K$ as soon as it holds when every pair is $(1,1)$, $(1,0)$ or
$(1+t,-t)$.
\end{proposition}
\begin{proof}
For $g\neq g_0$ let $s(g)$ be the sum of $s_{g'}$ over $g$ and the groups
$g'$ below it. By induction from the leaves,
$(-1)^{s(g)}(W_g(0),W_g(1))\in\mathcal K$: at an element with no group
below it the pair is $(1,1)$; otherwise, by Lemma~\ref{lem:ss-cone},
$(-1)^{\sigma_v}(W_v(0),W_v(1))\in\mathcal K$, where $\sigma_v$ is the sum
of $s(g)$ over the groups $g$ with $r_g=v$, and since $W_g(0)$, $W_g(1)$
are linear in each pair, these signs factor out. At $g_0$,
Lemma~\ref{lem:ss-tree-sum} gives $(-1)^s\widetilde\Lambda\geq0$. The last
claim holds since the conditions are linear in each pair and
$\mathcal K$ is closed under sums and $\mathbb Z_{\geq0}[t]$-multiples.
\end{proof}

\begin{theorem}[Sign flip]\label{thm:ss-trees}
Suppose that the distinct sets $D_1,\ldots,D_k$ of one side each have at
least two elements, and that every group is a single set, a two-member group neither of whose members contains the other, or a three-member
core group. Let $s$ be the number of three-member core groups. Then
\[
 (-1)^{r-k+s}\Lambda(N_1,\ldots,N_r;N)\in(2+t)^f\mathbb Z_{\geq0}[t].
\]
If both sides satisfy these hypotheses, then
$(-1)^{k+s}\mathcal M_C(Y)\in(2+t)^f\mathbb Z_{\geq0}[t]$, where now $k$ and $f$ are counted over both sides, as in Theorem~\ref{thm:ss-hyperforest}, and $s$ is the total number of three-member core groups.
\end{theorem}
For the three-member core groups, the proof uses an exact computer check
of finitely many polynomial inequalities.\footnote{It checks the fifteen
identities of Step~6, the identity for $\Xi$, and the inequalities at all
generator tuples, in exact integer polynomial arithmetic (Python~3 with
SymPy; about one minute on one core). The ancillary files accompany this
paper: the program \texttt{block\_cone\_certificate.py}, with SHA-256
\texttt{0bcaa32e4bb5bfc1\allowbreak 59461913004d4cc0\allowbreak
ec0d43901e2dcf1c\allowbreak c856f8d658b79304}, and its output
\texttt{block\_cone\_certificate\_output.txt}, whose checksum is listed in
the ancillary file \texttt{README.txt}.}

\begin{corollary}[Incomparable members]\label{cor:ss-incomparable}
If the distinct sets of one side each have at least two elements and each of its groups is a single set or a two-member group neither of whose members contains the other, then
$(-1)^{r-k}\Lambda(N_1,\ldots,N_r;N)\in(2+t)^f\mathbb Z_{\geq0}[t]$. If
both sides are of this kind, then
$(-1)^k\mathcal M_C(Y)\in(2+t)^f\mathbb Z_{\geq0}[t]$, where now $k$ and $f$ are counted over both sides, as in Theorem~\ref{thm:ss-hyperforest}.
\end{corollary}
Unlike Theorem~\ref{thm:ss-pendant}, this gives no factor $(1+t)^k$: for the two-member group $\{\{1,2,3\},\{2,3,4\}\}$ ($r=k=2$, $f=0$) only $Z=\varnothing$, $\{2\}$, $\{3\}$ and $\{1,4\}$ contribute, and
$\Lambda=t(1+t)^2(1+2t)+2t(1+t)^2-t(1+t)=t(1+t)(2+t)(1+2t)$, of order
$1<k$ at $t=-1$; here $Z=\{1,4\}$ makes the two sets equal. The proof of Corollary~\ref{cor:ss-incomparable}, Steps~1--5 below, uses no computer.

\begin{proof}[Proof of Theorem~\ref{thm:ss-trees}]
By Proposition~\ref{prop:ss-reduction} it suffices to check both
conditions for one group, for every choice of its root, when every pair
is $(1,1)$, $(1,0)$ or $(1+t,-t)$. We call
\[
 \sum_{X\subseteq V_g}T_g(X)\prod_{v\in V_g}W_v([v\in X])
\]
the \emph{sum} of $g$. For a set $X$ of elements carrying
such pairs and $K\subseteq X$ (the kept elements) put
$W_K=\prod_{v\in K}W_v(0)\prod_{v\in X\setminus K}W_v(1)$ and
\[
 \bar\mu_X=\sum_Ku^{|K|}W_K=\prod_{v\in X}\bigl(uW_v(0)+W_v(1)\bigr),\qquad
 \bar\zeta_X=W_\varnothing=\prod_{v\in X}W_v(1),
\]
$\bar e_X=\sum_Ke_{|K|}W_K$ (with $e_0=0$),
$\bar\eta_X=t\bar\mu_X-u(\bar\mu_X-\bar e_X)$ and
$\bar\beta_X=\sum_{K\neq\varnothing}t\,h_{|K|}W_K=\bar\eta_X+\bar\zeta_X$.
If $i$ of the pairs on $X$ are $(1,1)$, $j$ are $(1,0)$ and $l$ are $(1+t,-t)$, then
\[
 \bar\mu_X=(2+t)^iu^j(1+t+t^2)^l,\qquad
 \bar\mu_X-\bar e_X=\sum_Kt^{|K|}W_K=u^it^{j+2l},\qquad
 \bar\zeta_X=[j=0](-t)^l.
\]
Put $\iota_X=[j=l=0]$ and $\vartheta_X=[j=0<l](-t)^l$, so
$\bar\zeta_X=\iota_X+\vartheta_X$, and $\bar\eta^+_X=\bar\eta_X+\iota_X$, so
$\bar\beta_X=\bar\eta^+_X+\vartheta_X$. Inequalities are coefficientwise.
For a polynomial $\phi$, we write $[t^j]\phi$ for the coefficient of $t^j$ in $\phi$; these square brackets are not a condition. We write $|\phi|$ for the polynomial whose coefficients are the absolute values of those of $\phi$, so $|\phi+\phi'|\leq|\phi|+|\phi'|$ and $|\phi\phi'|\leq|\phi|\,|\phi'|$.

\emph{Step 1: one block.}
(a) $\bar e_X\geq0$, and $\bar e_X\geq1$ if $X\neq\varnothing$: termwise
$(2+t)^i\geq u^i$, $u^j\geq t^j$, $(1+t+t^2)^l\geq t^{2l}$, and the
constant term of $\bar e_X$ is $2^i-\iota_X$.
(b) $0\leq\bar\eta^+_X\leq t\bar e_X$: if $j\geq1$ then
$t\bar\mu_X\geq tu^i\,u\,t^{j-1}t^{2l}=u(\bar\mu_X-\bar e_X)$, and if $l\geq1$
then $(1+t+t^2)^l\geq u\,t^{2l-1}$ gives the same; if $j=l=0$ then
$\bar\eta^+_X=t(2+t)^i-u^{i+1}+1=H_i\geq0$ by
Corollary~\ref{cor:ss-layered-formula}; and
$\bar\eta^+_X=t\bar e_X-(u^it^{j+2l}-\iota_X)$.
(c) $\bar\beta_X\geq0$: this is (b) unless $j=0<l$, and then
$[t^l]\bar\eta_X=[t^{l-1}]\bar\mu_X\geq1$, since $u^it^{2l}$ has order
$2l>l$.
(d) If $j=0<l$, every coefficient of $\bar e_X$ in degrees
$0,\ldots,2l-1$ is at least $1$, and
$\bar\mu_X\geq t^{l-1}(1+t+t^2)$: the coefficients of $(1+t+t^2)^l$ in
degrees $0,\ldots,2l$ are at least $1$.
(e) $|\bar\zeta_X|\leq\bar\mu_X$; if $X\neq\varnothing$, then
$|\bar\zeta_X|\leq\bar e_X$, $|\vartheta_X|\leq t\bar e_X$ and
$\bar\beta_X\leq u\bar e_X$, by (a), (d) and
$\bar\beta_X=t\bar e_X-u^it^{j+2l}+\bar\zeta_X$.
(f) If $j=l=0<i$, then $H_i\leq t(\bar e_X-1)$, as $u^i-1\geq t$.

\emph{Step 2: single sets.} For $g=\{S\}$ with root $r$ and
$P=S\setminus\{r\}$, the identity $h_{1+n}=u\,e_n$ gives $W_g(0)=u\bar e_P$ and
$W_g(1)=\bar\beta_P$, so $W_g(1)\geq0$ and
$W_g(0)-W_g(1)=\bar\mu_P-\bar\zeta_P\geq0$ by (c) and (e): the pair is
$W_g(1)(1,1)+(W_g(0)-W_g(1))(1,0)\in\mathcal K$. For $g_0=\{S\}$ the
sum is $\bar\beta_S\geq0$.

\emph{Step 3: the sum of a two-member group.} Let $g=\{A,B\}$ with
blocks $P=A\setminus B$, $Q=B\setminus A$, $C=A\cap B$, where $P,Q\neq\varnothing$.
For kept parts of sizes $p',q',c'$, the proof of
Lemma~\ref{lem:ss-two-member} gives
$T_g=t^{p'+q'+c'}\bigl(a_{p'}a_{q'}a_{c'}(1+t^{-1})^2-(a_{p'}-1)(a_{q'}-1)(a_{c'}-1)\bigr)$,
with $a_n$ as in that proof, whenever both
members keep an element: for $c'\geq2$ by that lemma (this includes the cases $p'=0$, $q'=0$ and $A'=B'$, where $A'$ and $B'$ are the kept parts of $A$ and $B$); for $c'=1$ and for $c'=0$ by
Lemma~\ref{lem:ss-blocks}, as $t\,h_{p'+1}h_{q'+1}$ and
$t^2h_{p'}h_{q'}$ (both $0$, like $T_g$, when a member keeps one
element). Since $t^na_n=t\,e_n$ and $t^n(a_n-1)=t\,h_n$ for
$n\geq1$, and $a_0=0$, summing over all kept parts gives
$t\,u^2\bar e_P\bar e_Q\bar e_C-\bar\eta_P\bar\eta_Q\bar\eta_C$; the choices of kept parts for which a member becomes empty, where the formula gives $-t\,h_{q'}$, $-t\,h_{p'}$
or $1$ instead of $0$, add up to
$-\bar\zeta_C(\bar\zeta_P\bar\eta_Q+\bar\zeta_Q\bar\eta_P+\bar\zeta_P\bar\zeta_Q)$.
So the sum $R(P,Q,C)$ of $g$ is
\begin{equation}\label{eq:ss-pair-sum}
 R=t\,u^2\bar e_P\bar e_Q\bar e_C-\bar\eta_P\bar\eta_Q\bar\eta_C
 +\bar\zeta_C(\bar\zeta_P\bar\eta_Q+\bar\zeta_Q\bar\eta_P+\bar\zeta_P\bar\zeta_Q).
\end{equation}

\emph{Step 4: $R\geq0$ for $P,Q\neq\varnothing$ and any $C$.} Substituting $\bar\eta=\bar\eta^+-\iota$ and $\bar\zeta=\iota+\vartheta$ gives
\begin{align*}
 R&=S_0+\iota_P\bar\eta^+_Q\bar\eta^+_C+\iota_Q\bar\eta^+_P\bar\eta^+_C
 +\iota_C\bar\beta_P\bar\beta_Q-\iota_P\iota_Q\bar\beta_C+\vartheta_C\Psi,\\
 S_0&=t\,u^2\bar e_P\bar e_Q\bar e_C-\bar\eta^+_P\bar\eta^+_Q\bar\eta^+_C,\qquad
 \Psi=\bar\eta^+_P\bar\zeta_Q+\bar\eta^+_Q\bar\zeta_P+\vartheta_P\vartheta_Q,
\end{align*}
and by (b), $S_0\geq(t+2t^2)\bar e_P\bar e_Q\bar e_C+t^2\bar e_P\bar e_Q(\bar\mu_C-\bar e_C-\iota_C)\geq0$,
with $\bar e_P,\bar e_Q\geq1$. If $\vartheta_C=0$, the only negative term is
$-\bar\beta_C$, when $\iota_P=\iota_Q=1$, and then $S_0-\bar\beta_C\geq
2t^2\bar e_C+(1+t^2)(\bar\mu_C-\bar e_C-\iota_C)\geq0$.
Let $\vartheta_C=\pm t^l$, $l\geq1$. If $\iota_P\iota_Q=0$, then by (b)
and (e) $|\Psi|\leq(1+2t)\bar e_P\bar e_Q$, and $t^l\leq t\bar e_C$
by (d), so $\vartheta_C\Psi\geq-(t+2t^2)\bar e_P\bar e_Q\bar e_C$. If $\iota_P=\iota_Q=1$, where $P$ and $Q$ have $p$ and $q$ elements, then $\Psi=H_p+H_q\geq0$ and $\bar\beta_C=t\bar e_C-u^it^{2l}+\vartheta_C$;
for $l$ even, $R\geq2t^2\bar e_C-t^l\geq0$ by (d); for $l$ odd,
$\vartheta_C\Psi\geq-t\bar e_C\cdot t(\bar e_P+\bar e_Q)$ and
$R\geq t\bar e_C\bigl((\bar e_P\bar e_Q-1)+t\bar e_P(\bar e_Q-1)+t\bar e_Q(\bar e_P-1)\bigr)\geq0$.

\emph{Step 5: the pairs $(W_g(0),W_g(1))$ of a two-member group.} For $W_g(0)$, give the root the pair $(1,0)$, and then divide by $t$; for $W_g(1)$, give it the pair $(0,1)$. Write $\bar\mu_0,\bar e_0,\bar\zeta_0,\ldots$ for the quantities of the block of the root without the root.

\emph{(i) $r\in C$.} Then $W_g(1)=R(P,Q,C\setminus\{r\})\geq0$
by Step~4 and
$W_g(0)-W_g(1)=\bar\mu_0L+\bar\zeta_0L'$ with
$L=u^2\bar e_P\bar e_Q-\bar\eta_P\bar\eta_Q\geq0$ and
$L+L'=u^2\bar e_P\bar e_Q-\bar\beta_P\bar\beta_Q\geq0$ by (a), (b), (c), (e). For
$\bar\zeta_0\geq0$ this gives $W_g(0)-W_g(1)=(\bar\mu_0-\bar\zeta_0)L+\bar\zeta_0(L+L')\geq0$.
For $\bar\zeta_0=-t^l$ ($l$ odd), $-L'=\Psi-\iota_P\iota_Q$; if
$\iota_P\iota_Q=0$, then $L\geq(1+2t)\bar e_P\bar e_Q$, $|\Psi|\leq(2t+t^2)\bar e_P\bar e_Q$
and $\bar\mu_0(1+2t)\geq t^{l-1}(1+t+t^2)(1+2t)\geq t^l(2t+t^2)$ by (d), so
$W_g(0)-W_g(1)=\bar\mu_0L+t^l\Psi\geq0$; if $\iota_P=\iota_Q=1$, then
$L\geq2t$ and $W_g(0)-W_g(1)\geq2t\bar\mu_0-t^l\geq0$. 

\emph{(ii) $r\in P$ and $P\neq\{r\}$.} Then $W_g(1)=R(P\setminus\{r\},Q,C)\geq0$ and
$W_g(0)-W_g(1)=\bar\mu_0L_1+(\bar\mu_0-\bar\zeta_0)\bar\zeta_C\bar\beta_Q$ with
$L_1=u^2\bar e_Q\bar e_C-\bar\beta_C\bar\eta_Q\geq u\bar e_Q\bar e_C$, which is
enough if $\bar\zeta_C\geq0$, by (c) and (e); for $\bar\zeta_C=-t^l$ also $\bar\beta_C\leq t\bar e_C$, so $L_1\geq(1+2t)\bar e_Q\bar e_C$,
$\bar e_C\geq t^{l-1}u$, and
$W_g(0)-W_g(1)\geq t^{l-1}u\bar e_Q\bigl(\bar\mu_0u-t|\bar\zeta_0|\bigr)\geq0$.
In cases (i) and (ii) the pair is $W_g(1)(1,1)+(W_g(0)-W_g(1))(1,0)$. 

\emph{(iii) $P=\{r\}$.} Then $W_g(0)=u^2\bar e_Q\bar e_C$ and $W_g(1)=\bar\beta_C\bar\eta_Q$.
If $\iota_Q=0$, then $W_g(1)\geq0$ and $W_g(0)-W_g(1)\geq u\bar e_Q\bar e_C$.
If $\iota_Q=1$, where $Q$ has $q$ elements, take $x_3=\bar\beta_C/t$: then
$x_1=\bar\beta_CH_q\geq0$ and, with $\bar\beta_C=t\bar e_C-\rho_C$,
$\rho_C=\bar\mu_C-\bar e_C-\bar\zeta_C$ (a multiple of $t$, and
$\rho_C\geq-t^l$ with $l\geq2$ if it has a negative term),
$x_2=u^2\bar e_Q\bar e_C-\bar\beta_CH_q-u\bar\beta_C/t\geq u(t\bar e_C+\rho_C/t)\geq0$
by (a), (e), (f) and (d). Steps 4 and 5 hold for $Q$ in place of $P$.

\emph{Step 6: three-member core groups.} Here the pairs must be
multiplied by $-1$. In this step, for a block $X$, let $\bar\pi_X=\bar\mu_X-\bar e_X$. Let $g=\{A,B,C\}$ (now $C$ is a member) have the blocks
$X_A,X_B,X_C,Y$. Summing
the formula of the proof of Theorem~\ref{thm:ss-three-lambda},
$T_g=F(a',b',c',y')$ with the exceptions there, over all kept parts as in Step~3 (the factors $e_n$, $\gamma_n=e_{n-1}$, $u^n$ and $t^n$ give $\bar e$, $\bar\mu/u-\bar\pi/t$, $\bar\mu$ and $\bar\pi$, respectively), and removing the exceptional
parts by inclusion and exclusion, gives minus the sum of $g$ as
\begin{align*}
 \Xi={}&t(2+3t)\bar\mu_A\bar\mu_B\bar\mu_C\bar\mu_Y
 -t\,u(\bar\mu_Y+\bar\pi_Y)\textstyle\sum\bar\mu_A\bar\mu_B\bar\pi_C
 +t\,u\,\bar\pi_Y\sum\bar\mu_A\bar\pi_B\bar\pi_C
 +u\,\bar\pi_A\bar\pi_B\bar\pi_C\bar\pi_Y\\
 &+\bar\zeta_Y\bigl(\textstyle\sum\bar\zeta_A\bar\zeta_B\bar\eta_C+2\bar\zeta_A\bar\zeta_B\bar\zeta_C\bigr),
\end{align*}
each sum over the three choices of the special block among $X_A,X_B,X_C$
(written with the indices $A,B,C$). The polynomial $\Xi$ is linear in each of the vectors $\mathbf b_X=(\bar\mu_X,\bar\pi_X,\bar\zeta_X)$. Adding to $X$ an element whose pair is $(1,1)$, $(1,0)$ or $(1+t,-t)$ multiplies $\mathbf b_X$ componentwise by $m_1=(2+t,u,1)$, $m_2=(u,t,0)$ or $m_3=(1+t+t^2,t^2,-t)$, respectively, and $\mathbf b_\varnothing=\mathbf d=(1,1,1)$. Let $\mathcal V$ be the set of combinations, with
coefficients in $\mathbb Z_{\geq0}[t]$, of
\[
 \mathbf d=(1,1,1),\quad \mathbf x=(1,0,0),\quad \mathbf y=(t,t,0),\quad
 \mathbf z_1=(u,0,-t),\quad \mathbf z_2=\bigl(u(1+t+t^2),0,t^2\bigr).
\]
Then $m_i\mathcal V\subseteq\mathcal V$, since
\begin{align*}
 &m_1\mathbf d=\mathbf d+\mathbf x+\mathbf y,\quad m_1\mathbf x=(2+t)\mathbf x,\quad
 m_1\mathbf y=u\mathbf y+t\mathbf x,\\
 &m_1\mathbf z_1=\mathbf z_1+u^2\mathbf x,\quad m_1\mathbf z_2=\mathbf z_2+u^2(1+t+t^2)\mathbf x,\\
 &m_2\mathbf d=\mathbf x+\mathbf y,\quad m_2\mathbf x=u\mathbf x,\quad m_2\mathbf y=t\mathbf y+t\mathbf x,\\
 &m_2\mathbf z_1=u^2\mathbf x,\quad m_2\mathbf z_2=u^2(1+t+t^2)\mathbf x,\\
 &m_3\mathbf d=\mathbf z_1+t\mathbf y,\quad m_3\mathbf x=(1+t+t^2)\mathbf x,\quad
 m_3\mathbf y=t^2\mathbf y+(t+t^2)\mathbf x,\\
 &m_3\mathbf z_1=\mathbf z_2,\quad m_3\mathbf z_2=t^2\mathbf z_1+u(1+2t+2t^2+2t^3+t^4)\mathbf x.
\end{align*}
So every $\mathbf b_X$ lies in $\mathcal V$, and $\mathbf b_X$ lies in the cone
$\mathcal V_1$ spanned by the fifteen vectors $m_i\mathbf v$,
$\mathbf v\in\{\mathbf d,\mathbf x,\mathbf y,\mathbf z_1,\mathbf z_2\}$,
if $X\neq\varnothing$. By linearity, $\Xi\geq0$ follows from $\Xi\geq0$ at the $680\cdot5$ tuples of generators: the vectors of $X_A,X_B,X_C$ in $\mathcal V_1$, up to order by symmetry, and that of $Y$ in $\mathcal V$. For a root $r$ in $X_A$ (in $X_B$, $X_C$ by symmetry) or in $Y$, the pairs $-(W_g(0),W_g(1))$ are multilinear in the four block vectors; the block of $r$ has the vector $m_2\mathbf v$ for $W_g(0)$ (then divide by $t$) and $\mathbf v$ for $W_g(1)$, with $\mathbf v\in\mathcal V$ the vector of the block without $r$. Lemma~\ref{lem:ss-cone} reduces their membership in $\mathcal K$ to $5\cdot120\cdot5$ tuples of generators for a root in $X_A$ and to $680\cdot5$ tuples for a root in $Y$. The program \texttt{block\_cone\_certificate.py} checks all these polynomials in exact arithmetic, and every such $W_g(0)$ is a polynomial. Two-member groups pass the same check, which gives a second proof of Steps~4 and~5.
\end{proof}

\paragraph{Groups with four members.}
Theorem~\ref{thm:ss-three-lambda} settles a side whose distinct sets
form one three-member core group. For larger groups we express $\Lambda$ in terms of blocks of equal membership. Fix one side as
in~\eqref{eq:ss-admissible}, with nonempty members $N_1,\ldots,N_r$,
which may repeat. The \emph{type} of an element of $N'$ is the set of
$j\in[r]$ with the element in $N_j$; we write $12$ for the type
$\{1,2\}$, $1234$ for $\{1,2,3,4\}$, and so on. For a nonempty $T\subseteq[r]$ let
$X_T$ be the set of elements of type $T$ and $a_T=|X_T|$, and let
$\mathcal E$ be the set of types $T$ with $X_T\neq\varnothing$; so $N_j$
is the union of the $X_T$ with $j\in T\in\mathcal E$. For
$S\subseteq\mathcal E$ and $j\in[r]$ put $S_j=\{T\in S:j\in T\}$, and use
the coordinates $y_T$, $T\in S$, on $\RR^S$. Let
$\hat e_a=(2+t)^a-(1+t)^a$, as in Theorem~\ref{thm:ss-three-lambda}, and
$\hat\tau_a=((1+t)^a-1)/t=\sum_{i=1}^a\binom ai\tau_i$, with
$\tau_i=t^{i-1}$ as in~\eqref{eq:ss-three-positive}.

\begin{lemma}[Block formula]\label{lem:ss-block-formula}
For $S\subseteq\mathcal E$, $J\subseteq[r]$ and a cone $\sigma$ of the
common refinement, in $\RR^S$, of the fans of $\max_{T\in S_j}y_T$,
$j\in J$ (trivial if $|S_j|\leq1$), let $\operatorname{Top}(\sigma,J)$
be the set of $T\in S$ that lie in $\operatorname{argmax}_{T'\in S_j}y_{T'}$
on the relative interior of $\sigma$ for some $j\in J$. Then
\begin{equation}\label{eq:ss-block-formula}
\begin{split}
 (2+t)^{-f}\Lambda(N_1,\ldots,N_r;N)
 &=\sum_{S\subseteq\mathcal E}\ \sum_{J\subseteq[r]}(-1)^{r-|J|}\\
 &\qquad\sum_\sigma t^{\dim\sigma}\prod_{T\in\operatorname{Top}(\sigma,J)}\hat e_{a_T}
 \prod_{T\in S\setminus\operatorname{Top}(\sigma,J)}\hat\tau_{a_T}.
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
By the definition of $\Lambda$, $(2+t)^{-f}\Lambda$ is the sum over
$Z\subseteq N'$ and $J\subseteq[r]$ of
$(-1)^{r-|J|}\Phi_{N'\setminus Z}(N_j\setminus Z:j\in J)$. Fix $Z$ and
$J$, put $W=N'\setminus Z$, $b_T=|X_T\setminus Z|$ and
$S=\{T\in\mathcal E:b_T\geq1\}$, and for $x\in\RR^W$ let $y(x)\in\RR^S$ be
given by $y(x)_T=\max_{X_T\setminus Z}x$. Then
$\max_{N_j\setminus Z}x=\max_{T\in S_j}y(x)_T$. A cell of the
refinement in $\RR^W$, with the argmax sets $I_j$ of the nonempty sets
$N_j\setminus Z$, $j\in J$, is mapped by $x\mapsto y(x)$ into the relative
interior of the cone $\sigma$ with the argmax sets
$\{T:I_j\cap X_T\neq\varnothing\}$, and for
$T\in\operatorname{Top}(\sigma,J)$ the set
$I_T=I_j\cap X_T=\operatorname{argmax}_{X_T\setminus Z}x$ does not
depend on $j$. Conversely, $\sigma$ and nonempty sets
$I_T\subseteq X_T\setminus Z$, $T\in\operatorname{Top}(\sigma,J)$,
determine exactly one cell: the set of $x$ with $y(x)$ in the relative
interior of $\sigma$ and $\operatorname{argmax}_{X_T\setminus Z}x=I_T$
for these $T$. On $\sigma$, a coordinate $y_T$ with
$T\notin\operatorname{Top}(\sigma,J)$ is only bounded from above, by the
maxima over the $S_j$ with $j\in J\cap T$, and these are attained in
$\operatorname{Top}(\sigma,J)$. So, as in the proof of
Lemma~\ref{lem:ss-equal-blocks}, every element of such a block
$X_T\setminus Z$ varies in an open half-line or a line over the other
coordinates, and the cell has dimension
\[
 \dim\sigma+\sum_{T\in\operatorname{Top}(\sigma,J)}(b_T-|I_T|)
 +\sum_{T\in S\setminus\operatorname{Top}(\sigma,J)}(b_T-1).
\]
As $\sum_It^{b-|I|}=e_b$, the sum over the nonempty subsets $I$ of a set
with $b$ elements, we get
\[
 \Phi_W(N_j\setminus Z:j\in J)=\sum_\sigma t^{\dim\sigma}
 \prod_{T\in\operatorname{Top}(\sigma,J)}e_{b_T}
 \prod_{T\in S\setminus\operatorname{Top}(\sigma,J)}t^{b_T-1},
\]
where the cones $\sigma$ and the sets $\operatorname{Top}(\sigma,J)$
depend only on $S$ and $J$. Exactly $\prod_T\binom{a_T}{b_T}$ sets $Z$
give the numbers $b_T$, and $\sum_{b=1}^a\binom abe_b=\hat e_a$ and
$\sum_{b=1}^a\binom abt^{b-1}=\hat\tau_a$.
\end{proof}

\begin{lemma}[Top coefficient]\label{lem:ss-top}
Let $N_1,\ldots,N_r$ be nonempty subsets of a finite set $W$ with union
$W$, and $n=|W|$. Call $F\subseteq W$ \emph{detachable} if every nonempty
$G\subseteq F$ meets some $N_j$ in exactly one element. Then the
coefficient of $t^n$ in $\Delta_W(N_1,\ldots,N_r)$ is
$(-1)^r\sum_F(-1)^{|F|}$, the sum over the detachable sets $F$.
Consequently, the coefficient of $t^{|N'|}$ in
$(2+t)^{-f}\Lambda(N_1,\ldots,N_r;N)$ is
$(-1)^r\sum_{S\in\mathcal U}\prod_{T\in S}(-a_T)$, where $\mathcal U$ is the set of $S\subseteq\mathcal E$ such that every nonempty $S'\subseteq S$ has an index $j$ that lies in exactly one type of $S'$.
\end{lemma}
\begin{proof}
Let $\chi_c$ be the compactly supported Euler characteristic, as in
the proof of Theorem~\ref{thm:ss-chromatic}. For $j\in[r]$ let
$\mathcal W_j\subseteq\RR^W$ be the set where $\max_{N_j}x$ is attained at least
twice, and put $\mathcal W_K=\bigcap_{k\in K}\mathcal W_k$ for $K\subseteq[r]$, with
$\mathcal W_\varnothing=\RR^W$. For $J\subseteq[r]$, the cones of dimension $n$
of the refinement of the fans of $\max_{N_j}x$, $j\in J$, are the
closures of the sets of $x$ with given one-element sets
$\operatorname{argmax}_{N_j}x$, $j\in J$, which
are open and convex and are the components of
$\RR^W\setminus\bigcup_{j\in J}\mathcal W_j$. So the coefficient of $t^n$ in
$\Phi_W(N_j:j\in J)$ is
$(-1)^n\chi_c\bigl(\RR^W\setminus\bigcup_{j\in J}\mathcal W_j\bigr)
=(-1)^n\sum_{K\subseteq J}(-1)^{|K|}\chi_c(\mathcal W_K)$, and since
$\sum_{J\supseteq K}(-1)^{r-|J|}=[K=[r]]$, the coefficient of $t^n$ in
$\Delta_W(N_1,\ldots,N_r)$ is $(-1)^{n+r}\chi_c(\mathcal W_{[r]})$.

The braid cells of $\RR^W$, the sets of points with a given weak order
of the coordinates, partition $\RR^W$, and a braid cell with $l$ levels
is homeomorphic to $\RR^l$. For $x\in\RR^W$ let $\mathcal Q(x)$ be the set of
$e\in W$ that are the unique maximum of $x$ on some $N_j$ containing
$e$. Then $\mathcal W_{[r]}=\{x:\mathcal Q(x)=\varnothing\}$, and $\mathcal Q$ is constant on each
braid cell. Writing
$[\mathcal Q(x)=\varnothing]=\sum_{F\subseteq\mathcal Q(x)}(-1)^{|F|}$ and summing over
the braid cells gives
\[
 \chi_c(\mathcal W_{[r]})=\sum_{F\subseteq W}(-1)^{|F|}\chi_c(R_F),\qquad
 R_F=\{x:F\subseteq\mathcal Q(x)\}.
\]
If $F\subseteq\mathcal Q(x)$ and $\varnothing\neq G\subseteq F$, let $e\in G$
have the least value $x_e$ on $G$; some $N_j$ has $e$ as its unique
maximum, so it contains no other element of $G$, and $N_j\cap G=\{e\}$.
So $R_F=\varnothing$ unless $F$ is detachable.

Let $F$ be detachable. Then $R_F=\bigcap_{e\in F}A_e$, where $A_e$ is
the union of the open sets
$\{x:x_e>x_{e'}\text{ for }e'\in N_j\setminus\{e\}\}$ over the $j$ with
$e\in N_j$, and $A_e$ is preserved when a coordinate other than $x_e$
decreases. So $R_F$ is open, it is a union of braid cells, and it is
preserved when $x_v$ decreases, for every $v\notin F$. We use the following fact. Let $V$ be a finite set, $v\in V$, and let
$U\subseteq\RR^V$ be open, a union of braid cells, and preserved when
$x_v$ decreases; let $U_v\subseteq\RR^{V\setminus\{v\}}$ be the set of
$y$ with $(y,x_v)\in U$ for all small enough $x_v$. Then
$\chi_c(U)=-\chi_c(U_v)$. Indeed, let $\beta'$ be a braid cell of
$\RR^{V\setminus\{v\}}$ with $l$ levels. The braid cells of $\RR^V$
that restrict to $\beta'$ put $x_v$ below all levels, in the lowest
level, between the two lowest levels, and so on, up to above all
levels; these $2l+1$ cells have alternately $l+1$ and $l$ levels. Those
in $U$ form an initial part of this list, since $U$ is preserved when
$x_v$ decreases; this part is empty unless $\beta'\subseteq U_v$, and
otherwise it ends with a cell with $l+1$ levels, since $U$ is open. So
these cells contribute $(-1)^{l+1}$ to $\chi_c(U)$ if
$\beta'\subseteq U_v$, and $0$ otherwise.

We apply this fact to the elements $v\notin F$, one at a time; an
element below all others does not affect the conditions for the
elements of $F$. This gives $\chi_c(R_F)=(-1)^{n-m}\chi_c(R'_F)$, where
$m=|F|$ and $R'_F\subseteq\RR^F$ is the set of $y$ such that every
$e\in F$ is the unique maximum of $y$ on $N_j\cap F$ for some $j$ with
$e\in N_j$. As $F$ is detachable, it has an order $w_1,\ldots,w_m$ with
$N_{j_i}\cap\{w_i,\ldots,w_m\}=\{w_i\}$ for some $j_i$. If $m\geq1$, the
condition for $w_1$ holds on all of $\RR^F$, as $N_{j_1}\cap F=\{w_1\}$,
and the other conditions are preserved when $y_{w_1}$ decreases; so
the fact gives $\chi_c(R'_F)=-\chi_c(R'_{F\setminus\{w_1\}})$, where
$F\setminus\{w_1\}$ is detachable. By induction on $m$, with
$R'_\varnothing=\RR^\varnothing$ a point, $\chi_c(R'_F)=(-1)^m$. Hence
$\chi_c(R_F)=(-1)^n$, and the first claim follows from the display above and the formula $(-1)^{n+r}\chi_c(\mathcal W_{[r]})$ for the coefficient of $t^n$.

For the consequence, only $Z=\varnothing$ reaches the degree $|N'|$ in
the definition of $\Lambda$, so the coefficient is that of $t^{|N'|}$ in
$\Delta_{N'}(N_1,\ldots,N_r)$. Two elements of one block lie in the same
members, so a detachable set meets each block in at most one element.
If $F$ meets the blocks $X_T$, $T\in S$, in one element each, a set
$G\subseteq F$ meets $N_j$ in exactly one element if and only if $j$
lies in exactly one of the types of the blocks that $G$ meets; so $F$ is
detachable if and only if $S\in\mathcal U$, and there are $\prod_{T\in S}a_T$ such sets $F$.
\end{proof}

\begin{lemma}[The coefficient of $1+t$]\label{lem:ss-c1}
Let $r\geq1$, and for $J\subseteq[r]$ let $\omega_J$ be the number of
components of the hypergraph on $N'$ with the edges $N_j$, $j\in J$; an
element in none of these edges is a component by itself. Then
$(2+t)^{-f}\Lambda(N_1,\ldots,N_r;N)$ vanishes at $t=-1$, and the coefficient of $1+t$ in its expansion in powers of $1+t$ is $\sum_{J\subseteq[r]}(-1)^{r-|J|}\omega_J$. This
is $(-1)^r(a_{[r]}-1)$ if $[r]\in\mathcal E$, that is, if some element
lies in all members, and it does not depend on the sizes $a_T$
otherwise.
\end{lemma}
\begin{proof}
By the proof of Theorem~\ref{thm:ss-chromatic},
\[
 (2+t)^{-f}\Lambda=\sum_\beta(-1)^{\dim\beta}
 \sum_{J\subseteq[r]}(-1)^{r-|J|}(-t)^{\omega_J(\beta)},
\]
the sum over the braid cells $\beta$ of $\RR^{N'}_{\geq0}$, where, for
the zero set $Z$ and the argmax sets $I_j$ of $\beta$, $\omega_J(\beta)$ (called $c_J(\beta)$ there) is
the number of components of the graph on $N'\setminus Z$ joining two
elements when both lie in $I_j$ for some $j\in J$ with $N_j\not\subseteq Z$. Since $u=1+t$, we have $(-t)^k\equiv1-ku$ modulo $u^2$. As $r\geq1$, the inner sum
vanishes at $u=0$, and the coefficient of $u$ is
$-\sum_\beta(-1)^{\dim\beta}\varphi(\beta)$ with
$\varphi(\beta)=\sum_J(-1)^{r-|J|}\omega_J(\beta)$.

If some $j$ has $N_j\subseteq Z$ or $|I_j|=1$, then
$\omega_{J\cup\{j\}}(\beta)=\omega_J(\beta)$ for $j\notin J$, and $\varphi(\beta)=0$; we
drop these $\beta$. For the others let $H=\bigcup_jI_j$; an element of
$N'\setminus(Z\cup H)$ is a component for every $J$ and contributes
$\sum_J(-1)^{r-|J|}=0$, so $\varphi(\beta)$ depends only on the sets $I_j$.
Sort these $\beta$ into classes by $H$ and their weak order on $H$, a braid cell
$\beta_H$ of $\RR^H$ with positive values. The cells of a class fill the
set of $x\in\RR^{N'}_{\geq0}$ with $x|_H\in\beta_H$ and
$0\leq x_e<m_e(x|_H)$ for $e\notin H$, where $m_e$ is the least of the
maxima of the members containing $e$. This set is homeomorphic to
$\beta_H\times[0,1)^{N'\setminus H}$, so the signs $(-1)^{\dim\beta}$ of the class add up to
$\chi_c(\beta_H)\chi_c([0,1))^{|N'\setminus H|}=0$, unless $H=N'$.
If $H=N'$, then $Z=\varnothing$, and every level of $\beta$ contains some
$I_j$. If $\beta$ has $l\geq2$ levels, let $M_i$ be the set of $j$ with
$I_j$ in the $i$-th level; then $\omega_J(\beta)$ is the sum over $i$ of the
number of components of the $i$-th level for the edges $I_j$,
$j\in J\cap M_i$. Each summand depends only on $J\cap M_i$, and
$[r]\setminus M_i\neq\varnothing$, so its alternating sum over $J$ is $0$. So only the braid cell with one level
remains, of dimension $1$; there $I_j=N_j$ and $\omega_J(\beta)=\omega_J$,
which gives the coefficient $\sum_J(-1)^{r-|J|}\omega_J$.

Two elements of one block lie in the same members, so a block that
meets an edge $N_j$, $j\in J$, lies in one component, and
$\omega_J=\bar\omega_J+\sum_{T\cap J=\varnothing}a_T$, where $\bar\omega_J$ is the
number of components formed by the blocks $X_T$ with
$T\cap J\neq\varnothing$; it depends only on $\mathcal E$. As
$\sum_{J\subseteq[r]\setminus T}(-1)^{r-|J|}=(-1)^r[T=[r]]$, the
coefficient is $\sum_J(-1)^{r-|J|}\bar\omega_J+(-1)^ra_{[r]}[[r]\in\mathcal E]$.
If $[r]\in\mathcal E$, the block $X_{[r]}$ lies in every member, so
$\bar\omega_J=1$ for $J\neq\varnothing$ and $\bar\omega_\varnothing=0$, and the first
sum is $-(-1)^r$.
\end{proof}
Since $(2+t)^f\equiv1$ modulo $1+t$, Lemma~\ref{lem:ss-c1} holds for
$\Lambda$ itself. For a three-member core group of shape $(a,b,c,y)$ it
gives $(-1)^{r-3}(1-y)$, which is $\Theta(-1)=1-y$ in
Theorem~\ref{thm:ss-three-lambda}.

\begin{theorem}[A side formed by a four-member group]\label{thm:ss-four}
Suppose that the distinct sets $D_1,\ldots,D_4$ of one side each have at
least two elements and form one group, that every element of $N'$ lies
in at least two of them, and that none of them is the union of the
others inside it. Then exactly one of the following holds:
\begin{enumerate}
\item[(a)] $\Lambda=0$; this happens exactly when the sets are
$\{p,q\}$, $\{p\}\cup X$, $\{q\}\cup X$ and $X$, with $|X|\geq2$ and
$p\neq q$ outside $X$;
\item[(b)] the order of vanishing of $\Lambda$ at $t=-1$ is at most $3$;
\item[(c)] the order is at least $4$, and the coefficient of
$t^{|N'|+f}$ in $(-1)^{r-4}\Lambda$ is negative.
\end{enumerate}
So the conclusion of Theorem~\ref{thm:ss-hyperforest} fails for this
side unless $\Lambda=0$.
\end{theorem}
The proof uses an exact computer enumeration
of type sets and an exact check of finitely many polynomial identities
and inequalities.\footnote{The
program \texttt{k4\_certificate.py} checks the steps (1)--(5) of the
proof (the type sets of step (1) come from the imported module
\texttt{core\_type\_sets.py}) in exact integer arithmetic (Python~3, standard library only; about
five minutes on one core). It and its output
\texttt{k4\_certificate\_output.txt} are ancillary files that accompany
this paper; its SHA-256 is
\texttt{01b9d491afe75096\allowbreak 3e44b3a6da242592\allowbreak
afa39dd2fa6c0d5e\allowbreak 2c572ad5b8ed8ea7}, and the checksums of the
programs it imports and of all outputs are listed in the ancillary file
\texttt{README.txt}.}
\begin{proof}
By~\eqref{eq:ss-admissible}, $(-1)^{r-4}(2+t)^{-f}\Lambda$ depends only
on $D_1,\ldots,D_4$, and $(2+t)^f$ has the value $1$ at $t=-1$ and the
leading coefficient $1$; so we may assume $r=4$, $N_j=D_j$ and $f=0$.
Up to renaming the members, the side is then given by $\mathcal E$ and
the sizes $a_T\geq1$, $T\in\mathcal E$. Write
$\Lambda=\sum_{m\geq1}c_m(1+t)^m$ (Lemma~\ref{lem:ss-c1}), and let
$\Lambda_{\mathrm{top}}(a)=\sum_{S\in\mathcal U}(-1)^{|S|}\prod_{T\in S}a_T$
be the coefficient of $t^{|N'|}$ (Lemma~\ref{lem:ss-top}); it is
multilinear in the sizes.

(1) For $120$ type sets $\mathcal E$ the hypotheses hold when every block has
one element, and then for all sizes, since larger blocks keep the group
and do not affect the other hypotheses. For $10$ more sets $\mathcal E$
they hold only when certain blocks have at least two elements, and for
no other $\mathcal E$, since all hypotheses depend only on which blocks
have one element, and larger blocks never break them.

(2) For $99$ of the $120$, every coefficient of the polynomial
$\Lambda_{\mathrm{top}}(1+x)$ in $x=(x_T)_{T\in\mathcal E}$ is at most
$0$ and its constant term is negative. So $\Lambda_{\mathrm{top}}(a)<0$
for all sizes, and (b) or (c) holds.

(3) For $4$ of the remaining $21$, $1234\notin\mathcal E$ and $c_1=-1$
by Lemma~\ref{lem:ss-c1}; so (b) holds, with order $1$.

(4) The other $17$ contain the type $1234$, so $c_1=a_{1234}-1$ by
Lemma~\ref{lem:ss-c1}, and (b) holds if $a_{1234}\geq2$. Let
$a_{1234}=1$. For $8$ of them, every coefficient of
$\Lambda_{\mathrm{top}}(1+x)$ at $x_{1234}=0$ is at most $0$ and the
constant term is negative. For the last $9$ we use $c_2$ and $c_3$. The
coefficients of $(1+t)^i$ in $\hat e_a$ and $\hat\tau_a$ are $[a>i]\binom ai$ and $[a>i]$, respectively; for $i\leq3$ and $a\geq3$ they equal
$\binom ai$ and $1$, except that both are $0$ for $i=a=3$. By
\eqref{eq:ss-block-formula}, for each type $T$ with $a_T=3$, lowering both coefficients of $(1+t)^3$ from $1$ to $0$ alters only $c_3$, by
$-\sum_{S\ni T}\sum_J(-1)^{r-|J|}\sum_\sigma(-1)^{\dim\sigma}$ (all
other factors are $1$ at $t=-1$), and this is $0$, as
$\sum_\sigma(-1)^{\dim\sigma}=(-1)^{|S|}$ for every $J$. So $c_2$ and
$c_3$ are polynomials in the $a_T$ on each region where every $a_T$ is
$1$, $2$ or at least $3$; they are computed exactly
from~\eqref{eq:ss-block-formula}, with $a_T=3+z_T$, $z_T\geq0$, where $a_T\geq3$. A region is settled if $c_2$ or $c_3$ has a nonzero constant
term and no coefficient of the opposite sign, or if
$\Lambda_{\mathrm{top}}$ has a negative constant term and no positive
coefficient. If $c_2$ is a nonzero constant times $z_T$ plus a
polynomial free of $z_T$, for some type $T$, then (b) holds where $c_2\neq0$. On the part where $c_2=0$, the solution $z_T$ of $c_2=0$ is substituted into $c_3$ and $\Lambda_{\mathrm{top}}$, and this part is tested and split in the same way; dropping the conditions on $z_T$ only enlarges the part. If $c_2$ has no such form, a variable $z_T$ is split into $z_T=0$ and $z_T\geq1$. All $1009$ parts are settled, so (b) or (c) holds.

(5) The $10$ sets of (1) are checked in the same way, with $c_1$, $c_2$,
$c_3$ and $\Lambda_{\mathrm{top}}$ on the sizes allowed there;
$780$ parts are settled; the other $2$ are those with $\mathcal E=\{12,13,234\}$
and $a_{12}=a_{13}=1$. These are the sides of (a), with $X=X_{234}$ and
$|X|\geq2$. They satisfy the hypotheses: a cycle through $p$, $q$ and an
element of $X$ links $\{p,q\}$, $\{p\}\cup X$ and $\{q\}\cup X$, and a
cycle through two elements of $X$ links $X$ to them. Since $\hat e_1=\hat\tau_1=1$,
\eqref{eq:ss-block-formula} gives
$\Lambda=\Lambda_1\hat e_{|X|}+\Lambda_2\hat\tau_{|X|}+\Lambda_3$, with
$\Lambda_1,\Lambda_2,\Lambda_3\in\mathbb Z[t]$ independent of $|X|$. The program
finds $\Lambda=0$ for $|X|=2,3,4$, and the determinant of the rows
$(\hat e_a,\hat\tau_a,1)$, $a=2,3,4$, is
$-(1+t)^3(2+t)^2\neq0$; so $\Lambda_1=\Lambda_2=\Lambda_3=0$, and $\Lambda=0$ for
all $|X|$. In all other cases (b) or (c) holds, so $\Lambda\neq0$.
\end{proof}

\begin{example}[Order four]\label{ex:ss-order-four}
Let the blocks $X_{12}$, $X_{123}$, $X_{1234}$, $X_{13}$, $X_{14}$ and $X_{23}$ have the sizes $4$, $2$, $1$, $4$, $3$ and $1$, respectively, and let all other blocks be empty;
so $D_1$ has $14$ elements, $D_2$ and $D_3$ have $8$, $D_4$ has $4$,
$|N'|=15$ and $f=0$. The hypotheses of Theorem~\ref{thm:ss-four} hold,
and the ancillary program \texttt{block\_formula.py}, which evaluates the
block formula~\eqref{eq:ss-block-formula} exactly, gives $\Lambda=-t(1+t)^4\Upsilon$ with
\begin{align*}
 \Upsilon&=12551+98822t+302117t^2+512660t^3+551841t^4+399748t^5\\
 &\quad+198994t^6+67548t^7+15009t^8+1975t^9+117t^{10}.
\end{align*}
The output of the program, which contains this polynomial, is the file \texttt{block\_formula\_output.txt}; its checksum is listed in \texttt{README.txt}. So the order is exactly $4$ and every nonzero coefficient has the wrong
sign: case (c) occurs. Here $1234\in\mathcal E$ and $a_{1234}=1$, so the
coefficient of $1+t$ vanishes by Lemma~\ref{lem:ss-c1}.
\end{example}

\subsection{Comparable switches}\label{subsec:ss-bridge}
Theorem~\ref{thm:ss-identity} requires pairwise incomparable switches.
Now let $q_1<q_2$ be order elements, and define $C_J$ for
$J\subseteq\{1,2\}$ and $\mathcal M_C(q_1,q_2)$ by the formulas of
Section~\ref{subsec:ss-envelopes}. We call $q_1\lessdot q_2$ a
\emph{bridge} if $q_2$ is the only upper cover of $q_1$ and $q_1$ is
the only lower cover of $q_2$. Equivalently, every element above $q_1$
is $q_2$ or lies above $q_2$, and every element below $q_2$ is $q_1$ or
lies below $q_1$. For a bridge, let $\bar P$ be the poset obtained by
identifying $q_1$ and $q_2$ to one order element $q$: on
$P\setminus\{q_1,q_2\}$ it has the order of $P$, $x<q$ if and only if
$x<q_1$, and $q<y$ if and only if $q_2<y$. Since $q_1$ is not minimal
and $q_2$ is not maximal (they are unmarked), $\bar P$ has the extrema
and the marking of
$P$, so it satisfies the bounded hypotheses of Section~1.

Put $B=Q_C(P\setminus\{q_1,q_2\},\lambda)$. Define $L_1$ on $B$ by the
formula for $L$ in Section~\ref{subsec:switch-base} with $q=q_1$,
and $U_2$ by the formula for $U$ with $q=q_2$, with chains in $C$ and
endpoints in $A\cup(O\setminus\{q_1,q_2\})$. These are the envelopes of
$q$ in $\bar P$, whose deleted base is $B$. Let $\SSS_1,\TT_2$ be their
effective affinity subdivisions of $B$, and let $\Delta$ be the
alternating sum of Section~\ref{subsec:ss-envelopes} for
subdivisions of this $B$.

\begin{lemma}[Fibres over a bridge]\label{lem:ss-bridge-fibres}
Let $q_1\lessdot q_2$ be a bridge, and write $z_1,z_2$ for the
coordinates of $q_1,q_2$. After reordering coordinates,
$Q_{C_J}(P,\lambda)$ is the set of $(u,z_1,z_2)\in B\times\RR^2$ with
\begin{align*}
 &L_1(u)\leq z_1\leq z_2\leq U_2(u) && (J=\varnothing),\\
 &0\leq z_1\leq z_2-L_1(u),\quad z_2\leq U_2(u) && (J=\{1\}),\\
 &L_1(u)\leq z_1,\quad 0\leq z_2\leq U_2(u)-z_1 && (J=\{2\}),\\
 &0\leq z_1,\quad 0\leq z_2,\quad z_1+z_2\leq U_2(u)-L_1(u) && (J=\{1,2\}),
\end{align*}
and $L_1\leq U_2$ on $B$.
\end{lemma}
\begin{proof}
The inequalities \eqref{eq:endpoint} whose chains avoid $q_1$ and $q_2$
are those of $B$. If a chain has consecutive members $x<y$ with
$x<q_i<y$, insert $q_i$. If $q_i$ is a chain element, the new
inequality has the additional term $z_i$ on its left side; as $z_i\geq0$, it implies the old one. If $q_i$ is an order element, the new chain splits
at $q_i$ into two chains whose inequalities add up to the old one. So
$Q_{C_J}(P,\lambda)$ is cut out by the inequalities of $B$, by
$z_i\geq0$ for $i\in J$, and by the inequalities of the chains that meet
$\{q_1,q_2\}$ and admit no insertion. By the bridge property, such a
chain is a run of consecutive members of $K,q_1,q_2,H$, for a chain $K$
below $q_1$ and a chain $H$ above $q_2$, possibly empty; its endpoints
are marked or order elements, and its interior lies in $C_J$. For
$J=\varnothing$ these
chains give $L_1\leq z_1$, $z_1\leq z_2$ and $z_2\leq U_2$ (maxima over
$K$ and minima over $H$, as in Section~\ref{subsec:switch-base}); for
$J=\{1\}$ they give $L_1+z_1\leq z_2$ and $z_2\leq U_2$; for $J=\{2\}$
they give $L_1\leq z_1$ and $z_1+z_2\leq U_2$; and for $J=\{1,2\}$ they
give $L_1+z_1+z_2\leq U_2$. Finally, a chain $K$ below $q_1$ followed by a chain
$H$ above $q_2$ is a chain of $P\setminus\{q_1,q_2\}$, so $L_1\leq U_2$
on $B$.
\end{proof}

\begin{theorem}[Bridges]\label{thm:ss-bridge}
Let $q_1\lessdot q_2$ be a bridge of order elements. Then
\[
 F_{Q_C(P,\lambda)}=F_{Q_{C\cup\{q_1\}}(P,\lambda)}
 =F_{Q_{C\cup\{q_2\}}(P,\lambda)}
\]
and
\[
 \mathcal M_C(q_1,q_2)
 =(1+t)\bigl(F_{Q_{C\cup\{q\}}(\bar P,\lambda)}-F_{Q_C(\bar P,\lambda)}\bigr)
 =(1+t)\,\Delta(\SSS_1,\TT_2).
\]
In particular $\mathcal M_C(q_1,q_2)\in(1+t)^3\mathbb Z_{\geq0}[t]$, and
$\mathcal M_C(q_1,q_2)=0$ if $L_1$ or $U_2$ is affine.
\end{theorem}
\begin{proof}
Write $F_0,F_1,F_2,F_{12}$ for $F_{Q_{C_J}(P,\lambda)}$ with $J=\varnothing$, $\{1\}$, $\{2\}$ and $\{1,2\}$, respectively, and put $V=Q_C(\bar P,\lambda)$ and
$V'=Q_{C\cup\{q\}}(\bar P,\lambda)$. By
Section~\ref{subsec:switch-base}, $V$ and $V'$ are the sets of
$(u,z)$, $u\in B$, with $L_1(u)\leq z\leq U_2(u)$, respectively $0\leq z\leq U_2(u)-L_1(u)$, and Lemma~\ref{lem:tool} on $B$ gives
$F_{V'}-F_V=\Delta(\SSS_1,\TT_2)$.

By Lemma~\ref{lem:ss-bridge-fibres}, $Q_C(P,\lambda)$ and
$Q_{C\cup\{q_1\}}(P,\lambda)$ are the polytopes
$\{L_1(u)\leq z_1\leq z_2\}$ and $\{0\leq z_1\leq z_2-L_1(u)\}$ over
$V$, in the coordinates $(u,z_2)$ on $V$. Apply Lemma~\ref{lem:tool} on
$V$: the upper function $z_2$ is affine, so its effective affinity
subdivision is the face complex of $V$, and the right side of
\eqref{eq:identity} is $0$. Thus $F_1=F_0$. In the same way,
$Q_C(P,\lambda)$ and $Q_{C\cup\{q_2\}}(P,\lambda)$ are
$\{z_1\leq z_2\leq U_2(u)\}$ and $\{0\leq z_2\leq U_2(u)-z_1\}$ over $V$
in the coordinates $(u,z_1)$, with the affine lower function $z_1$, so
$F_2=F_0$.

Hence $\mathcal M_C(q_1,q_2)=F_{12}-F_2$. In the coordinates $(u,z_2)$
on $V'$, the polytopes $Q_{C\cup\{q_2\}}(P,\lambda)$ and
$Q_{C\cup\{q_1,q_2\}}(P,\lambda)$ are $\{L_1(u)\leq z_1\leq U_2(u)-z_2\}$
and $\{0\leq z_1\leq U_2(u)-z_2-L_1(u)\}$ over $V'$, and
$L_1\leq U_2-z_2$ on $V'$. Put $\theta=U_2-L_1$, a concave function with
$\theta\geq0$ on $B$. If $\theta=0$ on $B$, then $L_1=U_2$ is affine,
$Q_{C\cup\{q_2\}}(P,\lambda)$ and $Q_{C\cup\{q_1,q_2\}}(P,\lambda)$ are
both affinely isomorphic to $B$, and both sides vanish. Otherwise let
$Z_q=\{u\in B:\theta(u)=0\}$. If $\theta$ vanishes at a relative-interior point of a face of $B$, it vanishes on that face, since $\theta$ is
concave and nonnegative. So $Z_q$ is a union of proper faces of $B$,
closed under taking faces; it need not be convex. Hence every maximal
affinity domain of $L_1$, or of $U_2$, meets $B\setminus Z_q$, and its
preimage in $V'$
is full-dimensional. For a subdivision $\mathcal G$ of $B$ that includes
all faces, let $V'\vee\mathcal G$ be the face complex of $V'$ refined
by the preimage of $\mathcal G$. Then the effective affinity
subdivisions of $L_1$ and of $U_2-z_2$ on $V'$ are $V'\vee\SSS_1$ and
$V'\vee\TT_2$, and Lemma~\ref{lem:tool} on $V'$ gives
\[
 \mathcal M_C(q_1,q_2)
 =F_{V'}+F_{V'\vee\SSS_1\vee\TT_2}-F_{V'\vee\SSS_1}-F_{V'\vee\TT_2}.
\]
Every relatively open cell $c$ of such a $\mathcal G$ lies in $Z_q$ or in
$B\setminus Z_q$. If $c$ lies in $B\setminus Z_q$, the cells of
$V'\vee\mathcal G$ over $c$ are $c\times\{0\}$, the set
$\{(u,z):u\in c,\ 0<z<\theta(u)\}$ of dimension $\dim c+1$, and the
graphs of $\theta$ over the cells of $\mathcal G\vee\SSS_1\vee\TT_2$
inside $c$. On a face $E$ of $B$ contained in $Z_q$, $L_1=U_2$ is both
convex and concave, hence affine, and every affine piece of $L_1$ or of
$U_2$ agrees with it on a face of $E$. So, for each
$\mathcal G\in\{\mathcal G_\varnothing,\SSS_1,\TT_2,\SSS_1\vee\TT_2\}$, where $\mathcal G_\varnothing$ is the face complex of $B$,
the cells of $V'\vee\mathcal G$ over $Z_q$ are the sets $E\times\{0\}$
for the faces $E$ of $B$ contained in $Z_q$, taken relatively open.
Writing $F_{Z_q}$ for the face polynomial of the subcomplex $Z_q$,
\[
 F_{V'\vee\mathcal G}=(1+t)(F_{\mathcal G}-F_{Z_q})+F_{\SSS_1\vee\TT_2},
\]
and the alternating sum is $(1+t)\Delta(\SSS_1,\TT_2)$.

Finally, Corollary~\ref{cor:marked-quotient-positive} for $\bar P$ gives
$F_{V'}-F_V\in(1+t)^2\mathbb Z_{\geq0}[t]$. If $L_1$ or $U_2$ is affine,
then $\SSS_1$ or $\TT_2$ is trivial and $\Delta(\SSS_1,\TT_2)=0$.
\end{proof}

\begin{example}[A bridge]\label{ex:ss-bridge}
Let $P$ have the cover relations
$\hat0\lessdot a_i\lessdot q_1\lessdot q_2\lessdot b_j\lessdot\hat1$
($i,j=1,2$), with marks $0$ and $1$ on $\hat0$ and $\hat1$, respectively, and let
$C=\{a_1,a_2,b_1,b_2\}$. Then $\bar P$ is the layered poset with
$Y=\{q\}$, $N^-=\{a_1,a_2\}$ and $N^+=\{b_1,b_2\}$, so
Corollary~\ref{cor:ss-layered-formula} gives
$F_{Q_{C\cup\{q\}}(\bar P,\lambda)}-F_{Q_C(\bar P,\lambda)}=H_2^2
=t^2(1+t)^2$, and Theorem~\ref{thm:ss-bridge} gives
$\mathcal M_C(q_1,q_2)=t^2(1+t)^3$.
\end{example}

For comparable order elements $q_1<q_2$ put $M=\{x\in P:q_1<x<q_2\}$.
We treat two further cases:
\begin{itemize}
\item[(T)] $M\subseteq C$, every element above $q_1$ lies in $M$, is
$q_2$ or lies above $q_2$, and every element below $q_2$ lies in $M$,
is $q_1$ or lies below $q_1$;
\item[(R)] every maximal chain $q_1\lessdot c_1\lessdot\cdots\lessdot
c_k\lessdot q_2$ of the interval $[q_1,q_2]$ has some $c_i\in O$.
\end{itemize}
For $M=\varnothing$, (T) says exactly that $q_1\lessdot q_2$ is a
bridge. Under (T), an upper cover $y$ of an element $c\in M$ lies in
$M\cup\{q_2\}$, since $y>q_1$, while $y>q_2$ would give $c<q_2<y$; dually,
a lower cover of $c$ lies in $M\cup\{q_1\}$. Define $B$, $L_1$,
$U_2$, $\SSS_1$, $\TT_2$ and $\bar P$ by the same formulas as for a
bridge. In $\bar P$ the elements of $M$ are incomparable with $q$. Since
$q_1$ and $q_2$ are unmarked, there are marked elements $a<q_1$ and
$b>q_2$; every element above $q_1$ or $q_2$ lies above $a$, and every
element below $q_1$ or $q_2$ lies below $b$. So $\bar P$ has the extrema
and the marking of $P$, its deleted base at $q$ is $B$, and the
envelopes of $q$ in $\bar P$ are $L_1$ and $U_2$. Put
\[
 D_M(u)=\max_\gamma\sum_{c\in\gamma}u_c\qquad(u\in B),
\]
the maximum over the chains $\gamma$ of $M$, the empty chain included,
and let $\mathcal D_M$ be its effective affinity subdivision of $B$.

\begin{lemma}[Fibres under (T)]\label{lem:ss-triangle-fibres}
Assume (T), and write $z_1,z_2$ for the coordinates of $q_1,q_2$. After
reordering coordinates, $Q_{C_J}(P,\lambda)$ is the set of
$(u,z_1,z_2)\in B\times\RR^2$ with
\begin{align*}
 &L_1(u)\leq z_1,\quad z_1+D_M(u)\leq z_2,\quad z_2\leq U_2(u) && (J=\varnothing),\\
 &0\leq z_1,\quad L_1(u)+z_1+D_M(u)\leq z_2,\quad z_2\leq U_2(u) && (J=\{1\}),\\
 &L_1(u)\leq z_1,\quad 0\leq z_2,\quad z_1+D_M(u)+z_2\leq U_2(u) && (J=\{2\}),\\
 &0\leq z_1,\quad 0\leq z_2,\quad L_1(u)+z_1+D_M(u)+z_2\leq U_2(u) && (J=\{1,2\}),
\end{align*}
and $L_1+D_M\leq U_2$ on $B$.
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{lem:ss-bridge-fibres}, $Q_{C_J}(P,\lambda)$
is cut out by the inequalities of $B$, by $z_i\geq0$ for $i\in J$, and by
the inequalities of the chains that meet $\{q_1,q_2\}\cup M$ and admit
no insertion of $q_1$ or $q_2$. Let such a chain have a member $m$ in
$\{q_1,q_2\}\cup M$. Every member is comparable with $m$, so by (T) it
lies in exactly one of the classes $\{x:x<q_1\}$, $\{q_1\}$, $M$,
$\{q_2\}$, $\{x:x>q_2\}$, and the classes occur in this order along the
chain. If the chain has a member below $q_1$ and a later member in
$M\cup\{q_2\}$ or above $q_2$, then $q_1$ is a member: otherwise the
last member below $q_1$ and the next member would admit the insertion
of $q_1$. The dual statement holds for $q_2$. The endpoints are not in $M\subseteq C$, so a
chain with a member in $M$ contains $q_1$ and $q_2$. Hence the chain is
a run of consecutive members of $K,q_1,\gamma,q_2,H$, for a chain $K$
below $q_1$, a chain $\gamma$ of $M$ and a chain $H$ above $q_2$,
possibly empty; its endpoints are marked or order elements, and its
interior lies in $C_J$. Maxima over $K$ and $\gamma$ and minima over
$H$, as in Section~\ref{subsec:switch-base}, give the four systems.
Finally, $K$, $\gamma$ and $H$ together form a chain of
$P\setminus\{q_1,q_2\}$ with interior in $C$, so $L_1+D_M\leq U_2$ on $B$.
\end{proof}

The four polytopes are thus triangle fibrations over $B$ with fixed edge normals, that is, polytopes $\Omega$ as in Lemma~\ref{lem:ss-triangle-faces} below. That lemma counts their faces as in Lemma~\ref{lem:ss-interval-faces}.

\begin{lemma}[Faces of triangle fibrations]\label{lem:ss-triangle-faces}
Let $n_1,n_2,n_3\in\RR^2$ be pairwise linearly independent with
$n_1+n_2+n_3=0$, let $h_1,h_2,h_3$ be finite minima of affine functions
on $B$ with effective affinity subdivisions
$\mathcal H_1,\mathcal H_2,\mathcal H_3$, and suppose that
$g=h_1+h_2+h_3\geq0$ on $B$. Put
\[
 \Omega=\{(u,\zeta)\in B\times\RR^2:\langle n_e,\zeta\rangle\leq h_e(u)\ (e=1,2,3)\},
 \qquad Z=\{u\in B:g(u)=0\}.
\]
For $I\subseteq\{1,2,3\}$ with $|I|\leq2$ let
$\mathcal R_I=\bigvee_{e\in I}\mathcal H_e$, the face complex of $B$ for
$I=\varnothing$. Then
\[
 F_\Omega=F_Z+\sum_{|I|\leq2}t^{2-|I|}\bigl(F_{\mathcal R_I}-F_Z\bigr),
\]
where $F_Z$ is the face polynomial of the complex of faces of $B$
contained in $Z$.
\end{lemma}
\begin{proof}
Since $g$ is concave and nonnegative, $Z$ is a union of faces of $B$,
closed under taking faces, as in the proof of
Theorem~\ref{thm:ss-bridge}. On a face of $B$ contained in $Z$ the
concave functions $h_e$ have sum $0$, so each is affine there, by the
Jensen argument in the proof of Lemma~\ref{A-lem:polyhedral-tool}.
A cell of $\mathcal R_I$ contained in $Z$ has its carrier in $Z$, since a
relative-interior point of the cell lies in the relative interior of its
carrier. By Lemma~\ref{lem:ss-affine-face}, the cells of $\mathcal R_I$
contained in $Z$ are therefore exactly the faces of $B$ contained in
$Z$. For $u\in B\setminus Z$ the fibre of $\Omega$ is a triangle with
outer normals $n_1,n_2,n_3$ and nonempty interior; for $u\in Z$ it is a
point, at which all three inequalities are tight, because they add up
to $0\leq g(u)=0$.

Every nonempty face of $\Omega$ is exposed by a functional
$\psi(u,\zeta)=c(u)+\langle\beta,\zeta\rangle$. The normal fan of the
triangle is complete, so $\beta=\sum_{e\in I}\alpha_en_e$ with
$\alpha_e>0$ for a unique $I$ with $|I|\leq2$. For $u\in B\setminus Z$,
the maximum of $\psi$ on the fibre is attained exactly on the face of
the triangle on which the edges in $I$ are tight, and for every $u\in B$
it equals
\[
 \varphi(u)=c(u)+\sum_{e\in I}\alpha_eh_e(u).
\]
By the Jensen argument, the affinity subdivision of $\varphi$ is
$\mathcal R_I$. As in the proof of Lemma~\ref{lem:ss-interval-faces},
the face exposed by $\psi$ is
\[
 G_I(\sigma)=\{(u,\zeta)\in\Omega:u\in\sigma,\ \langle n_e,\zeta\rangle=h_e(u)\ (e\in I)\}
\]
with $\sigma=\operatorname{argmax}_B\varphi\in\mathcal R_I$. Conversely,
for $|I|\leq2$ and $\sigma\in\mathcal R_I$ choose an affine $\ell$ with
$\sigma=\operatorname{argmax}_B(\ell+\sum_{e\in I}h_e)$; then
$\ell(u)+\langle\sum_{e\in I}n_e,\zeta\rangle$ exposes $G_I(\sigma)$.

If $\sigma\not\subseteq Z$, then $\relint(\sigma)$ misses $Z$, the
$h_e$ with $e\in I$ are affine on $\sigma$, and over $\relint(\sigma)$
the fibre of $G_I(\sigma)$ is the face of a nondegenerate triangle on
which exactly the edges in $I$ are tight. So
$\dim G_I(\sigma)=\dim\sigma+2-|I|$; moreover $\sigma$ is the
projection of $G_I(\sigma)$, and $I$ is the set of $e$ with
$\langle n_e,\zeta\rangle=h_e(u)$ on all of $G_I(\sigma)$. If
$\sigma\subseteq Z$, then $G_I(\sigma)$ is the graph of the point fibre
over $\sigma$, a face of $B$ contained in $Z$, the same for every $I$.
Hence the nonempty faces of $\Omega$ correspond bijectively to the pairs
$(I,\sigma)$ with $\sigma\in\mathcal R_I$ and $\sigma\not\subseteq Z$,
together with the faces of $B$ contained in $Z$, with the dimensions just given. Counting these faces by dimension gives the formula.
\end{proof}

\begin{theorem}[Chain elements between comparable switches]\label{thm:ss-triangle}
Assume (T). Then
\[
 \mathcal M_C(q_1,q_2)=(1+t)\,\Delta(\SSS_1,\TT_2)+t\,\Delta(\mathcal D_M,\SSS_1,\TT_2),
\]
and $\Delta(\SSS_1,\TT_2)=F_{Q_{C\cup\{q\}}(\bar P,\lambda)}-F_{Q_C(\bar P,\lambda)}$,
and $\mathcal M_C(q_1,q_2)\in(1+t)^3\mathbb Z_{\geq0}[t]$. If $D_M$ is
affine on $B$, for instance if $M$ is empty or a chain, then
$\mathcal M_C(q_1,q_2)=(1+t)\Delta(\SSS_1,\TT_2)$; for $M=\varnothing$ this
is Theorem~\ref{thm:ss-bridge}. If $L_1$ or $U_2$ is affine, then
$\mathcal M_C(q_1,q_2)=0$.
\end{theorem}
\begin{proof}
Write $F_0,F_1,F_2,F_{12}$ for $F_{Q_{C_J}(P,\lambda)}$ with $J=\varnothing$, $\{1\}$, $\{2\}$ and $\{1,2\}$, respectively, and put $G=U_2-L_1-D_M\geq0$. By
Lemma~\ref{lem:ss-triangle-fibres}, each $Q_{C_J}(P,\lambda)$ is a
polytope $\Omega$ as in Lemma~\ref{lem:ss-triangle-faces} in the coordinates
$\zeta=(z_1,z_2)$, with $g=G$ and hence with the same $Z$ for all four
$J$. The normals $n_1,n_2,n_3$, the functions $h_1,h_2,h_3$ and their
subdivisions are as follows, by the Jensen argument for the sums:
\[
\begin{array}{llll}\toprule
 J & \text{normals } n_1,n_2,n_3 & \text{functions } h_1,h_2,h_3 & \text{subdivisions}\\ \midrule
 \varnothing & (-1,0),\ (0,1),\ (1,-1) & -L_1,\ U_2,\ -D_M & \SSS_1,\ \TT_2,\ \mathcal D_M\\
 \{1\} & (-1,0),\ (0,1),\ (1,-1) & 0,\ U_2,\ -L_1-D_M & \mathcal G_\varnothing,\ \TT_2,\ \SSS_1\vee\mathcal D_M\\
 \{2\} & (-1,0),\ (0,-1),\ (1,1) & -L_1,\ 0,\ U_2-D_M & \SSS_1,\ \mathcal G_\varnothing,\ \mathcal D_M\vee\TT_2\\
 \{1,2\} & (-1,0),\ (0,-1),\ (1,1) & 0,\ 0,\ U_2-L_1-D_M & \mathcal G_\varnothing,\ \mathcal G_\varnothing,\ \SSS_1\vee\mathcal D_M\vee\TT_2\\ \bottomrule
\end{array}
\]
In $\mathcal M_C(q_1,q_2)=F_{12}-F_1-F_2+F_0$ the terms $F_Z$ cancel. For
$I=\{2\}$ and $I=\{1,3\}$ the complex $\mathcal R_I$ is the same for $J$
and $J\cup\{1\}$, and for $I=\{1\}$ and $I=\{2,3\}$ it is the same for
$J$ and $J\cup\{2\}$; for $I=\varnothing$ it is always the face complex.
So these terms cancel. The case $I=\{1,2\}$ contributes
$F_{\mathcal G_\varnothing}-F_{\TT_2}-F_{\SSS_1}+F_{\SSS_1\vee\TT_2}=\Delta(\SSS_1,\TT_2)$,
and the case $I=\{3\}$ contributes $t$ times
\[
 F_{\mathcal D_M}-F_{\SSS_1\vee\mathcal D_M}-F_{\mathcal D_M\vee\TT_2}
 +F_{\SSS_1\vee\mathcal D_M\vee\TT_2}
 =\Delta(\SSS_1,\TT_2)+\Delta(\mathcal D_M,\SSS_1,\TT_2).
\]
This proves the identity. By Section~\ref{subsec:switch-base} for $q$ in
$\bar P$ and Lemma~\ref{lem:tool} on $B$, as in the proof of
Theorem~\ref{thm:ss-bridge},
$F_{Q_{C\cup\{q\}}(\bar P,\lambda)}-F_{Q_C(\bar P,\lambda)}=\Delta(\SSS_1,\TT_2)$,
and Corollary~\ref{cor:marked-quotient-positive} for $\bar P$ shows that it lies in $(1+t)^2\mathbb Z_{\geq0}[t]$. If $D_M$, $L_1$ or $U_2$ is affine, its
subdivision is trivial, and the corresponding terms vanish by
Lemma~\ref{lem:ss-collapse}(1).

It remains to show that $\mathcal D_M,\SSS_1,\TT_2$ are mutually
transverse relative to every face of $B$; then
Corollary~\ref{A-cor:polyhedral-multi-quotient} puts
$\Delta(\mathcal D_M,\SSS_1,\TT_2)$ in $(1+t)^3\mathbb Z_{\geq0}[t]$. We
follow the proof of Proposition~\ref{prop:ss-product}. Fix a face $E$ of
$B$, a point $x\in\relint(E)$, and put $V=\dir(E)$. If $G(x)=0$, then
$G=0$ on $E$, so the concave functions $-L_1$, $-D_M$ and $U_2$ have sum
$0$ on $E$; they are affine there, and all three conormal spaces are
zero by Lemma~\ref{lem:ss-affine-face}(1). Otherwise choose
$\eta_1,\eta_2$ with $L_1(x)<\eta_1$ and $\eta_1+D_M(x)<\eta_2<U_2(x)$,
and mark $q_1,q_2$ by $\eta_1,\eta_2$. By (T) and $M\subseteq C$, a
marked element comparable with $q_1$ or $q_2$ lies below $q_1$ or above
$q_2$; so the empty branches and $D_M(x)\geq0$ show that the marking
stays order-preserving. As in Lemma~\ref{lem:ss-triangle-fibres}, where
a marked $q_i$ is an endpoint, the polytope $\Pi$ of this marking is the
set of $u\in B$ with $L_1(u)\leq\eta_1$, $\eta_1+D_M(u)\leq\eta_2$ and
$\eta_2\leq U_2(u)$, and these inequalities are strict at $x$. As in the
proof of Proposition~\ref{prop:ss-product}, with
$Y=\{q_1,q_2\}$ and $P^\circ$, $\Gamma$ as in
Section~\ref{subsec:ss-product}, restrictions to $V$ of linear forms
supported on disjoint sets of components of $\Gamma$ span subspaces of
$V^*$ whose sum is direct. The branches of $L_1$ have all their members
below $q_1$, so their saturated refinements in that proof avoid $q_1$,
$q_2$ and $M$; likewise for $U_2$ above $q_2$. So, as there,
$N(\SSS_1)$ and $N(\TT_2)$ consist of restrictions of forms supported
on the components in $\kappa^-(q_1)$ and $\kappa^+(q_2)$. If
$M\neq\varnothing$, the empty chain is dominated in $D_M$, since
$u_c\geq0$ for $c\in M$, and every chain of $M$ refines, by adding
elements of $M\subseteq C$, to a maximal chain of $[q_1,q_2]$. So $D_M$
is the maximum of the linear forms $\sum_ju_{c_j}$ over the saturated
chains $q_1\lessdot c_1\lessdot\cdots\lessdot c_k\lessdot q_2$, and
the conormal space $N(\mathcal D_M)$ consists of restrictions of forms supported on the interval $M$.
By the description of the covers of the elements of $M$ given after (T), the set $M$ is a union of
components of $\Gamma$, and these are not in
$\kappa^-(q_1)\cup\kappa^+(q_2)$. Hence the sum of $N(\mathcal D_M)$
and $N(\SSS_1)+N(\TT_2)$ is direct. Finally
$N(\SSS_1)\cap N(\TT_2)=0$ by Section~\ref{subsec:carrier-separation},
applied to $q$ in $\bar P$, whose deleted base is $B$ and whose
envelopes $L_1,U_2$ satisfy $L_1(x)<U_2(x)$. So the three conormal
spaces form a direct sum.
\end{proof}

\begin{example}[Chain elements between switches]\label{ex:ss-triangle}
Let $P$ have the cover relations
$\hat0\lessdot a_i\lessdot q_1\lessdot c_j\lessdot q_2\lessdot b_k\lessdot\hat1$
($i,j,k=1,2$), with marks $0$ and $1$ on $\hat0$ and $\hat1$, respectively, and let
$C=\{a_1,a_2,c_1,c_2,b_1,b_2\}$. Then (T) holds with $M=\{c_1,c_2\}$,
and $B$ is the $6$-dimensional polytope given by $x\geq0$ and
$x_{a_i}+x_{c_j}+x_{b_k}\leq1$ (the other inequalities are implied). Here $L_1=\max(x_{a_1},x_{a_2})$,
$U_2=1-\max(x_{b_1},x_{b_2})$ and $D_M=\max(x_{c_1},x_{c_2})$, so
$\SSS_1$, $\TT_2$ and $\mathcal D_M$ are the cuts by the walls
$x_{a_1}=x_{a_2}$, $x_{b_1}=x_{b_2}$ and $x_{c_1}=x_{c_2}$. On a face
where some $x_{a_i}$ or $x_{b_k}$ vanishes, $L_1$ or $U_2$ is affine; on a
face where $x_{a_i}+x_{c_j}+x_{b_k}=1$, the other inequalities give
$x_{a_{i'}}\leq x_{a_i}$, so $L_1=x_{a_i}$ is affine. By
Lemmas~\ref{lem:ss-affine-face}(1) and~\ref{lem:ss-collapse}(1), only the
carriers $B$, $\{x_{c_1}=0\}$, $\{x_{c_2}=0\}$ and
$\{x_{c_1}=x_{c_2}=0\}$ count, and $D_M$ is affine on the last three.
The walls are independent and meet the relative interiors of these
faces, for instance at the points with all nonzero coordinates
equal to $\frac14$, and every sign region there is convex and nonempty.
So $\Delta(\mathcal D_M,\SSS_1,\TT_2)=t^6(1+t^{-1})^3=t^3(1+t)^3$ and
$\Delta(\SSS_1,\TT_2)=(t^6+2t^5+t^4)(1+t^{-1})^2=t^2(1+t)^4$, and
Theorem~\ref{thm:ss-triangle} gives
$\mathcal M_C(q_1,q_2)=t^2(1+t)^3(2t^2+2t+1)$.
\end{example}

\begin{proposition}[Order elements between comparable switches]\label{prop:ss-rectangle}
Assume (R). Put $B=Q_C(P\setminus\{q_1,q_2\},\lambda)$, and for
$\{i,j\}=\{1,2\}$ let $L_i,U_i$ be the envelopes of $q_i$ in
$P\setminus\{q_j\}$, whose deleted base is $B$, with effective affinity
subdivisions $\SSS_i,\TT_i$. Then Lemma~\ref{lem:ss-fibres},
Theorem~\ref{thm:ss-identity}, Corollary~\ref{cor:ss-collapse},
Theorem~\ref{thm:ss-sign} and Proposition~\ref{prop:ss-product} hold for
$Y=\{q_1,q_2\}$ with these envelopes; in particular
\[
 \mathcal M_C(q_1,q_2)=\Delta(\SSS_1,\TT_1,\SSS_2,\TT_2).
\]
\end{proposition}
\begin{proof}
We use the insertion argument from the proof of Lemma~\ref{lem:ss-bridge-fibres}.
A chain whose inequality involves both $q_1$ and $q_2$ contains both,
and its members strictly between them lie in $C$. Extend these members,
with $q_1$ and $q_2$, to a maximal chain of $[q_1,q_2]$. By (R) it has an order element $o$, which is not a member and is comparable with every member. Inserting $o$ splits the chain into one through $q_1$ but not
$q_2$ and one through $q_2$ but not $q_1$, whose inequalities add up to
the old one. A chain through $q_i$ but not $q_j$ is a chain of
$P\setminus\{q_j\}$, so Section~\ref{subsec:switch-base} for $q_i$ in
$P\setminus\{q_j\}$ gives the conditions of Lemma~\ref{lem:ss-fibres} and
$L_i\leq U_i$ on $B$. The proofs of Theorem~\ref{thm:ss-identity},
Corollary~\ref{cor:ss-collapse} and Theorem~\ref{thm:ss-sign} use only
Lemmas~\ref{lem:ss-fibres}, \ref{lem:ss-affine-face},
\ref{lem:ss-interval-faces} and~\ref{lem:ss-collapse}, the Jensen argument and
Appendices~\ref{A-sec:comparison}--\ref{A-sec:multi-binomial}, so they apply.

In the proof of Proposition~\ref{prop:ss-product}, three steps use that
$Y$ is an antichain; the others apply unchanged, with
Section~\ref{subsec:carrier-separation} applied to $q_i$ in
$P\setminus\{q_j\}$.

\emph{(a) The marking.} If $q_1$ and $q_2$ are both
marked, then for an order element $o$ with $q_1<o<q_2$, given by (R),
the empty chains of $q_1<o$ and $o<q_2$ give $U_1\leq y_o\leq L_2$ on
$B$; so $\eta_1<U_1(x)\leq L_2(x)<\eta_2$. 

\emph{(b) The polytope $\Pi$.} A
marked $q_i$ and an order element $q_j\in Y_d$ are never interior
members of a chain. So a chain through $q_1$ and $q_2$ is $q_1<K<q_2$
with $K\subseteq C$; inserting $o$ as above splits it into $q_1<K'<o$ and
$o<K''<q_2$, whose inequalities follow from $w_1\leq U_1(u)$ and
$L_2(u)\leq w_2$, where $w_i$ is $\eta_i$ or $z_i$. So $\Pi$ has the
description given there. 

\emph{(c) The envelope conormals.} Call a lower chain
$a<K<q_2$ of $q_2$ in $P\setminus\{q_1\}$ \emph{straddling} if it has
consecutive members $x<y$ with $x<q_1<y$. The refinement in that proof
inserts elements strictly between consecutive members, so it keeps a
chain non-straddling and never inserts $q_1$ into it. A straddling
branch is dominated on $B$ by a non-straddling one: the members of $K$
after $x$ lie in $(q_1,q_2)\cap C$; extend them, with $q_1$ and $q_2$,
to a maximal chain of $[q_1,q_2]$ and insert its order element $o$.
The part $a<K'<o$ is a chain of $P\setminus\{q_1,q_2\}$, so
$y_a+\sum_{c\in K'}u_c\leq y_o$ on $B$, and the branch is at most the
branch of $o<K''<q_2$, a chain above $q_1$. Hence $L_2$ is the maximum
of the branches of saturated chains of $P$ that avoid $q_1$; their
unmarked members form paths in $\Gamma$ ending at a lower cover of
$q_2$. Dually, $U_1$ is the minimum of the branches of saturated chains
that avoid $q_2$. The branches of $L_1$ lie below $q_1$ and those of
$U_2$ above $q_2$, so their refinements avoid $q_2$, respectively $q_1$.
\end{proof}

If no marked element lies in $[q_1,q_2]$, then under (R) the elements
strictly between $q_1$ and $q_2$ on every maximal chain of $[q_1,q_2]$
form a path in $\Gamma$ from an upper cover of $q_1$
to a lower cover of $q_2$, so $\kappa^+(q_1)$ and $\kappa^-(q_2)$ meet.
If $\TT_1$ and $\SSS_2$ are distinct and both nontrivial, then $\{\TT_1,\SSS_2\}$ is
not an isolated pair: it equals $\{\SSS_1,\TT_1\}$ only if $\SSS_2=\SSS_1$, it equals $\{\SSS_2,\TT_2\}$ only if $\TT_1=\TT_2$, and in either case that pair is not isolated.
Hence (PC) holds only if $\TT_1=\SSS_2$, as in
Example~\ref{ex:ss-rectangle}, or if $U_1$ or $L_2$ is affine, and in the
latter case $\mathcal M_C(q_1,q_2)=0$ by Corollary~\ref{cor:ss-collapse}.

\begin{example}[Order elements between switches]\label{ex:ss-rectangle}
Let $P$ have the cover relations
$\hat0\lessdot a_i\lessdot q_1\lessdot o_j\lessdot q_2\lessdot b_k\lessdot\hat1$
($i,j,k=1,2$), with marks $0$ and $1$ on $\hat0$ and $\hat1$, respectively, and let
$C=\{a_1,a_2,b_1,b_2\}$, so that $o_1,o_2\in O$ and (R) holds. Then
$L_1=\max(x_{a_1},x_{a_2})$, $U_1=\min(y_{o_1},y_{o_2})$,
$L_2=\max(y_{o_1},y_{o_2})$ and $U_2=1-\max(x_{b_1},x_{b_2})$. So
$\TT_1=\SSS_2$ is the cut by $y_{o_1}=y_{o_2}$, and there are $k=3$
distinct subdivisions; Corollary~\ref{cor:ss-collapse} gives
$\mathcal M_C(q_1,q_2)=-\Delta(\SSS_1,\TT_1,\TT_2)$. No envelope is
affine, and the graph $\Gamma$ has no edges, so (PC) holds, and
Proposition~\ref{prop:ss-rectangle} with Theorem~\ref{thm:ss-sign} gives
$-\mathcal M_C(q_1,q_2)\in(1+t)^3\mathbb Z_{\geq0}[t]$. Explicitly, the
$6$-dimensional polytope $B$ is cut out by $x_{a_i}\geq0$,
$x_{a_i}\leq y_{o_j}$, $y_{o_j}+x_{b_k}\leq1$ and $x_{b_k}\geq0$ (the
other inequalities are implied), and where one of them is tight, $L_1$
or $U_2$ is affine; for instance $x_{a_i}=y_{o_j}$ gives
$x_{a_{i'}}\leq x_{a_i}$. So only the carrier $B$ counts; there the
three walls are independent and meet at $x_{a_i}=x_{b_k}=\frac14$,
$y_{o_j}=\frac12$. Hence
$\mathcal M_C(q_1,q_2)=-t^6(1+t^{-1})^3=-t^3(1+t)^3$: the coincidence
$\TT_1=\SSS_2$ reverses the sign.
\end{example}

\begin{remark}[Open points]\label{rem:ss-open}
The conclusion of Theorem~\ref{thm:ss-sign} holds in cases where (PC)
fails; Theorem~\ref{thm:ss-hyperforest} gives layered ones. In that theorem, $k$ counts distinct sets; this is the number of distinct subdivisions whenever $\mathcal M_C(Y)\neq0$, since a set with at least two elements determines its subdivision and a set with one element forces $\mathcal M_C(Y)=0$. For $c_1,c_2<q_1<d_1,d_2$ and
$c_3,c_4<q_2<d_3,d_4$ with the additional cover relation $c_3\lessdot d_1$, Example~\ref{ex:ss-crossed-values}(c)
gives $t^3(1+t)^5$, consistent with
Theorem~\ref{thm:ss-sign} for $k=4$; whether transversality holds
there is open. By Theorem~\ref{thm:ss-graphs} and its proof, Berge-acyclicity
is necessary in Theorem~\ref{thm:ss-hyperforest} when all
neighbourhoods have two elements, also for the lower and the upper
factor separately. For larger sets it is not
(Example~\ref{ex:ss-not-necessary}). Three questions remain open.
\begin{enumerate}
\item A necessary and sufficient poset condition for mutual
transversality.
\item A sharp criterion for the conclusion of
Theorem~\ref{thm:ss-hyperforest} when some neighbourhood has at least
three elements. Known results:
\begin{itemize}
\item when every group has at most two members, Section~\ref{subsec:ss-large} gives a sufficient condition and the leading term at $t=-1$, and Example~\ref{ex:ss-local} shows that the condition is not sharp;
\item for one three-member core group the conclusion fails
in every nonzero coefficient by Theorem~\ref{thm:ss-three-lambda}, also with
one-member groups attached (Proposition~\ref{prop:ss-three-trees});
\item when
every group is a single set, a two-member group neither of whose members contains the other, or a three-member core group, $(-1)^{r-k+s}\Lambda$ has
nonnegative coefficients, with $s$ the number of three-member core groups
(Theorem~\ref{thm:ss-trees});
\item the conclusion fails whenever the
distinct sets of a side form one group with three or four members,
with every element in at least two of them and with no member equal to the union of the other members inside it, unless $\Lambda=0$
(Theorems~\ref{thm:ss-three-lambda} and~\ref{thm:ss-four}; for four
members $\Lambda=0$ only for $\{p,q\}$, $\{p\}\cup X$, $\{q\}\cup X$
and $X$, with $|X|\geq2$).
\end{itemize}
\item A formula for comparable switches outside the cases (T) and (R) of
Section~\ref{subsec:ss-bridge}.
\end{enumerate}
\end{remark}

\appendix

\section{Introduction and conventions}\label{A-sec:conventions}
Appendices~\ref{A-sec:comparison}--\ref{A-sec:multi-binomial} prove the results on
transverse polyhedral subdivisions that are used in the main text.
Section~\ref{sec:imported-tools} restates those for one and two
subdivisions. Section~\ref{sec:several-switches} cites the results for
$m$ subdivisions (Proposition~\ref{A-prop:multiple-carrier-euler},
Corollary~\ref{A-cor:polyhedral-multi-quotient},
Remark~\ref{A-rem:arrangement-tutte},
Theorem~\ref{A-thm:multi-binomial}) directly. This appendix fixes their
conventions. The appendices do not use the main
text.

The common refinement of two subdivisions can acquire cells that are
absent from either subdivision separately. A useful comparison retains
the dimension of each cell and the smallest face of the original base
containing it. For a nonempty polyhedron or finite polyhedral complex
$\mathcal K$, write
\[
F_{\mathcal K}(t)=\sum_{\substack{A\in\mathcal K\\ A\ne\varnothing}}
t^{\dim A}.
\]
For a polyhedron this means its face complex. We count each nonempty
geometric cell once, include whole polyhedra, and add no faces at infinity.
Dimensions, affine hulls and relative interiors are intrinsic.
Polynomial inequalities are coefficientwise. The lowest degree
of a nonzero polynomial with nonnegative coefficients is the least
degree with a positive coefficient; it may be zero. For a polynomial $f$,
$[t^k]f$ denotes its coefficient of $t^k$.

A finite polyhedral subdivision of a nonempty polyhedron $B$ is a
finite face-to-face complex with support $B$, including every nonempty
face of each of its cells. Its cells lie in $B$. Restricting to any face
of $B$ gives a subdivision of that face. The \emph{carrier} of a cell
is the smallest face of $B$ containing it.
For subdivisions $\SSS,\TT$, their common refinement
$\Refine=\SSS\vee\TT$ consists of their nonempty cell intersections
and faces, counted without duplication.
For a face $E$ of $B$ and $x\in\relint(E)$, let $S$ and $T$ be the minimal cells of the restrictions of $\SSS$ and $\TT$ to $E$ that contain $x$ in their relative interiors.
The pair is \emph{transverse relative to every face} if
\[
\dim(S\cap T)=\dim S+\dim T-\dim E
\]
for every such $E,x$. Here $E$ runs over the faces of $B$ itself, not over
the faces that a truncation adds.

For $e=\dim E$, let $s_E(k)$, $t_E(k)$ and $r_E(k)$ count the $k$-cells with carrier $E$ of $\SSS$, $\TT$ and $\Refine$, respectively, and set
\[
\delta_{E,k}=r_E(k)-s_E(k)-t_E(k)+\mathbf1_{k=e},\qquad
\delta_E(t)=\sum_k\delta_{E,k}t^k.
\]
The total defect is
\[
\Delta(t)=\sum_E\delta_E(t)=F_B+F_{\Refine}-F_{\SSS}-F_{\TT}.
\]
The effective affinity subdivision of a finite maximum $L$ of affine
functions on $B$ is the complex formed by the maximal convex subsets of
$B$ of dimension $\dim B$ on which $L$ is affine, together with all
their nonempty faces; a finite minimum is treated after negation. The affine functions of a finite maximum or minimum are its \emph{branches}; a branch is \emph{effective} if it agrees with the maximum, or minimum, on a set of dimension $\dim B$.
A subdivision is called \emph{regular} in the support results when it
is the effective affinity subdivision of a maximum of finitely many
affine functions, with all nonempty faces included. No rationality
assumption is made.

The hypotheses differ across the results:
\begin{itemize}
\item For arbitrary finite transverse pairs, each $\delta_E$ is in
$(1+t)^2\mathbb Z_{\geq0}[t]$
(Corollary~\ref{A-cor:polyhedral-quotient-positive}).
\item For regular transverse pairs on a $d$-dimensional base,
a nonzero $\Delta$ has its positive coefficients exactly in the degrees $r,\ldots,d$, with $0\leq r\leq d-2$,
and $\Delta(t)\geq t^r(1+t)^{d-r}$
(Theorems~\ref{A-thm:polyhedral-terminal-support}
and~\ref{A-thm:transverse-binomial}).
By Corollary~\ref{A-cor:transverse-binomial-attainment}, bounded examples attain this bound.
\item A single finite subdivision has
$F_{\SSS}-F_B\in(1+t)\mathbb Z_{\geq0}[t]$ without transversality;
terminal support is established for affinity subdivisions
(Proposition~\ref{A-prop:one-subdivision-quotient}
and Theorem~\ref{A-thm:one-envelope-support}).
\item For $m$ subdivisions the higher-order Euler statement requires
mutual transversality and gives divisibility by $(1+t)^m$
(Proposition~\ref{A-prop:multiple-carrier-euler}). For every $m$,
the quotient has nonnegative integer coefficients without regularity
or boundedness assumptions
(Corollary~\ref{A-cor:polyhedral-multi-quotient}).
\item For any $m\geq1$ finite subdivisions, mutually transverse relative
to every face and not necessarily regular, a nonzero $\Delta$ has its positive coefficients exactly in the degrees $r,\ldots,d$, with $0\leq r\leq d-m$, and
$\Delta(t)\geq t^r(1+t)^{d-r}$; bounded examples attain the bound
(Theorem~\ref{A-thm:multi-binomial} and
Corollaries~\ref{A-cor:multi-terminal-support}
and~\ref{A-cor:multi-binomial-attainment}). For $m=2$ and $m=1$ this
removes the regularity hypotheses of the second and third items
(Remark~\ref{A-rem:multi-binomial-regularity}).
\end{itemize}

The fibre comparison identities of Appendix~\ref{A-sec:comparison}
extend Fourier's proofs of \cite[Lemmas 4.1 and 4.3]{Fourier},
stated there for chain-order fibrations, to general polyhedral data.
Weighted alternating face sums for Minkowski sums were studied by Fukuda and Weibel \cite{FW}. The nonnegative quotient argument uses
classical double-complex algebra \cite{Stelzig} and its $m$-direction
analogue (Lemma~\ref{A-lem:exact-multi-ranks}), together with a
relative cellular construction for the subdivisions.
No identification with a local or mixed $h$-polynomial is needed.

Appendix~\ref{A-sec:comparison} establishes the comparison identities.
Appendix~\ref{A-sec:pair-support} develops crossing and support arguments,
followed by the sharp quantitative bound in
Appendix~\ref{A-subsec:transverse-binomial}.
Appendix~\ref{A-subsec:weighted-carrier-euler} treats Euler identities,
and Appendix~\ref{A-subsec:bounded-quotient-positive} proves pair-quotient
positivity, first for bounded relative carriers and then by truncation.
Appendix~\ref{A-subsec:multi-quotient-positive} establishes positivity for
any number of mutually transverse subdivisions, by an induction on
successive relative-chain quotients and an $m$-direction rank identity.
Appendix~\ref{A-sec:multi-binomial} localizes these quotients at a point
and proves the binomial bound and terminal support for any number of
mutually transverse subdivisions, without regularity.

\section{Comparison identities}\label{A-sec:comparison}
\subsection{Bounded fibre comparison}
Let $B$ be a polytope and let $L\leq U$ be a convex and a concave function, respectively, each given by finitely many affine pieces. Let $\SSS,\TT$ be their affinity
subdivisions, including all nonempty faces, and put
$\Refine=\SSS\vee\TT$. Carriers and transversality relative to every
face are as in Appendix~\ref{A-sec:conventions}.

\begin{lemma}[Fourier's comparison tool]\label{A-lem:tool}
Put $Q=\{(u,z):u\in B,L(u)\leq z\leq U(u)\}$ and
$Q'=\{(u,w):u\in B,0\leq w\leq U(u)-L(u)\}$. Then
\begin{equation}\label{A-eq:identity}
 F_{Q'}-F_Q=F_B+F_{\Refine}-F_{\SSS}-F_{\TT}.
\end{equation}
Under relative transversality, for every carrier $E$ of dimension $e$,
the carrier defects of Appendix~\ref{A-sec:conventions} satisfy
\begin{equation}\label{A-eq:carrier}
 \delta_{E,k}\geq0.
\end{equation}
\end{lemma}
These statements follow from the proofs of Lemmas 4.1 and 4.3 in
\cite{Fourier}, whose stated setting is the chain-order fibration.
The arguments work for the displayed general polytopal data relative
to $\aff(B)$, including degenerate bases.
Lemma~\ref{A-lem:polyhedral-tool} below records them for polyhedra
that may be unbounded; its proof is Fourier's proof of
\cite[Lemmas 4.1 and 4.3]{Fourier}, extended to that setting.
We will also use the counting mechanism in the carrierwise proof:
for $k<e$, the refinement families of original $k$-cells with carrier
$E$ are nonempty and mutually disjoint; for $k=e$, full cells form a
connected bipartite intersection graph whose edges are refinement
cells. These facts identify the surplus cells used below.

\subsection{Finite polyhedral subdivisions}
Let $B$ be a nonempty polyhedron, and let $L\leq U$ be finite-valued
functions on $B$, with $L$ a maximum and $U$ a minimum of finitely
many affine functions. Let $\SSS,\TT$ be their effective affinity
subdivisions, including all nonempty faces, and let
$\Refine=\SSS\vee\TT$. Carriers and relative transversality are as in
Appendix~\ref{A-sec:conventions}.

\begin{lemma}[Polyhedral comparison tool]\label{A-lem:polyhedral-tool}
Put
\[
 Q=\{(u,z):u\in B,\ L(u)\leq z\leq U(u)\},\qquad
 Q'=\{(u,w):u\in B,\ 0\leq w\leq U(u)-L(u)\}.
\]
Then
\[
 F_{Q'}-F_Q=F_B+F_{\Refine}-F_{\SSS}-F_{\TT}.
\]
If $\SSS,\TT$ are transverse relative to every face of $B$, the
right-hand side is coefficientwise nonnegative. More precisely,
for each carrier $E$ of dimension $e$ and each $k$,
\[
 r_E(k)-s_E(k)-t_E(k)+\mathbf1_{k=e}\geq0,
\]
where the three cell counts refer to $\Refine,\SSS,\TT$ respectively.
No boundedness assumption on $B$ is required.
\end{lemma}
\begin{proof}
Set $H=U-L\geq0$ and $Z=\{u\in B:H(u)=0\}$. If
$x\in\relint(E)$ and $H(x)=0$, then for any $y\in E$ one can extend
the segment from $y$ to $x$ a short distance past $x$ while remaining
in $E$. Concavity and nonnegativity force $H(y)=0$. Hence $Z$ is a
union of faces of $B$. On each such face $L=U$ is both convex and
concave, and therefore affine. Both restricted subdivisions are
trivial there. Write $F_Z$ for the polynomial of this subcomplex,
with $F_Z=0$ if it is empty.

For an effective lower branch $\ell_i$, the valid inequality
$z\geq\ell_i(u)$ has tight face
\[
 \{(u,L(u)):u\in B,\ L(u)=\ell_i(u)\}.
\]
Projection identifies this face with its affinity domain. Taking
faces gives all lower graph faces: if a lower graph face has a
relative-interior point in one of these tight faces, that tight
face contains the whole graph face. The upper graph is treated
identically. These arguments use supporting inequalities and the
transitivity of the face relation, so unbounded graph faces cause
no change. The two collections overlap exactly in the lifted base
faces belonging to $Z$.

For completeness, let a nonempty face of $Q$ be exposed by a functional $c(u)+\alpha z$ that attains a finite maximum on $Q$. If $\alpha<0$,
the face lies on the lower graph; if $\alpha>0$, it lies on the
upper graph. If $\alpha=0$, surjectivity of the projection onto
$B$ shows that the face is the full interval lift of a face $E$
of $B$. For $E\subseteq Z$ this was already counted. Otherwise
$H>0$ on $\relint(E)$ and this lift has dimension $\dim E+1$.
Thus
\[
 F_Q=F_{\SSS}+F_{\TT}-F_Z+t(F_B-F_Z).
\]
This count includes $Q$ itself.

The corresponding formula for $Q'$ is
\[
 F_{Q'}=F_B+F_{\mathcal H}-F_Z+t(F_B-F_Z),
\]
where $\mathcal H$ is the affinity subdivision of $H$.
For a concave function $g$, points $u_i$ and weights $\lambda_i\geq0$ with $\sum_i\lambda_i=1$, the number $g(\sum_i\lambda_iu_i)-\sum_i\lambda_ig(u_i)$ is nonnegative; we call it the \emph{Jensen deficit} of $g$. The Jensen deficits of the concave functions $U$ and $-L$ add up to that of $H$. Consequently $H$ is affine on
a convex set exactly when both $L$ and $U$ are affine there.
Both complexes consist of all faces of their full cells, and by
this Jensen argument their full cells coincide.
Hence $\mathcal H=\Refine$, proving the identity. In particular,
if $Z=B$, the formulas remain valid without adding a spurious
dimension to the collapsed fibres.

We prove the inequality separately for each carrier $E$ and
dimension $k$, putting $e=\dim E$. If $e<k$ there are no such cells.
For $e>k$, each original $k$-cell $S$ has a nonempty family of
refinement $k$-cells contained in it. Indeed, a finite collection
of lower-dimensional cells cannot cover $\relint(S)$. Each chosen
refinement cell has the same carrier: its relative interior lies
in $\relint(S)$ and hence in $\relint(E)$.
These families are disjoint for distinct original cells of one
subdivision. They are disjoint across the two subdivisions as
well: a shared $k$-cell would give, at a relative-interior point,
an intersection of dimension at least $k$, whereas transversality
gives $2k-e<k$. Thus $r_E(k)\geq s_E(k)+t_E(k)$.

For $e=k$, form the bipartite graph whose vertices are the full
cells of $\SSS|_E$ and $\TT|_E$, and whose edges are their
full-dimensional intersections. Its edges correspond exactly to
the full cells of $\Refine|_E$.
The dual graph of $\Refine|_E$ is connected.
To see this without boundedness, choose interior points of any
two full cells off the finitely many wall hyperplanes, and join them
by a generic polygonal path inside
the convex set $\relint(E)$. The path can avoid the finite
codimension-at-least-two skeleton and cross only facet interiors.
Its segments meet finitely many cells because the subdivision is
finite. For $e=1$ an interval suffices, and for $e=0$ the claim
is immediate.

At a facet crossed by this path, the two original cell labels cannot
both change. Otherwise an $\SSS$-wall and a $\TT$-wall of codimension
one would share a codimension-one refinement face in $\relint(E)$,
contrary to the transverse intersection dimension $e-2$.
Thus successive refinement cells correspond to edges of the
bipartite graph sharing a vertex. Every original full cell is
incident with an edge, since a finite union of lower-dimensional
cells cannot cover its relative interior. The bipartite graph
is therefore connected. Its number of edges is at least its
number of vertices minus one, giving
$r_E(e)\geq s_E(e)+t_E(e)-1$. Summing over carriers proves the
coefficientwise inequality.
\end{proof}

\subsection{An epigraph identity}
\begin{lemma}[Epigraph and ray-product faces]\label{A-lem:epigraph-faces}
Let $B$ be a nonempty polyhedron, let $L$ be a finite maximum of
affine functions on $B$, and let $\SSS$ be its effective affinity
subdivision. Then
\begin{equation}\label{A-eq:epigraph-faces}
F_{\operatorname{epi}_B(L)}=F_{\SSS}+tF_B,\qquad
F_{B\times[0,\infty)}=(1+t)F_B,
\end{equation}
and $F_{\SSS}\geq F_B$ coefficientwise.
\end{lemma}
\begin{proof}
The graph faces of $\operatorname{epi}_B(L)$ are
indexed by $\SSS$, preserving dimensions. Every other face
is the full epigraph lift over a face $E$ of $B$, of dimension
$\dim E+1$. Indeed, in an exposing functional the vertical
coefficient is negative for a graph face or zero for a full
lift; a positive coefficient is unbounded on a vertical ray.
Graph faces and full lifts are disjoint, and hence~\eqref{A-eq:epigraph-faces} holds.
Each $k$-face $E$ of $B$ contains a $k$-cell of the restricted
finite subdivision with carrier $E$. Such cells for different
carriers are distinct, so $F_{\SSS}\geq F_B$ coefficientwise.
\end{proof}

\section{Crossing and terminal support}\label{A-sec:pair-support}
This appendix first counts faces and cofaces and finds the surplus from an ordinary crossing. It then proves terminal support for two transverse subdivisions, of a polytope and of a polyhedron, and for one affinity subdivision.

\subsection{Face and coface counts}
\begin{lemma}[Face and coface lower bounds]\label{A-lem:face-coface-count}
A full-dimensional $s$-polytope has at least
$\binom{s+1}{j+1}$ faces of dimension $j$, for $-1\leq j\leq s$;
for $j=-1$, and only in this lemma, the empty face is counted.
If $E$ is a nonempty $e$-face of a nonempty $d$-polyhedron $B$,
then for every $0\leq j\leq d-e$ there are at least
$\binom{d-e}{j}$ cofaces of $E$ of dimension $e+j$.
No pointedness or boundedness of $B$ is required.
\end{lemma}
\begin{proof}
Choose a facet $F$ and a vertex $v$
outside it. The $j$-faces lying in $F$ and those
containing $v$ are disjoint families.
Induction applied to $F$ and the vertex figure at $v$
gives respectively $\binom{s}{j+1}$ and
$\binom{s}{j}$ faces, whose sum is the asserted bound.
For vertices the latter family contributes $v$ itself,
corresponding to the empty face of the vertex figure.
For $j=s$ the only face is the polytope itself, and the case $s=0$ is immediate.

Put $q=d-e$.
The normal cone of $E$ in $\dir(B)^*$ is pointed, of dimension $q$, and its faces correspond, in reverse order, to the cofaces of $E$.
A cone face of dimension $\ell$ corresponds to a
coface of dimension $d-\ell$.
For $q>0$, a compact transverse section is a
$(q-1)$-polytope.
The face lower bound above gives at least
$\binom{q}{j}$ cofaces of dimension $e+j$ for
$0\leq j\leq q$: the endpoints are $E$ and $B$,
and the intervening counts come from the section.
The case $q=0$ has only $E=B$.
\end{proof}

\subsection{The surplus from a crossing}
\begin{lemma}\label{A-lem:crossing}
Suppose that two subdivisions satisfying the relative transversality of
Appendix~\ref{A-sec:conventions} have an ordinary
crossing in $\relint(E)$, where $\dim E=e$: locally there is one wall
from each subdivision, their normals are independent, and all four
full-dimensional sign regions occur. Then $\delta_E(t)\geq t^{e-2}(1+t)^2$.
\end{lemma}
\begin{proof}
At the crossing point the minimal original cells are two walls of
dimension $e-1$, while their refinement intersection has dimension
$e-2$. This refinement cell lies in neither family assigned to an
original $(e-2)$-cell: its relative-interior point lies in the relative
interior of a strictly larger original cell on each side. It is a surplus cell in degree $e-2$, since distinct cells of a subdivision
have disjoint relative interiors.

Each wall is divided by the other into at least two refinement
$(e-1)$-cells. The two refinement families are disjoint by relative
transversality, so there are at least two surplus cells in degree $e-1$.
Finally the two full cells on each side meet in all four combinations.
They give a four-cycle in the connected bipartite intersection graph of the carrier; by convexity, two full cells have a connected intersection. Thus the number of edges minus the number of vertices plus one is at least one, which gives the surplus in degree $e$. Other coefficients are nonnegative
by the carrier inequality of Lemma~\ref{A-lem:polyhedral-tool} (its
carrier part uses neither $L\leq U$ nor regularity, and $B$ may be
unbounded; see its proof). All these cells have carrier $E$, since each chosen relative-interior point lies in $\relint(E)$.
\end{proof}

\subsection{Terminal support for bounded transverse subdivisions}
\label{A-subsec:terminal-support}
Regular subdivisions are as in Appendix~\ref{A-sec:conventions}. We work in the affine hull of the underlying polytope.

\begin{theorem}\label{A-thm:terminal-support}
Let $B$ be a nonempty $d$-dimensional polytope, and let
$\SSS,\TT$ be finite regular affinity subdivisions transverse
relative to every nonempty face of $B$.
Put $\Refine=\SSS\vee\TT$ and
\[
 \Delta(t)=F_B(t)+F_{\Refine}(t)-F_{\SSS}(t)-F_{\TT}(t),
\]
counting each nonempty geometric cell once.
Then either $\Delta=0$, or its positive coefficients occur
exactly in degrees $r,r+1,\ldots,d$ for some
$0\leq r\leq d-2$. In particular $\Delta=0$ when $d<2$.
\end{theorem}
\begin{proof}
We first fix realizations of the two subdivisions. The proof then has three steps. We find a carrier $E$ that contributes to the lowest degree $r$ of $\Delta$ and contains a mixed cell (defined below). The local product of fans at that cell, with Lemma~\ref{A-lem:crossing}, gives positive coefficients in every degree from $r$ to $e=\dim E$. Finally, an ordinary crossing in $\relint(E)$ lifts to every face containing $E$, and this gives the remaining degrees up to $d$.

Since $\SSS$ is regular, it is the affinity subdivision of a maximum $L$ of finitely many affine functions. Likewise $\TT$ is the affinity subdivision of a minimum $U$ of finitely many affine functions; to obtain $U$, negate a convex realization of $\TT$ if necessary. Since $B$ is compact, adding a large enough constant to $U$ gives $L\leq U$, and this changes neither affinity subdivision. So the carrier counts and their nonnegativity in \eqref{A-eq:carrier} apply. Both these carrier counts and the
associated fibre identity are recorded in Lemma~\ref{A-lem:tool}
and proved for general polyhedral data in
Lemma~\ref{A-lem:polyhedral-tool} (compare \cite[Lemmas 4.1 and 4.3]{Fourier}). The proof of Lemma~\ref{A-lem:polyhedral-tool} also shows that, for every face $E$ of $B$, the intersection graph of the full cells of $\SSS|_E$ and $\TT|_E$ is connected.

\paragraph{Descent from the lowest degree.}
Let $E$ be a face of dimension $e$, and let $s_E(k)$, $t_E(k)$, $r_E(k)$ and $\delta_{E,k}$ be as in Appendix~\ref{A-sec:conventions}. Call a refinement cell \emph{mixed} if its dimension is
strictly less than the dimensions of both original cells
containing its relative interior.
For $k<e$, assign to each original $k$-cell with carrier
$E$ all refinement $k$-cells contained in it.
Each assigned family is nonempty. The families are pairwise disjoint, both within and across the two subdivisions, by the carrierwise argument in the proof of Lemma~\ref{A-lem:polyhedral-tool}. A refinement $k$-cell outside all these families has both original-cell dimensions greater than $k$, so it is mixed. Conversely, a mixed cell belongs to none of these families.
Consequently
\begin{align}
 \delta_{E,k}
 &=\#\{\text{mixed refinement $k$-cells with carrier }E\}
 \notag\\
 &\quad+\sum_{A\in\SSS,\,\dim A=k,\,\operatorname{car}(A)=E}
       (\nu(A)-1)
 +\sum_{A\in\TT,\,\dim A=k,\,\operatorname{car}(A)=E}
       (\nu(A)-1),                                      \label{A-eq:terminal-mixed-count}
\end{align}
where $\nu(A)$ is the size of the family assigned to $A$, and $\operatorname{car}(A)$ denotes the carrier of $A$. We call the family of $A$ \emph{excessive} if $\nu(A)>1$.

Now suppose that the family of an original $k$-cell $A$ of $\SSS$ is excessive. The refinement subdivides $A$ into $\nu(A)\geq2$ cells of dimension $k$, so this subdivision of $A$ has an internal $(k-1)$-face $G$ separating two of them, with $\relint(G)\subset\relint(A)\subset\relint(E)$. At a point of $\relint(G)$, the minimal $\SSS$-cell is $A$. If the minimal $\TT$-cell is $T$, transversality gives
\[
 k-1=k+\dim T-e,\qquad\text{so }\dim T=e-1.
\]
Since $k<e$, the cell $G$ is mixed, and $\delta_{E,k-1}>0$. The argument for $\TT$ is the same. When $k=0$, a point has no nontrivial subdivision, so no family is excessive.

For each carrier $E$ we also have the Euler identity
\begin{equation}\label{A-eq:terminal-euler}
 \sum_{k=0}^{e}(-1)^k\delta_{E,k}=0.
\end{equation}
Indeed, for any subdivision, the cells with carrier $E$ have alternating sum $(-1)^e$, the relative Euler characteristic of $(E,\partial E)$. This value does not depend on the subdivision. Applying it to $\Refine$, $\SSS$, $\TT$ and to the face complex of $B$, whose only cell with carrier $E$ is $E$ itself, shows that the four terms of $\delta_E$ cancel.

Now suppose that $\Delta\neq0$. Let $r$ be its lowest degree, and choose $E$ with $\delta_{E,r}>0$. Since $\Delta=\sum_E\delta_E$ and every carrier coefficient is nonnegative, all carrier coefficients in degrees below $r$ vanish. A cell with carrier $E$ has dimension at most $e$, so $r\leq e$; and $e=r$ would contradict \eqref{A-eq:terminal-euler}, since $\delta_{E,r}$ would then be its only nonzero term. Hence $e>r$. An excessive family in degree $r$ would give a positive coefficient in degree $r-1$, which is impossible. So, by \eqref{A-eq:terminal-mixed-count}, there is a mixed refinement $r$-cell with carrier $E$. If its original-cell dimensions are $a$ and $b$, then
\[
 r=a+b-e,\qquad a>r,\quad b>r.
\]
It follows that $a,b<e$ and $e\geq r+2$.

\paragraph{A local product of fans.}
Choose $p$ in the relative interior of this mixed cell; then $p\in\relint(E)$. Set $\sigma=e-a$ and $\tau=e-b$; then $\sigma,\tau\geq1$ and $r=e-\sigma-\tau$. A branch of $L$ is \emph{active} at $p$ if it agrees with $L$ at $p$, and likewise for $U$. The differences of the branches of $L$ active at $p$ span the conormal space $N_S$ of the minimal $\SSS$-cell at $p$ in $\dir(E)^*$, and the differences of the active branches of $U$ span the conormal space $N_T$ of the minimal $\TT$-cell. Indeed, the minimal face of the epigraph of $L$ at $(p,L(p))$ is defined by the active branches, taken as equalities. Eliminating the height coordinate turns these equalities into exactly the branch differences, as equations for the affine hull of the cell, and all other inequalities are strict near $p$. For $U$, the same argument uses the hypograph. Relative transversality gives $N_S\cap N_T=\{0\}$, and $N_S$ and $N_T$ have dimensions $\sigma$ and $\tau$.

Choose a splitting
\[
 \dir(E)=K\oplus X\oplus Y,
 \qquad \dim K=r,\quad\dim X=\sigma,\quad\dim Y=\tau,
\]
where $K$ is the common kernel of $N_S+N_T$, $X$ is a complement
of $K$ in the annihilator of $N_T$, and $Y$ is a
complement of $K$ in the annihilator of $N_S$.
The sum is direct. Indeed, the forms in $N_S$ vanish on $K$ and on $Y$. Applied to a vanishing sum, they show that its $X$-term is annihilated by $N_S$; it is also annihilated by $N_T$, so it lies in $K\cap X=\{0\}$. The forms in $N_T$ do the same for the $Y$-term. So the differences of the branches of $L$ depend only on the $X$-component, and those of $U$ only on the $Y$-component.

Choose a neighbourhood of $p$ so small that the branches inactive at $p$ remain inactive on it. Subtract one active branch of $L$ from all active branches of $L$, and take the convex hull in $X^*$ of the resulting gradients, including the zero gradient of the subtracted branch itself. This gradient polytope is full-dimensional, because the differences span $X^*$. Its normal fan is complete and pointed, and it is exactly the local affinity fan of $L$ in $X$. Do the same in $Y^*$ for the negatives of the active branches of $U$. Near $p$, the refinement is then the product of $K$ with these two fans.

A pointed complete fan in dimension $\sigma$ has cones of every dimension $0,\ldots,\sigma$: take a flag of faces of one full-dimensional cone. Choose cones of dimensions $i<\sigma$ and $j<\tau$ in the two fans. Their product with $K$ is the germ at $p$ of a refinement cell of dimension $r+i+j$. The two original cells that contain its relative interior have dimensions $r+i+\tau$ and $r+\sigma+j$, both strictly larger. These germs lie in the relative interiors of cells of the subdivisions and in $\relint(E)$, so they are mixed, with carrier $E$. As $i$ and $j$ vary, all dimensions $r,\ldots,e-2$ occur, and by \eqref{A-eq:terminal-mixed-count} each corresponding coefficient $\delta_{E,k}$ is positive.

For dimension $e-2$, take $i=\sigma-1$ and $j=\tau-1$.
The two original cells then have dimension $e-1$, and a relative-interior point of the germ is an ordinary crossing of two effective walls, with four full regions. Lemma~\ref{A-lem:crossing} gives positive carrier coefficients in degrees $e-2$, $e-1$ and $e$. So $\delta_{E,k}>0$ for every $k=r,\ldots,e$.

\paragraph{Lifting an ordinary crossing to a coface.}
We now prove that an ordinary crossing in $\relint(E)$ persists: the relative interior of every face $E'$ containing $E$ also contains an ordinary crossing. Take such a crossing $p$, and choose vectors $v_x,v_y\in\dir(E)$ dual to its two independent wall normals. Use coordinates $x,y$ in these directions, centred at $p$, and complete them by residual coordinates $z$ on $\aff(E')$. Write $z_0$ for the residual coordinate of $p$.

First we describe $E'$ near $p$. Every defining inequality of $E'$ that is tight at $p$ is tight on all of $E$, since $p\in\relint(E)$, so its linear part vanishes on $\dir(E)$. In a small enough product neighbourhood of $p$, the inequalities that are strict at $p$ stay strict, and the tight ones involve only $z$. Thus, near $p$, the set $E'$ is the product of the $(x,y)$-plane with a residual feasible set $Q$. The set $Q$ is full-dimensional in the residual space, since $E'$ is full-dimensional in $\aff(E')$ and $x,y$ are free. Near $z_0$, the set $Q$ is the feasible polyhedral cone at $z_0$ intersected with a neighbourhood, so $z_0$ lies in the closure of the interior of $Q$. Hence a point $z\in\operatorname{int}(Q)$ near $z_0$, together with small enough $x$ and $y$, gives a point of $\relint(E')$.

Next we describe $L$ and $U$ near $p$. We keep every branch active at $p$, including the branches that are redundant on $E$. An active branch $\ell$ of $L$ agrees with $L$ on the whole minimal wall cell of $\SSS$ through $p$. Indeed, on that cell the difference $L-\ell$ is affine and nonnegative, and it vanishes at a relative-interior point; so it vanishes on the affine hull of the cell. Therefore the linear parts of the differences of the active branches of $L$ vanish on $v_y$, and, for the same reason, those for $U$ vanish on $v_x$. After we subtract one affine function from $L$ and another from $U$, the local envelopes have the forms
\begin{equation}\label{A-eq:terminal-local-envelopes}
 \max_i\bigl(\lambda_i x+A_i(z)\bigr),
 \qquad
 \min_j\bigl(\mu_j y+B_j(z)\bigr),
\end{equation}
where $A_i(z_0)=B_j(z_0)=0$.
At least two distinct $\lambda_i$ and two distinct
$\mu_j$ occur, since both original walls are effective.
Branches inactive at $p$ remain inactive once the neighbourhood is small enough.

The choices are made in the following order. First, fix the product neighbourhood, small enough that the branches inactive at $p$ stay inactive. Then choose $\varepsilon>0$ so small that $x$ and $y$ may vary in $[-\varepsilon,\varepsilon]$. Next, take $z$ so close to $z_0$ that, in the maximum, the form with the smallest slope exceeds every form with a larger slope at $x=-\varepsilon$, and the form with the largest slope exceeds every form with a smaller slope at $x=\varepsilon$. In the minimum, the analogous comparisons hold with the order of the slopes reversed. At $z_0$ these are strict comparisons between forms of distinct slopes, so they persist for $z$ near $z_0$. The generic feasible $z$ is chosen last, as follows.

First we remove redundant forms. We regard two affine forms as equal if they coincide on $\aff(E')$. Two forms with the same slope have the same intercept only for $z$ in an affine hyperplane of the residual space, unless the forms are equal. For three forms with distinct slopes, the condition that their three lines pass through one point is also an affine condition on $z$, after clearing the fixed slope differences. If that condition holds for every $z$, the form with the intermediate slope is redundant.
Explicitly, for $\lambda_1<\lambda_2<\lambda_3$ put
\[
 \theta=\frac{\lambda_3-\lambda_2}{\lambda_3-\lambda_1}.
\]
Concurrence for every $z$ means $A_2=\theta A_1+(1-\theta)A_3$ on $\aff(Q)$, and hence
\[
 \lambda_2x+A_2(z)
 =\theta\bigl(\lambda_1x+A_1(z)\bigr)
 +(1-\theta)\bigl(\lambda_3x+A_3(z)\bigr),
 \qquad 0<\theta<1.
\]
So removing this form changes neither the maximum nor the minimum. We repeatedly remove such forms and any repeated copies of a form. The finite list strictly shrinks, and its extreme slopes remain. We do this on both sides of \eqref{A-eq:terminal-local-envelopes}.

For the remaining forms, the exceptional sets of $z$, where two parallel lines coincide or three lines pass through one point, are finitely many proper hyperplanes. They cannot cover the open set $\relint(Q)$ near $z_0$, so we choose $z$ there outside all of them. The residual space is zero-dimensional only when $E'=E$ and $E$ is two-dimensional; then every possible concurrence is an identity, and these forms were removed above.

At this $z$, the maximum is attained by the form of smallest slope at $x=-\varepsilon$ and by the form of largest slope at $x=\varepsilon$. So, as a function of $x$, it has a breakpoint $x_*$ in $(-\varepsilon,\varepsilon)$. For the same reason, the minimum has a breakpoint $y_*$. At each breakpoint exactly two forms are active, and their slopes are distinct, because triple concurrences and coincident parallel lines were excluded. The inactive forms are strictly away from the envelope at the breakpoints, so the same two forms stay active nearby, and the place where they are equal is an affine function of $z$. The point $(x_*,y_*,z)$ lies in $\relint(E')$, by the description of $E'$ near $p$ given above. One of the two wall normals has a nonzero $x$-coefficient and a zero $y$-coefficient, and the other has the reverse. So the normals are independent, and all four sign regions occur near this point.

Finally, we restore the removed forms; this creates no new effective wall. Indeed, if a positive convex combination of forms is active in a maximum or minimum, then every form of the combination is active as well, and the gradient differences of the combination lie in the span of theirs. So $(x_*,y_*,z)$ is an ordinary crossing for the original subdivisions on $E'$. Forms with intermediate slopes may become active after the lift: for example,
$\max(-x,x,z)$ has one wall for $z\leq0$ and two walls for $z>0$.

\paragraph{Conclusion.}
Return to the carrier $E$ found in the descent from the lowest degree. It has an ordinary crossing, and $\delta_{E,k}>0$ for every $k=r,\ldots,e$. Choose a flag of cofaces from $E$ to $B$ with one face in every dimension $e,\ldots,d$; such a flag exists because the face lattice of a polytope is graded. By the lifting argument, the relative interior of each face of this flag contains an ordinary crossing.
By Lemma~\ref{A-lem:crossing}, a flag face of dimension
$h$ contributes positively in degrees $h-2,h-1,h$.
Together these cover every degree $r,\ldots,d$. Since every carrier coefficient is nonnegative, nothing cancels, and the minimality of $r$ gives zero coefficients below $r$.
Since $e\geq r+2$, we have $r\leq d-2$.
\end{proof}

\subsection{Terminal support for finite polyhedral subdivisions}
\label{A-subsec:polyhedral-terminal-support}
We now extend Theorem~\ref{A-thm:terminal-support} to polyhedra. Regular subdivisions are as in Appendix~\ref{A-sec:conventions}.
No relation between the two realizing envelopes is assumed.

\begin{theorem}\label{A-thm:polyhedral-terminal-support}
Let $B$ be a nonempty $d$-dimensional polyhedron, possibly
unbounded or with lineality. Let $\SSS,\TT$ be finite regular
affinity subdivisions transverse relative to every nonempty
face of $B$, and put $\Refine=\SSS\vee\TT$.
Counting all nonempty cells, including unbounded cells, set
\[
 \Delta(t)=F_B(t)+F_{\Refine}(t)-F_{\SSS}(t)-F_{\TT}(t).
\]
Then either $\Delta=0$, or its positive coefficients occur
exactly in degrees $r,\ldots,d$ for some $0\leq r\leq d-2$.
In particular $\Delta=0$ if $d<2$.
\end{theorem}
\begin{proof}
We work in the affine hull of $B$. Since $\SSS$ and $\TT$ are regular, $\SSS$ is the affinity subdivision of a maximum $L$ of finitely many affine functions, and $\TT$ is that of a minimum $U$ of finitely many affine functions. We do not require $L\leq U$: on an unbounded base, a constant shift need not give this inequality. The proof has two parts. First we prove the carrier inequalities and the carrier Euler identity without using $L\leq U$. Then we reuse the local arguments of the proof of Theorem~\ref{A-thm:terminal-support} on the original polyhedron.

\paragraph{Carrier counts without ordered envelopes.}
Let $E$ be a face of dimension $e$, and let $\delta_{E,k}$ be as in Appendix~\ref{A-sec:conventions}. The carrier-counting part of the proof of Lemma~\ref{A-lem:polyhedral-tool} uses neither $L\leq U$ nor boundedness. So $\delta_{E,k}\geq0$ for all $k$, and Lemma~\ref{A-lem:crossing} holds here, with this nonnegativity in place of~\eqref{A-eq:carrier}.

\paragraph{The Euler identity on each original carrier.}
We prove the carrier Euler identity without assuming
transversality on any artificial boundary.
There are finitely many nonempty faces of $B$ and
finitely many cells of $\SSS,\TT,\Refine$.
Choose a relative-interior point in each of them.
In $\aff(B)\cong\mathbb R^d$, take a closed full-dimensional
box $W$ with all these points in its interior, and
put $B_W=B\cap W$.
For each original face $E$, the set $E_W=E\cap W$
is a face of $B_W$ of the same dimension and
\[
 \relint(E_W)=\relint(E)\cap\operatorname{int}(W).
\]
An exposing functional for $E$ still exposes $E_W$;
the dimension and relative-interior identity follow
because the selected relative-interior point lies
strictly inside $W$.

Restrict each subdivision to $B_W$, including every
face of every restricted cell.
Every old cell $A$ becomes $A\cap W$ of the same
dimension, with its chosen witness in its relative
interior. This map on old cells is injective. If two
truncated cells agreed, their common set would contain
the chosen relative-interior points of both old cells.
Their old intersection is a face of each; containing
both witnesses forces both old cells to equal that face.
Any new face created by truncation lies on the box boundary. It cannot have carrier $E_W$
for an old $E$, whose relative interior lies in
$\operatorname{int}(W)$.
Moreover an old cell has carrier $E$ exactly when its
truncation has carrier $E_W$, as witnessed at the
chosen interior point. These assertions hold for
the common refinement as well as for both original
subdivisions, since all its cells were included
when choosing the box.

Consequently every cell count with an original carrier
is preserved, in every dimension.
Apply the ordinary bounded relative Euler identity
to the subdivisions of the polytope $E_W$.
The alternating sum over cells with carrier $E_W$
is $(-1)^e$ for each subdivision, where $e=\dim E$.
Transferring the counts back to $E$ gives
\begin{equation}\label{A-eq:polyhedral-terminal-euler}
 \sum_{k=0}^{e}(-1)^k\delta_{E,k}=0.
\end{equation}
This is the analogue of \eqref{A-eq:terminal-euler}.
The box is used only for this Euler calculation.
The bounded terminal-support theorem is not applied
to $B_W$: its artificial faces need not satisfy
transversality.

\paragraph{The local proof on the original polyhedron.}
We now work again on $B$, with no box faces involved.
Identity \eqref{A-eq:terminal-mixed-count} depends only on the disjoint refinement families just obtained, so it still holds. If an original $k$-cell has more than one full refinement cell, that is, if its family is excessive, then a compact generic path inside its relative interior crosses an internal refinement facet. Transversality there gives an original cell of the other subdivision, of dimension $e-1$, exactly as in the descent from the lowest degree in the proof of Theorem~\ref{A-thm:terminal-support}. Thus an excessive family gives a mixed cell one degree lower, and a point has no excessive family. Together with \eqref{A-eq:polyhedral-terminal-euler} and nonnegativity, the same descent gives a mixed
$r$-cell in a carrier $E$ with $e=\dim E\geq r+2$,
where $r$ is the lowest degree of $\Delta$.

At a relative-interior point of that mixed cell,
the conormal splitting and the complete pointed normal fans of the active gradient polytopes are exactly those in the proof of Theorem~\ref{A-thm:terminal-support}. They use finitely many affine branches and a neighbourhood inside $\relint(E)$, not the boundedness of $E$. The zero gradient is still included after one active branch is subtracted. The product fans give mixed cells in every degree $r,\ldots,e-2$, and an ordinary crossing. The crossing count above gives the remaining degrees $e-1$ and $e$.

The lifting argument of that proof is local as well. Let $E'\supseteq E$ be a coface. The linear parts of the defining inequalities of $E'$ that are tight at the crossing vanish on $\dir(E)$, and all other inequalities stay strict in a small enough neighbourhood. So, as in that proof, near the crossing the set $E'$ is the product of the plane of the two free wall coordinates with a full-dimensional residual feasible set in $\aff(E')$. All active branches, including those with intermediate slopes, depend on the two free coordinates in the same separated way. The choices are made in the same order: the neighbourhood, the radius $\varepsilon$ of the free coordinates, the neighbourhood of $z_0$, and finally the generic residual point $z$. There are finitely many exceptional hyperplanes, and the concurrences that hold for every $z$ are removed by the same convex-combination identities. The two breakpoints give an ordinary crossing in $\relint(E')$, and restoring the removed forms adds no effective wall.

\paragraph{Coface flags without vertices.}
The normal cone of $E$ in $\dir(B)^*$ is pointed and has dimension $d-e$.
Indeed, if both a covector and its negative were
normal at $E$, that covector would be constant on
$B$, hence zero in this relative dual space.
The normals of the facets containing $E$ generate
this cone and span the annihilator of $\dir(E)$,
giving the dimension assertion.
Polarity of the tangent cone at a point of $\relint(E)$ matches the faces of this normal cone, in reverse order, with the cofaces of $E$ in $B$: a $j$-dimensional face of the cone corresponds to a coface of dimension $d-j$. So a graded flag of faces of the pointed cone gives a coface of every dimension $e,e+1,\ldots,d$. If $E=B$, the normal cone is zero and the flag is trivial.

Lift the ordinary crossing to each face of the flag.
By the crossing count, a carrier of dimension $h$ contributes positively in degrees $h-2$, $h-1$ and $h$. Together with the degrees $r,\ldots,e$ already obtained, these cover $r,\ldots,d$. Since every carrier coefficient is nonnegative, nothing cancels, and the minimality of $r$ gives zero coefficients below $r$. Finally $r\leq e-2\leq d-2$, which proves the theorem.
\end{proof}

\begin{remark}
Theorem~\ref{A-thm:polyhedral-terminal-support} gives no lower bound on $r$ in terms of the lineality of $B$. For $B=\mathbb R^2$ and the two
affinity subdivisions defined by $\max(0,x)$ and
$\max(0,y)$, $\Delta$ is
\[
 t^2+(4t^2+4t+1)-2(2t^2+t)=(1+t)^2.
\]
The base has two-dimensional lineality, but the
refinement has a mixed vertex. A subdivision cell
need not inherit the lineality of its base.
\end{remark}

\subsection{Support for one affinity subdivision}
\begin{theorem}[Support of one affinity subdivision]
\label{A-thm:one-envelope-support}
Let $B$ be a nonempty polyhedron of dimension $d$, let
$L$ be the maximum of finitely many affine functions on $B$,
and let $\SSS$ be its effective affinity subdivision, including
all nonempty faces, with each geometric cell counted once.
Then $F_{\SSS}-F_B=0$ if and only if $L$ is affine on $B$.
Otherwise its positive coefficients occur exactly in degrees
$r,r+1,\ldots,d$, for some $0\leq r\leq d-1$.
The polyhedron and its cells may be unbounded and may have lineality.
\end{theorem}
\begin{proof}
For a face $E$ of $B$ of dimension $e$, let $s_E(k)$ count the
$k$-cells of $\SSS$ whose carrier is $E$, and put
\[
 \varepsilon_E(k)=s_E(k)-\mathbf1_{k=e}.
\]
The restricted finite subdivision covers $E$, so it has at
least one $e$-cell with carrier $E$. Consequently every
$\varepsilon_E(k)$ is nonnegative, and
\[
 F_{\SSS}(t)-F_B(t)=\sum_{E\ne\varnothing}\sum_k
                       \varepsilon_E(k)t^k.
\]
If the difference is nonzero, let $r$ be its lowest degree, and choose $E$ with $\varepsilon_E(r)>0$.
Necessarily $e\geq r$. If $e=r$, there are at least two
full-dimensional affinity cells on $E$. For $e>0$, a compact
polygonal path between interior points of two such cells,
chosen in $\relint(E)$ and generic with respect to the finite
codimension-two skeleton, crosses an internal facet.
This gives $\varepsilon_E(r-1)>0$, a contradiction.
For $e=0$ there is only one geometric cell. Thus $e>r$, and
there is an $r$-cell with carrier $E$.

Choose $p$ in the relative interior of that cell, hence in
$\relint(E)$, and let $K$ be its $r$-dimensional tangent space
inside $\dir(E)$. In a neighbourhood of $p$ only the affine
forms active at $p$ matter. Their gradient differences span
the conormal of $K$: the active equalities define the
minimal epigraph face at $(p,L(p))$, and eliminating height
gives the equations for the cell's affine hull. Every other
inequality is strict at $p$. Subtract one active form and pass to
$\dir(E)/K$. The convex hull of the remaining gradients,
together with the zero gradient of the subtracted form,
is therefore a full-dimensional polytope of dimension $e-r$.
Its normal fan is complete and pointed and is exactly the
local affinity fan in this quotient. A face flag in a full
cone gives cell germs of every dimension from $r$ to $e-1$.
They lie in $\relint(E)$ and extend to distinct cells of the
same dimensions and carrier. There are also at least two
full cones, since a positive-dimensional polytope has at
least two vertices. Hence
\[
 \varepsilon_E(k)>0\qquad(r\leq k\leq e).
\]
In particular there is an ordinary wall of the subdivision
in $\relint(E)$, that is, an $(e-1)$-cell with two adjacent
full-dimensional effective affinity regions.

We next show that an ordinary wall persists in every coface
$E'\supseteq E$. Choose a point $p_0$ in the relative interior
of such a wall. Inside $\dir(E)$ choose a direction $v$
transverse to the wall and use coordinates
$p_0+xv+z$ in $\aff(E')$, where $z$ belongs to a complementary
space. The linear part of every defining inequality of $E'$ tight at $p_0$ vanishes on $\dir(E)$, and in particular on $v$. All other
inequalities are strict in a sufficiently small neighbourhood.
Thus, near $p_0$, the set $E'$ is the product of the $x$-axis with a residual polyhedral cone $Q$ in the $z$-space.
This cone is full-dimensional there: the tangent cone of
$E'$ at $p_0$ is full-dimensional in $\dir(E')$ and has the
free direction $v$. Points with small $z\in\relint(Q)$ and
small $x$ lie in $\relint(E')$.

We keep all branches active at $p_0$, including branches
redundant on $E$. After subtracting a common affine form,
they have the form
\[
                  \lambda_i x+A_i(z),\qquad A_i(0)=0.
\]
Their restrictions along the wall agree: $L$ is affine on
the wall cell, and each active branch minus $L$ is affine,
nonpositive there, and zero at its relative-interior point
$p_0$. It is therefore identically zero on that cell.
Since this is an
effective wall on $E$, the minimum and maximum slopes
$\lambda_i$ are distinct. First fix a small neighbourhood
where inactive branches stay inactive, and choose $\eta>0$ so that the points with $x=\pm\eta$ and $z=0$ lie in it. Next restrict
$z$ to a sufficiently small neighbourhood of zero.
At $x=-\eta$ every maximizing branch then has the minimum slope, and at $x=\eta$ every maximizing branch has the maximum slope. This follows from the positive gaps between distinct
slopes and the finiteness of the branch family.

We now choose $z$ generically. Delete duplicate affine forms. For three distinct
slopes, concurrence of their three affine functions of $x$
is an affine equation in $z$. If it holds identically, the
middle-slope form is an affine convex combination of the
two extreme-slope forms on the full local affine span and
can be removed without changing the maximum. Repeating this
deletion leaves only proper concurrence hyperplanes.
Equal-slope forms either were duplicates or have equal
intercepts only on a proper hyperplane. Choose a small
$z\in\relint(Q)$ outside these finitely many proper
hyperplanes. In zero residual dimension there are no proper
exceptional hyperplanes to avoid, and the same conclusion holds.
The maximum as a function of $x$ changes maximizing slope
between $-\eta$ and $\eta$. At each breakpoint exactly two
remaining forms are active, with different slopes. Their
equality defines an ordinary wall in $\relint(E')$.
Restoring a deleted convex-combination form adds neither an
effective region nor a gradient direction at a tie: if it
is active, both its constituents are active, and its gradient
difference lies in their span. Thus the wall is an ordinary
wall of the original effective subdivision as well.
If $h=\dim E'$, this wall and its two adjacent full cells give
\[
                  \varepsilon_{E'}(h-1)>0,
                  \qquad \varepsilon_{E'}(h)>0.
\]

By the paragraph ``Coface flags without vertices'' in the proof of Theorem~\ref{A-thm:polyhedral-terminal-support}, which holds also for unbounded polyhedra, $E$ lies in a flag of faces of every dimension $e,\ldots,d$. Lifting the wall through this flag fills every degree from $e$ to $d$. Together with the previously obtained
degrees $r,\ldots,e$, and nonnegative carrier contributions,
this proves the asserted interval of positive coefficients.

Finally, if $L$ is affine its effective complex is just the
face complex of $B$. Conversely, if there were only one full
affinity region, its closed domain would cover $\relint(B)$
and, by continuity, all of $B$, so $L$ would be affine.
A nonaffine $L$ consequently has at least two full regions,
and the coefficient in degree $d$ is positive. The argument from the lowest degree above also gives $r<e\leq d$, completing the proof.
\end{proof}

\section{A quantitative bound from the lowest degree}
\label{A-subsec:transverse-binomial}
In this section the polynomial variable is $z$,
since $s$ and $t$ denote conormal ranks.

\begin{theorem}\label{A-thm:transverse-binomial}
Let $B$ be a nonempty $d$-dimensional polyhedron, and let
$\SSS,\TT$ be finite regular affinity subdivisions transverse
relative to every nonempty face of $B$.
Set $\Refine=\SSS\vee\TT$ and
\[
 \Delta(z)=F_B(z)+F_{\Refine}(z)-F_{\SSS}(z)-F_{\TT}(z).
\]
If $\Delta\ne0$ and $r$ is its lowest degree, then
\begin{equation}\label{A-eq:transverse-binomial}
 \Delta(z)\geq z^r(1+z)^{d-r}
\end{equation}
coefficientwise. Moreover $0\leq r\leq d-2$ by
Theorem~\ref{A-thm:polyhedral-terminal-support}.
\end{theorem}
\begin{proof}
We use the carrierwise nonnegativity, the identity \eqref{A-eq:terminal-mixed-count} and the local product of normal fans from the proofs of Theorems~\ref{A-thm:terminal-support} and~\ref{A-thm:polyhedral-terminal-support}. All dimensions and conormal spaces below are relative
to the affine hull of the indicated carrier.

\paragraph{A local deficit is bounded by its carrier deficit.}
First consider any mixed $k$-cell with carrier $E$, where
$e=\dim E$, and take $p$ in its relative interior.
Let $s,t>0$ be the conormal ranks of its two original
cells, so $k=e-s-t$.
The local product model at $p$ is a $k$-dimensional
affine factor times two complete pointed normal fans
of dimensions $s$ and $t$.
Let $\mathcal A_s(z)$ and $\mathcal A_t(z)$ count all cones of those fans,
including their zero cones, by dimension.
The polynomials $F_B$, $F_{\Refine}$, $F_{\SSS}$, $F_{\TT}$ of this local model are, respectively,
\[
 z^{k+s+t},\qquad z^k\mathcal A_s(z)\mathcal A_t(z),\qquad z^{k+t}\mathcal A_s(z),\qquad z^{k+s}\mathcal A_t(z).
\]
Their alternating sum is
\begin{equation}\label{A-eq:local-fan-deficit}
 z^k\bigl(\mathcal A_s(z)-z^s\bigr)\bigl(\mathcal A_t(z)-z^t\bigr).
\end{equation}

This local deficit is a coefficientwise lower bound
for $\sum_i\delta_{E,i}z^i$.
To justify the comparison despite its negative terms,
we use the exact mixed-cell and excessive-family
decomposition \eqref{A-eq:terminal-mixed-count}, which
also holds for the transverse complete fans of the
local model.
Every local cell germ comes from a unique global cell
meeting $\relint(E)$ and has that cell's dimension.
Distinct cones of a gradient polytope's normal fan have
distinct active sets: each exposed face is the convex hull
of the gradients active there. These active sets, or their
pairs for the refinement, distinguish the local germs.
A global cell has a constant active set on its relative
interior, so distinct germs cannot come from the same cell.
This applies to both original subdivisions and their
refinement.

For degree $i<e$, local mixed cells therefore inject
into global mixed cells with carrier $E$.
For each local original $i$-cell, its refinement
$i$-cell family injects into the global family of the same original cell.
Thus $\nu_{\mathrm{local}}-1\leq\nu_{\mathrm{global}}-1$ for
each such family; both are nonempty.
The other global families have nonnegative excess.
The exact decomposition now proves the desired
comparison in every degree below $e$.

For degree $e$, let $m_S,m_T$ be the numbers of full
cones in the two local fans.
Their full-cell intersection graph is the complete
bipartite graph with these vertex classes.
Its vertices and edges inject into the connected
global intersection graph of the carrier $E$.
In particular, a pair of global full cells cannot
produce two distinct refinement edges, since their
intersection is convex.
The local top coefficient is
\[
 m_Sm_T-m_S-m_T+1=(m_S-1)(m_T-1),
\]
the cycle rank of this connected subgraph.
Cycle rank cannot decrease under inclusion into a
connected graph: its independent cycles remain
independent in the larger graph.
The global carrier coefficient in degree $e$ is the number of edges minus the number of vertices plus one of the global intersection graph, that is, its cycle rank, so it dominates
the local coefficient as well.
This proves the comparison with \eqref{A-eq:local-fan-deficit}
in all degrees.

\paragraph{Lower bounds for the two fan polynomials.}
By Lemma~\ref{A-lem:face-coface-count}, a full-dimensional
$s$-polytope has at least $\binom{s+1}{j+1}$ faces of dimension $j$.

An $i$-cone of the normal fan corresponds to an
$(s-i)$-face of its full-dimensional gradient polytope.
Therefore
\[
 \mathcal A_s(z)\geq\sum_{i=0}^s\binom{s+1}{i}z^i.
\]
Since $s\geq1$, subtracting $z^s$ leaves coefficients
at least $\binom{s+1}{i}\geq\binom{s}{i}$ for $i<s$,
and a top coefficient at least $s\geq1$.
Hence $\mathcal A_s(z)-z^s\geq(1+z)^s$, including $s=1$.
The same argument applies to $t$.
Both factors have nonnegative coefficients, so
\eqref{A-eq:local-fan-deficit} yields
\begin{equation}\label{A-eq:mixed-carrier-binomial}
 \sum_i\delta_{E,i}z^i\geq z^k(1+z)^{s+t}
                         =z^k(1+z)^{e-k}
\end{equation}
whenever there is a mixed $k$-cell with carrier $E$.

\paragraph{A lift preserving both conormal ranks.}
The descent from the lowest degree in the proof of Theorem~\ref{A-thm:polyhedral-terminal-support} gives a mixed $r$-cell in a carrier $E$ of
dimension $e$, with positive ranks $s,t$ and
$s+t=e-r$.
We show that every coface $E'\supseteq E$ of
dimension $h$ has a mixed cell of dimension
$h-s-t=r+h-e$, with the same two ranks.

At a relative-interior point $p$ of the original mixed
cell, use the splitting $\dir(E)=K\oplus X\oplus Y$
constructed in the local-product argument of
Theorem~\ref{A-thm:terminal-support} (where the ranks $s,t$ are called
$\sigma,\tau$). Choose free coordinates
$x\in\mathbb R^s$ on $X$ and $y\in\mathbb R^t$ on $Y$,
dual to the two conormal spaces, and residual coordinates $u$ in
$\aff(E')$, centred so that $p=(0,0,0)$.
The linear part of every feasibility row tight at $p$ vanishes on $\dir(E)$, while the other rows stay strict locally.
Thus $x,y$ are locally free over a residual feasible
set $Q$ full-dimensional in its residual space, with
$0$ in the closure of $\operatorname{int}(Q)$.
All envelope branches active at $p$ agree along
their corresponding original minimal cell.
On that cell the envelope is affine, and an active
branch minus the envelope is affine, has one sign,
and vanishes at the relative-interior point $p$;
it therefore vanishes throughout the cell.
Their lower differences have no $y$ component and
their upper differences have no $x$ component.
After subtracting a common affine term on each side,
the local envelopes are
\begin{equation}\label{A-eq:rank-lift-envelopes}
 \max_i f_i(x,u),\quad f_i(x,u)=a_i^\mathsf{T}x+A_i(u),
 \qquad
 \min_j g_j(y,u),\quad g_j(y,u)=b_j^\mathsf{T}y+B_j(u),
\end{equation}
where $A_i(0)=B_j(0)=0$.
The convex hulls of the $x$-gradients and of the
$y$-gradients are full-dimensional, of dimensions
$s$ and $t$. All branches inactive at $p$ remain
inactive throughout a sufficiently small fixed neighbourhood.

For every residual $u$, consider the auxiliary lower
maximum over only the branches active at $p$,
on all of $\mathbb R^s$.
Its epigraph is a nonempty pointed polyhedron.
Indeed, a line direction $(v,c)$ would require
$a_i^\mathsf{T}v=c$ for every $i$.
Since the gradients $a_i$ affinely span $\mathbb R^s$, this forces $v=0$ and then $c=0$.
A nonempty pointed polyhedron has a vertex.
At such a vertex, $s+1$ active inequalities have
independent normals, so their slopes are affinely
independent. The upper minimum has the same property
after negation.

Call a set $I=\{i_0,i_1,\ldots,i_s\}$ of lower branches active at $p$ a \emph{lower basis} if their slopes are affinely independent; upper bases are defined in the same way, after negation. Enumerate the finitely many lower bases.
Their equality systems have the form
\[
 G_I(x,u)=M_Ix+c_I(u)=0,
\]
where $M_I$ is the invertible matrix of slope
differences and $c_I(0)=0$.
The corresponding candidate vertex is
\[
 x_I(u)=-M_I^{-1}c_I(u).
\]
It is affine in $u$ and vanishes at zero.
Every vertex of the auxiliary envelope is one of these candidates, and at least one candidate is feasible for every $u$, in the sense made precise by the residuals below.
Because there are finitely many fixed invertible
matrices, all candidates obey a common bound
$\|x_I(u)\|\leq C\|u\|$ near zero.
The upper candidates $y_J(u)$ satisfy the analogous
bound. Consequently all feasible candidates are
inside the original free-coordinate neighbourhood
when $u$ is sufficiently small; the omitted branches
stay inactive there.

For each basis and every lower branch, define its
affine feasibility residual
\[
 \rho_{I,i}(u)=f_i(x_I(u),u)-f_{i_0}(x_I(u),u).
\]
Feasibility requires $\rho_{I,i}(u)\leq0$ for all $i$.
Define the corresponding upper residuals, with
the reverse inequalities.
Choose $u\in\relint(Q)$ close to zero and outside the zero hyperplanes of the residuals that are not identically zero, for all lower and upper bases;
and then choose any feasible lower basis $I$ and
upper basis $J$.
Such $u$ exists because $Q$ is full-dimensional;
feasible bases exist at every $u$ by the preceding
epigraph argument. In zero residual dimension,
all residuals are identities and there are no
proper exceptional hyperplanes.

Suppose an additional lower branch is active at
$x_I(u)$. Its residual vanishes at the generic $u$,
and hence is identically zero in the residual space.
Write its difference from the base branch as
\[
 f_i-f_{i_0}=\alpha^\mathsf{T}x+c_i(u),
 \qquad \gamma^\mathsf{T}=\alpha^\mathsf{T}M_I^{-1}.
\]
Subtract the basis combination
$\gamma^\mathsf{T}G_I(x,u)$ from this difference.
The $x$ part cancels, leaving
$c_i(u)-\gamma^\mathsf{T}c_I(u)$.
This is exactly the residual obtained on substituting
$x_I(u)$, so it vanishes identically.
Thus the full affine difference is a linear
combination of the $s$ basis differences on
$\aff(E')$, including its residual dependence.
Every additional active branch has this property.
The full lower conormal rank is therefore exactly
$s$, since the basis projects independently onto
the $x$ coordinates. The upper rank is exactly
$t$ by the same argument.

The lower conormal span has zero $y$ projection
and injective $x$ projection, while the upper span
has zero $x$ projection and injective $y$ projection.
Their intersection is zero.
At the feasible point $(x_I(u),y_J(u),u)\in\relint(E')$,
the common cell consequently has dimension
$h-s-t=r+h-e$; its two original cells have dimensions
$h-s$ and $h-t$, both larger.
This is the required mixed cell with preserved ranks.
The envelope vertices need not be simple: genericity
controls the extra active residuals.

\paragraph{Summing over all cofaces.}
Put $q=d-e$. Lemma~\ref{A-lem:face-coface-count} gives at least
$\binom{q}{j}$ cofaces of dimension $e+j$, for $0\leq j\leq q$,
including the endpoints $E$ and $B$.

On each coface of dimension $e+j$, the lifted mixed
cell has dimension $r+j$ and conormal ranks $s,t$.
Applying \eqref{A-eq:mixed-carrier-binomial} there gives
a carrier contribution at least
$z^{r+j}(1+z)^{s+t}$.
Different cofaces are different carriers, so these
bounds add without double counting.
All other carrier contributions are nonnegative.
Therefore
\[
 \Delta(z)\geq
 z^r(1+z)^{s+t}\sum_{j=0}^{d-e}\binom{d-e}{j}z^j
 =z^r(1+z)^{d-r},
\]
as required.
The bound $r\leq d-2$ comes from Theorem~\ref{A-thm:polyhedral-terminal-support}, not from this inequality alone.
\end{proof}

For the attainment construction we return to $t$ as the
polynomial variable.

\begin{corollary}[Bounded attainment in every allowed dimension]
\label{A-cor:transverse-binomial-attainment}
For every pair of integers $0\leq r\leq d-2$, there is a
bounded $d$-dimensional polytope $B$ with two finite regular
affinity subdivisions $\SSS,\TT$, transverse relative to
every nonempty face of $B$, such that
\[
 F_B(t)+F_{\SSS\vee\TT}(t)-F_{\SSS}(t)-F_{\TT}(t)
       =t^r(1+t)^{d-r}.
\]
In particular, the bound in Theorem~\ref{A-thm:transverse-binomial}
is attained by bounded examples for every allowed $(r,d)$.
\end{corollary}
\begin{proof}
We first construct an example in dimension $r+2$, the \emph{seed}.
For $r\geq1$, let $W\subset\RR^r$ be any full-dimensional
bounded polytope with facet description
$\ell_i(w)\geq0$, where the $\ell_i$ are affine. Set
\[
 B_0=\{(x,y,w): |x|\leq\ell_i(w),\quad
                       |y|\leq\ell_i(w)\text{ for every }i\}.
\]
These finitely many affine inequalities imply $w\in W$.
The fibre over $w$ is the square of half-width
$\min_i\ell_i(w)$, which is positive in $\relint(W)$
and zero on its boundary. Compactness of $W$ and boundedness
of all the $\ell_i$ on $W$ make $B_0$ bounded. The
positive-width fibres over $\relint(W)$ show that its dimension is $r+2$. For $r=0$ use
$B_0=[-1,1]^2$ instead. In both cases take the affinity subdivisions of the maxima of finitely many affine functions
\[
                  L=\max(0,x),\qquad M=\max(0,y).
\]
Thus the subdivisions are regular; their walls are the
two coordinate hyperplanes.

We check all proper faces before counting the full carrier.
Suppose $r\geq1$ and a proper face $E$ has a
relative-interior point $(0,0,w)$. The point $w$ cannot
belong to $\relint(W)$, since then every defining inequality
of $B_0$ would be strict. Choose $i$ with $\ell_i(w)=0$.
All four inequalities
\[
 \ell_i(w)-x\geq0,\quad \ell_i(w)+x\geq0,\quad
 \ell_i(w)-y\geq0,\quad \ell_i(w)+y\geq0
\]
are tight at a relative-interior point of $E$, so each is
tight throughout $E$. Hence $x=y=\ell_i(w)=0$ on $E$.
Both envelope restrictions are affine there and both
restricted subdivisions are trivial. They are transverse
on $E$ and their carrier deficit is zero.

For any other proper face, the two walls do not meet
simultaneously in its relative interior. This includes
faces meeting only one wall or neither wall. At each
relative-interior point at most one restricted subdivision
has a nontrivial wall; the other minimal cell is
full-dimensional in $E$. The transverse dimension formula
therefore holds. If one envelope is affine on all of $E$,
its restricted subdivision is the face complex of $E$,
and the restricted defect cancels identically.

When both restrictions are nonaffine, we count the
proper-carrier deficit directly. Each
effective wall cuts $\relint(E)$ in a nonempty convex
set, and these two sets are disjoint. Each wall section
therefore lies entirely on one side of the other wall
and is not subdivided by it. The only cells below top
dimension with carrier $E$ are the two unchanged wall
cells of dimension $\dim E-1$. They appear once each in
the refinement and once each among the original
subdivisions, so their contributions cancel. There are
three full-dimensional refinement regions: each of the
two disjoint hyperplane cuts splits just one existing
convex region. Each original subdivision has two full
regions. The top carrier deficit is consequently
$1+3-2-2=0$. There is no lower-dimensional cell with
carrier $E$, since that would require the two walls to
meet in $\relint(E)$. This also covers one-dimensional
faces with two distinct interior cuts; a point has only
the trivial subdivisions. For the square used when
$r=0$, the walls have no common boundary point, and the
same proper-face reasoning applies. Thus every proper
carrier contributes zero, and transversality holds on
every proper face.

In the relative interior of $B_0$ the two walls are
independent, so transversality holds there as well.
Their intersection is one $r$-cell, namely
$\{(0,0,w):w\in W\}$ when $r\geq1$, or the origin when
$r=0$. It has carrier $B_0$; every proper face of it
lies on a proper face of $B_0$.
Each original subdivision has one full-carrier wall
of dimension $r+1$ and two full regions of dimension
$r+2$. Their common refinement has the joint $r$-cell,
four half-wall cells of dimension $r+1$, and four full
regions. All four sign regions are nonempty, because
the square fibres have positive width in the interior.
The contribution of the full carrier is therefore
\[
 t^{r+2}+
 \bigl(t^r+4t^{r+1}+4t^{r+2}\bigr)
       -2\bigl(t^{r+1}+2t^{r+2}\bigr)
       =t^r(1+t)^2.
\]
Together with the vanishing of all proper-carrier deficits, this gives the complete defect polynomial of the seed.

It remains to increase dimension without changing the
lowest degree. Embed a bounded polytope $B$ at
height one and take its pyramid with apex at the origin
at height zero. Cone every subdivision cell to the apex,
retaining its base cell. If the original realizing
envelope has affine forms $a_i\cdot z+b_i$, use the
homogeneous forms $a_i\cdot Z+b_i h$ on the pyramid.
At $(Z,h)=(hz,h)$, with $h>0$, their maximum is $h$
times the original envelope value at $z$. Its affinity
domains are exactly the cones over the old affinity
domains. In particular no two distinct full affinity
regions merge: restricting to $h=1$ would then merge
the corresponding old regions. At the apex all forms
agree. This realizes the coned subdivisions as finite
regular affinity subdivisions.

The nonempty faces of the pyramid are the base faces
$E\times\{1\}$, their cones, and the apex, with $E$
ranging over all nonempty faces of $B$. Moreover
\[
 \relint(\operatorname{cone}(E))
   =\{(hz,h):z\in\relint(E),\ 0<h<1\},
\]
where $\operatorname{cone}(E)$ denotes the bounded cone
from the apex to $E\times\{1\}$.
At a relative-interior point of such a face, minimal
cells are cones over the old minimal cells. Their
intersection is the cone over the old intersection,
and the cell, intersection and carrier dimensions
each increase by one. Thus
\[
 \dim(S\cap T)=\dim S+\dim T-\dim E
\]
is preserved after coning. Base-face restrictions are
unchanged and the apex restrictions are trivial.
This proves transversality relative to every face of
the pyramid, including its boundary faces.

If $F$ is the face polynomial of the face complex of $B$, of either subdivision, or of their common refinement, then the coned complex has face polynomial $(1+t)F+1$: its cells are the old cells,
their cones, and the single apex. Intersections of
nonempty cones away from the apex correspond to the
old intersections; if the old cells are disjoint,
their cones meet only at that already counted apex.
Thus the refinement is also exactly the coned old
refinement. The four added apex terms cancel in the
defect, and pyramiding multiplies it by $1+t$.
Applying this operation $d-r-2$ times to the seed
gives a bounded $d$-polytope with defect
$t^r(1+t)^{d-r}$, as claimed.
\end{proof}

\begin{remark}
These examples are general polyhedral constructions, not built from posets.
Section~\ref{sec:ordinary-sharp} realizes the case $r=2$ by a switch of
a poset, and Theorem~\ref{thm:sharp-equality} classifies the posets
with equality in Theorem~\ref{thm:sharp}.
\end{remark}

\section{Weighted carrier Euler identities}
\label{A-subsec:weighted-carrier-euler}

Identities for weighted alternating face sums of Minkowski sums in relative general position were proved by Fukuda and Weibel
\cite[Theorems 2 and 4]{FW}; their proof uses polynomial
differentiation for exact face decompositions and Euler counts
in normal-fan subdivisions \cite[Lemmas 7 and 10]{FW}.

The carrier identity below uses the same weighted Euler
principle, but its defect includes the base-face term and
counts all nonempty cells. We give a direct proof for finite
polyhedral subdivisions, including unbounded and nonregular ones.

\begin{lemma}[Weighted carrier Euler identity]
\label{A-lem:weighted-carrier-euler}
Let $B$ be a nonempty polyhedron and let $\SSS,\TT$ be
finite polyhedral subdivisions, including all nonempty
faces, transverse relative to every nonempty face of $B$.
Put $\Refine=\SSS\vee\TT$.
For a face $E$ of dimension $e$, let $s_E(k),t_E(k),r_E(k)$
count the $k$-cells of the three complexes with carrier $E$,
and set
\[
 \delta_E(t)=\sum_k\bigl(r_E(k)-s_E(k)-t_E(k)
                           +\mathbf1_{k=e}\bigr)t^k.
\]
Then
\[
 \delta_E(-1)=0,\qquad
 \sum_k k(-1)^k[t^k]\delta_E(t)=0.
\]
Consequently $(1+t)^2$ divides every $\delta_E(t)$ and
the total defect $F_B+F_{\Refine}-F_{\SSS}-F_{\TT}$.
For any nonzero such polynomial, $-1$ is a root of
multiplicity at least two. Regularity of the subdivisions
is not required.
\end{lemma}
\begin{proof}
Fix a carrier $E$. For every refinement cell $C$ with
carrier $E$, let $A_S(C)$ and $A_T(C)$ be the unique minimal cells of $\SSS$ and $\TT$ whose relative interiors contain $\relint(C)$. Set
\[
 c=\dim C,\qquad a(C)=\dim A_S(C),\qquad b(C)=\dim A_T(C).
\]
At a relative-interior point of $C$ the transversality
hypothesis gives
\begin{equation}\label{A-eq:weighted-minimal-dimensions}
                 c=a(C)+b(C)-e.
\end{equation}
Both original cells have carrier $E$, since their
relative interiors meet $\relint(E)$. Thus the map
$C\mapsto A_S(C)$ is defined on \emph{all} refinement
cells with carrier $E$ and lands in original $\SSS$-cells
with that carrier. Conversely, for every such original
cell $A$, the relative interiors of the refinement cells
with $A_S(C)=A$ partition $\relint(A)$.
Indeed each point has a unique minimal refinement cell,
and being in $\relint(A)$ makes $A$ its unique minimal
original $\SSS$-cell. Since $\relint(A)\subseteq\relint(E)$,
all these refinement cells have carrier $E$ as well.
The same statements hold for $C\mapsto A_T(C)$.

We justify the relative Euler count for this partition,
also when $A$ is unbounded. Choose one closed box $W$
in $\aff(B)$ containing, in its interior, a
relative-interior witness of every nonempty face of $B$
and every cell of $\SSS,\TT,\Refine$.
Each original cell intersected with $W$ retains its
dimension. For the induced subdivision of $A$, the old
cells are the refinement cells contained in $A$, together
with their faces. The old cells with carrier $A$ correspond
exactly to truncated cells with carrier $A\cap W$.
Indeed, the old relative-interior witnesses lie inside $W$, whereas each new face produced
by truncation lies on its boundary. Such a new face
cannot have carrier $A\cap W$, whose relative interior
is $\relint(A)\cap\operatorname{int}(W)$.
Distinct old cells stay distinct: if their truncations
coincided, their common old face would contain a
relative-interior witness of each, forcing the old cells
to coincide. Carrier preservation follows from the same
witnesses. Thus the bounded relative Euler identity on
$A\cap W$ gives
\begin{equation}\label{A-eq:weighted-minimal-euler}
 \sum_{C:A_S(C)=A}(-1)^{\dim C}=(-1)^{\dim A}.
\end{equation}
The same argument works for the $\TT$-cells,
and for each subdivision restricted to $E$. In particular
the total signed sum of cells with carrier $E$ is
$(-1)^e$ in each of the three subdivisions. Subtracting
these sums proves $\delta_E(-1)=0$.

For a complex $\mathcal K$, write
\[
 \Omega_{\mathcal K}(E)=
   \sum_{C\in\mathcal K,\ \operatorname{car}(C)=E}
                      \dim C\,(-1)^{\dim C}.
\]
Using \eqref{A-eq:weighted-minimal-dimensions}, and then
regrouping by the unique minimal cells, yields
\begin{align*}
 \Omega_{\Refine}(E)
 &=\sum_{C\in\Refine,\ \operatorname{car}(C)=E}
       (-1)^c\bigl(a(C)+b(C)-e\bigr)\\
 &=\sum_{A\in\SSS,\ \operatorname{car}(A)=E}
       \dim A\sum_{C:A_S(C)=A}(-1)^c
   +\sum_{D\in\TT,\ \operatorname{car}(D)=E}
       \dim D\sum_{C:A_T(C)=D}(-1)^c-e(-1)^e\\
 &=\Omega_{\SSS}(E)+\Omega_{\TT}(E)-e(-1)^e.
\end{align*}
The middle line counts each refinement cell once in each
of the two indicated sums. This proves the weighted identity. After moving terms it reads $\sum_kk(-1)^k[t^k]\delta_E(t)=0$, that is, $\delta_E'(-1)=0$; so both the value and the first derivative of $\delta_E$ vanish at $-1$. Polynomial
division gives the asserted divisibility in $\mathbb Z[t]$,
since $(1+t)^2$ is monic, and summing
over carriers gives it for the total defect.
\end{proof}

\begin{remark}
The weighted identity alone gives divisibility. Nonnegativity of the
pair quotient follows from Corollary~\ref{A-cor:polyhedral-quotient-positive}.
\end{remark}
\subsection{Higher-order identities}
The same minimal-cell Euler grouping also gives a higher-order
form of the identity. Here mutual transversality, rather than
pairwise transversality, is essential.

\begin{proposition}[Higher-order carrier Euler identity]
\label{A-prop:multiple-carrier-euler}
Let $\SSS_1,\ldots,\SSS_m$, with $m\geq1$, be finite polyhedral
subdivisions of a nonempty $d$-polyhedron $B$, including all
nonempty faces. Assume that the subdivisions are mutually transverse relative to every face:
if $p\in\relint(E)$ and $A_i$ is the minimal restricted
$\SSS_i$-cell containing $p$, then, with $e=\dim E$,
\[
 \dim\bigcap_{i=1}^m A_i
       =e-\sum_{i=1}^m(e-\dim A_i).
\]
For $J\subseteq[m]$, write $\SSS_J=\bigvee_{i\in J}\SSS_i$,
with $\SSS_\varnothing$ the face complex of $B$, and put
$\mathcal R=\SSS_{[m]}$. Define
\[
 P_{J,E}(t)=\sum_{\substack{D\in\SSS_J\\
                              \operatorname{car}(D)=E}}t^{\dim D},
 \qquad
 \Delta_E(t)=\sum_{J\subseteq[m]}(-1)^{m-|J|}P_{J,E}(t).
\]
For $C\in\mathcal R$ with carrier $E$, let $A_i(C)$ be its
unique minimal original $\SSS_i$-cell, and set
$\alpha_i(C)=e-\dim A_i(C)$. Then
\begin{equation}\label{A-eq:multiple-carrier-product}
 \Delta_E(t)=
 \sum_{\substack{C\in\mathcal R\\\operatorname{car}(C)=E}}
 t^{\dim C}\prod_{i=1}^m\bigl(1-(-t)^{\alpha_i(C)}\bigr).
\end{equation}
In particular, $(1+t)^m$ divides $\Delta_E(t)$ in $\mathbb Z[t]$,
and $\Delta_E=0$ if $m>e$. Thus it also divides
\[
 \Delta(t)=\sum_{J\subseteq[m]}(-1)^{m-|J|}F_{\SSS_J}(t),
\]
which is zero when $m>d$. Neither boundedness nor regularity
of the subdivisions is required.
\end{proposition}
\begin{proof}
At a common relative-interior point, mutual transversality says
that the conormal spaces of the original cells form a direct
sum in $\dir(E)^*$. The same is true for any subfamily.
Consequently the unique minimal $\SSS_J$-cell associated to $C$ is
$A_J(C)=\bigcap_{i\in J}A_i(C)$, has carrier $E$, and satisfies
\[
 \dim A_J(C)=e-\sum_{i\in J}\alpha_i(C)
           =c+\sum_{i\notin J}\alpha_i(C),\qquad c=\dim C.
\]
For $J=\varnothing$ this means $A_J(C)=E$.
For each $D\in\SSS_J$ with carrier $E$, the relative interiors
of the cells $C$ satisfying $A_J(C)=D$ partition $\relint(D)$.
The relative Euler count, also for unbounded $D$, gives
\[
 \sum_{C:A_J(C)=D}(-1)^{\dim C}=(-1)^{\dim D}.
\]
This is the grouping proved in
\eqref{A-eq:weighted-minimal-euler}: apply its witness-box argument
to the finitely many subfamily refinements. Equivalently, it is the additivity of the compactly supported Euler characteristic, since
a relatively open convex polyhedron of dimension $k$ has compactly supported Euler characteristic $(-1)^k$.
Regrouping therefore gives the polynomial identity
\[
 P_{J,E}(t)=
 \sum_{\substack{C\in\mathcal R\\\operatorname{car}(C)=E}}
       (-1)^c(-t)^{\dim A_J(C)}.
\]
Indeed, the cells $C$ with $A_J(C)=D$ contribute
$(-1)^{\dim D}(-t)^{\dim D}=t^{\dim D}$.
In the alternating sum over $J$, replace $J$ by its complement.
For each fixed $C$ the inner sum becomes
\[
 (-1)^c(-t)^c
 \sum_{K\subseteq[m]}(-1)^{|K|}
            \prod_{i\in K}(-t)^{\alpha_i(C)}
   =t^c\prod_{i=1}^m\bigl(1-(-t)^{\alpha_i(C)}\bigr),
\]
proving \eqref{A-eq:multiple-carrier-product}.
If some $\alpha_i(C)=0$, this summand is zero.
Otherwise every factor is divisible by $1+t$ in $\mathbb Z[t]$.
If $m>e$, the equality
$\sum_i\alpha_i(C)=e-c\leq e$ forces a zero factor in every
summand. Summing over carriers proves the total assertions.
\end{proof}

\begin{remark}\label{A-rem:multiple-euler-examples}
The exponent $m$ cannot be increased. On $[-1,1]^m$ take
the $m$ coordinate cuts $x_i=0$, realized by $|x_i|$.
They are mutually transverse on every face. Only the origin
has all $\alpha_i>0$, and there $c=0$ and $\alpha_i=1$;
on a proper face a fixed coordinate makes one subdivision trivial.
Formula~\eqref{A-eq:multiple-carrier-product} gives
$\Delta=(1+t)^m$. Taking the product with an unsubdivided
$(d-m)$-cube gives $(1+t)^m(2+t)^{d-m}$ for every $d\geq m$,
so the root at $-1$ has multiplicity exactly $m$.

Pairwise transversality alone does not suffice. In $\RR^2$,
use the three line subdivisions $x=0$, $y=0$, $x+y=0$.
Each single complex has polynomial $t+2t^2$, each pair refinement
has $1+4t+4t^2$, and the full refinement has $1+6t+6t^2$.
Together with $F_{\RR^2}=t^2$, their alternating defect is
$-2-3t-t^2=-(1+t)(2+t)$. The three conormals at the origin
are not a direct sum. The proposition establishes divisibility for
mutually transverse families. Nonnegativity of the quotient, for
every $m$, is proved separately in
Corollary~\ref{A-cor:polyhedral-multi-quotient}.
\end{remark}

\section{Nonnegative quotients}
\label{A-subsec:bounded-quotient-positive}

We use a standard consequence of the square decomposition of bounded
double complexes over a field; see
\cite[Theorem 3 and Proposition 6]{Stelzig}.
We include the elementary rank argument to isolate the algebra from
the geometric construction that follows.

\begin{lemma}[Ranks in an exact double complex]
\label{A-lem:exact-double-ranks}
Let $D^{p,q}$ be a finite-dimensional double complex supported in
finitely many bidegrees, with differentials $h,v$ of bidegrees
$(1,0),(0,1)$ satisfying $h^2=v^2=hv+vh=0$.
If every row and every column is exact, and
\[
 \rho_{p,q}=\operatorname{rank}
   (vh:D^{p,q}\longrightarrow D^{p+1,q+1}),
\]
then
\[
 \dim D^{p,q}=
 \rho_{p,q}+\rho_{p-1,q}+\rho_{p,q-1}+\rho_{p-1,q-1}.
\]
\end{lemma}
\begin{proof}
Set $I^{p,q}=\operatorname{im}(h:D^{p-1,q}\to D^{p,q})$.
Anticommutation makes each $I^{p,*}$ a column subcomplex.
Replace the vertical differential on column $p$ by $(-1)^p v$,
so that the horizontal maps commute with these column differentials.
Row exactness gives short exact sequences of column complexes
\[
 0\longrightarrow I^{p,*}\longrightarrow D^{p,*}
   \xrightarrow{h} I^{p+1,*}\longrightarrow0.
\]
Starting to the left of the finite support, where $I^{p,*}=0$,
the long exact cohomology sequence and column exactness show
inductively that every $I^{p,*}$ is exact.
The incoming and outgoing vertical ranks at $I^{p+1,q}$
are $\rho_{p,q-1}$ and $\rho_{p,q}$, respectively; signs
do not affect ranks. Therefore
$\dim I^{p+1,q}=\rho_{p,q-1}+\rho_{p,q}$.
Finally row exactness gives
$\dim D^{p,q}=\dim I^{p,q}+\dim I^{p+1,q}$, proving the formula.
\end{proof}

\begin{theorem}[Nonnegative bounded carrier quotients]
\label{A-thm:bounded-quotient-positive}
Let $\SSS,\TT$ be finite polyhedral subdivisions of a nonempty
polytope $B$, including all nonempty faces, and suppose they are
transverse relative to every face of $B$.
Put $\Refine=\SSS\vee\TT$. For each face $E$ of dimension $e$,
the carrier defect satisfies
\[
 \delta_E(t)=
 \sum_k\bigl(r_E(k)-s_E(k)-t_E(k)+\mathbf1_{k=e}\bigr)t^k
       =(1+t)^2 Q_E(t),
 \qquad Q_E(t)\in\mathbb Z_{\geq0}[t].
\]
Consequently
$(F_B+F_{\Refine}-F_{\SSS}-F_{\TT})/(1+t)^2$
has nonnegative integer coefficients. Regularity of the subdivisions
is not required.
\end{theorem}
\begin{proof}
Fix $E$ and use cellular chains with real coefficients.
For $\mathcal U=\SSS,\TT,\Refine$, let $K_{\mathcal U}$ be the
cellular chain complex of the induced subdivision of the pair
$(E,\partial E)$. Its basis consists of the cells with carrier $E$.
These are the oriented polytopal cells themselves, not simplices of
an auxiliary triangulation. The finite polytopal complexes are
regular CW complexes, and $\partial E$ is a subcomplex, so
their oriented cellular chains compute the relative homology.
Since a polytope is a closed ball,
each complex has one-dimensional homology in degree $e$,
generated by its relative fundamental chain, and zero homology
in every other degree. For $e=0$ this is the pair consisting of
one point and the empty set.

\paragraph{Subdivision maps and the double grading.}
Subdivision sends each oriented cell $A$ to the signed sum of
the refined cells of dimension $\dim A$ in $A$.
This is a chain map: each interior codimension-one cell belongs
to exactly two top-dimensional cells, with opposite induced
orientations, whereas each boundary one belongs to exactly one.
The interior contributions cancel, while boundary facets give precisely
the subdivided oriented boundary of $A$.
Cells in $\partial E$ are discarded consistently on both sides.
The map is injective, since distinct original cells of the same
dimension have disjoint relative-interior supports in the refinement.
Identify $K_{\SSS}$ and $K_{\TT}$ with their images in $K_{\Refine}$.
Their fundamental chains of $E$ agree; write $K_0=\RR[E]$
for the subcomplex spanned by this chain in degree $e$.

For a refinement cell $C$ of carrier $E$, let $A_S(C),A_T(C)$
be its minimal original cells. Their relative interiors meet at
a point of $\relint(C)$, so that point lies in the relative
interior of their intersection. The intersection is a refinement
cell, and uniqueness of the minimal cell gives
$C=A_S(C)\cap A_T(C)$. Give $C$ bidegree
\[
 p=e-\dim A_S(C),\qquad q=e-\dim A_T(C).
\]
Transversality gives $\dim C=e-p-q$.
If a facet $C'$ of $C$ still has carrier $E$, each minimal
original cell of $C'$ is a face of the corresponding original
cell of $C$. Thus neither $p$ nor $q$ decreases, and their sum
increases by one. Exactly one increases by one.
The relative cellular boundary consequently splits as $h+v$
of bidegrees $(1,0)$ and $(0,1)$.
Sorting the identity $\partial^2=0$ by bidegree gives
$h^2=v^2=hv+vh=0$.

The subdivision image of an original $\SSS$-cell of dimension $k$
is supported in bidegree $(e-k,0)$: a refined $k$-cell in its
relative interior must have a full-dimensional minimal
$\TT$-cell by transversality.
Because subdivision is a chain map, its boundary is again in
this image on $q=0$; hence $v$ vanishes on the image, while
$h$ is its original boundary.
Likewise $K_{\TT}$ lies on $p=0$ and $h$ vanishes on it.
Both images are therefore sub-double-complexes.

Below degree $e$, the two images have distinct bidegrees
and hence zero intersection.
If an $e$-chain lies in both images, its boundary lies in
their lower-degree intersection and is zero.
The relative top cycles of $K_{\Refine}$ are exactly $\RR[E]$,
since there are no $(e+1)$-chains and top homology is one-dimensional.
Thus
\[
 K_{\SSS}\cap K_{\TT}=K_0.
\]
It follows that the quotient double complex
\[
 D=K_{\Refine}/(K_{\SSS}+K_{\TT})
\]
has ordinary-degree dimensions
\begin{equation}\label{A-eq:quotient-chain-dimensions}
 \sum_{p+q=e-k}\dim D^{p,q}
     =r_E(k)-s_E(k)-t_E(k)+\mathbf1_{k=e}
     =\delta_{E,k}.
\end{equation}

\paragraph{Exact rows and columns.}
Fix $q$. Before taking the quotient, the $h$-row is a direct sum
over the $\TT$-cells $T_0$ of dimension $e-q$ and carrier $E$.
The block for $T_0$ consists of refinement cells whose minimal
$\TT$-cell is $T_0$.
Indeed, along an $h$-boundary the minimal $\TT$-cell is a
face of $T_0$ of the same dimension, so it is $T_0$ itself.
This block is precisely the relative cellular complex of the
induced subdivision of $(T_0,\partial T_0)$, read in degree
$p=e-q-\dim C$. Facets in $\partial T_0$ leave the block
or lie in $\partial E$ and are discarded.
Even if $T_0$ touches $\partial E$, its relative interior
lies in $\relint(E)$, so no interior cell of the block is missing.
Its only homology is at $p=0$, represented by the
subdivision fundamental chain $[T_0]$.

First quotient by $K_{\TT}$. In each row its generators are
exactly these fundamental cycles at $p=0$, one for each $T_0$.
The quotient rows are therefore exact.
The remaining image of $K_{\SSS}$ lies entirely in row $q=0$
and is $K_{\SSS}/K_0$. This is an exact $h$-complex, because
$K_0\to K_{\SSS}$ induces an isomorphism on the only nonzero relative homology group. Quotienting the already exact
row $q=0$ by this exact subcomplex preserves exactness;
all other rows are unchanged.
Thus every row of $D$ is exact. Interchanging $\SSS$ and $\TT$
proves that every column is exact as well.

\paragraph{Nonnegative ranks.}
Apply Lemma~\ref{A-lem:exact-double-ranks} to $D$.
Combining its rank formula with \eqref{A-eq:quotient-chain-dimensions}
and grouping the four occurrences of each rank gives
\[
 \delta_E(t)=(1+t)^2
   \sum_{\rho_{p,q}>0}\rho_{p,q}\,t^{e-p-q-2}.
\]
If $\rho_{p,q}>0$, its target $D^{p+1,q+1}$ is nonzero,
so $e-p-q-2\geq0$. The displayed quotient is therefore
a polynomial with nonnegative integer coefficients.
Summing over carriers proves the total assertion.
\end{proof}

\begin{lemma}[Relative-interior transversality suffices]
\label{A-lem:interior-quotient-positive}
Let $E$ be a nonempty polytope with two finite polyhedral
subdivisions of $E$, including all nonempty faces, transverse
at every point of $\relint(E)$. Carriers are taken relative to $E$.
No transversality condition is imposed on its proper faces.
Counting only cells with carrier $E$, one still has
$\delta_E(t)\in(1+t)^2\mathbb Z_{\geq0}[t]$.
\end{lemma}
\begin{proof}
Use the fixed-carrier construction in the proof of
Theorem~\ref{A-thm:bounded-quotient-positive}.
The relative chain complexes, subdivision injections and fundamental
classes need no transversality assumption.
Every cell retained after quotienting out $\partial E$, and every
retained facet used to split its boundary, has its relative interior
in $\relint(E)$. Thus the codimension grading, the axis supports
and the intersection of the two images require only the stated
interior hypothesis.

For the row block associated to $T_0$, every retained interior
facet has the same minimal $\TT$-cell $T_0$ and is an $h$-term.
A facet on $\partial T_0$ but inside $\relint(E)$ has larger
$\TT$-codimension and leaves the block through $v$;
a facet on $\partial E$ was already discarded.
Hence the block is exactly the relative complex of
$(T_0,\partial T_0)$ without any boundary transversality assumption.
The two successive quotients make the rows exact as before;
the column argument is symmetric.
The rank formula and its nonnegative coefficients are unchanged.
\end{proof}

\begin{corollary}[Nonnegative polyhedral carrier quotients]
\label{A-cor:polyhedral-quotient-positive}
Let $B$ be a nonempty polyhedron and let $\SSS,\TT$ be finite
polyhedral subdivisions transverse relative to every nonempty
face of $B$. Then each carrier defect and their total satisfy
\[
 \delta_E(t)\in(1+t)^2\mathbb Z_{\geq0}[t],
 \qquad
 F_B+F_{\SSS\vee\TT}-F_{\SSS}-F_{\TT}
       \in(1+t)^2\mathbb Z_{\geq0}[t].
\]
No boundedness, pointedness or regularity assumption is required.
\end{corollary}
\begin{proof}
Choose a closed box $W$ in $\aff(B)$ whose interior contains
a relative-interior witness for every nonempty face of $B$
and every cell of $\SSS,\TT,\Refine=\SSS\vee\TT$.
For an original carrier $E$, the polytope $E_W=E\cap W$
has dimension $\dim E$ and
\[
 \relint(E_W)=\relint(E)\cap\operatorname{int}(W).
\]
Each original cell $A$ with carrier $E$ gives a cell $A\cap W$
with carrier $E_W$, the same dimension, and nonempty relative
interior $\relint(A)\cap\operatorname{int}(W)$.
Distinct original cells remain distinct, since their relative
interiors are disjoint and every one retains such an interior piece.
Old cells on a proper face of $E$ remain on its proper truncated
face. A new cell on $\partial W$ cannot meet
$\relint(E_W)$ and is not counted.
Thus the three original carrier polynomials are preserved exactly.
The truncated refinement is the common refinement of the truncated
subdivisions, since the cell intersections commute with truncation.

At a point of $\relint(E_W)$ no box constraint is active.
The minimal cells of the two truncated subdivisions, and their
intersection, therefore have the same local dimensions as the
original minimal cells at that point.
Transversality holds throughout $\relint(E_W)$.
Apply Lemma~\ref{A-lem:interior-quotient-positive} to $E_W$.
It yields the asserted nonnegative quotient for the original
$\delta_E$.
Sum over the original carriers $E$.
\end{proof}

\begin{proposition}[A single-subdivision quotient]
\label{A-prop:one-subdivision-quotient}
For any finite polyhedral subdivision $\SSS$ of a nonempty
polyhedron $B$, including all nonempty faces, the carrier
excess and its total satisfy
\[
 \sum_k\bigl(s_E(k)-\mathbf1_{k=\dim E}\bigr)t^k
       \in(1+t)\mathbb Z_{\geq0}[t],
 \qquad F_{\SSS}-F_B\in(1+t)\mathbb Z_{\geq0}[t].
\]
No regularity or transversality hypothesis is needed.
\end{proposition}
\begin{proof}
First let the carrier $E$ be bounded.
Its relative subdivision complex $K_{\SSS}$ has only the
fundamental homology class $[E]$.
Thus $Q=K_{\SSS}/\RR[E]$ is acyclic, with
$\dim Q_k=s_E(k)-\mathbf1_{k=\dim E}$.
Put $\beta_k=\operatorname{rank}(\partial_k:Q_k\to Q_{k-1})$,
with $\beta_0=0$.
Ordinary rank-nullity and exactness give
$\dim Q_k=\beta_k+\beta_{k+1}$, hence
\[
 \sum_k\dim Q_k\,t^k
       =(1+t)\sum_{k\geq1}\beta_k t^{k-1}.
\]
This also covers a zero-dimensional carrier, for which $Q=0$.
For an unbounded carrier, the witness-box construction of
Corollary~\ref{A-cor:polyhedral-quotient-positive} preserves
its single-subdivision carrier counts exactly.
Apply the bounded argument to that relative carrier;
no transversality condition is involved.
Finally sum over the original carriers.
\end{proof}

\begin{remark}
The unbounded reduction uses bounded relative cellular pairs;
it does not apply an all-faces transversality theorem to the
artificial box faces.
The double-complex argument is stronger than total acyclicity
and a double root alone: two contractible two-term complexes in
degrees $(0,1)$ and $(3,4)$ have dimension polynomial
$1+t+t^3+t^4=(1+t)^2(1-t+t^2)$.
Exactness in both directions is the additional ingredient.
\end{remark}

\section{Any number of mutually transverse subdivisions}
\label{A-subsec:multi-quotient-positive}
This appendix extends the nonnegative pair quotient of Appendix~\ref{A-subsec:bounded-quotient-positive} to any number $m$ of mutually transverse subdivisions. Lemma~\ref{A-lem:exact-multi-ranks} extends the rank identity of Lemma~\ref{A-lem:exact-double-ranks} to $m$ directions; Theorem~\ref{A-thm:local-multi-quotient} and Corollary~\ref{A-cor:polyhedral-multi-quotient} then give the nonnegative quotient, by an induction on successive relative-chain quotients.

\begin{lemma}[Rank identity for $m$ directions]
\label{A-lem:exact-multi-ranks}
Let $m\geq1$, and let $D=\bigoplus_{p\in\mathbb Z^m}D^p$ be a
finite-dimensional complex supported in finitely many
multidegrees. Suppose its differentials $d_1,\ldots,d_m$ have
the unit coordinate degrees, square to zero and anticommute
pairwise. Write $\mathbf 1=(1,\ldots,1)$.
Assume that the complex is exact in each direction, and put
\[
 \rho_p=\operatorname{rank}
   (d_m\cdots d_1:D^{p}\longrightarrow D^{p+\mathbf 1}),
\]
with $\rho_p=0$ outside the support. Then
\[
 \dim D^{p}=\sum_{\varepsilon\in\{0,1\}^m}\rho_{p-\varepsilon}.
\]
\end{lemma}
\begin{proof}
We induct on $m$. For $m=1$, exactness and rank-nullity give
$\dim D^p=\rho_p+\rho_{p-1}$.
For $m=2$ this is Lemma~\ref{A-lem:exact-double-ranks}; the
following step from $m-1$ to $m\geq2$ is the same argument.
Write $p=(p_1,q)$ with $q\in\mathbb Z^{m-1}$, and put
$I^{p_1,q}=\operatorname{im}(d_1:D^{p_1-1,q}\to D^{p_1,q})$.
By anticommutation, each slice $I^{p_1,*}$ is closed under
$d_2,\ldots,d_m$.
On slice $p_1$ replace each of $d_2,\ldots,d_m$ by
$(-1)^{p_1}$ times itself. The adjusted differentials still
square to zero and anticommute pairwise, and $d_1$ commutes
with them.
Exactness in the first direction gives short exact sequences
\[
 0\longrightarrow I^{p_1,*}\longrightarrow D^{p_1,*}
    \xrightarrow{d_1} I^{p_1+1,*}\longrightarrow0
\]
of complexes for each adjusted differential.
Each slice $D^{p_1,*}$ is exact in the directions $2,\ldots,m$,
because it contains every line in those directions through its
points. Starting to the left of the finite support, the long
exact cohomology sequences in these directions show inductively
that every $I^{p_1,*}$ is exact in all of them.
The rank of the adjusted composite $d_m\cdots d_2$ on
$I^{p_1+1,q}$ equals $\rho_{p_1,q}$, because $d_1$ maps
$D^{p_1,q}$ onto $I^{p_1+1,q}$ and sign adjustments do not
affect ranks. The identity for $m-1$ directions, applied to
$I^{p_1+1,*}$, therefore gives
\[
 \dim I^{p_1+1,q}
   =\sum_{\varepsilon'\in\{0,1\}^{m-1}}\rho_{p_1,q-\varepsilon'}.
\]
Adding this formula to the one for $I^{p_1,q}$, and using
$\dim D^{p_1,q}=\dim I^{p_1,q}+\dim I^{p_1+1,q}$,
proves the assertion.
\end{proof}

\begin{theorem}[Local quotients for $m$ subdivisions]
\label{A-thm:local-multi-quotient}
Let $E$ be a nonempty $e$-polytope and $m\geq1$. Let
$\SSS_1,\ldots,\SSS_m$ be finite polyhedral subdivisions of $E$,
including all nonempty faces. Suppose they are mutually transverse
at every point of $\relint(E)$: if $A_i$ is the minimal
original $\SSS_i$-cell at such a point, then
\[
 \dim(A_1\cap\cdots\cap A_m)
       =e-\sum_{i=1}^m(e-\dim A_i).
\]
No transversality on the proper faces of $E$ is required.
For $J\subseteq[m]=\{1,\ldots,m\}$ let
$\SSS_J=\bigvee_{j\in J}\SSS_j$, with $\SSS_\varnothing$
the face complex of $E$, and define
\[
 P_{J,E}(t)=\sum_{\substack{A\in\SSS_J\\
                                  \operatorname{car}(A)=E}}t^{\dim A}.
\]
Then
\[
 \Delta_E(t)=\sum_{J\subseteq[m]}(-1)^{m-|J|}P_{J,E}(t)
                    \in(1+t)^m\mathbb Z_{\geq0}[t].
\]
No regularity assumption is needed.
\end{theorem}
\begin{proof}
We use real cellular chains relative to $(E,\partial E)$,
with the oriented polytopal cells themselves as bases.
Let $K_J$ be the relative complex for $\SSS_J$ and
$K=K_{[m]}$. For $J=\varnothing$, this is the single
relative fundamental $e$-cell.
Subdivision maps send each oriented cell to its fundamental
sum of refined cells. They are injective chain maps, by
disjoint relative-interior supports and cancellation of
internal oriented facets. These maps are coherent under
composition: subdividing a fundamental chain twice gives
the same fundamental chain in the final refinement.
We regard every $K_J$ as its image in $K$.

\paragraph{Multigrading.}
For a cell $C$ of the common refinement $\SSS_{[m]}$ with carrier $E$, let
$A_i(C)$ be its minimal original $\SSS_i$-cell and put
$p_i=e-\dim A_i(C)$. The minimal cell for any subfamily
is the intersection of the corresponding $A_i(C)$.
These cells have a common relative-interior point, and
the relative interior of their intersection is the
intersection of their relative interiors: locally all
inequalities other than the affine-hull equalities are
strict. In particular $C=\bigcap_{i=1}^m A_i(C)$.
Mutual transversality makes the $m$ conormal spaces a
direct sum in $\dir(E)^*$. A subfamily of a direct sum is
direct, so every subfamily of $\SSS_1,\ldots,\SSS_m$ is again
mutually transverse on $\relint(E)$, and the minimal cell of
$C$ for the subfamily indexed by $J$ has dimension
$e-\sum_{i\in J}p_i$. In particular, with $|p|=p_1+\cdots+p_m$,
\[
                    \dim C=e-|p|.
\]
Along a retained facet, each minimal original cell moves
to one of its faces; no $p_i$ decreases and their sum
increases by one. The relative boundary consequently
splits into $m$ differentials $d_i$ of the unit coordinate
degrees. Sorting the identity $\partial^2=0$ by multidegree
shows that they square to zero and anticommute pairwise.
This is a finite multicomplex supported in the first orthant
$\mathbb Z_{\geq0}^m$. Facets on $\partial E$ have
already been discarded.
The cohomology of $d_j$ is taken along the lines on which
all coordinates other than $p_j$ are fixed, and long exact
sequences are taken line by line.

For $I\subseteq[m]$, write $U_I=K_{[m]\setminus I}$
for its embedded image in $K$; use subscripts such as
$U_{12}$ for $U_{\{1,2\}}$, and write $I+j$ for $I\cup\{j\}$.
Let $A$ be a cell of $\SSS_J$ with carrier $E$, where
$J=[m]\setminus I$. Since $\SSS_J$ refines $\SSS_j$ for
$j\in J$, the relative interior of $A$ lies in the relative
interior of a single $\SSS_j$-cell. A refined cell of the
same dimension in the subdivision image of $A$ has its
relative interior in $\relint(A)$, hence the same minimal
original cells for all $j\in J$. The dimension formula for the
subfamily indexed by $J$ then forces $p_i=0$ for $i\in I$.
Thus the image of $A$ lies in a single multidegree, with
$|p|=e-\dim A$. Hence $U_I$ is multigraded and supported on
$p_i=0$ for $i\in I$.
It is closed under the total boundary and hence, by its
multigrading, under each component. Its differentials $d_i$
with $i\in I$ vanish, since they would land at $p_i=1$.
By coherence, $U_{I'}\subseteq U_I$ when $I\subseteq I'$, and
\[
 U_\varnothing=K,\qquad U_{[m]}=\RR[E].
\]
Since subdivision maps are injective and the image of a
$c$-cell lies in ordinary degree $e-|p|=c$,
\begin{equation}\label{A-eq:multi-cell-count}
 \sum_p\dim U_I^p\,t^{e-|p|}=P_{[m]\setminus I,E}(t).
\end{equation}

\paragraph{Directional homology of the subspaces.}
For $I\subseteq[m]$ and $j\notin I$, the following
identification is natural under all the embedded inclusions:
\begin{equation}\label{A-eq:multi-directional-homology}
 H_{d_j}^{a}(U_I)=
 \begin{cases}
 U_{I+j},&a=0,\\
 0,&a\ne0.
 \end{cases}
\end{equation}
Here $a=p_j$ and the other gradings are retained.
We prove the assertion using explicit fundamental-cycle representatives, rather than an abstract homology isomorphism.
Put $J=[m]\setminus I$. The $d_j$-complex of $U_I=K_J$ splits
into blocks indexed by carrier-$E$ cells $A$ of
$\SSS_{J\setminus\{j\}}$.
The minimal subfamily cells are the intersections just
described. Along a $d_j$-facet the coordinates $p_i$ with
$i\in J\setminus\{j\}$ do not change, so the corresponding
minimal cells move to faces of the same dimensions, hence
are the same cells. Thus their intersection $A$ remains fixed.

The block over $A$ is precisely the relative cellular
complex of the $\SSS_j$-induced subdivision of
$(A,\partial A)$, read in degree
$p_j=\dim A-\dim C$. Cells in $\relint(A)$ have
carrier $E$, even if $A$ touches $\partial E$.
A facet on $\partial A$ changes the minimal $\SSS_i$-cell
for some $i\in J\setminus\{j\}$, so it is a term of that
$d_i$, or it lies in $\partial E$ and was already discarded.
Since $A$ is bounded and convex, the only homology is
its relative fundamental cycle at $p_j=0$. These cycles
are exactly the embedded images in $U_{I+j}$ of the cells $A$.
Coherence of subdivision maps proves naturality.
For $J\setminus\{j\}=\varnothing$ the block is the
subdivision of $(E,\partial E)$ itself, with the same conclusion.

There are no incoming chains at $p_j=-1$. Consequently
these zero-degree homology groups are kernels: $U_{I+j}$ is the kernel of $d_j$ on
$U_I$ in the hyperplane $p_j=0$. More generally, in every
multigraded subquotient of $K$ the $d_l$-cohomology at
$p_l=0$ is the kernel of $d_l$ there.

\paragraph{Subfamilies.}
Fix $j\in[m]$, and let $\SSS'$ be the family obtained by
omitting $\SSS_j$, indexed by $[m]\setminus\{j\}$ in the
inherited order. It is a family of $m-1$ subdivisions of $E$,
mutually transverse on $\relint(E)$; for $m=1$ it is empty.
Its relative complex $K'$ is
$K_{[m]\setminus\{j\}}$, embedded in $K$ as $U_j$. By the
homogeneity shown above, the multigrading of $K'$ is that of
$K$ restricted to the hyperplane $p_j=0$; the embedding is a
multigraded chain map, so it identifies each differential of
$K'$ with the corresponding $d_i$, $i\neq j$. By coherence,
the subspace $U'_I$ of $K'$ attached to
$I\subseteq[m]\setminus\{j\}$ is $U_{I+j}$.

\paragraph{Successive quotients.}
For $0\leq k\leq m$ put
\[
 Q_k=K/(U_1+\cdots+U_k),\qquad Q_0=K.
\]
These are multicomplexes supported in the first orthant.
Call a family \emph{eligible} if it consists of $m\geq0$
finite polyhedral subdivisions of a nonempty polytope $E$,
including all nonempty faces, mutually transverse at every
point of $\relint(E)$; for $m=0$ the family is empty and
$K=\RR[E]$. We prove the following statement $\mathrm P(k)$,
for every eligible family and every $0\leq k\leq m$, by
induction on $m$ and, for a fixed family, on $k$.
\begin{itemize}
\item[(a)] In every multidegree,
 $\dim Q_k=\sum_{I\subseteq[k]}(-1)^{|I|}\dim U_I$.
\item[(b)] $Q_k$ is $d_i$-exact for every $i\leq k$.
\item[(c)] For every $l>k$:
 \begin{itemize}
 \item[(c1)] $H_{d_l}^a(Q_k)=0$ for $a\neq0$;
 \item[(c2)] the kernel of $d_l$ on $Q_k$ in the hyperplane
  $p_l=0$ is the image of $U_l$;
 \item[(c3)] $U_l\cap(U_1+\cdots+U_k)=U_{1l}+\cdots+U_{kl}$.
 \end{itemize}
\end{itemize}
For $m=0$ there is nothing to prove: $K=\RR[E]$, and (b) and
(c) are empty. For $k=0$, statement (a) is trivial, (b) is
empty, and (c1), (c2) are \eqref{A-eq:multi-directional-homology}
with $I=\varnothing$; (c3) reads $U_l\cap0=0$.

Now let $m\geq1$. Assume $\mathrm P$ for every eligible family
of $m-1$ subdivisions and every $k\leq m-1$, and assume
$\mathrm P(k)$ for $\SSS_1,\ldots,\SSS_m$ with some $k<m$.
Put $j=k+1$, and let
$\SSS'$ be the family obtained by omitting $\SSS_j$, as in the
previous paragraph. Since $j=k+1$, its first $k$ members are
$\SSS_1,\ldots,\SSS_k$, and its quotients are
$Q'_k=K'/(U'_1+\cdots+U'_k)$.

\emph{The piece.} Let $V$ be the image of $U_j$ in $Q_k$.
By (c3) with $l=j$,
\[
 V\cong U_j/\bigl(U_j\cap(U_1+\cdots+U_k)\bigr)
  =U_j/(U_{1j}+\cdots+U_{kj})=Q'_k,
\]
an identification of multicomplexes in the directions other
than $j$. Moreover $V$ lies in the hyperplane $p_j=0$, and
$d_j$ vanishes on it. Since $k\leq m-1$, statement $\mathrm P(k)$ holds for $\SSS'$ by induction on $m$, and it gives the following: $V$ is $d_i$-exact for $i\leq k$;
for $l>j$, its $d_l$-cohomology vanishes off $p_l=0$, and its
$d_l$-kernel at $p_l=0$ is the image of $U'_l=U_{jl}$; and in
every multidegree
\[
 \dim V=\sum_{I\subseteq[k]}(-1)^{|I|}\dim U_{I+j}.
\]
We use the short exact sequence of multicomplexes
\[
 0\longrightarrow V\longrightarrow Q_k\longrightarrow
   Q_{k+1}=Q_k/V\longrightarrow0
\]
and its long exact sequences in each direction.

\emph{Directions $i\leq k$.} Both $V$ and $Q_k$ are
$d_i$-exact, hence so is $Q_{k+1}$.

\emph{Direction $j$.} By (c1) and (c2) with $l=j$, the
$d_j$-cohomology of $Q_k$ is concentrated at $p_j=0$, where it
is the kernel, the image of $U_j$, which is $V$. The
$d_j$-cohomology of $V$ is $V$ itself, at $p_j=0$, and the map
between them is the identity of $V$. The long exact sequence
shows that $Q_{k+1}$ is $d_j$-exact.

\emph{Directions $l>j$.} The $d_l$-cohomology of $V$ and of
$Q_k$ vanishes off $p_l=0$. Hence that of $Q_{k+1}$ vanishes
in degrees $a\geq1$, and in negative degrees there is nothing.
This is (c1) for $k+1$. Since $H^1_{d_l}(V)=0$, the map from
$H^0_{d_l}(Q_k)$ to $H^0_{d_l}(Q_{k+1})$ is onto. Both are kernels at $p_l=0$, so the kernel of $d_l$ on $Q_{k+1}$
at $p_l=0$ is the image of $U_l$. This is (c2) for $k+1$.
For (c3), let $x\in U_l\cap(U_1+\cdots+U_{k+1})$. Its image in
$Q_k$ lies in $V$ and, since $U_l$ lies at $p_l=0$ with $d_l=0$,
in the $d_l$-kernel of $V$ at $p_l=0$. That kernel is the image
of $U_{jl}$. Choose $y\in U_{jl}$ with
$x-y\in U_1+\cdots+U_k$. As $U_{jl}\subseteq U_l$, statement
(c3) for $k$ gives
\[
 x-y\in U_l\cap(U_1+\cdots+U_k)=U_{1l}+\cdots+U_{kl}.
\]
Thus $x\in U_{1l}+\cdots+U_{k+1,l}$. The reverse inclusion
holds because $U_{il}\subseteq U_i\cap U_l$. This is (c3)
for $k+1$.

\emph{Dimensions.} In every multidegree,
\[
 \dim Q_{k+1}=\dim Q_k-\dim V
  =\sum_{I\subseteq[k]}(-1)^{|I|}\dim U_I
   -\sum_{I\subseteq[k]}(-1)^{|I|}\dim U_{I+j}
  =\sum_{I\subseteq[k+1]}(-1)^{|I|}\dim U_I.
\]
This is (a) for $k+1$, and completes the induction.

\paragraph{The dimension and the nonnegative quotient.}
By $\mathrm P(m)$ the quotient
\[
 D=Q_m=K/(U_1+\cdots+U_m)
\]
is exact in all $m$ directions. By (a) and
\eqref{A-eq:multi-cell-count}, with $J=[m]\setminus I$,
\[
 \sum_p\dim D^p\,t^{e-|p|}
   =\sum_{I\subseteq[m]}(-1)^{|I|}P_{[m]\setminus I,E}(t)
   =\Delta_E(t).
\]
Apply Lemma~\ref{A-lem:exact-multi-ranks} to $D$.
Each composite rank $\rho_q$ occurs at the $2^m$ multidegrees
$q+\varepsilon$, $\varepsilon\in\{0,1\}^m$, of ordinary degrees
$e-|q|-|\varepsilon|$. Hence
\[
 \Delta_E(t)=(1+t)^m
    \sum_{\rho_q>0}\rho_q\,t^{e-|q|-m}.
\]
A nonzero composite has nonzero target
$D^{q+\mathbf 1}$, whose ordinary degree is
$e-|q|-m\geq0$. The displayed quotient therefore
has nonnegative integer coefficients. In particular
$\Delta_E=0$ when $e<m$, as in
Proposition~\ref{A-prop:multiple-carrier-euler}.
\end{proof}

\begin{corollary}[Polyhedral quotients for $m$ subdivisions]
\label{A-cor:polyhedral-multi-quotient}
Let $\SSS_1,\ldots,\SSS_m$, with $m\geq1$, be finite polyhedral
subdivisions of a nonempty polyhedron $B$, mutually
transverse relative to every nonempty face of $B$, as in
Proposition~\ref{A-prop:multiple-carrier-euler}.
Then each carrier defect satisfies
$\Delta_E(t)\in(1+t)^m\mathbb Z_{\geq0}[t]$, and
\[
 \sum_{J\subseteq[m]}(-1)^{m-|J|}F_{\SSS_J}(t)
                         \in(1+t)^m\mathbb Z_{\geq0}[t],
\]
where $\SSS_\varnothing$ is the face complex of $B$.
Boundedness, pointedness and regularity are not required.
\end{corollary}
\begin{proof}
For a nonempty face $E$ of $B$, restricting each $\SSS_i$ to $E$
gives a subdivision of $E$, and the cells of each $\SSS_J$ with
carrier $E$ are cells of the restricted refinement.
Choose one closed box in $\aff(B)$ whose interior
contains relative-interior witnesses of every base face and of
every cell of all $2^m$ subfamily refinements.
The old-carrier preservation argument of
Corollary~\ref{A-cor:polyhedral-quotient-positive}
applies simultaneously to these finitely many complexes.
For each original carrier $E$, all $2^m$ carrier
polynomials are unchanged by truncation.
At points of the relative interior of the truncated
carrier no box constraint is active. Minimal original
cells and their intersections retain their local
dimensions, so mutual transversality holds there.
Apply Theorem~\ref{A-thm:local-multi-quotient} to this
bounded relative carrier. Transfer its nonnegative
quotient to the original carrier and sum over carriers.
\end{proof}

\begin{remark}\label{A-rem:multi-quotient-small-m}
For $m=1$ the induction shows that $K_1/\RR[E]$ is exact, the
relative statement in the proof of
Proposition~\ref{A-prop:one-subdivision-quotient}. For $m=2$ it
recovers the row and column exactness used for
Theorem~\ref{A-thm:bounded-quotient-positive} and
Lemma~\ref{A-lem:interior-quotient-positive}. For $m=3$ the
successive quotients are $K/U_1$, $K/(U_1+U_2)$ and $D$. The pieces added after $U_1$ are $U_2/U_{12}$ and
$U_3/(U_{13}+U_{23})=K_{12}/(K_1+K_2)$, the two-subdivision
quotient of $\SSS_1,\SSS_2$. Statement (c3) at $k=2$ is the
relation $U_3\cap(U_1+U_2)=U_{13}+U_{23}$, which is derived
from exactness, not assumed.
\end{remark}

\begin{remark}
By Remark~\ref{A-rem:multiple-euler-examples}, the power $m$ is sharp
also for the nonnegative quotient of
Corollary~\ref{A-cor:polyhedral-multi-quotient};
Section~\ref{sec:several-switches} interprets these sums for
simultaneous switches.
\end{remark}

\begin{remark}[Hyperplane arrangements]\label{A-rem:arrangement-tutte}
Without mutual transversality the power of $1+t$ can drop; for central
hyperplane arrangements we compute the exact power. Let
$H_1,\ldots,H_m$ be linear hyperplanes of $\RR^d$ (repetitions are
allowed), let $\SSS_i$ be the subdivision of $\RR^d$ into $H_i$ and its
two closed half-spaces, and let $\mathcal M$ be the matroid of the normal
vectors on $[m]$, with Tutte polynomial $T_{\mathcal M}$. Take $B=\RR^d$,
which has one face, and $\SSS_\varnothing=\{\RR^d\}$, so that
$F_{\SSS_\varnothing}=t^d$, as in
Proposition~\ref{A-prop:multiple-carrier-euler}. Then
\[
 \Delta(t)=\sum_{J\subseteq[m]}(-1)^{m-|J|}F_{\SSS_J}(t)
 =(-1)^{m-\operatorname{rk}\mathcal M}\,t^{\,d-\operatorname{rk}\mathcal M}\,
 T_{\mathcal M}(1+t,0).
\]
Indeed, the cells of $\SSS_J$ (each counted once, as a set) are exactly
the closed faces of the arrangement $\{H_j\}_{j\in J}$. The indices
$j\in J$ such that $H_j$ contains a given face form a set $G$ that is
closed in $\mathcal M|_J$: if $j\in J$ lies in the closure of $G$, then
$H_j$ contains $X_G=\bigcap_{i\in G}H_i$, which contains the face. The
face has dimension $d-\operatorname{rk}G$, and the relative interiors of
the faces with this $G$ are exactly the regions of the restriction of the
arrangement to $X_G$, whose matroid is $(\mathcal M/G)|_{J\setminus G}$
(parallel elements may occur). By Zaslavsky's theorem \cite{Zaslavsky}, a central arrangement
has $(-1)^{\operatorname{rk}\mathcal N}\chi_{\mathcal N}(-1)$ regions,
where $\chi_{\mathcal N}$ is the characteristic polynomial of its matroid $\mathcal N$. For an arrangement in a space $V$, the characteristic polynomial of the arrangement is $q^{\dim V-\operatorname{rk}\mathcal N}\chi_{\mathcal N}(q)$. Moreover, $\chi_{\mathcal N}$ depends only on the lattice of flats, so parallel elements do no harm. With Whitney's expansion \cite{Whitney} of $\chi_{\mathcal N}$,
in its matroid form \cite{BrylawskiOxley}, a central arrangement with matroid $\mathcal N$ on
a set $R$ has $\sum_{P\subseteq R}(-1)^{|P|-\operatorname{rk}_{\mathcal
N}P}$ regions. Since $\operatorname{cl}_{\mathcal M|_J}G=J\cap
\operatorname{cl}_{\mathcal M}G$, the pairs $(J,G)$ with $G$ a flat of
$\mathcal M|_J$ correspond one to one, via $J=G\sqcup R$, to the pairs
$(G,R)$ with $G\subseteq[m]$ arbitrary and
$R\subseteq[m]\setminus\operatorname{cl}_{\mathcal M}G$. Sum over $R$
first: only $P=[m]\setminus\operatorname{cl}_{\mathcal M}G$ survives, the
signs combine to
$(-1)^{(m-\operatorname{rk}\mathcal M)-(|G|-\operatorname{rk}G)}$, and the
remaining sum, over all subsets $G\subseteq[m]$, is the subset expansion
of $T_{\mathcal M}(1+t,0)$.

The matroid $\mathcal M$ has no loops, since every $H_j$ is a proper
subspace. The polynomial $T_{\mathcal M}$ has nonnegative coefficients and
is multiplicative over the connected components of $\mathcal M$; for a
connected loopless $\mathcal N$ the polynomial $T_{\mathcal N}(x,0)$ has
constant term $0$ and a positive coefficient of $x$ (Crapo's invariant
\cite{Crapo, BrylawskiOxley}); and $T_{\mathcal M}(x,0)$ has leading term
$x^{\operatorname{rk}\mathcal M}$. Hence $\Delta\neq0$, its nonzero
coefficients are exactly those in degrees
$d-\operatorname{rk}\mathcal M,\ldots,d$, they all have the sign
$(-1)^{m-\operatorname{rk}\mathcal M}$, and $1+t$ divides $\Delta$ exactly
$\kappa(\mathcal M)$ times, where $\kappa(\mathcal M)$ is the number of
connected components of $\mathcal M$. A loopless one-element component is
a coloop, so $\kappa(\mathcal M)=m$ exactly when every element is a
coloop, that is, when the normals are linearly independent. At a point
$v$ the minimal cell of $\SSS_i$ containing $v$ is $H_i$ if $v\in H_i$,
and a closed half-space otherwise; so independent normals give mutual
transversality at every point, and at the origin mutual transversality
means independent normals. So $(1+t)^m$ divides $\Delta$ if and only if
the $\SSS_i$ are mutually transverse, and then $\Delta=t^{d-m}(1+t)^m$.
When $m-\operatorname{rk}\mathcal M$ is odd, every nonzero coefficient of
$\Delta$ is negative, so the transversality hypothesis of
Corollary~\ref{A-cor:polyhedral-multi-quotient} cannot be dropped; and four
distinct lines through the origin in $\RR^2$ give $\Delta=(1+t)(3+t)$, positive but
not divisible by $(1+t)^4$. For three planes through a common line in
$\RR^3$, $T_{\mathcal M}=x^2+x+y$ and $\Delta=-t(1+t)(2+t)$.
\end{remark}

\section{A binomial bound for any number of subdivisions}
\label{A-sec:multi-binomial}

Throughout this section $\SSS_1,\ldots,\SSS_m$, with $m\geq1$, are finite
polyhedral subdivisions of a nonempty $d$-polyhedron $B$, including all
nonempty faces, mutually transverse relative to every nonempty face of $B$
as in Proposition~\ref{A-prop:multiple-carrier-euler}. We write
\[
 \Delta(t)=\sum_{J\subseteq[m]}(-1)^{m-|J|}F_{\SSS_J}(t)
          =\sum_{E}\Delta_E(t),
\]
the sum running over the nonempty faces $E$ of $B$. For a cell $C$ of
the full refinement with carrier $E$, where $e=\dim E$, put
$\alpha_i(C)=e-\dim A_i(C)$, where $A_i(C)$ is its minimal original
$\SSS_i$-cell. We call $C$ \emph{fully mixed} if $\alpha_i(C)\geq1$
for every $i$. No regularity is assumed in this section.

\subsection{Localization}
\begin{lemma}[Localization]\label{A-lem:localization}
Let $E$ be a nonempty $e$-polytope with finite polyhedral subdivisions
$\SSS_1,\ldots,\SSS_m$, including all nonempty faces, mutually transverse
at every point of $\relint(E)$, and let $p\in\relint(E)$. Every cell of
every $\SSS_J$ containing $p$ has carrier $E$. Put
\[
 L_p(t)=\sum_{J\subseteq[m]}(-1)^{m-|J|}
   \sum_{\substack{A\in\SSS_J\\ p\in A}}t^{\dim A}.
\]
Write $\Delta_E=(1+t)^mR_E$ and $L_p=(1+t)^mR_{(p)}$ with the quotients of
Theorem~\ref{A-thm:local-multi-quotient}, the second for the subdivisions
induced on a small box around $p$. Then
\[
 R_E\geq R_{(p)}\qquad\text{and}\qquad \Delta_E\geq L_p
\]
coefficientwise. If $C_0$ is the cell of $\SSS_{[m]}$ with
$p\in\relint(C_0)$, $k=\dim C_0$ and $\alpha_i=\alpha_i(C_0)$, then
\begin{equation}\label{A-eq:local-product-defect}
 L_p(t)=t^k\prod_{i=1}^m\bigl(a_i(t)-t^{\alpha_i}\bigr),
\end{equation}
where $a_i(t)$ counts, by dimension, all cones of the local fan of
$\SSS_i$ at $p$ modulo its lineality space, including the zero cone.
\end{lemma}
\begin{proof}
Let $K$, $U_I$ and $D=K/(U_1+\cdots+U_m)$ be as in the proof of
Theorem~\ref{A-thm:local-multi-quotient}. A cell contains $p$ if and only if
it contains $C_0$, the least cell containing $p$; such a cell meets
$\relint(E)$ at $p$, so its carrier is $E$.
Let $K_{\mathrm{out}}$ be the span of the cells with carrier $E$ that do not
contain $C_0$. The faces of such a cell do not contain $C_0$, so
$K_{\mathrm{out}}$ is a multigraded subcomplex, and $K/K_{\mathrm{out}}$ has as
basis the cells containing $C_0$.

Choose a closed box $W$ in $\aff(E)$ around $p$, so small that
$W\subseteq\relint(E)$ and $W$ meets only the cells containing $p$.
The induced subdivisions of the polytope $W$ include all nonempty faces and
are mutually transverse on $\operatorname{int}(W)$, so they satisfy the
hypotheses of Theorem~\ref{A-thm:local-multi-quotient}. The cells of their common refinement with carrier $W$ are
the sets $C\cap W$ with $C\supseteq C_0$; they have the dimensions of the
corresponding $C$, and distinct $C$ give distinct sets. A facet of
$C\cap W$ is either $C'\cap W$ for a facet $C'$ of $C$ containing $C_0$,
or $C$ intersected with a facet of $W$; the latter lies in $\partial W$
and is discarded. Hence the relative cellular complex of
$(W,\partial W)$ is $K/K_{\mathrm{out}}$, with the same incidence numbers and,
since the local minimal cells have the same codimensions, the same
multigrading. Projecting the subdivision chain of a cell $A$ of
$\SSS_{[m]\setminus\{i\}}$ keeps its top pieces containing $C_0$: nothing
if $p\notin A$, and otherwise the subdivision chain of $A\cap W$ in the
local refinement, with the same orientations. Every local cell arises in
this way. Consequently
\[
 D_{(p)}=K/(K_{\mathrm{out}}+U_1+\cdots+U_m)
\]
is the multicomplex of Theorem~\ref{A-thm:local-multi-quotient} for the
local model, and the projection $f:D\to D_{(p)}$ is onto in every multidegree.
By statement (a) of $\mathrm P(m)$ in that proof, the dimension
polynomial of $D_{(p)}$ is $L_p$. The composite $d_m\cdots d_1$ commutes with $f$, so $f$ maps its
image in $D^q$ onto its image in $(D_{(p)})^q$. Therefore every composite
rank of $D$ is at least the corresponding rank of $D_{(p)}$, and
Lemma~\ref{A-lem:exact-multi-ranks}, applied to both complexes, gives
$R_E\geq R_{(p)}$; multiplying by $(1+t)^m$ gives $\Delta_E\geq L_p$.

For \eqref{A-eq:local-product-defect}, the conormal spaces $N_i$ of the
minimal cells at $p$ form a direct sum in $\dir(E)^*$. Choose subspaces
$X_i\subseteq\dir(E)$ with $N_j|_{X_i}=0$ for $j\ne i$ and
$N_i|_{X_i}$ a perfect pairing, and let $X_0$ be the common kernel of
the $N_i$. Then $\dir(E)=X_0\oplus X_1\oplus\cdots\oplus X_m$,
$\dim X_0=k$, $\dim X_i=\alpha_i$, and
$\dir(A_i(C_0))=X_0\oplus\bigoplus_{l\ne i}X_l$.
Near $p$, each cell of $\SSS_i$ through $p$ coincides with $p$ plus its
tangent cone, whose lineality space contains $\dir(A_i(C_0))$. Thus
$\SSS_i$ is locally $\dir(A_i(C_0))\times\Sigma_i$, where $\Sigma_i$ is a
complete fan in $X_i$ with least cone $\{0\}$, and cells through $p$
correspond to cones of the same dimension. The local refinement
$\SSS_J$ is $X_0\times\prod_{i\in J}\Sigma_i\times\prod_{i\notin J}X_i$,
with polynomial $t^k\prod_{i\in J}a_i\prod_{i\notin J}t^{\alpha_i}$,
and the alternating sum factors as stated.
\end{proof}

\begin{lemma}[Cones of a complete pointed fan]\label{A-lem:pointed-fan-count}
Let $\Sigma$ be a complete fan in $\RR^b$, $b\geq1$, whose cones are
pointed, and let $a(t)$ count its cones by dimension. Then
$a(t)-t^b\geq(1+t)^b$.
\end{lemma}
\begin{proof}
Let $\sigma$ be a maximal cone; it is pointed of dimension $b$. For
$1\leq j\leq b$, its $j$-dimensional faces correspond to the
$(j-1)$-faces of a compact cross-section, a $(b-1)$-polytope, so by
Lemma~\ref{A-lem:face-coface-count} there are at least $\binom bj$ of them,
and they are cones of $\Sigma$. The zero cone gives the constant term.
Since $\sigma\ne\RR^b$, the fan has at least two maximal cones, so the
coefficient of $t^b$ in $a-t^b$ is at least one.
\end{proof}

For a regular subdivision the local fan is the normal fan of a
full-dimensional gradient polytope, and the count in the proof of
Theorem~\ref{A-thm:transverse-binomial} gives the same bound; the lemma
does not need regularity.

\subsection{The bound}
\begin{theorem}\label{A-thm:multi-binomial}
If $\Delta\ne0$ and $r$ is its lowest degree, then
$0\leq r\leq d-m$ and
\[
 \Delta(t)\geq t^r(1+t)^{d-r}
\]
coefficientwise.
\end{theorem}
\begin{proof}
\emph{The lowest degree.} By Proposition~\ref{A-prop:multiple-carrier-euler},
\[
 \Delta(t)=\sum_E\ \sum_{\operatorname{car}(C)=E}
   t^{\dim C}\prod_{i=1}^m\bigl(1-(-t)^{\alpha_i(C)}\bigr).
\]
Only fully mixed cells contribute, and each contributes a polynomial
with lowest term $t^{\dim C}$. Hence the lowest nonzero coefficient of $\Delta$ is in the degree equal to the least dimension of a fully mixed cell and equals the
number of such cells; in particular $\Delta\ne0$ if and only if a fully
mixed cell exists, and $r$ is that least dimension. Fix a fully mixed
$r$-cell $C_0$ with carrier $E$ of dimension $e$, ranks
$\alpha_i=\alpha_i(C_0)\geq1$ with $\sum_i\alpha_i=e-r$, and a point
$p\in\relint(C_0)$. Then $r\leq e-m\leq d-m$.

\emph{A local bound.} Let $C$ be a fully mixed $c$-cell with carrier
$E'$, $h=\dim E'$, and minimal-cell codimensions $\beta_i\geq1$. Apply
Lemma~\ref{A-lem:localization} at a point of $\relint(C)$; for an unbounded
carrier, first truncate as in the proof of
Corollary~\ref{A-cor:polyhedral-multi-quotient}, with a box whose interior
also contains that point. By Lemma~\ref{A-lem:pointed-fan-count},
\begin{equation}\label{A-eq:multi-local-binomial}
 \Delta_{E'}(t)\geq t^c\prod_{i=1}^m(1+t)^{\beta_i}=t^c(1+t)^{h-c}.
\end{equation}

\emph{A lift to every coface.} Let $E'\supseteq E$ be a face of
dimension $h=e+j$. We show that $E'$ contains a fully mixed cell of
dimension at most $r+j$. Use the splitting
$\dir(E)=X_0\oplus X_1\oplus\cdots\oplus X_m$ of the proof of
Lemma~\ref{A-lem:localization} at $p$, and a complement $V$ of $\dir(E)$ in
$\dir(E')$. Rows tight on $E'$ are equalities of $\aff(E')$; the other
rows tight at $p$ cut out the tangent cone $\dir(E)+Q$ of $E'$ at $p$,
where $Q\subseteq V$ is a full-dimensional polyhedral cone. Its lineality
space is $\dir(E)$, because $p\in\relint(E)$ and $E$ is a face, so $Q$ is
pointed. The cell $A_i=A_i(C_0)$ is also the minimal $\SSS_i$-cell at
$p$ in $E'$. Near $p$, inside $E'$, the subdivision $\SSS_i$ is
$\dir(A_i)\times\Phi_i$, where $\Phi_i$ is a finite fan covering
$X_i\times Q$. Since $Q$ is pointed, $X_i\times\{0\}$ is a face of
$X_i\times Q$; so for every cone $\sigma$ of $\Phi_i$ the intersection
$\sigma\cap(X_i\times\{0\})$ is a face of $\sigma$ and a cone of
$\Sigma_i$.

Fix $v\in\operatorname{int}(Q)$. The sets $\sigma\cap(X_i\times\{v\})$,
$\sigma\in\Phi_i$, form a finite complete polyhedral subdivision of
$X_i\times\{v\}$, and this subdivision has a vertex. Otherwise all its
cells have one common lineality space $L\ne0$: a polyhedron and its faces
have the same lineality space, and the full cells are connected through
common facets, since the complement of the codimension-two skeleton is
connected. Take a full cone $\sigma$ whose section is a full cell, and a
point $(x,v)$ of that cell. Then $(x+l,v)\in\sigma$ for all $l\in L$;
since $\sigma$ is a cone, $(sx+l,sv)\in\sigma$ for all $s>0$ and $l\in L$,
and letting $s\to0$ gives $L\times\{0\}\subseteq\sigma$. Then the cone
$\sigma\cap(X_i\times\{0\})$ of $\Sigma_i$ contains a line, which is
impossible.

Choose a vertex $x_i$ of the section of $\Phi_i$ at $v$ for each $i$.
For $s>0$, $sx_i$ is a vertex of the section at $sv$. The point
$q_s=p+(0,sx_1,\ldots,sx_m,sv)$, in the coordinates of
$X_0\oplus X_1\oplus\cdots\oplus X_m\oplus V$, lies in $\relint(E')$ and,
for small $s$, near $p$; there $\SSS_i$ depends only on the $X_i$ and $V$
coordinates. Let $M_i$ be the cone of $\Phi_i$ with $(sx_i,sv)$ in its
relative interior. Because the affine subspace $H=X_i\times\{sv\}$ passes
through a relative-interior point of $M_i$, we have
$\relint(M_i\cap H)=\relint(M_i)\cap H$, so $M_i\cap H$ is the vertex, and
$0=\dim(M_i\cap H)\geq\dim M_i-\dim V$. Thus $\dim M_i\leq j$, and the
minimal $\SSS_i$-cell at $q_s$ has dimension at most
$j+\dim A_i=h-\alpha_i$, that is, codimension $\beta_i\geq\alpha_i\geq1$
in $E'$. By mutual transversality at $q_s$, the cell of the common refinement there has dimension $c'=h-\sum_i\beta_i\leq h-(e-r)=r+j$, and it is fully
mixed.

\emph{Summing over cofaces.} On such a coface, $c'\geq r$ by the first
step, and \eqref{A-eq:multi-local-binomial} gives
\[
 \Delta_{E'}(t)\geq t^{c'}(1+t)^{r+j-c'}(1+t)^{e-r}
             \geq t^{r+j}(1+t)^{e-r}.
\]
By Lemma~\ref{A-lem:face-coface-count}, $E$ has at least $\binom{d-e}{j}$
cofaces of dimension $e+j$, for $0\leq j\leq d-e$. Distinct cofaces are
distinct carriers, and every other carrier contribution is nonnegative by
Corollary~\ref{A-cor:polyhedral-multi-quotient}. Therefore
\[
 \Delta(t)\geq t^r(1+t)^{e-r}\sum_{j=0}^{d-e}\binom{d-e}{j}t^j
          =t^r(1+t)^{d-r}.
\]
\end{proof}

\begin{corollary}[Terminal support]\label{A-cor:multi-terminal-support}
Either $\Delta=0$, or the positive coefficients of $\Delta$ occur exactly
in the degrees $r,r+1,\ldots,d$ for some $0\leq r\leq d-m$. For $m=1$,
where mutual transversality holds automatically,
this holds for $F_{\SSS}-F_B$, for every finite polyhedral subdivision $\SSS$ of $B$, and $F_{\SSS}-F_B$ vanishes exactly when $\SSS$ is the face complex of $B$; otherwise $F_{\SSS}-F_B\geq t^r(1+t)^{d-r}$ with $r\leq d-1$.
\end{corollary}
\begin{proof}
Below $r$ every coefficient vanishes by the definition of $r$. From $r$
to $d$, Theorem~\ref{A-thm:multi-binomial} gives, in each degree $k$, a coefficient at least $\binom{d-r}{k-r}\geq1$. No coefficient is negative, by
Corollary~\ref{A-cor:polyhedral-multi-quotient}. For $m=1$, a subdivision
other than the face complex has a cell of smaller dimension than its
carrier, which is fully mixed: some face $E$ of $B$, of dimension $e$,
is not a cell, so at least two $e$-cells have carrier $E$, and two of
them share a facet that meets $\relint(E)$ (connect them through facets
meeting $\relint(E)$, as in the proof of Lemma~\ref{A-lem:polyhedral-tool}).
\end{proof}

\begin{remark}\label{A-rem:multi-binomial-regularity}
For $m=2$, Theorem~\ref{A-thm:multi-binomial} and
Corollary~\ref{A-cor:multi-terminal-support} give the conclusions of
Theorems~\ref{A-thm:terminal-support}, \ref{A-thm:polyhedral-terminal-support}
and~\ref{A-thm:transverse-binomial} without the regularity hypothesis. For
$m=1$, Corollary~\ref{A-cor:multi-terminal-support} contains the conclusion
of Theorem~\ref{A-thm:one-envelope-support} for an arbitrary finite
polyhedral subdivision. We keep the earlier proofs: they are local and
constructive, and for two regular subdivisions the lift in the proof of
Theorem~\ref{A-thm:transverse-binomial} gives more, a fully mixed cell with the same ranks on every coface.
\end{remark}

\subsection{Attainment}
\begin{corollary}[Bounded attainment for $m$ subdivisions]
\label{A-cor:multi-binomial-attainment}
For all integers $m\geq1$ and $0\leq r\leq d-m$ there are a bounded
$d$-polytope $B$ and $m$ regular affinity subdivisions of it, mutually
transverse relative to every nonempty face, with
$\Delta(t)=t^r(1+t)^{d-r}$.
\end{corollary}
\begin{proof}
First let the dimension be $r+m$. For $r\geq1$, let $W\subset\RR^r$ be a
full-dimensional bounded polytope with facet description
$\ell_k(w)\geq0$, and put
\[
 B_0=\{(x_1,\ldots,x_m,w):|x_i|\leq\ell_k(w)\text{ for all }i,k\};
\]
for $r=0$ put $B_0=[-1,1]^m$. As in the proof of
Corollary~\ref{A-cor:transverse-binomial-attainment}, $B_0$ is bounded of
dimension $r+m$. Let $\SSS_i$ be the affinity subdivision of
$\max(0,x_i)$; its wall is $x_i=0$.

Let $y$ be a relative-interior point of a face $E$. If $\ell_k(w)=0$ at
$y$ for some $k$, all the inequalities $|x_i|\leq\ell_k(w)$ are tight at
$y$, hence on $E$, so $x=0$ on $E$ and every $\SSS_i$ is trivial on $E$.
Otherwise, for $T=\{i:x_i(y)=0\}$, no inequality involving $x_i$ with
$i\in T$ is tight at $y$; so $\dir(E)$ contains the coordinate directions of the $x_i$ with $i\in T$, the forms $x_i$ with $i\in T$ are independent on $\dir(E)$, and the other walls miss $y$. Thus the family is mutually transverse
relative to every face. A fully mixed cell on a proper face would need
$x=0$ at a relative-interior point with every $\SSS_i$ nontrivial; by the first case, every $\ell_k(w)$ is then positive, so no inequality is tight there, since each involves some $x_i$, and that point would be interior to $B_0$. Hence proper carriers
contribute nothing. The only fully mixed cell with carrier $B_0$ is
$\{0\}\times W$ (the origin when $r=0$), of dimension $r$ with
all $\alpha_i=1$. By Proposition~\ref{A-prop:multiple-carrier-euler},
$\Delta=t^r(1+t)^m$.

Now take pyramids as in the proof of
Corollary~\ref{A-cor:transverse-binomial-attainment}. The homogenized
maxima keep the subdivisions regular, the coned refinements are the
refinements of the cones, and every $F_{\SSS_J}$ becomes
$(1+t)F_{\SSS_J}+1$. The $2^m$ added constants cancel in the alternating
sum, so $\Delta$ is multiplied by $1+t$. Coning raises the dimensions of
every cell, every intersection and every carrier by one, so mutual
transversality is kept on every face. After $d-r-m$ pyramids we obtain a
bounded $d$-polytope with $\Delta=t^r(1+t)^{d-r}$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\end{document}